\documentclass[11pt]{article}
\usepackage[a4paper,left=25mm,right=25mm,top=21.5mm,bottom=20.5mm,headheight=16pt,headsep=11pt,footskip=25pt]{geometry}
\usepackage{cmap}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[scaled=.98]{XCharter}
\usepackage{textcomp}
\usepackage[english]{babel}
\usepackage{amsmath,amssymb}
\usepackage[xcharter,scaled=.98]{newtxmath}
\usepackage{needspace}
\usepackage{multicol}
\usepackage{array}
\usepackage{url}
\usepackage[protrusion=true,expansion=false]{microtype}
\microtypesetup{letterspace=150}
\usepackage{xcolor}
\usepackage{colortbl}
\usepackage[unicode,colorlinks=true,bookmarksopen=true,bookmarksopenlevel=1,pdfpagemode=UseOutlines,hypertexnames=false]{hyperref}
\usepackage[user,abspage,lastpage]{zref}
\input{glyphtounicode}\pdfgentounicode=1
\DeclareUnicodeCharacter{2212}{\ensuremath{-}}\DeclareUnicodeCharacter{221A}{\ensuremath{\surd}}\DeclareUnicodeCharacter{2248}{\ensuremath{\approx}}
\DeclareUnicodeCharacter{25A1}{\raisebox{-.08em}{\ensuremath{\square}}\hskip.06em plus .05em\relax}\DeclareUnicodeCharacter{25CB}{\raisebox{-.02em}{\ensuremath{\bigcirc}}}
\DeclareUnicodeCharacter{2070}{\textsuperscript{0}}\DeclareUnicodeCharacter{2074}{\textsuperscript{4}}\DeclareUnicodeCharacter{2075}{\textsuperscript{5}}\DeclareUnicodeCharacter{2076}{\textsuperscript{6}}\DeclareUnicodeCharacter{2078}{\textsuperscript{8}}\DeclareUnicodeCharacter{2080}{\textsubscript{0}}
\DeclareUnicodeCharacter{2153}{\ensuremath{\tfrac13}}\DeclareUnicodeCharacter{2159}{\ensuremath{\tfrac16}}\DeclareUnicodeCharacter{0394}{\ensuremath{\Delta}}\DeclareUnicodeCharacter{03C0}{\ensuremath{\pi}}
\usepackage{tikz}
\usepackage{glyphsource}
\GlyphSourceBegin{TC}{0}{ZRPWXW+NotoSerifCJKsc-Regular}{-997 -1049 2929 1809}{880}{-120}{}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceMap{/CIDInit /ProcSet findresource begin
12 dict begin
begincmap
/CIDSystemInfo << /Registry (Adobe) /Ordering (UCS) /Supplement 0 >> def
/CMapName /Adobe-Identity-UCS def
/CMapType 2 def
1 begincodespacerange
<0000> <FFFF>
endcodespacerange
100 beginbfchar
<0570> <2FF1>
<0585> <300A>
<0586> <300B>
<0587> <300C>
<0588> <300D>
<0D60> <3777>
<10CC> <3AB7>
<10DA> <3AC4>
<136D> <3D31>
<17C9> <4137>
<1AC7> <4409>
<1B1A> <4453>
<2527> <4E00>
<2528> <4E01>
<252C> <4E03>
<2530> <4E07>
<2531> <4E08>
<2532> <4E09>
<2533> <4E0A>
<2534> <4E0B>
<2536> <4E0D>
<2545> <4E14>
<254A> <4E16>
<254C> <4E18>
<254D> <4E19>
<255D> <4E26>
<2565> <4E2D>
<2575> <4E38>
<2578> <4E3B>
<2583> <4E43>
<2585> <4E45>
<258E> <4E4B>
<2591> <4E4E>
<25A0> <4E58>
<25A1> <4E59>
<25A6> <4E5D>
<25A9> <4E5F>
<25C1> <4E73>
<25D0> <4E7E>
<25E1> <4E88>
<25E4> <4E8B>
<25E5> <4E8C>
<25E7> <4E8E>
<25EC> <4E91>
<25EE> <4E92>
<25F0> <4E94>
<2606> <4EA1>
<2608> <4EA2>
<260B> <4EA4>
<260D> <4EA5>
<260F> <4EA6>
<2619> <4EAC>
<261B> <4EAD>
<2633> <4EBA>
<263A> <4EC1>
<2647> <4ECA>
<264C> <4ECD>
<264D> <4ECE>
<2657> <4ED6>
<265A> <4ED8>
<2661> <4EDD>
<2668> <4EE3>
<266B> <4EE4>
<266C> <4EE5>
<2681> <4EF2>
<268D> <4EFB>
<26DD> <4F38>
<26E2> <4F3C>
<26EE> <4F46>
<26F9> <4F4D>
<26FE> <4F50>
<2704> <4F55>
<270A> <4F59>
<270B> <4F5A>
<270E> <4F5C>
<2731> <4F75>
<2743> <4F7F>
<274A> <4F83>
<274F> <4F86>
<2755> <4F8B>
<2771> <4F9D>
<278B> <4FAF>
<27A5> <4FBF>
<27AE> <4FC2>
<27CD> <4FD7>
<27D6> <4FDD>
<27DF> <4FE1>
<27EF> <4FEE>
<27F4> <4FF1>
<2800> <4FF8>
<2809> <4FFE>
<281A> <5009>
<2822> <500D>
<282A> <5012>
<283A> <501A>
<2843> <501F>
<2845> <5021>
<2849> <5023>
<284A> <5024>
<287C> <5041>
endbfchar
100 beginbfchar
<2886> <5047>
<28AD> <505C>
<28DA> <5074>
<28DD> <5076>
<290C> <5091>
<291D> <5099>
<2951> <50B3>
<2987> <50CF>
<2991> <50D5>
<29B1> <50E7>
<29D0> <50F5>
<29D7> <50F9>
<29E2> <5100>
<29EB> <5104>
<2A0E> <5117>
<2A5A> <5141>
<2A5D> <5143>
<2A62> <5146>
<2A65> <5148>
<2A66> <5149>
<2A69> <514B>
<2A76> <5154>
<2A92> <5165>
<2A96> <5167>
<2A99> <5169>
<2AA0> <516B>
<2AA3> <516C>
<2AA5> <516D>
<2AAB> <5171>
<2AB0> <5175>
<2AB1> <5176>
<2AB3> <5178>
<2AB9> <517C>
<2ACB> <518A>
<2ACE> <518D>
<2AEA> <51A0>
<2AF4> <51A5>
<2AFC> <51AC>
<2B04> <51B2>
<2B1D> <51C2>
<2B24> <51C6>
<2B56> <51E1>
<2B78> <51FA>
<2B8D> <5206>
<2B8F> <5207>
<2B92> <520A>
<2BA2> <5217>
<2BAA> <521D>
<2BB5> <5225>
<2BBC> <5229>
<2BBD> <522A>
<2BBE> <522B>
<2BC5> <5230>
<2BCE> <5236>
<2BD2> <5239>
<2BD6> <523B>
<2BE6> <5247>
<2BEA> <524A>
<2BEE> <524D>
<2BFC> <5256>
<2C1D> <5269>
<2C28> <526F>
<2C2F> <5272>
<2C57> <5289>
<2C7C> <529F>
<2C7D> <52A0>
<2C88> <52A9>
<2CCF> <52D9>
<2D07> <52FA>
<2D0C> <52FE>
<2D32> <5316>
<2D34> <5317>
<2D47> <5320>
<2D5B> <532A>
<2D78> <5339>
<2D8D> <5341>
<2D8F> <5343>
<2D93> <5347>
<2D94> <5348>
<2D96> <534A>
<2DA4> <5354>
<2DA7> <5357>
<2DAC> <535A>
<2DB4> <5360>
<2DC7> <536F>
<2DCA> <5370>
<2DD0> <5374>
<2DD5> <5377>
<2DDC> <537B>
<2DDF> <537D>
<2E02> <5398>
<2E04> <539A>
<2E0C> <539F>
<2E13> <53A5>
<2E1C> <53AA>
<2E26> <53AF>
<2E3D> <53BB>
<2E4A> <53C3>
<2E4C> <53C4>
<2E52> <53C8>
endbfchar
100 beginbfchar
<2E58> <53CD>
<2E64> <53D6>
<2E66> <53D7>
<2E7B> <53E4>
<2E7C> <53E5>
<2E81> <53EA>
<2E89> <53EF>
<2E8D> <53F2>
<2E8E> <53F3>
<2E95> <53F8>
<2EA3> <5404>
<2EA7> <5408>
<2EA8> <5409>
<2EAB> <540C>
<2EAC> <540D>
<2EAF> <540F>
<2EB0> <5410>
<2EB1> <5411>
<2EBF> <541B>
<2EC4> <541E>
<2EEA> <5433>
<2EFA> <543E>
<2F0F> <544A>
<2F39> <5468>
<2F4C> <5475>
<2F56> <547C>
<2F57> <547D>
<2F6A> <548C>
<3029> <5510>
<3053> <552F>
<3080> <5546>
<308C> <554F>
<30A6> <555F>
<30D9> <5584>
<3105> <559C>
<3129> <55AE>
<31CC> <5609>
<31E7> <5617>
<3221> <563F>
<32EF> <56AE>
<332F> <56CF>
<3342> <56DB>
<334A> <56E0>
<3351> <56E4>
<3373> <56FA>
<3390> <570B>
<339F> <5713>
<33A3> <5716>
<33AC> <571C>
<33B2> <571F>
<33BC> <5728>
<33C2> <572D>
<33C6> <5730>
<33E5> <5747>
<3438> <577F>
<343D> <5782>
<3450> <5793>
<345E> <579C>
<3468> <57A3>
<3491> <57C3>
<34A0> <57CE>
<34FD> <5805>
<34FF> <5806>
<352A> <5821>
<352F> <5824>
<353D> <582A>
<3549> <5831>
<3587> <5858>
<35B5> <5875>
<35FA> <589C>
<35FD> <589E>
<3637> <58C1>
<3658> <58D3>
<365A> <58D4>
<367C> <58E4>
<3686> <58EB>
<3688> <58EC>
<3695> <58F7>
<369D> <58FD>
<36BF> <590F>
<36CD> <5915>
<36CF> <5916>
<36D3> <591A>
<36E6> <5927>
<36EA> <5929>
<36EC> <592A>
<36ED> <592B>
<36F2> <592E>
<36F5> <5931>
<3706> <593E>
<3712> <5947>
<372F> <5957>
<374B> <5965>
<3754> <596A>
<378D> <5982>
<3793> <5984>
<37C4> <5999>
<3841> <59CB>
<3850> <59D1>
<3856> <59D3>
endbfchar
100 beginbfchar
<3BEC> <5B50>
<3BED> <5B51>
<3BF5> <5B57>
<3BF7> <5B58>
<3BFD> <5B5D>
<3BFF> <5B5F>
<3C05> <5B63>
<3C08> <5B64>
<3C14> <5B6B>
<3C1E> <5B70>
<3C2B> <5B78>
<3C4D> <5B88>
<3C50> <5B89>
<3C54> <5B8B>
<3C6D> <5B97>
<3C6F> <5B98>
<3C73> <5B9A>
<3C75> <5B9B>
<3C77> <5B9C>
<3C80> <5BA2>
<3CAB> <5BB6>
<3CB2> <5BB9>
<3CB5> <5BBB>
<3CC5> <5BC4>
<3CC7> <5BC5>
<3CC9> <5BC6>
<3CDF> <5BD2>
<3CE8> <5BD6>
<3CFD> <5BDF>
<3D0C> <5BE5>
<3D0E> <5BE6>
<3D1B> <5BEB>
<3D35> <5BF6>
<3D37> <5BF8>
<3D45> <5C02>
<3D48> <5C04>
<3D4F> <5C07>
<3D50> <5C08>
<3D57> <5C0B>
<3D59> <5C0D>
<3D5C> <5C0E>
<3D5D> <5C0F>
<3D62> <5C11>
<3D68> <5C16>
<3D6B> <5C19>
<3D6C> <5C1A>
<3D77> <5C20>
<3D7D> <5C24>
<3D94> <5C31>
<3DA3> <5C39>
<3DA5> <5C3A>
<3DAA> <5C3E>
<3DAC> <5C40>
<3DB5> <5C45>
<3DEA> <5C64>
<3DFB> <5C6C>
<3E04> <5C71>
<3E48> <5C91>
<3F07> <5CEF>
<3F0A> <5CF0>
<3F18> <5CF6>
<3F4B> <5D10>
<3F5D> <5D18>
<40C6> <5DBA>
<410F> <5DDE>
<4116> <5DE1>
<411B> <5DE5>
<411C> <5DE6>
<411E> <5DE7>
<4127> <5DEE>
<412C> <5DF1>
<412D> <5DF2>
<4142> <5E02>
<4143> <5E03>
<4168> <5E1D>
<417E> <5E2B>
<4190> <5E36>
<4193> <5E38>
<41EE> <5E73>
<41EF> <5E74>
<41F3> <5E76>
<4200> <5E7D>
<4203> <5E7E>
<4222> <5E8F>
<422B> <5E95>
<4234> <5E9A>
<4238> <5E9C>
<4248> <5EA6>
<424A> <5EA7>
<4251> <5EAB>
<4257> <5EAD>
<4268> <5EB6>
<426F> <5EB8>
<428E> <5EC9>
<42A1> <5ED1>
<42BB> <5EDB>
<42C5> <5EE0>
<42CA> <5EE2>
<42CD> <5EE3>
<42F3> <5EF5>
endbfchar
50 beginbfchar
<42FF> <5EFA>
<4306> <5EFE>
<4324> <5F0F>
<432F> <5F15>
<4344> <5F1F>
<4353> <5F26>
<4356> <5F27>
<436C> <5F31>
<4373> <5F35>
<4377> <5F37>
<437C> <5F3A>
<439A> <5F48>
<43B6> <5F56>
<43BE> <5F59>
<43CD> <5F62>
<43E5> <5F70>
<43E7> <5F71>
<43F6> <5F79>
<43F9> <5F7C>
<4402> <5F80>
<4403> <5F81>
<4409> <5F85>
<4410> <5F8B>
<4413> <5F8C>
<4419> <5F90>
<441A> <5F91>
<441B> <5F92>
<4422> <5F97>
<442D> <5F9E>
<4433> <5FA1>
<443E> <5FA9>
<4441> <5FAA>
<444D> <5FAE>
<4458> <5FB5>
<445B> <5FB7>
<4467> <5FBD>
<446F> <5FC3>
<4471> <5FC5>
<4489> <5FD7>
<449D> <5FE0>
<44CC> <5FFD>
<44F8> <601D>
<4539> <6049>
<4546> <6052>
<F243> <5168>
<F263> <5305>
<F273> <53CA>
<F283> <5553>
<F64C> <3001>
<F64D> <3002>
endbfchar
endcmap
CMapName currentdict /CMap defineresource pop
end
end}
\GlyphSourceEnd
\GC{2FF1}{0570}{1000}\GC{3001}{F64C}{1000}\GC{3002}{F64D}{1000}\GC{300A}{0585}{1000}\GC{300B}{0586}{1000}%
\GC{300C}{0587}{1000}\GC{300D}{0588}{1000}\GC{3777}{0D60}{1000}\GC{3AB7}{10CC}{1000}\GC{3AC4}{10DA}{1000}%
\GC{3D31}{136D}{1000}\GC{4137}{17C9}{1000}\GC{4409}{1AC7}{1000}\GC{4453}{1B1A}{1000}\GC{4E00}{2527}{1000}%
\GC{4E01}{2528}{1000}\GC{4E03}{252C}{1000}\GC{4E07}{2530}{1000}\GC{4E08}{2531}{1000}\GC{4E09}{2532}{1000}%
\GC{4E0A}{2533}{1000}\GC{4E0B}{2534}{1000}\GC{4E0D}{2536}{1000}\GC{4E14}{2545}{1000}\GC{4E16}{254A}{1000}%
\GC{4E18}{254C}{1000}\GC{4E19}{254D}{1000}\GC{4E26}{255D}{1000}\GC{4E2D}{2565}{1000}\GC{4E38}{2575}{1000}%
\GC{4E3B}{2578}{1000}\GC{4E43}{2583}{1000}\GC{4E45}{2585}{1000}\GC{4E4B}{258E}{1000}\GC{4E4E}{2591}{1000}%
\GC{4E58}{25A0}{1000}\GC{4E59}{25A1}{1000}\GC{4E5D}{25A6}{1000}\GC{4E5F}{25A9}{1000}\GC{4E73}{25C1}{1000}%
\GC{4E7E}{25D0}{1000}\GC{4E88}{25E1}{1000}\GC{4E8B}{25E4}{1000}\GC{4E8C}{25E5}{1000}\GC{4E8E}{25E7}{1000}%
\GC{4E91}{25EC}{1000}\GC{4E92}{25EE}{1000}\GC{4E94}{25F0}{1000}\GC{4EA1}{2606}{1000}\GC{4EA2}{2608}{1000}%
\GC{4EA4}{260B}{1000}\GC{4EA5}{260D}{1000}\GC{4EA6}{260F}{1000}\GC{4EAC}{2619}{1000}\GC{4EAD}{261B}{1000}%
\GC{4EBA}{2633}{1000}\GC{4EC1}{263A}{1000}\GC{4ECA}{2647}{1000}\GC{4ECD}{264C}{1000}\GC{4ECE}{264D}{1000}%
\GC{4ED6}{2657}{1000}\GC{4ED8}{265A}{1000}\GC{4EDD}{2661}{1000}\GC{4EE3}{2668}{1000}\GC{4EE4}{266B}{1000}%
\GC{4EE5}{266C}{1000}\GC{4EF2}{2681}{1000}\GC{4EFB}{268D}{1000}\GC{4F38}{26DD}{1000}\GC{4F3C}{26E2}{1000}%
\GC{4F46}{26EE}{1000}\GC{4F4D}{26F9}{1000}\GC{4F50}{26FE}{1000}\GC{4F55}{2704}{1000}\GC{4F59}{270A}{1000}%
\GC{4F5A}{270B}{1000}\GC{4F5C}{270E}{1000}\GC{4F75}{2731}{1000}\GC{4F7F}{2743}{1000}\GC{4F83}{274A}{1000}%
\GC{4F86}{274F}{1000}\GC{4F8B}{2755}{1000}\GC{4F9D}{2771}{1000}\GC{4FAF}{278B}{1000}\GC{4FBF}{27A5}{1000}%
\GC{4FC2}{27AE}{1000}\GC{4FD7}{27CD}{1000}\GC{4FDD}{27D6}{1000}\GC{4FE1}{27DF}{1000}\GC{4FEE}{27EF}{1000}%
\GC{4FF1}{27F4}{1000}\GC{4FF8}{2800}{1000}\GC{4FFE}{2809}{1000}\GC{5009}{281A}{1000}\GC{500D}{2822}{1000}%
\GC{5012}{282A}{1000}\GC{501A}{283A}{1000}\GC{501F}{2843}{1000}\GC{5021}{2845}{1000}\GC{5023}{2849}{1000}%
\GC{5024}{284A}{1000}\GC{5041}{287C}{1000}\GC{5047}{2886}{1000}\GC{505C}{28AD}{1000}\GC{5074}{28DA}{1000}%
\GC{5076}{28DD}{1000}\GC{5091}{290C}{1000}\GC{5099}{291D}{1000}\GC{50B3}{2951}{1000}\GC{50CF}{2987}{1000}%
\GC{50D5}{2991}{1000}\GC{50E7}{29B1}{1000}\GC{50F5}{29D0}{1000}\GC{50F9}{29D7}{1000}\GC{5100}{29E2}{1000}%
\GC{5104}{29EB}{1000}\GC{5117}{2A0E}{1000}\GC{5141}{2A5A}{1000}\GC{5143}{2A5D}{1000}\GC{5146}{2A62}{1000}%
\GC{5148}{2A65}{1000}\GC{5149}{2A66}{1000}\GC{514B}{2A69}{1000}\GC{5154}{2A76}{1000}\GC{5165}{2A92}{1000}%
\GC{5167}{2A96}{1000}\GC{5168}{F243}{1000}\GC{5169}{2A99}{1000}\GC{516B}{2AA0}{1000}\GC{516C}{2AA3}{1000}%
\GC{516D}{2AA5}{1000}\GC{5171}{2AAB}{1000}\GC{5175}{2AB0}{1000}\GC{5176}{2AB1}{1000}\GC{5178}{2AB3}{1000}%
\GC{517C}{2AB9}{1000}\GC{518A}{2ACB}{1000}\GC{518D}{2ACE}{1000}\GC{51A0}{2AEA}{1000}\GC{51A5}{2AF4}{1000}%
\GC{51AC}{2AFC}{1000}\GC{51B2}{2B04}{1000}\GC{51C2}{2B1D}{1000}\GC{51C6}{2B24}{1000}\GC{51E1}{2B56}{1000}%
\GC{51FA}{2B78}{1000}\GC{5206}{2B8D}{1000}\GC{5207}{2B8F}{1000}\GC{520A}{2B92}{1000}\GC{5217}{2BA2}{1000}%
\GC{521D}{2BAA}{1000}\GC{5225}{2BB5}{1000}\GC{5229}{2BBC}{1000}\GC{522A}{2BBD}{1000}\GC{522B}{2BBE}{1000}%
\GC{5230}{2BC5}{1000}\GC{5236}{2BCE}{1000}\GC{5239}{2BD2}{1000}\GC{523B}{2BD6}{1000}\GC{5247}{2BE6}{1000}%
\GC{524A}{2BEA}{1000}\GC{524D}{2BEE}{1000}\GC{5256}{2BFC}{1000}\GC{5269}{2C1D}{1000}\GC{526F}{2C28}{1000}%
\GC{5272}{2C2F}{1000}\GC{5289}{2C57}{1000}\GC{529F}{2C7C}{1000}\GC{52A0}{2C7D}{1000}\GC{52A9}{2C88}{1000}%
\GC{52D9}{2CCF}{1000}\GC{52FA}{2D07}{1000}\GC{52FE}{2D0C}{1000}\GC{5305}{F263}{1000}\GC{5316}{2D32}{1000}%
\GC{5317}{2D34}{1000}\GC{5320}{2D47}{1000}\GC{532A}{2D5B}{1000}\GC{5339}{2D78}{1000}\GC{5341}{2D8D}{1000}%
\GC{5343}{2D8F}{1000}\GC{5347}{2D93}{1000}\GC{5348}{2D94}{1000}\GC{534A}{2D96}{1000}\GC{5354}{2DA4}{1000}%
\GC{5357}{2DA7}{1000}\GC{535A}{2DAC}{1000}\GC{5360}{2DB4}{1000}\GC{536F}{2DC7}{1000}\GC{5370}{2DCA}{1000}%
\GC{5374}{2DD0}{1000}\GC{5377}{2DD5}{1000}\GC{537B}{2DDC}{1000}\GC{537D}{2DDF}{1000}\GC{5398}{2E02}{1000}%
\GC{539A}{2E04}{1000}\GC{539F}{2E0C}{1000}\GC{53A5}{2E13}{1000}\GC{53AA}{2E1C}{1000}\GC{53AF}{2E26}{1000}%
\GC{53BB}{2E3D}{1000}\GC{53C3}{2E4A}{1000}\GC{53C4}{2E4C}{1000}\GC{53C8}{2E52}{1000}\GC{53CA}{F273}{1000}%
\GC{53CD}{2E58}{1000}\GC{53D6}{2E64}{1000}\GC{53D7}{2E66}{1000}\GC{53E4}{2E7B}{1000}\GC{53E5}{2E7C}{1000}%
\GC{53EA}{2E81}{1000}\GC{53EF}{2E89}{1000}\GC{53F2}{2E8D}{1000}\GC{53F3}{2E8E}{1000}\GC{53F8}{2E95}{1000}%
\GC{5404}{2EA3}{1000}\GC{5408}{2EA7}{1000}\GC{5409}{2EA8}{1000}\GC{540C}{2EAB}{1000}\GC{540D}{2EAC}{1000}%
\GC{540F}{2EAF}{1000}\GC{5410}{2EB0}{1000}\GC{5411}{2EB1}{1000}\GC{541B}{2EBF}{1000}\GC{541E}{2EC4}{1000}%
\GC{5433}{2EEA}{1000}\GC{543E}{2EFA}{1000}\GC{544A}{2F0F}{1000}\GC{5468}{2F39}{1000}\GC{5475}{2F4C}{1000}%
\GC{547C}{2F56}{1000}\GC{547D}{2F57}{1000}\GC{548C}{2F6A}{1000}\GC{5510}{3029}{1000}\GC{552F}{3053}{1000}%
\GC{5546}{3080}{1000}\GC{554F}{308C}{1000}\GC{5553}{F283}{1000}\GC{555F}{30A6}{1000}\GC{5584}{30D9}{1000}%
\GC{559C}{3105}{1000}\GC{55AE}{3129}{1000}\GC{5609}{31CC}{1000}\GC{5617}{31E7}{1000}\GC{563F}{3221}{1000}%
\GC{56AE}{32EF}{1000}\GC{56CF}{332F}{1000}\GC{56DB}{3342}{1000}\GC{56E0}{334A}{1000}\GC{56E4}{3351}{1000}%
\GC{56FA}{3373}{1000}\GC{570B}{3390}{1000}\GC{5713}{339F}{1000}\GC{5716}{33A3}{1000}\GC{571C}{33AC}{1000}%
\GC{571F}{33B2}{1000}\GC{5728}{33BC}{1000}\GC{572D}{33C2}{1000}\GC{5730}{33C6}{1000}\GC{5747}{33E5}{1000}%
\GC{577F}{3438}{1000}\GC{5782}{343D}{1000}\GC{5793}{3450}{1000}\GC{579C}{345E}{1000}\GC{57A3}{3468}{1000}%
\GC{57C3}{3491}{1000}\GC{57CE}{34A0}{1000}\GC{5805}{34FD}{1000}\GC{5806}{34FF}{1000}\GC{5821}{352A}{1000}%
\GC{5824}{352F}{1000}\GC{582A}{353D}{1000}\GC{5831}{3549}{1000}\GC{5858}{3587}{1000}\GC{5875}{35B5}{1000}%
\GC{589C}{35FA}{1000}\GC{589E}{35FD}{1000}\GC{58C1}{3637}{1000}\GC{58D3}{3658}{1000}\GC{58D4}{365A}{1000}%
\GC{58E4}{367C}{1000}\GC{58EB}{3686}{1000}\GC{58EC}{3688}{1000}\GC{58F7}{3695}{1000}\GC{58FD}{369D}{1000}%
\GC{590F}{36BF}{1000}\GC{5915}{36CD}{1000}\GC{5916}{36CF}{1000}\GC{591A}{36D3}{1000}\GC{5927}{36E6}{1000}%
\GC{5929}{36EA}{1000}\GC{592A}{36EC}{1000}\GC{592B}{36ED}{1000}\GC{592E}{36F2}{1000}\GC{5931}{36F5}{1000}%
\GC{593E}{3706}{1000}\GC{5947}{3712}{1000}\GC{5957}{372F}{1000}\GC{5965}{374B}{1000}\GC{596A}{3754}{1000}%
\GC{5982}{378D}{1000}\GC{5984}{3793}{1000}\GC{5999}{37C4}{1000}\GC{59CB}{3841}{1000}\GC{59D1}{3850}{1000}%
\GC{59D3}{3856}{1000}\GC{5B50}{3BEC}{1000}\GC{5B51}{3BED}{1000}\GC{5B57}{3BF5}{1000}\GC{5B58}{3BF7}{1000}%
\GC{5B5D}{3BFD}{1000}\GC{5B5F}{3BFF}{1000}\GC{5B63}{3C05}{1000}\GC{5B64}{3C08}{1000}\GC{5B6B}{3C14}{1000}%
\GC{5B70}{3C1E}{1000}\GC{5B78}{3C2B}{1000}\GC{5B88}{3C4D}{1000}\GC{5B89}{3C50}{1000}\GC{5B8B}{3C54}{1000}%
\GC{5B97}{3C6D}{1000}\GC{5B98}{3C6F}{1000}\GC{5B9A}{3C73}{1000}\GC{5B9B}{3C75}{1000}\GC{5B9C}{3C77}{1000}%
\GC{5BA2}{3C80}{1000}\GC{5BB6}{3CAB}{1000}\GC{5BB9}{3CB2}{1000}\GC{5BBB}{3CB5}{1000}\GC{5BC4}{3CC5}{1000}%
\GC{5BC5}{3CC7}{1000}\GC{5BC6}{3CC9}{1000}\GC{5BD2}{3CDF}{1000}\GC{5BD6}{3CE8}{1000}\GC{5BDF}{3CFD}{1000}%
\GC{5BE5}{3D0C}{1000}\GC{5BE6}{3D0E}{1000}\GC{5BEB}{3D1B}{1000}\GC{5BF6}{3D35}{1000}\GC{5BF8}{3D37}{1000}%
\GC{5C02}{3D45}{1000}\GC{5C04}{3D48}{1000}\GC{5C07}{3D4F}{1000}\GC{5C08}{3D50}{1000}\GC{5C0B}{3D57}{1000}%
\GC{5C0D}{3D59}{1000}\GC{5C0E}{3D5C}{1000}\GC{5C0F}{3D5D}{1000}\GC{5C11}{3D62}{1000}\GC{5C16}{3D68}{1000}%
\GC{5C19}{3D6B}{1000}\GC{5C1A}{3D6C}{1000}\GC{5C20}{3D77}{1000}\GC{5C24}{3D7D}{1000}\GC{5C31}{3D94}{1000}%
\GC{5C39}{3DA3}{1000}\GC{5C3A}{3DA5}{1000}\GC{5C3E}{3DAA}{1000}\GC{5C40}{3DAC}{1000}\GC{5C45}{3DB5}{1000}%
\GC{5C64}{3DEA}{1000}\GC{5C6C}{3DFB}{1000}\GC{5C71}{3E04}{1000}\GC{5C91}{3E48}{1000}\GC{5CEF}{3F07}{1000}%
\GC{5CF0}{3F0A}{1000}\GC{5CF6}{3F18}{1000}\GC{5D10}{3F4B}{1000}\GC{5D18}{3F5D}{1000}\GC{5DBA}{40C6}{1000}%
\GC{5DDE}{410F}{1000}\GC{5DE1}{4116}{1000}\GC{5DE5}{411B}{1000}\GC{5DE6}{411C}{1000}\GC{5DE7}{411E}{1000}%
\GC{5DEE}{4127}{1000}\GC{5DF1}{412C}{1000}\GC{5DF2}{412D}{1000}\GC{5E02}{4142}{1000}\GC{5E03}{4143}{1000}%
\GC{5E1D}{4168}{1000}\GC{5E2B}{417E}{1000}\GC{5E36}{4190}{1000}\GC{5E38}{4193}{1000}\GC{5E73}{41EE}{1000}%
\GC{5E74}{41EF}{1000}\GC{5E76}{41F3}{1000}\GC{5E7D}{4200}{1000}\GC{5E7E}{4203}{1000}\GC{5E8F}{4222}{1000}%
\GC{5E95}{422B}{1000}\GC{5E9A}{4234}{1000}\GC{5E9C}{4238}{1000}\GC{5EA6}{4248}{1000}\GC{5EA7}{424A}{1000}%
\GC{5EAB}{4251}{1000}\GC{5EAD}{4257}{1000}\GC{5EB6}{4268}{1000}\GC{5EB8}{426F}{1000}\GC{5EC9}{428E}{1000}%
\GC{5ED1}{42A1}{1000}\GC{5EDB}{42BB}{1000}\GC{5EE0}{42C5}{1000}\GC{5EE2}{42CA}{1000}\GC{5EE3}{42CD}{1000}%
\GC{5EF5}{42F3}{1000}\GC{5EFA}{42FF}{1000}\GC{5EFE}{4306}{1000}\GC{5F0F}{4324}{1000}\GC{5F15}{432F}{1000}%
\GC{5F1F}{4344}{1000}\GC{5F26}{4353}{1000}\GC{5F27}{4356}{1000}\GC{5F31}{436C}{1000}\GC{5F35}{4373}{1000}%
\GC{5F37}{4377}{1000}\GC{5F3A}{437C}{1000}\GC{5F48}{439A}{1000}\GC{5F56}{43B6}{1000}\GC{5F59}{43BE}{1000}%
\GC{5F62}{43CD}{1000}\GC{5F70}{43E5}{1000}\GC{5F71}{43E7}{1000}\GC{5F79}{43F6}{1000}\GC{5F7C}{43F9}{1000}%
\GC{5F80}{4402}{1000}\GC{5F81}{4403}{1000}\GC{5F85}{4409}{1000}\GC{5F8B}{4410}{1000}\GC{5F8C}{4413}{1000}%
\GC{5F90}{4419}{1000}\GC{5F91}{441A}{1000}\GC{5F92}{441B}{1000}\GC{5F97}{4422}{1000}\GC{5F9E}{442D}{1000}%
\GC{5FA1}{4433}{1000}\GC{5FA9}{443E}{1000}\GC{5FAA}{4441}{1000}\GC{5FAE}{444D}{1000}\GC{5FB5}{4458}{1000}%
\GC{5FB7}{445B}{1000}\GC{5FBD}{4467}{1000}\GC{5FC3}{446F}{1000}\GC{5FC5}{4471}{1000}\GC{5FD7}{4489}{1000}%
\GC{5FE0}{449D}{1000}\GC{5FFD}{44CC}{1000}\GC{601D}{44F8}{1000}\GC{6049}{4539}{1000}\GC{6052}{4546}{1000}%
\GlyphSourceBegin{TC}{1}{BFVLVB+NotoSerifCJKsc-Regular}{-997 -1049 2929 1809}{880}{-120}{}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceMap{/CIDInit /ProcSet findresource begin
12 dict begin
begincmap
/CIDSystemInfo << /Registry (Adobe) /Ordering (UCS) /Supplement 0 >> def
/CMapName /Adobe-Identity-UCS def
/CMapType 2 def
1 begincodespacerange
<0000> <FFFF>
endcodespacerange
100 beginbfchar
<4578> <606F>
<4579> <6070>
<459F> <6089>
<45C2> <609E>
<45CB> <60A3>
<461A> <60D1>
<4633> <60DF>
<464B> <60F3>
<4680> <610F>
<46BF> <6133>
<46CF> <613C>
<46E8> <6148>
<4734> <616E>
<4746> <6176>
<4762> <6182>
<477E> <6191>
<478A> <6199>
<47CF> <61BE>
<47E4> <61C9>
<4860> <620A>
<4869> <6210>
<486A> <6211>
<4870> <6216>
<488E> <622A>
<489F> <6234>
<48A2> <6236>
<48B4> <6240>
<48C4> <6247>
<48D0> <624B>
<48D3> <624D>
<4924> <6284>
<4938> <6291>
<4942> <6298>
<4945> <629B>
<4992> <62D4>
<49B3> <62EC>
<49CF> <6301>
<49D7> <6307>
<49DD> <6309>
<4A16> <632F>
<4A81> <6377>
<4AA5> <638C>
<4ACA> <63A2>
<4AD0> <63A5>
<4AD6> <63A8>
<4B13> <63D0>
<4B26> <63DA>
<4B29> <63DB>
<4B49> <63ED>
<4BBF> <642D>
<4BD7> <643A>
<4C06> <6458>
<4C1A> <6460>
<4C9A> <64AB>
<4CA1> <64AE>
<4CA5> <64B0>
<4CF7> <64DA>
<4DB1> <652F>
<4DBB> <6536>
<4DBD> <6537>
<4DC0> <6539>
<4DC9> <653F>
<4DD0> <6545>
<4DDC> <654E>
<4DEC> <6559>
<4DF7> <6562>
<4DFA> <6563>
<4E18> <6577>
<4E1B> <6578>
<4E2A> <6581>
<4E35> <6587>
<4E51> <6597>
<4E56> <659B>
<4E58> <659C>
<4E5F> <65A0>
<4E65> <65A4>
<4E72> <65AF>
<4E75> <65B0>
<4E88> <65B9>
<4E8C> <65BC>
<4E97> <65C1>
<4EE1> <65E3>
<4EE3> <65E5>
<4EE4> <65E6>
<4EF0> <65F1>
<4F1D> <660C>
<4F20> <660E>
<4F2A> <6613>
<4F2B> <6614>
<4F46> <6625>
<4F52> <662F>
<4F6C> <6642>
<4F9E> <6666>
<4FAB> <666E>
<4FE1> <6691>
<5040> <66C9>
<5085> <66F0>
<5089> <66F4>
<5091> <66F8>
<5092> <66F9>
endbfchar
100 beginbfchar
<509A> <66FE>
<50A1> <6700>
<50A8> <6703>
<50B1> <6708>
<50B3> <6709>
<50BC> <670F>
<50D3> <671B>
<50D7> <671D>
<50E2> <6722>
<50EE> <6728>
<50F0> <672A>
<50F1> <672B>
<50F3> <672C>
<50F9> <6731>
<5121> <674E>
<5135> <675F>
<514C> <6771>
<5162> <677E>
<517F> <6790>
<518F> <679A>
<5191> <679C>
<5192> <679D>
<51DC> <67D0>
<51DD> <67D1>
<51E1> <67D3>
<51E8> <67D8>
<51FC> <67E5>
<5212> <67F3>
<5255> <6821>
<5263> <682A>
<5279> <6838>
<527B> <6839>
<527E> <683C>
<5286> <6840>
<5289> <6842>
<528A> <6843>
<5293> <6848>
<52F1> <6885>
<530B> <6893>
<530C> <6894>
<5317> <689D>
<5336> <68AD>
<533A> <68AF>
<535B> <68C4>
<53E3> <6909>
<53F4> <6912>
<544E> <694A>
<549E> <6975>
<5504> <69AE>
<5514> <69B7>
<556D> <69E7>
<5576> <69EA>
<55A3> <6A02>
<55C1> <6A13>
<55CC> <6A19>
<55DE> <6A21>
<5602> <6A38>
<5663> <6A6B>
<567D> <6A80>
<5784> <6B0A>
<57AE> <6B20>
<57B1> <6B21>
<57B4> <6B23>
<57CB> <6B32>
<57E3> <6B3E>
<5800> <6B4C>
<582C> <6B62>
<582D> <6B63>
<582F> <6B64>
<5831> <6B65>
<5847> <6B72>
<584A> <6B74>
<584F> <6B77>
<5850> <6B78>
<5865> <6B86>
<587E> <6B98>
<58AB> <6BB5>
<58DA> <6BCB>
<58E0> <6BCD>
<58E4> <6BCF>
<58F1> <6BD4>
<5900> <6BDB>
<5916> <6BEB>
<5917> <6BEC>
<593D> <6C02>
<5954> <6C0F>
<5957> <6C10>
<5959> <6C11>
<598F> <6C34>
<5993> <6C38>
<599E> <6C42>
<59CA> <6C5F>
<59CC> <6C60>
<59D8> <6C6A>
<5A07> <6C88>
<5A24> <6C99>
<5A47> <6CB3>
<5A50> <6CB9>
<5A53> <6CBB>
<5A59> <6CBF>
endbfchar
100 beginbfchar
<5A5F> <6CC4>
<5A65> <6CC9>
<5A72> <6CD2>
<5A77> <6CD5>
<5A97> <6CE8>
<5AC9> <6D0E>
<5B01> <6D35>
<5B08> <6D3B>
<5B12> <6D41>
<5B2C> <6D59>
<5B3C> <6D63>
<5B5A> <6D77>
<5B6F> <6D88>
<5C0A> <6DE6>
<5C0D> <6DE8>
<5C1B> <6DEE>
<5C24> <6DF1>
<5C29> <6DF3>
<5C31> <6DF7>
<5C32> <6DF8>
<5C35> <6DFA>
<5C46> <6E05>
<5C61> <6E1B>
<5C80> <6E2C>
<5C97> <6E38>
<5C9B> <6E3A>
<5CCC> <6E56>
<5CF4> <6E6E>
<5D22> <6E90>
<5D2B> <6E96>
<5D38> <6E9D>
<5D46> <6EA5>
<5D4F> <6EAA>
<5D8E> <6ECB>
<5DEF> <6EFF>
<5DFA> <6F06>
<5E0C> <6F0F>
<5E17> <6F14>
<5E2E> <6F20>
<5E31> <6F22>
<5E42> <6F2B>
<5EF9> <6F97>
<5F0D> <6FA4>
<5F8E> <6FEB>
<5F8F> <6FEC>
<5FA2> <6FF6>
<5FB7> <7001>
<5FF0> <701B>
<6125> <70BA>
<61B3> <7109>
<61E5> <7121>
<620F> <7136>
<6231> <7149>
<623C> <714E>
<62EB> <719F>
<634A> <71C8>
<6367> <71D5>
<642D> <7232>
<643E> <723E>
<644E> <7246>
<6450> <7247>
<6453> <7248>
<6471> <7256>
<6482> <725B>
<6496> <7269>
<64AC> <7279>
<64B3> <727D>
<6568> <72F9>
<65CD> <7336>
<660E> <7358>
<6628> <7368>
<6638> <7372>
<664D> <737B>
<665E> <7384>
<6665> <7387>
<6668> <7389>
<666A> <738B>
<66C1> <73CD>
<66D7> <73E0>
<66EE> <73ED>
<6712> <7406>
<6718> <7409>
<6742> <7426>
<675E> <7433>
<67EC> <7483>
<67FD> <748B>
<6840> <74B0>
<68D3> <74F6>
<6907> <750C>
<6928> <7518>
<692C> <751A>
<6933> <751F>
<693F> <7528>
<6944> <752B>
<694D> <7530>
<694E> <7531>
<694F> <7532>
<6950> <7533>
<696C> <7546>
<6975> <754C>
endbfchar
100 beginbfchar
<697E> <7552>
<6987> <7559>
<6998> <7562>
<699D> <7565>
<69A4> <756A>
<69A9> <756E>
<69AE> <7570>
<69B6> <7576>
<69B8> <7578>
<69BA> <7579>
<69CE> <7587>
<69D2> <758A>
<69D9> <758F>
<69DC> <7591>
<6A37> <75C5>
<6BAE> <7678>
<6BB1> <767B>
<6BB3> <767C>
<6BB4> <767D>
<6BB5> <767E>
<6BC0> <7686>
<6BC1> <7687>
<6BFE> <76AE>
<6C23> <76C8>
<6C27> <76CA>
<6C40> <76DB>
<6C46> <76DE>
<6C4A> <76E1>
<6C4E> <76E3>
<6C62> <76EE>
<6C6C> <76F4>
<6C72> <76F8>
<6C83> <7701>
<6CA9> <771E>
<6CAB> <771F>
<6CDC> <7740>
<6D17> <7763>
<6D89> <77AC>
<6DEB> <77E2>
<6DEE> <77E3>
<6DF1> <77E5>
<6E0B> <77F3>
<6E6A> <7834>
<6EB1> <786E>
<6EB3> <786F>
<6F0F> <78A9>
<6F81> <78E8>
<6FCC> <7919>
<700F> <793A>
<7038> <7950>
<7044> <7956>
<7047> <7957>
<70F2> <79AE>
<7107> <79B9>
<7109> <79BA>
<7111> <79BE>
<7121> <79C7>
<7127> <79CB>
<712F> <79D1>
<7143> <79DD>
<7145> <79DF>
<7152> <79E6>
<7160> <79ED>
<7182> <7A05>
<71CB> <7A2E>
<71E7> <7A3B>
<71F1> <7A40>
<71FC> <7A46>
<720A> <7A4D>
<7250> <7A74>
<7256> <7A76>
<7260> <7A7A>
<726D> <7A7F>
<728B> <7A8A>
<72DE> <7AAE>
<7300> <7ABA>
<732F> <7ACA>
<7331> <7ACB>
<7356> <7ADF>
<7358> <7AE0>
<7364> <7AE5>
<737A> <7AEF>
<738B> <7AF9>
<7396> <7AFF>
<73E0> <7B26>
<73EF> <7B2C>
<741E> <7B46>
<7424> <7B49>
<743F> <7B54>
<744C> <7B5E>
<746C> <7B6D>
<749F> <7B87>
<74C6> <7B97>
<74DD> <7BA1>
<74EC> <7BAC>
<74EE> <7BAD>
<7505> <7BB8>
<7515> <7BC0>
<7523> <7BC7>
<7527> <7BC9>
endbfchar
50 beginbfchar
<7564> <7BE4>
<75EC> <7C21>
<7648> <7C4C>
<764A> <7C4D>
<76A5> <7C73>
<76D5> <7C89>
<76E6> <7C92>
<76FB> <7C9F>
<7717> <7CAE>
<7721> <7CB2>
<7725> <7CB3>
<773E> <7CBE>
<7754> <7CCA>
<777C> <7CD9>
<7794> <7CE2>
<779B> <7CE7>
<77AE> <7CEF>
<77B4> <7CF2>
<77B9> <7CF4>
<77D3> <7D00>
<77DB> <7D04>
<77DD> <7D05>
<77F0> <7D0D>
<780A> <7D19>
<781F> <7D22>
<782F> <7D2C>
<7835> <7D2F>
<7837> <7D30>
<7846> <7D39>
<7859> <7D42>
<7875> <7D50>
<787E> <7D55>
<78A1> <7D66>
<78AA> <7D6B>
<78B5> <7D71>
<78B7> <7D72>
<78C6> <7D79>
<78F9> <7D93>
<790D> <7D9C>
<7933> <7DAD>
<7943> <7DB4>
<7958> <7DBE>
<795B> <7DBF>
<F1CE> <79E4>
<F31C> <62B1>
<F325> <6368>
<F352> <66C1>
<F3A9> <6DFB>
<F402> <77E9>
<F414> <7A0B>
endbfchar
endcmap
CMapName currentdict /CMap defineresource pop
end
end}
\GlyphSourceEnd
\GC{606F}{4578}{1000}\GC{6070}{4579}{1000}\GC{6089}{459F}{1000}\GC{609E}{45C2}{1000}\GC{60A3}{45CB}{1000}%
\GC{60D1}{461A}{1000}\GC{60DF}{4633}{1000}\GC{60F3}{464B}{1000}\GC{610F}{4680}{1000}\GC{6133}{46BF}{1000}%
\GC{613C}{46CF}{1000}\GC{6148}{46E8}{1000}\GC{616E}{4734}{1000}\GC{6176}{4746}{1000}\GC{6182}{4762}{1000}%
\GC{6191}{477E}{1000}\GC{6199}{478A}{1000}\GC{61BE}{47CF}{1000}\GC{61C9}{47E4}{1000}\GC{620A}{4860}{1000}%
\GC{6210}{4869}{1000}\GC{6211}{486A}{1000}\GC{6216}{4870}{1000}\GC{622A}{488E}{1000}\GC{6234}{489F}{1000}%
\GC{6236}{48A2}{1000}\GC{6240}{48B4}{1000}\GC{6247}{48C4}{1000}\GC{624B}{48D0}{1000}\GC{624D}{48D3}{1000}%
\GC{6284}{4924}{1000}\GC{6291}{4938}{1000}\GC{6298}{4942}{1000}\GC{629B}{4945}{1000}\GC{62B1}{F31C}{1000}%
\GC{62D4}{4992}{1000}\GC{62EC}{49B3}{1000}\GC{6301}{49CF}{1000}\GC{6307}{49D7}{1000}\GC{6309}{49DD}{1000}%
\GC{632F}{4A16}{1000}\GC{6368}{F325}{1000}\GC{6377}{4A81}{1000}\GC{638C}{4AA5}{1000}\GC{63A2}{4ACA}{1000}%
\GC{63A5}{4AD0}{1000}\GC{63A8}{4AD6}{1000}\GC{63D0}{4B13}{1000}\GC{63DA}{4B26}{1000}\GC{63DB}{4B29}{1000}%
\GC{63ED}{4B49}{1000}\GC{642D}{4BBF}{1000}\GC{643A}{4BD7}{1000}\GC{6458}{4C06}{1000}\GC{6460}{4C1A}{1000}%
\GC{64AB}{4C9A}{1000}\GC{64AE}{4CA1}{1000}\GC{64B0}{4CA5}{1000}\GC{64DA}{4CF7}{1000}\GC{652F}{4DB1}{1000}%
\GC{6536}{4DBB}{1000}\GC{6537}{4DBD}{1000}\GC{6539}{4DC0}{1000}\GC{653F}{4DC9}{1000}\GC{6545}{4DD0}{1000}%
\GC{654E}{4DDC}{1000}\GC{6559}{4DEC}{1000}\GC{6562}{4DF7}{1000}\GC{6563}{4DFA}{1000}\GC{6577}{4E18}{1000}%
\GC{6578}{4E1B}{1000}\GC{6581}{4E2A}{1000}\GC{6587}{4E35}{1000}\GC{6597}{4E51}{1000}\GC{659B}{4E56}{1000}%
\GC{659C}{4E58}{1000}\GC{65A0}{4E5F}{1000}\GC{65A4}{4E65}{1000}\GC{65AF}{4E72}{1000}\GC{65B0}{4E75}{1000}%
\GC{65B9}{4E88}{1000}\GC{65BC}{4E8C}{1000}\GC{65C1}{4E97}{1000}\GC{65E3}{4EE1}{1000}\GC{65E5}{4EE3}{1000}%
\GC{65E6}{4EE4}{1000}\GC{65F1}{4EF0}{1000}\GC{660C}{4F1D}{1000}\GC{660E}{4F20}{1000}\GC{6613}{4F2A}{1000}%
\GC{6614}{4F2B}{1000}\GC{6625}{4F46}{1000}\GC{662F}{4F52}{1000}\GC{6642}{4F6C}{1000}\GC{6666}{4F9E}{1000}%
\GC{666E}{4FAB}{1000}\GC{6691}{4FE1}{1000}\GC{66C1}{F352}{1000}\GC{66C9}{5040}{1000}\GC{66F0}{5085}{1000}%
\GC{66F4}{5089}{1000}\GC{66F8}{5091}{1000}\GC{66F9}{5092}{1000}\GC{66FE}{509A}{1000}\GC{6700}{50A1}{1000}%
\GC{6703}{50A8}{1000}\GC{6708}{50B1}{1000}\GC{6709}{50B3}{1000}\GC{670F}{50BC}{1000}\GC{671B}{50D3}{1000}%
\GC{671D}{50D7}{1000}\GC{6722}{50E2}{1000}\GC{6728}{50EE}{1000}\GC{672A}{50F0}{1000}\GC{672B}{50F1}{1000}%
\GC{672C}{50F3}{1000}\GC{6731}{50F9}{1000}\GC{674E}{5121}{1000}\GC{675F}{5135}{1000}\GC{6771}{514C}{1000}%
\GC{677E}{5162}{1000}\GC{6790}{517F}{1000}\GC{679A}{518F}{1000}\GC{679C}{5191}{1000}\GC{679D}{5192}{1000}%
\GC{67D0}{51DC}{1000}\GC{67D1}{51DD}{1000}\GC{67D3}{51E1}{1000}\GC{67D8}{51E8}{1000}\GC{67E5}{51FC}{1000}%
\GC{67F3}{5212}{1000}\GC{6821}{5255}{1000}\GC{682A}{5263}{1000}\GC{6838}{5279}{1000}\GC{6839}{527B}{1000}%
\GC{683C}{527E}{1000}\GC{6840}{5286}{1000}\GC{6842}{5289}{1000}\GC{6843}{528A}{1000}\GC{6848}{5293}{1000}%
\GC{6885}{52F1}{1000}\GC{6893}{530B}{1000}\GC{6894}{530C}{1000}\GC{689D}{5317}{1000}\GC{68AD}{5336}{1000}%
\GC{68AF}{533A}{1000}\GC{68C4}{535B}{1000}\GC{6909}{53E3}{1000}\GC{6912}{53F4}{1000}\GC{694A}{544E}{1000}%
\GC{6975}{549E}{1000}\GC{69AE}{5504}{1000}\GC{69B7}{5514}{1000}\GC{69E7}{556D}{1000}\GC{69EA}{5576}{1000}%
\GC{6A02}{55A3}{1000}\GC{6A13}{55C1}{1000}\GC{6A19}{55CC}{1000}\GC{6A21}{55DE}{1000}\GC{6A38}{5602}{1000}%
\GC{6A6B}{5663}{1000}\GC{6A80}{567D}{1000}\GC{6B0A}{5784}{1000}\GC{6B20}{57AE}{1000}\GC{6B21}{57B1}{1000}%
\GC{6B23}{57B4}{1000}\GC{6B32}{57CB}{1000}\GC{6B3E}{57E3}{1000}\GC{6B4C}{5800}{1000}\GC{6B62}{582C}{1000}%
\GC{6B63}{582D}{1000}\GC{6B64}{582F}{1000}\GC{6B65}{5831}{1000}\GC{6B72}{5847}{1000}\GC{6B74}{584A}{1000}%
\GC{6B77}{584F}{1000}\GC{6B78}{5850}{1000}\GC{6B86}{5865}{1000}\GC{6B98}{587E}{1000}\GC{6BB5}{58AB}{1000}%
\GC{6BCB}{58DA}{1000}\GC{6BCD}{58E0}{1000}\GC{6BCF}{58E4}{1000}\GC{6BD4}{58F1}{1000}\GC{6BDB}{5900}{1000}%
\GC{6BEB}{5916}{1000}\GC{6BEC}{5917}{1000}\GC{6C02}{593D}{1000}\GC{6C0F}{5954}{1000}\GC{6C10}{5957}{1000}%
\GC{6C11}{5959}{1000}\GC{6C34}{598F}{1000}\GC{6C38}{5993}{1000}\GC{6C42}{599E}{1000}\GC{6C5F}{59CA}{1000}%
\GC{6C60}{59CC}{1000}\GC{6C6A}{59D8}{1000}\GC{6C88}{5A07}{1000}\GC{6C99}{5A24}{1000}\GC{6CB3}{5A47}{1000}%
\GC{6CB9}{5A50}{1000}\GC{6CBB}{5A53}{1000}\GC{6CBF}{5A59}{1000}\GC{6CC4}{5A5F}{1000}\GC{6CC9}{5A65}{1000}%
\GC{6CD2}{5A72}{1000}\GC{6CD5}{5A77}{1000}\GC{6CE8}{5A97}{1000}\GC{6D0E}{5AC9}{1000}\GC{6D35}{5B01}{1000}%
\GC{6D3B}{5B08}{1000}\GC{6D41}{5B12}{1000}\GC{6D59}{5B2C}{1000}\GC{6D63}{5B3C}{1000}\GC{6D77}{5B5A}{1000}%
\GC{6D88}{5B6F}{1000}\GC{6DE6}{5C0A}{1000}\GC{6DE8}{5C0D}{1000}\GC{6DEE}{5C1B}{1000}\GC{6DF1}{5C24}{1000}%
\GC{6DF3}{5C29}{1000}\GC{6DF7}{5C31}{1000}\GC{6DF8}{5C32}{1000}\GC{6DFA}{5C35}{1000}\GC{6DFB}{F3A9}{1000}%
\GC{6E05}{5C46}{1000}\GC{6E1B}{5C61}{1000}\GC{6E2C}{5C80}{1000}\GC{6E38}{5C97}{1000}\GC{6E3A}{5C9B}{1000}%
\GC{6E56}{5CCC}{1000}\GC{6E6E}{5CF4}{1000}\GC{6E90}{5D22}{1000}\GC{6E96}{5D2B}{1000}\GC{6E9D}{5D38}{1000}%
\GC{6EA5}{5D46}{1000}\GC{6EAA}{5D4F}{1000}\GC{6ECB}{5D8E}{1000}\GC{6EFF}{5DEF}{1000}\GC{6F06}{5DFA}{1000}%
\GC{6F0F}{5E0C}{1000}\GC{6F14}{5E17}{1000}\GC{6F20}{5E2E}{1000}\GC{6F22}{5E31}{1000}\GC{6F2B}{5E42}{1000}%
\GC{6F97}{5EF9}{1000}\GC{6FA4}{5F0D}{1000}\GC{6FEB}{5F8E}{1000}\GC{6FEC}{5F8F}{1000}\GC{6FF6}{5FA2}{1000}%
\GC{7001}{5FB7}{1000}\GC{701B}{5FF0}{1000}\GC{70BA}{6125}{1000}\GC{7109}{61B3}{1000}\GC{7121}{61E5}{1000}%
\GC{7136}{620F}{1000}\GC{7149}{6231}{1000}\GC{714E}{623C}{1000}\GC{719F}{62EB}{1000}\GC{71C8}{634A}{1000}%
\GC{71D5}{6367}{1000}\GC{7232}{642D}{1000}\GC{723E}{643E}{1000}\GC{7246}{644E}{1000}\GC{7247}{6450}{1000}%
\GC{7248}{6453}{1000}\GC{7256}{6471}{1000}\GC{725B}{6482}{1000}\GC{7269}{6496}{1000}\GC{7279}{64AC}{1000}%
\GC{727D}{64B3}{1000}\GC{72F9}{6568}{1000}\GC{7336}{65CD}{1000}\GC{7358}{660E}{1000}\GC{7368}{6628}{1000}%
\GC{7372}{6638}{1000}\GC{737B}{664D}{1000}\GC{7384}{665E}{1000}\GC{7387}{6665}{1000}\GC{7389}{6668}{1000}%
\GC{738B}{666A}{1000}\GC{73CD}{66C1}{1000}\GC{73E0}{66D7}{1000}\GC{73ED}{66EE}{1000}\GC{7406}{6712}{1000}%
\GC{7409}{6718}{1000}\GC{7426}{6742}{1000}\GC{7433}{675E}{1000}\GC{7483}{67EC}{1000}\GC{748B}{67FD}{1000}%
\GC{74B0}{6840}{1000}\GC{74F6}{68D3}{1000}\GC{750C}{6907}{1000}\GC{7518}{6928}{1000}\GC{751A}{692C}{1000}%
\GC{751F}{6933}{1000}\GC{7528}{693F}{1000}\GC{752B}{6944}{1000}\GC{7530}{694D}{1000}\GC{7531}{694E}{1000}%
\GC{7532}{694F}{1000}\GC{7533}{6950}{1000}\GC{7546}{696C}{1000}\GC{754C}{6975}{1000}\GC{7552}{697E}{1000}%
\GC{7559}{6987}{1000}\GC{7562}{6998}{1000}\GC{7565}{699D}{1000}\GC{756A}{69A4}{1000}\GC{756E}{69A9}{1000}%
\GC{7570}{69AE}{1000}\GC{7576}{69B6}{1000}\GC{7578}{69B8}{1000}\GC{7579}{69BA}{1000}\GC{7587}{69CE}{1000}%
\GC{758A}{69D2}{1000}\GC{758F}{69D9}{1000}\GC{7591}{69DC}{1000}\GC{75C5}{6A37}{1000}\GC{7678}{6BAE}{1000}%
\GC{767B}{6BB1}{1000}\GC{767C}{6BB3}{1000}\GC{767D}{6BB4}{1000}\GC{767E}{6BB5}{1000}\GC{7686}{6BC0}{1000}%
\GC{7687}{6BC1}{1000}\GC{76AE}{6BFE}{1000}\GC{76C8}{6C23}{1000}\GC{76CA}{6C27}{1000}\GC{76DB}{6C40}{1000}%
\GC{76DE}{6C46}{1000}\GC{76E1}{6C4A}{1000}\GC{76E3}{6C4E}{1000}\GC{76EE}{6C62}{1000}\GC{76F4}{6C6C}{1000}%
\GC{76F8}{6C72}{1000}\GC{7701}{6C83}{1000}\GC{771E}{6CA9}{1000}\GC{771F}{6CAB}{1000}\GC{7740}{6CDC}{1000}%
\GC{7763}{6D17}{1000}\GC{77AC}{6D89}{1000}\GC{77E2}{6DEB}{1000}\GC{77E3}{6DEE}{1000}\GC{77E5}{6DF1}{1000}%
\GC{77E9}{F402}{1000}\GC{77F3}{6E0B}{1000}\GC{7834}{6E6A}{1000}\GC{786E}{6EB1}{1000}\GC{786F}{6EB3}{1000}%
\GC{78A9}{6F0F}{1000}\GC{78E8}{6F81}{1000}\GC{7919}{6FCC}{1000}\GC{793A}{700F}{1000}\GC{7950}{7038}{1000}%
\GC{7956}{7044}{1000}\GC{7957}{7047}{1000}\GC{79AE}{70F2}{1000}\GC{79B9}{7107}{1000}\GC{79BA}{7109}{1000}%
\GC{79BE}{7111}{1000}\GC{79C7}{7121}{1000}\GC{79CB}{7127}{1000}\GC{79D1}{712F}{1000}\GC{79DD}{7143}{1000}%
\GC{79DF}{7145}{1000}\GC{79E4}{F1CE}{1000}\GC{79E6}{7152}{1000}\GC{79ED}{7160}{1000}\GC{7A05}{7182}{1000}%
\GC{7A0B}{F414}{1000}\GC{7A2E}{71CB}{1000}\GC{7A3B}{71E7}{1000}\GC{7A40}{71F1}{1000}\GC{7A46}{71FC}{1000}%
\GC{7A4D}{720A}{1000}\GC{7A74}{7250}{1000}\GC{7A76}{7256}{1000}\GC{7A7A}{7260}{1000}\GC{7A7F}{726D}{1000}%
\GC{7A8A}{728B}{1000}\GC{7AAE}{72DE}{1000}\GC{7ABA}{7300}{1000}\GC{7ACA}{732F}{1000}\GC{7ACB}{7331}{1000}%
\GC{7ADF}{7356}{1000}\GC{7AE0}{7358}{1000}\GC{7AE5}{7364}{1000}\GC{7AEF}{737A}{1000}\GC{7AF9}{738B}{1000}%
\GC{7AFF}{7396}{1000}\GC{7B26}{73E0}{1000}\GC{7B2C}{73EF}{1000}\GC{7B46}{741E}{1000}\GC{7B49}{7424}{1000}%
\GC{7B54}{743F}{1000}\GC{7B5E}{744C}{1000}\GC{7B6D}{746C}{1000}\GC{7B87}{749F}{1000}\GC{7B97}{74C6}{1000}%
\GC{7BA1}{74DD}{1000}\GC{7BAC}{74EC}{1000}\GC{7BAD}{74EE}{1000}\GC{7BB8}{7505}{1000}\GC{7BC0}{7515}{1000}%
\GC{7BC7}{7523}{1000}\GC{7BC9}{7527}{1000}\GC{7BE4}{7564}{1000}\GC{7C21}{75EC}{1000}\GC{7C4C}{7648}{1000}%
\GC{7C4D}{764A}{1000}\GC{7C73}{76A5}{1000}\GC{7C89}{76D5}{1000}\GC{7C92}{76E6}{1000}\GC{7C9F}{76FB}{1000}%
\GC{7CAE}{7717}{1000}\GC{7CB2}{7721}{1000}\GC{7CB3}{7725}{1000}\GC{7CBE}{773E}{1000}\GC{7CCA}{7754}{1000}%
\GC{7CD9}{777C}{1000}\GC{7CE2}{7794}{1000}\GC{7CE7}{779B}{1000}\GC{7CEF}{77AE}{1000}\GC{7CF2}{77B4}{1000}%
\GC{7CF4}{77B9}{1000}\GC{7D00}{77D3}{1000}\GC{7D04}{77DB}{1000}\GC{7D05}{77DD}{1000}\GC{7D0D}{77F0}{1000}%
\GC{7D19}{780A}{1000}\GC{7D22}{781F}{1000}\GC{7D2C}{782F}{1000}\GC{7D2F}{7835}{1000}\GC{7D30}{7837}{1000}%
\GC{7D39}{7846}{1000}\GC{7D42}{7859}{1000}\GC{7D50}{7875}{1000}\GC{7D55}{787E}{1000}\GC{7D66}{78A1}{1000}%
\GC{7D6B}{78AA}{1000}\GC{7D71}{78B5}{1000}\GC{7D72}{78B7}{1000}\GC{7D79}{78C6}{1000}\GC{7D93}{78F9}{1000}%
\GC{7D9C}{790D}{1000}\GC{7DAD}{7933}{1000}\GC{7DB4}{7943}{1000}\GC{7DBE}{7958}{1000}\GC{7DBF}{795B}{1000}%
\GlyphSourceBegin{TC}{2}{BMEMVB+NotoSerifCJKsc-Regular}{-997 -1049 2929 1809}{880}{-120}{}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceMap{/CIDInit /ProcSet findresource begin
12 dict begin
begincmap
/CIDSystemInfo << /Registry (Adobe) /Ordering (UCS) /Supplement 0 >> def
/CMapName /Adobe-Identity-UCS def
/CMapType 2 def
1 begincodespacerange
<0000> <FFFF>
endcodespacerange
100 beginbfchar
<7995> <7DDA>
<799A> <7DDC>
<799D> <7DDD>
<79A8> <7DE3>
<79B3> <7DE8>
<7A2E> <7E23>
<7A41> <7E2B>
<7A48> <7E2E>
<7A4D> <7E31>
<7A6A> <7E3D>
<7A72> <7E41>
<7A9A> <7E54>
<7B15> <7E8C>
<7B2E> <7E96>
<7BE7> <7F3A>
<7C1C> <7F52>
<7C24> <7F55>
<7C47> <7F6E>
<7C4E> <7F72>
<7C6E> <7F83>
<7C71> <7F85>
<7C7A> <7F8A>
<7C7E> <7F8C>
<7CA5> <7FA3>
<7CAF> <7FA9>
<7CEE> <7FC5>
<7D0B> <7FD2>
<7D6C> <7FFB>
<7D70> <7FFC>
<7D7B> <8001>
<7D7E> <8003>
<7D81> <8005>
<7D8C> <800C>
<7DDC> <8033>
<7E29> <805A>
<7E32> <805E>
<7E56> <8070>
<7E87> <8086>
<7EBB> <80A1>
<7EC2> <80A5>
<7F26> <80D6>
<7F3F> <80E1>
<7F7B> <80FD>
<7FB4> <811A>
<7FD9> <812B>
<8052> <8166>
<8089> <817F>
<812B> <81C6>
<815B> <81DA>
<8172> <81E3>
<8176> <81E5>
<817C> <81E8>
<817F> <81EA>
<818F> <81F3>
<8192> <81F4>
<819E> <81FA>
<81A6> <81FE>
<81B5> <8207>
<81B6> <8208>
<81B9> <8209>
<81BC> <820A>
<81C0> <820D>
<8206> <822C>
<8211> <8232>
<821D> <8236>
<8226> <8239>
<82AF> <826F>
<82B3> <8272>
<82BC> <8278>
<8302> <829D>
<8336> <82B1>
<8390> <82DF>
<83A1> <82E5>
<83A6> <82E7>
<83EA> <8305>
<840A> <8317>
<843E> <832D>
<843F> <832E>
<8448> <8332>
<844C> <8334>
<8451> <8336>
<845A> <8339>
<847D> <8349>
<84BF> <8373>
<8542> <83AB>
<8579> <83C9>
<859F> <83DC>
<85CD> <83EF>
<864E> <842C>
<867B> <843D>
<86B5> <8457>
<86D0> <8462>
<8750> <8499>
<87D1> <84CB>
<883A> <84FA>
<88AA> <8523>
<88F6> <8543>
<8A53> <85CF>
<8A74> <85DD>
<8AE7> <860A>
endbfchar
100 beginbfchar
<8B9C> <8655>
<8BA5> <865B>
<8BB0> <865F>
<8C0A> <8695>
<8CCE> <871A>
<8CD2> <871C>
<8D64> <8774>
<8D6A> <8776>
<8EAA> <881F>
<8F04> <884C>
<8F0F> <8853>
<8F23> <8861>
<8F2E> <8868>
<8F40> <8870>
<8F76> <888B>
<8FA6> <88A4>
<8FDC> <88C1>
<8FF7> <88CF>
<9013> <88D9>
<9019> <88DC>
<901B> <88DD>
<905B> <88F9>
<906B> <8901>
<9134> <8956>
<917A> <8972>
<919B> <897F>
<919F> <8981>
<91A8> <8986>
<91AD> <8988>
<91B2> <898B>
<91B6> <898F>
<91C2> <8996>
<9209> <89C0>
<921B> <89D2>
<922F> <89DA>
<9242> <89E3>
<9265> <89F4>
<9280> <8A00>
<928F> <8A08>
<92A6> <8A13>
<92AC> <8A16>
<92B1> <8A18>
<92CA> <8A23>
<92D7> <8A2A>
<92DE> <8A2D>
<92FA> <8A3B>
<9356> <8A66>
<935D> <8A69>
<9368> <8A6E>
<9372> <8A73>
<937F> <8A79>
<939C> <8A87>
<93CA> <8A9E>
<93D4> <8AA3>
<93D7> <8AA4>
<93E6> <8AAA>
<93F4> <8AB0>
<93F7> <8AB2>
<9412> <8ABF>
<9423> <8AC7>
<942E> <8ACB>
<9448> <8AD6>
<9496> <8AF8>
<94B1> <8B02>
<94EE> <8B19>
<955E> <8B49>
<9564> <8B4C>
<9578> <8B54>
<9585> <8B58>
<95BC> <8B70>
<95CA> <8B77>
<95FA> <8B8A>
<9604> <8B8E>
<9608> <8B90>
<96C3> <8C37>
<96D9> <8C41>
<96E4> <8C46>
<96E7> <8C48>
<96FC> <8C55>
<9755> <8C8C>
<977A> <8CA0>
<977C> <8CA2>
<9785> <8CA7>
<9787> <8CA8>
<978D> <8CAB>
<9792> <8CAF>
<9798> <8CB4>
<979C> <8CB7>
<97A2> <8CBC>
<97A8> <8CBF>
<97B6> <8CC7>
<97C8> <8CD3>
<97C9> <8CD4>
<97E0> <8CE2>
<97E1> <8CE3>
<97E2> <8CE4>
<97E5> <8CE6>
<97EC> <8CEA>
<97FA> <8CF4>
<980B> <8CFE>
endbfchar
100 beginbfchar
<982C> <8D0F>
<988B> <8D64>
<98C3> <8D85>
<98CA> <8D8A>
<98E5> <8D99>
<98FA> <8DA3>
<9906> <8DA8>
<991D> <8DB3>
<9941> <8DCB>
<9972> <8DEF>
<99D5> <8E30>
<99DD> <8E35>
<9AC3> <8EAB>
<9AE1> <8EB9>
<9B04> <8ECA>
<9B07> <8ECD>
<9B4F> <8F03>
<9B51> <8F05>
<9B57> <8F09>
<9B68> <8F15>
<9B74> <8F19>
<9B7A> <8F1D>
<9B91> <8F29>
<9BB0> <8F38>
<9BD1> <8F49>
<9C40> <8F9B>
<9C5B> <8FA8>
<9C61> <8FAD>
<9C9C> <8FC4>
<9CBD> <8FD1>
<9CC7> <8FD4>
<9CEC> <8FE5>
<9D2E> <8FFD>
<9D37> <9000>
<9D61> <9010>
<9D66> <9012>
<9D7D> <901A>
<9D90> <9020>
<9D94> <9021>
<9D99> <9022>
<9D9C> <9023>
<9DB4> <902E>
<9DC0> <9032>
<9DEA> <9042>
<9DF4> <9046>
<9DF7> <9047>
<9DFE> <904A>
<9E07> <904D>
<9E0B> <904E>
<9E1B> <9053>
<9E3B> <905E>
<9E3F> <9060>
<9E59> <9069>
<9E83> <9078>
<9E8A> <907A>
<9EA6> <9083>
<9EA9> <9084>
<9EB9> <908A>
<9ECC> <9091>
<9EE3> <90A2>
<9EE4> <90A3>
<9EF0> <90AA>
<9EF8> <90B1>
<9F3F> <90E1>
<9F49> <90E8>
<9F53> <90ED>
<9F60> <90F5>
<9F6B> <90FD>
<9F80> <9109>
<9FC4> <912D>
<9FCC> <9130>
<A003> <9149>
<A00C> <914D>
<A016> <9152>
<A0E6> <91AE>
<A12E> <91CB>
<A12F> <91CC>
<A130> <91CD>
<A132> <91CF>
<A134> <91D0>
<A135> <91D1>
<A192> <9214>
<A1A5> <921E>
<A207> <9264>
<A22E> <9280>
<A250> <9296>
<A27A> <92B3>
<A281> <92B7>
<A2A7> <92CC>
<A2DB> <92EA>
<A307> <9304>
<A319> <9310>
<A33C> <9322>
<A342> <9326>
<A350> <932F>
<A353> <9332>
<A3B6> <936C>
<A405> <9396>
<A437> <93AE>
<A498> <93E1>
endbfchar
100 beginbfchar
<A565> <9451>
<A59F> <946F>
<A5BE> <947F>
<A5C3> <9481>
<A6BC> <9577>
<A6C8> <9580>
<A6D4> <958B>
<A6DA> <958E>
<A6DF> <9592>
<A6E1> <9593>
<A73F> <95CA>
<A7BD> <962E>
<A7D0> <963B>
<A7D4> <963F>
<A7DB> <9644>
<A7E3> <964B>
<A7E7> <964D>
<A7EC> <9650>
<A7F1> <9654>
<A809> <9664>
<A811> <966A>
<A81D> <9670>
<A823> <9673>
<A827> <9675>
<A836> <967D>
<A845> <9685>
<A847> <9686>
<A851> <968B>
<A860> <9694>
<A884> <96A8>
<A897> <96B1>
<A8A6> <96B8>
<A8AD> <96BB>
<A8B8> <96C1>
<A8C0> <96C5>
<A8C3> <96C6>
<A8C6> <96C7>
<A8E0> <96D5>
<A8E3> <96D6>
<A8EB> <96D9>
<A8F3> <96DC>
<A8F8> <96DE>
<A901> <96E2>
<A903> <96E3>
<A921> <96F2>
<A929> <96F6>
<AA0D> <9752>
<AA14> <9756>
<AA26> <975E>
<AA2C> <9760>
<AA31> <9761>
<AA33> <9762>
<AB05> <97D9>
<AB0B> <97DC>
<AB33> <97F3>
<AB45> <97FB>
<AB4C> <97FF>
<AB50> <9801>
<AB53> <9803>
<AB57> <9806>
<AB59> <9808>
<AB5E> <980C>
<AB63> <9810>
<AB86> <9824>
<AB93> <982D>
<ABBC> <9846>
<ABC5> <984C>
<ABD2> <9854>
<ABE2> <985E>
<ABF4> <9867>
<AC01> <986F>
<AC44> <98A8>
<ACA7> <98DB>
<ACA8> <98DC>
<ACAD> <98DF>
<ACE1> <98F2>
<AD1B> <990A>
<AD3F> <9918>
<AE42> <9996>
<AE46> <9999>
<AE74> <99AC>
<AE75> <99AD>
<AEA7> <99D1>
<AF09> <9A0E>
<B044> <9AC0>
<B07C> <9AD4>
<B089> <9AD8>
<B194> <9B4F>
<B1B0> <9B5A>
<B1D0> <9B6F>
<B22A> <9BAE>
<B401> <9CE5>
<B406> <9CE9>
<B45F> <9D28>
<B4AF> <9D5D>
<B4B0> <9D5E>
<B51F> <9DA1>
<B678> <9E7D>
<B6EE> <9EA5>
<B71B> <9EB5>
endbfchar
17 beginbfchar
<B72B> <9EBB>
<B741> <9EC3>
<B742> <9EC4>
<B758> <9ECD>
<B75A> <9ECE>
<B760> <9ED1>
<B77A> <9EDE>
<B868> <9F4A>
<B86C> <9F4B>
<B8AC> <9F61>
<E678> <FF1A>
<E679> <FF1B>
<E67D> <FF1F>
<F46D> <8017>
<F512> <8D77>
<F515> <8DDD>
<F64F> <FF0C>
endbfchar
endcmap
CMapName currentdict /CMap defineresource pop
end
end}
\GlyphSourceEnd
\GC{7DDA}{7995}{1000}\GC{7DDC}{799A}{1000}\GC{7DDD}{799D}{1000}\GC{7DE3}{79A8}{1000}\GC{7DE8}{79B3}{1000}%
\GC{7E23}{7A2E}{1000}\GC{7E2B}{7A41}{1000}\GC{7E2E}{7A48}{1000}\GC{7E31}{7A4D}{1000}\GC{7E3D}{7A6A}{1000}%
\GC{7E41}{7A72}{1000}\GC{7E54}{7A9A}{1000}\GC{7E8C}{7B15}{1000}\GC{7E96}{7B2E}{1000}\GC{7F3A}{7BE7}{1000}%
\GC{7F52}{7C1C}{1000}\GC{7F55}{7C24}{1000}\GC{7F6E}{7C47}{1000}\GC{7F72}{7C4E}{1000}\GC{7F83}{7C6E}{1000}%
\GC{7F85}{7C71}{1000}\GC{7F8A}{7C7A}{1000}\GC{7F8C}{7C7E}{1000}\GC{7FA3}{7CA5}{1000}\GC{7FA9}{7CAF}{1000}%
\GC{7FC5}{7CEE}{1000}\GC{7FD2}{7D0B}{1000}\GC{7FFB}{7D6C}{1000}\GC{7FFC}{7D70}{1000}\GC{8001}{7D7B}{1000}%
\GC{8003}{7D7E}{1000}\GC{8005}{7D81}{1000}\GC{800C}{7D8C}{1000}\GC{8017}{F46D}{1000}\GC{8033}{7DDC}{1000}%
\GC{805A}{7E29}{1000}\GC{805E}{7E32}{1000}\GC{8070}{7E56}{1000}\GC{8086}{7E87}{1000}\GC{80A1}{7EBB}{1000}%
\GC{80A5}{7EC2}{1000}\GC{80D6}{7F26}{1000}\GC{80E1}{7F3F}{1000}\GC{80FD}{7F7B}{1000}\GC{811A}{7FB4}{1000}%
\GC{812B}{7FD9}{1000}\GC{8166}{8052}{1000}\GC{817F}{8089}{1000}\GC{81C6}{812B}{1000}\GC{81DA}{815B}{1000}%
\GC{81E3}{8172}{1000}\GC{81E5}{8176}{1000}\GC{81E8}{817C}{1000}\GC{81EA}{817F}{1000}\GC{81F3}{818F}{1000}%
\GC{81F4}{8192}{1000}\GC{81FA}{819E}{1000}\GC{81FE}{81A6}{1000}\GC{8207}{81B5}{1000}\GC{8208}{81B6}{1000}%
\GC{8209}{81B9}{1000}\GC{820A}{81BC}{1000}\GC{820D}{81C0}{1000}\GC{822C}{8206}{1000}\GC{8232}{8211}{1000}%
\GC{8236}{821D}{1000}\GC{8239}{8226}{1000}\GC{826F}{82AF}{1000}\GC{8272}{82B3}{1000}\GC{8278}{82BC}{1000}%
\GC{829D}{8302}{1000}\GC{82B1}{8336}{1000}\GC{82DF}{8390}{1000}\GC{82E5}{83A1}{1000}\GC{82E7}{83A6}{1000}%
\GC{8305}{83EA}{1000}\GC{8317}{840A}{1000}\GC{832D}{843E}{1000}\GC{832E}{843F}{1000}\GC{8332}{8448}{1000}%
\GC{8334}{844C}{1000}\GC{8336}{8451}{1000}\GC{8339}{845A}{1000}\GC{8349}{847D}{1000}\GC{8373}{84BF}{1000}%
\GC{83AB}{8542}{1000}\GC{83C9}{8579}{1000}\GC{83DC}{859F}{1000}\GC{83EF}{85CD}{1000}\GC{842C}{864E}{1000}%
\GC{843D}{867B}{1000}\GC{8457}{86B5}{1000}\GC{8462}{86D0}{1000}\GC{8499}{8750}{1000}\GC{84CB}{87D1}{1000}%
\GC{84FA}{883A}{1000}\GC{8523}{88AA}{1000}\GC{8543}{88F6}{1000}\GC{85CF}{8A53}{1000}\GC{85DD}{8A74}{1000}%
\GC{860A}{8AE7}{1000}\GC{8655}{8B9C}{1000}\GC{865B}{8BA5}{1000}\GC{865F}{8BB0}{1000}\GC{8695}{8C0A}{1000}%
\GC{871A}{8CCE}{1000}\GC{871C}{8CD2}{1000}\GC{8774}{8D64}{1000}\GC{8776}{8D6A}{1000}\GC{881F}{8EAA}{1000}%
\GC{884C}{8F04}{1000}\GC{8853}{8F0F}{1000}\GC{8861}{8F23}{1000}\GC{8868}{8F2E}{1000}\GC{8870}{8F40}{1000}%
\GC{888B}{8F76}{1000}\GC{88A4}{8FA6}{1000}\GC{88C1}{8FDC}{1000}\GC{88CF}{8FF7}{1000}\GC{88D9}{9013}{1000}%
\GC{88DC}{9019}{1000}\GC{88DD}{901B}{1000}\GC{88F9}{905B}{1000}\GC{8901}{906B}{1000}\GC{8956}{9134}{1000}%
\GC{8972}{917A}{1000}\GC{897F}{919B}{1000}\GC{8981}{919F}{1000}\GC{8986}{91A8}{1000}\GC{8988}{91AD}{1000}%
\GC{898B}{91B2}{1000}\GC{898F}{91B6}{1000}\GC{8996}{91C2}{1000}\GC{89C0}{9209}{1000}\GC{89D2}{921B}{1000}%
\GC{89DA}{922F}{1000}\GC{89E3}{9242}{1000}\GC{89F4}{9265}{1000}\GC{8A00}{9280}{1000}\GC{8A08}{928F}{1000}%
\GC{8A13}{92A6}{1000}\GC{8A16}{92AC}{1000}\GC{8A18}{92B1}{1000}\GC{8A23}{92CA}{1000}\GC{8A2A}{92D7}{1000}%
\GC{8A2D}{92DE}{1000}\GC{8A3B}{92FA}{1000}\GC{8A66}{9356}{1000}\GC{8A69}{935D}{1000}\GC{8A6E}{9368}{1000}%
\GC{8A73}{9372}{1000}\GC{8A79}{937F}{1000}\GC{8A87}{939C}{1000}\GC{8A9E}{93CA}{1000}\GC{8AA3}{93D4}{1000}%
\GC{8AA4}{93D7}{1000}\GC{8AAA}{93E6}{1000}\GC{8AB0}{93F4}{1000}\GC{8AB2}{93F7}{1000}\GC{8ABF}{9412}{1000}%
\GC{8AC7}{9423}{1000}\GC{8ACB}{942E}{1000}\GC{8AD6}{9448}{1000}\GC{8AF8}{9496}{1000}\GC{8B02}{94B1}{1000}%
\GC{8B19}{94EE}{1000}\GC{8B49}{955E}{1000}\GC{8B4C}{9564}{1000}\GC{8B54}{9578}{1000}\GC{8B58}{9585}{1000}%
\GC{8B70}{95BC}{1000}\GC{8B77}{95CA}{1000}\GC{8B8A}{95FA}{1000}\GC{8B8E}{9604}{1000}\GC{8B90}{9608}{1000}%
\GC{8C37}{96C3}{1000}\GC{8C41}{96D9}{1000}\GC{8C46}{96E4}{1000}\GC{8C48}{96E7}{1000}\GC{8C55}{96FC}{1000}%
\GC{8C8C}{9755}{1000}\GC{8CA0}{977A}{1000}\GC{8CA2}{977C}{1000}\GC{8CA7}{9785}{1000}\GC{8CA8}{9787}{1000}%
\GC{8CAB}{978D}{1000}\GC{8CAF}{9792}{1000}\GC{8CB4}{9798}{1000}\GC{8CB7}{979C}{1000}\GC{8CBC}{97A2}{1000}%
\GC{8CBF}{97A8}{1000}\GC{8CC7}{97B6}{1000}\GC{8CD3}{97C8}{1000}\GC{8CD4}{97C9}{1000}\GC{8CE2}{97E0}{1000}%
\GC{8CE3}{97E1}{1000}\GC{8CE4}{97E2}{1000}\GC{8CE6}{97E5}{1000}\GC{8CEA}{97EC}{1000}\GC{8CF4}{97FA}{1000}%
\GC{8CFE}{980B}{1000}\GC{8D0F}{982C}{1000}\GC{8D64}{988B}{1000}\GC{8D77}{F512}{1000}\GC{8D85}{98C3}{1000}%
\GC{8D8A}{98CA}{1000}\GC{8D99}{98E5}{1000}\GC{8DA3}{98FA}{1000}\GC{8DA8}{9906}{1000}\GC{8DB3}{991D}{1000}%
\GC{8DCB}{9941}{1000}\GC{8DDD}{F515}{1000}\GC{8DEF}{9972}{1000}\GC{8E30}{99D5}{1000}\GC{8E35}{99DD}{1000}%
\GC{8EAB}{9AC3}{1000}\GC{8EB9}{9AE1}{1000}\GC{8ECA}{9B04}{1000}\GC{8ECD}{9B07}{1000}\GC{8F03}{9B4F}{1000}%
\GC{8F05}{9B51}{1000}\GC{8F09}{9B57}{1000}\GC{8F15}{9B68}{1000}\GC{8F19}{9B74}{1000}\GC{8F1D}{9B7A}{1000}%
\GC{8F29}{9B91}{1000}\GC{8F38}{9BB0}{1000}\GC{8F49}{9BD1}{1000}\GC{8F9B}{9C40}{1000}\GC{8FA8}{9C5B}{1000}%
\GC{8FAD}{9C61}{1000}\GC{8FC4}{9C9C}{1000}\GC{8FD1}{9CBD}{1000}\GC{8FD4}{9CC7}{1000}\GC{8FE5}{9CEC}{1000}%
\GC{8FFD}{9D2E}{1000}\GC{9000}{9D37}{1000}\GC{9010}{9D61}{1000}\GC{9012}{9D66}{1000}\GC{901A}{9D7D}{1000}%
\GC{9020}{9D90}{1000}\GC{9021}{9D94}{1000}\GC{9022}{9D99}{1000}\GC{9023}{9D9C}{1000}\GC{902E}{9DB4}{1000}%
\GC{9032}{9DC0}{1000}\GC{9042}{9DEA}{1000}\GC{9046}{9DF4}{1000}\GC{9047}{9DF7}{1000}\GC{904A}{9DFE}{1000}%
\GC{904D}{9E07}{1000}\GC{904E}{9E0B}{1000}\GC{9053}{9E1B}{1000}\GC{905E}{9E3B}{1000}\GC{9060}{9E3F}{1000}%
\GC{9069}{9E59}{1000}\GC{9078}{9E83}{1000}\GC{907A}{9E8A}{1000}\GC{9083}{9EA6}{1000}\GC{9084}{9EA9}{1000}%
\GC{908A}{9EB9}{1000}\GC{9091}{9ECC}{1000}\GC{90A2}{9EE3}{1000}\GC{90A3}{9EE4}{1000}\GC{90AA}{9EF0}{1000}%
\GC{90B1}{9EF8}{1000}\GC{90E1}{9F3F}{1000}\GC{90E8}{9F49}{1000}\GC{90ED}{9F53}{1000}\GC{90F5}{9F60}{1000}%
\GC{90FD}{9F6B}{1000}\GC{9109}{9F80}{1000}\GC{912D}{9FC4}{1000}\GC{9130}{9FCC}{1000}\GC{9149}{A003}{1000}%
\GC{914D}{A00C}{1000}\GC{9152}{A016}{1000}\GC{91AE}{A0E6}{1000}\GC{91CB}{A12E}{1000}\GC{91CC}{A12F}{1000}%
\GC{91CD}{A130}{1000}\GC{91CF}{A132}{1000}\GC{91D0}{A134}{1000}\GC{91D1}{A135}{1000}\GC{9214}{A192}{1000}%
\GC{921E}{A1A5}{1000}\GC{9264}{A207}{1000}\GC{9280}{A22E}{1000}\GC{9296}{A250}{1000}\GC{92B3}{A27A}{1000}%
\GC{92B7}{A281}{1000}\GC{92CC}{A2A7}{1000}\GC{92EA}{A2DB}{1000}\GC{9304}{A307}{1000}\GC{9310}{A319}{1000}%
\GC{9322}{A33C}{1000}\GC{9326}{A342}{1000}\GC{932F}{A350}{1000}\GC{9332}{A353}{1000}\GC{936C}{A3B6}{1000}%
\GC{9396}{A405}{1000}\GC{93AE}{A437}{1000}\GC{93E1}{A498}{1000}\GC{9451}{A565}{1000}\GC{946F}{A59F}{1000}%
\GC{947F}{A5BE}{1000}\GC{9481}{A5C3}{1000}\GC{9577}{A6BC}{1000}\GC{9580}{A6C8}{1000}\GC{958B}{A6D4}{1000}%
\GC{958E}{A6DA}{1000}\GC{9592}{A6DF}{1000}\GC{9593}{A6E1}{1000}\GC{95CA}{A73F}{1000}\GC{962E}{A7BD}{1000}%
\GC{963B}{A7D0}{1000}\GC{963F}{A7D4}{1000}\GC{9644}{A7DB}{1000}\GC{964B}{A7E3}{1000}\GC{964D}{A7E7}{1000}%
\GC{9650}{A7EC}{1000}\GC{9654}{A7F1}{1000}\GC{9664}{A809}{1000}\GC{966A}{A811}{1000}\GC{9670}{A81D}{1000}%
\GC{9673}{A823}{1000}\GC{9675}{A827}{1000}\GC{967D}{A836}{1000}\GC{9685}{A845}{1000}\GC{9686}{A847}{1000}%
\GC{968B}{A851}{1000}\GC{9694}{A860}{1000}\GC{96A8}{A884}{1000}\GC{96B1}{A897}{1000}\GC{96B8}{A8A6}{1000}%
\GC{96BB}{A8AD}{1000}\GC{96C1}{A8B8}{1000}\GC{96C5}{A8C0}{1000}\GC{96C6}{A8C3}{1000}\GC{96C7}{A8C6}{1000}%
\GC{96D5}{A8E0}{1000}\GC{96D6}{A8E3}{1000}\GC{96D9}{A8EB}{1000}\GC{96DC}{A8F3}{1000}\GC{96DE}{A8F8}{1000}%
\GC{96E2}{A901}{1000}\GC{96E3}{A903}{1000}\GC{96F2}{A921}{1000}\GC{96F6}{A929}{1000}\GC{9752}{AA0D}{1000}%
\GC{9756}{AA14}{1000}\GC{975E}{AA26}{1000}\GC{9760}{AA2C}{1000}\GC{9761}{AA31}{1000}\GC{9762}{AA33}{1000}%
\GC{97D9}{AB05}{1000}\GC{97DC}{AB0B}{1000}\GC{97F3}{AB33}{1000}\GC{97FB}{AB45}{1000}\GC{97FF}{AB4C}{1000}%
\GC{9801}{AB50}{1000}\GC{9803}{AB53}{1000}\GC{9806}{AB57}{1000}\GC{9808}{AB59}{1000}\GC{980C}{AB5E}{1000}%
\GC{9810}{AB63}{1000}\GC{9824}{AB86}{1000}\GC{982D}{AB93}{1000}\GC{9846}{ABBC}{1000}\GC{984C}{ABC5}{1000}%
\GC{9854}{ABD2}{1000}\GC{985E}{ABE2}{1000}\GC{9867}{ABF4}{1000}\GC{986F}{AC01}{1000}\GC{98A8}{AC44}{1000}%
\GC{98DB}{ACA7}{1000}\GC{98DC}{ACA8}{1000}\GC{98DF}{ACAD}{1000}\GC{98F2}{ACE1}{1000}\GC{990A}{AD1B}{1000}%
\GC{9918}{AD3F}{1000}\GC{9996}{AE42}{1000}\GC{9999}{AE46}{1000}\GC{99AC}{AE74}{1000}\GC{99AD}{AE75}{1000}%
\GC{99D1}{AEA7}{1000}\GC{9A0E}{AF09}{1000}\GC{9AC0}{B044}{1000}\GC{9AD4}{B07C}{1000}\GC{9AD8}{B089}{1000}%
\GC{9B4F}{B194}{1000}\GC{9B5A}{B1B0}{1000}\GC{9B6F}{B1D0}{1000}\GC{9BAE}{B22A}{1000}\GC{9CE5}{B401}{1000}%
\GC{9CE9}{B406}{1000}\GC{9D28}{B45F}{1000}\GC{9D5D}{B4AF}{1000}\GC{9D5E}{B4B0}{1000}\GC{9DA1}{B51F}{1000}%
\GC{9E7D}{B678}{1000}\GC{9EA5}{B6EE}{1000}\GC{9EB5}{B71B}{1000}\GC{9EBB}{B72B}{1000}\GC{9EC3}{B741}{1000}%
\GC{9EC4}{B742}{1000}\GC{9ECD}{B758}{1000}\GC{9ECE}{B75A}{1000}\GC{9ED1}{B760}{1000}\GC{9EDE}{B77A}{1000}%
\GC{9F4A}{B868}{1000}\GC{9F4B}{B86C}{1000}\GC{9F61}{B8AC}{1000}\GC{FF0C}{F64F}{1000}\GC{FF1A}{E678}{1000}%
\GC{FF1B}{E679}{1000}\GC{FF1F}{E67D}{1000}%
\GlyphSourceBegin{TC}{3}{WMCWMX+Jigmo2}{0 -120 1000 880}{880}{-120}{}
\GlyphSourceData{...
}
\GlyphSourceMap{/CIDInit /ProcSet findresource begin
12 dict begin
begincmap
/CIDSystemInfo << /Registry (Adobe) /Ordering (UCS) /Supplement 0 >> def
/CMapName /Adobe-Identity-UCS def
/CMapType 2 def
1 begincodespacerange
<0000> <FFFF>
endcodespacerange
5 beginbfchar
<0001> <D851DD5F>
<0002> <D859DFDB>
<0003> <D861DE7B>
<0004> <D869DF52>
<0005> <D870DFC9>
endbfchar
endcmap
CMapName currentdict /CMap defineresource pop
end
end}
\GlyphSourceEnd
\GC{2455F}{0001}{1000}%
\GC{267DB}{0002}{1000}%
\GC{2867B}{0003}{1000}%
\GC{2A752}{0004}{1000}%
\GC{2C3C9}{0005}{1000}%

\GlyphSourceBegin{TCB}{0}{SOPVSL+NotoSerifCJKsc-Bold}{-1011 -1046 2926 1806}{880}{-120}{}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceMap{/CIDInit /ProcSet findresource begin
12 dict begin
begincmap
/CIDSystemInfo << /Registry (Adobe) /Ordering (UCS) /Supplement 0 >> def
/CMapName /Adobe-Identity-UCS def
/CMapType 2 def
1 begincodespacerange
<0000> <FFFF>
endcodespacerange
100 beginbfchar
<0585> <300A>
<0586> <300B>
<10CC> <3AB7>
<2527> <4E00>
<2528> <4E01>
<252C> <4E03>
<2532> <4E09>
<2533> <4E0A>
<2534> <4E0B>
<2536> <4E0D>
<254D> <4E19>
<2565> <4E2D>
<258E> <4E4B>
<25A0> <4E58>
<25A1> <4E59>
<25A6> <4E5D>
<25C1> <4E73>
<25E5> <4E8C>
<25EC> <4E91>
<25EE> <4E92>
<25F0> <4E94>
<261B> <4EAD>
<2633> <4EBA>
<2647> <4ECA>
<266B> <4EE4>
<26F9> <4F4D>
<270E> <4F5C>
<2731> <4F75>
<2771> <4F9D>
<27EF> <4FEE>
<281A> <5009>
<2822> <500D>
<282A> <5012>
<283A> <501A>
<2843> <501F>
<2886> <5047>
<28AD> <505C>
<29D7> <50F9>
<2A5D> <5143>
<2A96> <5167>
<2AA0> <516B>
<2AA5> <516D>
<2AB3> <5178>
<2ACE> <518D>
<2B04> <51B2>
<2B78> <51FA>
<2B8D> <5206>
<2B92> <520A>
<2BA2> <5217>
<2BBC> <5229>
<2BEE> <524D>
<2C1D> <5269>
<2C28> <526F>
<2C57> <5289>
<2C7C> <529F>
<2C7D> <52A0>
<2CCF> <52D9>
<2D0C> <52FE>
<2D47> <5320>
<2D78> <5339>
<2D8D> <5341>
<2D96> <534A>
<2DAC> <535A>
<2DD5> <5377>
<2E3D> <53BB>
<2E4C> <53C4>
<2E52> <53C8>
<2E58> <53CD>
<2E7B> <53E4>
<2E81> <53EA>
<2E95> <53F8>
<2EA7> <5408>
<2EAB> <540C>
<2EAC> <540D>
<2F56> <547C>
<2F57> <547D>
<2F6A> <548C>
<3080> <5546>
<308C> <554F>
<3342> <56DB>
<334A> <56E0>
<3351> <56E4>
<339F> <5713>
<33A3> <5716>
<33C2> <572D>
<33C6> <5730>
<33E5> <5747>
<3438> <577F>
<345E> <579C>
<34FD> <5805>
<34FF> <5806>
<352A> <5821>
<3637> <58C1>
<365A> <58D4>
<367C> <58E4>
<3686> <58EB>
<36CF> <5916>
<36E6> <5927>
<36EA> <5929>
<36EC> <592A>
endbfchar
100 beginbfchar
<36ED> <592B>
<378D> <5982>
<3BEC> <5B50>
<3C2B> <5B78>
<3C6F> <5B98>
<3C73> <5B9A>
<3C80> <5BA2>
<3CB5> <5BBB>
<3CC5> <5BC4>
<3D0E> <5BE6>
<3D59> <5C0D>
<3D5D> <5C0F>
<3D62> <5C11>
<3DEA> <5C64>
<3F18> <5CF6>
<411C> <5DE6>
<4127> <5DEE>
<4143> <5E03>
<41EE> <5E73>
<4222> <5E8F>
<422B> <5E95>
<4251> <5EAB>
<428E> <5EC9>
<4324> <5F0F>
<432F> <5F15>
<4344> <5F1F>
<4353> <5F26>
<4356> <5F27>
<436C> <5F31>
<437C> <5F3A>
<43CD> <5F62>
<4413> <5F8C>
<441B> <5F92>
<442D> <5F9E>
<4433> <5FA1>
<4467> <5FBD>
<446F> <5FC3>
<4578> <606F>
<4633> <60DF>
<4942> <6298>
<4945> <629B>
<49B3> <62EC>
<4B26> <63DA>
<4B29> <63DB>
<4CF7> <64DA>
<4DB1> <652F>
<4E1B> <6578>
<4E35> <6587>
<4E56> <659B>
<4E58> <659C>
<4E5F> <65A0>
<4E65> <65A4>
<4E75> <65B0>
<4E88> <65B9>
<4EF0> <65F1>
<4F20> <660E>
<4F2A> <6613>
<5085> <66F0>
<50B1> <6708>
<50B3> <6709>
<50D3> <671B>
<50EE> <6728>
<50F3> <672C>
<50F9> <6731>
<5289> <6842>
<5293> <6848>
<530C> <6894>
<5336> <68AD>
<533A> <68AF>
<53F4> <6912>
<544E> <694A>
<549E> <6975>
<5663> <6A6B>
<567D> <6A80>
<57CB> <6B32>
<5800> <6B4C>
<582D> <6B63>
<5831> <6B65>
<5850> <6B78>
<58AB> <6BB5>
<58DA> <6BCB>
<58E0> <6BCD>
<58E4> <6BCF>
<5917> <6BEC>
<5954> <6C0F>
<598F> <6C34>
<599E> <6C42>
<5A07> <6C88>
<5A50> <6CB9>
<5A77> <6CD5>
<5B5A> <6D77>
<5B6F> <6D88>
<5C61> <6E1B>
<5D22> <6E90>
<5D2B> <6E96>
<5DEF> <6EFF>
<5DFA> <6F06>
<5FA2> <6FF6>
<61E5> <7121>
<634A> <71C8>
endbfchar
100 beginbfchar
<6450> <7247>
<6665> <7387>
<675E> <7433>
<6840> <74B0>
<6928> <7518>
<694D> <7530>
<694F> <7532>
<697E> <7552>
<6987> <7559>
<69A9> <756E>
<69AE> <7570>
<69B6> <7576>
<6BB4> <767D>
<6BB5> <767E>
<6BFE> <76AE>
<6C23> <76C8>
<6C4A> <76E1>
<6C62> <76EE>
<6C6C> <76F4>
<6C72> <76F8>
<6CA9> <771E>
<6DEB> <77E2>
<6E6A> <7834>
<7182> <7A05>
<71E7> <7A3B>
<720A> <7A4D>
<7260> <7A7A>
<726D> <7A7F>
<728B> <7A8A>
<7331> <7ACB>
<737A> <7AEF>
<7424> <7B49>
<743F> <7B54>
<746C> <7B6D>
<74C6> <7B97>
<74EE> <7BAD>
<7527> <7BC9>
<76A5> <7C73>
<76D5> <7C89>
<76FB> <7C9F>
<7725> <7CB3>
<777C> <7CD9>
<77AE> <7CEF>
<77B4> <7CF2>
<77B9> <7CF4>
<77DB> <7D04>
<77F0> <7D0D>
<782F> <7D2C>
<7837> <7D30>
<7859> <7D42>
<78B7> <7D72>
<78C6> <7D79>
<78F9> <7D93>
<7933> <7DAD>
<7958> <7DBE>
<795B> <7DBF>
<79B3> <7DE8>
<7A4D> <7E31>
<7A6A> <7E3D>
<7C47> <7F6E>
<7C6E> <7F83>
<7C71> <7F85>
<7D6C> <7FFB>
<7D8C> <800C>
<7E29> <805A>
<7EBB> <80A1>
<7F26> <80D6>
<7F3F> <80E1>
<7FB4> <811A>
<8052> <8166>
<8089> <817F>
<817F> <81EA>
<819E> <81FA>
<81B5> <8207>
<821D> <8236>
<82B3> <8272>
<8302> <829D>
<8336> <82B1>
<83A6> <82E7>
<840A> <8317>
<843E> <832D>
<844C> <8334>
<847D> <8349>
<84BF> <8373>
<859F> <83DC>
<8750> <8499>
<8BA5> <865B>
<8CD2> <871C>
<8EAA> <881F>
<8F04> <884C>
<8F0F> <8853>
<8F40> <8870>
<8FA6> <88A4>
<9013> <88D9>
<905B> <88F9>
<906B> <8901>
<9134> <8956>
<919F> <8981>
<921B> <89D2>
<9242> <89E3>
endbfchar
72 beginbfchar
<9280> <8A00>
<92CA> <8A23>
<9368> <8A6E>
<93D7> <8AA4>
<93F7> <8AB2>
<9496> <8AF8>
<9585> <8B58>
<95FA> <8B8A>
<977A> <8CA0>
<978D> <8CAB>
<9798> <8CB4>
<97A2> <8CBC>
<97E2> <8CE4>
<98C3> <8D85>
<98E5> <8D99>
<991D> <8DB3>
<9941> <8DCB>
<9AC3> <8EAB>
<9B07> <8ECD>
<9B4F> <8F03>
<9B7A> <8F1D>
<9D37> <9000>
<9D7D> <901A>
<9D99> <9022>
<9DC0> <9032>
<9E07> <904D>
<9E59> <9069>
<9EA9> <9084>
<A00C> <914D>
<A0E6> <91AE>
<A12E> <91CB>
<A130> <91CD>
<A135> <91D1>
<A22E> <9280>
<A2A7> <92CC>
<A307> <9304>
<A319> <9310>
<A33C> <9322>
<A342> <9326>
<A405> <9396>
<A6BC> <9577>
<A6C8> <9580>
<A6D4> <958B>
<A73F> <95CA>
<A7BD> <962E>
<A7E7> <964D>
<A809> <9664>
<A823> <9673>
<A845> <9685>
<A860> <9694>
<A884> <96A8>
<A8EB> <96D9>
<AA33> <9762>
<AB93> <982D>
<ABE2> <985E>
<ACA8> <98DC>
<AD3F> <9918>
<AE46> <9999>
<AE74> <99AC>
<B678> <9E7D>
<B6EE> <9EA5>
<B71B> <9EB5>
<B72B> <9EBB>
<B758> <9ECD>
<B868> <9F4A>
<F1CE> <79E4>
<F283> <5553>
<F3A9> <6DFB>
<F414> <7A0B>
<F46D> <8017>
<F512> <8D77>
<F64D> <3002>
endbfchar
endcmap
CMapName currentdict /CMap defineresource pop
end
end}
\GlyphSourceEnd
\GC{3002}{F64D}{1000}\GC{300A}{0585}{1000}\GC{300B}{0586}{1000}\GC{3AB7}{10CC}{1000}\GC{4E00}{2527}{1000}%
\GC{4E01}{2528}{1000}\GC{4E03}{252C}{1000}\GC{4E09}{2532}{1000}\GC{4E0A}{2533}{1000}\GC{4E0B}{2534}{1000}%
\GC{4E0D}{2536}{1000}\GC{4E19}{254D}{1000}\GC{4E2D}{2565}{1000}\GC{4E4B}{258E}{1000}\GC{4E58}{25A0}{1000}%
\GC{4E59}{25A1}{1000}\GC{4E5D}{25A6}{1000}\GC{4E73}{25C1}{1000}\GC{4E8C}{25E5}{1000}\GC{4E91}{25EC}{1000}%
\GC{4E92}{25EE}{1000}\GC{4E94}{25F0}{1000}\GC{4EAD}{261B}{1000}\GC{4EBA}{2633}{1000}\GC{4ECA}{2647}{1000}%
\GC{4EE4}{266B}{1000}\GC{4F4D}{26F9}{1000}\GC{4F5C}{270E}{1000}\GC{4F75}{2731}{1000}\GC{4F9D}{2771}{1000}%
\GC{4FEE}{27EF}{1000}\GC{5009}{281A}{1000}\GC{500D}{2822}{1000}\GC{5012}{282A}{1000}\GC{501A}{283A}{1000}%
\GC{501F}{2843}{1000}\GC{5047}{2886}{1000}\GC{505C}{28AD}{1000}\GC{50F9}{29D7}{1000}\GC{5143}{2A5D}{1000}%
\GC{5167}{2A96}{1000}\GC{516B}{2AA0}{1000}\GC{516D}{2AA5}{1000}\GC{5178}{2AB3}{1000}\GC{518D}{2ACE}{1000}%
\GC{51B2}{2B04}{1000}\GC{51FA}{2B78}{1000}\GC{5206}{2B8D}{1000}\GC{520A}{2B92}{1000}\GC{5217}{2BA2}{1000}%
\GC{5229}{2BBC}{1000}\GC{524D}{2BEE}{1000}\GC{5269}{2C1D}{1000}\GC{526F}{2C28}{1000}\GC{5289}{2C57}{1000}%
\GC{529F}{2C7C}{1000}\GC{52A0}{2C7D}{1000}\GC{52D9}{2CCF}{1000}\GC{52FE}{2D0C}{1000}\GC{5320}{2D47}{1000}%
\GC{5339}{2D78}{1000}\GC{5341}{2D8D}{1000}\GC{534A}{2D96}{1000}\GC{535A}{2DAC}{1000}\GC{5377}{2DD5}{1000}%
\GC{53BB}{2E3D}{1000}\GC{53C4}{2E4C}{1000}\GC{53C8}{2E52}{1000}\GC{53CD}{2E58}{1000}\GC{53E4}{2E7B}{1000}%
\GC{53EA}{2E81}{1000}\GC{53F8}{2E95}{1000}\GC{5408}{2EA7}{1000}\GC{540C}{2EAB}{1000}\GC{540D}{2EAC}{1000}%
\GC{547C}{2F56}{1000}\GC{547D}{2F57}{1000}\GC{548C}{2F6A}{1000}\GC{5546}{3080}{1000}\GC{554F}{308C}{1000}%
\GC{5553}{F283}{1000}\GC{56DB}{3342}{1000}\GC{56E0}{334A}{1000}\GC{56E4}{3351}{1000}\GC{5713}{339F}{1000}%
\GC{5716}{33A3}{1000}\GC{572D}{33C2}{1000}\GC{5730}{33C6}{1000}\GC{5747}{33E5}{1000}\GC{577F}{3438}{1000}%
\GC{579C}{345E}{1000}\GC{5805}{34FD}{1000}\GC{5806}{34FF}{1000}\GC{5821}{352A}{1000}\GC{58C1}{3637}{1000}%
\GC{58D4}{365A}{1000}\GC{58E4}{367C}{1000}\GC{58EB}{3686}{1000}\GC{5916}{36CF}{1000}\GC{5927}{36E6}{1000}%
\GC{5929}{36EA}{1000}\GC{592A}{36EC}{1000}\GC{592B}{36ED}{1000}\GC{5982}{378D}{1000}\GC{5B50}{3BEC}{1000}%
\GC{5B78}{3C2B}{1000}\GC{5B98}{3C6F}{1000}\GC{5B9A}{3C73}{1000}\GC{5BA2}{3C80}{1000}\GC{5BBB}{3CB5}{1000}%
\GC{5BC4}{3CC5}{1000}\GC{5BE6}{3D0E}{1000}\GC{5C0D}{3D59}{1000}\GC{5C0F}{3D5D}{1000}\GC{5C11}{3D62}{1000}%
\GC{5C64}{3DEA}{1000}\GC{5CF6}{3F18}{1000}\GC{5DE6}{411C}{1000}\GC{5DEE}{4127}{1000}\GC{5E03}{4143}{1000}%
\GC{5E73}{41EE}{1000}\GC{5E8F}{4222}{1000}\GC{5E95}{422B}{1000}\GC{5EAB}{4251}{1000}\GC{5EC9}{428E}{1000}%
\GC{5F0F}{4324}{1000}\GC{5F15}{432F}{1000}\GC{5F1F}{4344}{1000}\GC{5F26}{4353}{1000}\GC{5F27}{4356}{1000}%
\GC{5F31}{436C}{1000}\GC{5F3A}{437C}{1000}\GC{5F62}{43CD}{1000}\GC{5F8C}{4413}{1000}\GC{5F92}{441B}{1000}%
\GC{5F9E}{442D}{1000}\GC{5FA1}{4433}{1000}\GC{5FBD}{4467}{1000}\GC{5FC3}{446F}{1000}\GC{606F}{4578}{1000}%
\GC{60DF}{4633}{1000}\GC{6298}{4942}{1000}\GC{629B}{4945}{1000}\GC{62EC}{49B3}{1000}\GC{63DA}{4B26}{1000}%
\GC{63DB}{4B29}{1000}\GC{64DA}{4CF7}{1000}\GC{652F}{4DB1}{1000}\GC{6578}{4E1B}{1000}\GC{6587}{4E35}{1000}%
\GC{659B}{4E56}{1000}\GC{659C}{4E58}{1000}\GC{65A0}{4E5F}{1000}\GC{65A4}{4E65}{1000}\GC{65B0}{4E75}{1000}%
\GC{65B9}{4E88}{1000}\GC{65F1}{4EF0}{1000}\GC{660E}{4F20}{1000}\GC{6613}{4F2A}{1000}\GC{66F0}{5085}{1000}%
\GC{6708}{50B1}{1000}\GC{6709}{50B3}{1000}\GC{671B}{50D3}{1000}\GC{6728}{50EE}{1000}\GC{672C}{50F3}{1000}%
\GC{6731}{50F9}{1000}\GC{6842}{5289}{1000}\GC{6848}{5293}{1000}\GC{6894}{530C}{1000}\GC{68AD}{5336}{1000}%
\GC{68AF}{533A}{1000}\GC{6912}{53F4}{1000}\GC{694A}{544E}{1000}\GC{6975}{549E}{1000}\GC{6A6B}{5663}{1000}%
\GC{6A80}{567D}{1000}\GC{6B32}{57CB}{1000}\GC{6B4C}{5800}{1000}\GC{6B63}{582D}{1000}\GC{6B65}{5831}{1000}%
\GC{6B78}{5850}{1000}\GC{6BB5}{58AB}{1000}\GC{6BCB}{58DA}{1000}\GC{6BCD}{58E0}{1000}\GC{6BCF}{58E4}{1000}%
\GC{6BEC}{5917}{1000}\GC{6C0F}{5954}{1000}\GC{6C34}{598F}{1000}\GC{6C42}{599E}{1000}\GC{6C88}{5A07}{1000}%
\GC{6CB9}{5A50}{1000}\GC{6CD5}{5A77}{1000}\GC{6D77}{5B5A}{1000}\GC{6D88}{5B6F}{1000}\GC{6DFB}{F3A9}{1000}%
\GC{6E1B}{5C61}{1000}\GC{6E90}{5D22}{1000}\GC{6E96}{5D2B}{1000}\GC{6EFF}{5DEF}{1000}\GC{6F06}{5DFA}{1000}%
\GC{6FF6}{5FA2}{1000}\GC{7121}{61E5}{1000}\GC{71C8}{634A}{1000}\GC{7247}{6450}{1000}\GC{7387}{6665}{1000}%
\GC{7433}{675E}{1000}\GC{74B0}{6840}{1000}\GC{7518}{6928}{1000}\GC{7530}{694D}{1000}\GC{7532}{694F}{1000}%
\GC{7552}{697E}{1000}\GC{7559}{6987}{1000}\GC{756E}{69A9}{1000}\GC{7570}{69AE}{1000}\GC{7576}{69B6}{1000}%
\GC{767D}{6BB4}{1000}\GC{767E}{6BB5}{1000}\GC{76AE}{6BFE}{1000}\GC{76C8}{6C23}{1000}\GC{76E1}{6C4A}{1000}%
\GC{76EE}{6C62}{1000}\GC{76F4}{6C6C}{1000}\GC{76F8}{6C72}{1000}\GC{771E}{6CA9}{1000}\GC{77E2}{6DEB}{1000}%
\GC{7834}{6E6A}{1000}\GC{79E4}{F1CE}{1000}\GC{7A05}{7182}{1000}\GC{7A0B}{F414}{1000}\GC{7A3B}{71E7}{1000}%
\GC{7A4D}{720A}{1000}\GC{7A7A}{7260}{1000}\GC{7A7F}{726D}{1000}\GC{7A8A}{728B}{1000}\GC{7ACB}{7331}{1000}%
\GC{7AEF}{737A}{1000}\GC{7B49}{7424}{1000}\GC{7B54}{743F}{1000}\GC{7B6D}{746C}{1000}\GC{7B97}{74C6}{1000}%
\GC{7BAD}{74EE}{1000}\GC{7BC9}{7527}{1000}\GC{7C73}{76A5}{1000}\GC{7C89}{76D5}{1000}\GC{7C9F}{76FB}{1000}%
\GC{7CB3}{7725}{1000}\GC{7CD9}{777C}{1000}\GC{7CEF}{77AE}{1000}\GC{7CF2}{77B4}{1000}\GC{7CF4}{77B9}{1000}%
\GC{7D04}{77DB}{1000}\GC{7D0D}{77F0}{1000}\GC{7D2C}{782F}{1000}\GC{7D30}{7837}{1000}\GC{7D42}{7859}{1000}%
\GC{7D72}{78B7}{1000}\GC{7D79}{78C6}{1000}\GC{7D93}{78F9}{1000}\GC{7DAD}{7933}{1000}\GC{7DBE}{7958}{1000}%
\GC{7DBF}{795B}{1000}\GC{7DE8}{79B3}{1000}\GC{7E31}{7A4D}{1000}\GC{7E3D}{7A6A}{1000}\GC{7F6E}{7C47}{1000}%
\GC{7F83}{7C6E}{1000}\GC{7F85}{7C71}{1000}\GC{7FFB}{7D6C}{1000}\GC{800C}{7D8C}{1000}\GC{8017}{F46D}{1000}%
\GC{805A}{7E29}{1000}\GC{80A1}{7EBB}{1000}\GC{80D6}{7F26}{1000}\GC{80E1}{7F3F}{1000}\GC{811A}{7FB4}{1000}%
\GC{8166}{8052}{1000}\GC{817F}{8089}{1000}\GC{81EA}{817F}{1000}\GC{81FA}{819E}{1000}\GC{8207}{81B5}{1000}%
\GC{8236}{821D}{1000}\GC{8272}{82B3}{1000}\GC{829D}{8302}{1000}\GC{82B1}{8336}{1000}\GC{82E7}{83A6}{1000}%
\GC{8317}{840A}{1000}\GC{832D}{843E}{1000}\GC{8334}{844C}{1000}\GC{8349}{847D}{1000}\GC{8373}{84BF}{1000}%
\GC{83DC}{859F}{1000}\GC{8499}{8750}{1000}\GC{865B}{8BA5}{1000}\GC{871C}{8CD2}{1000}\GC{881F}{8EAA}{1000}%
\GC{884C}{8F04}{1000}\GC{8853}{8F0F}{1000}\GC{8870}{8F40}{1000}\GC{88A4}{8FA6}{1000}\GC{88D9}{9013}{1000}%
\GC{88F9}{905B}{1000}\GC{8901}{906B}{1000}\GC{8956}{9134}{1000}\GC{8981}{919F}{1000}\GC{89D2}{921B}{1000}%
\GC{89E3}{9242}{1000}\GC{8A00}{9280}{1000}\GC{8A23}{92CA}{1000}\GC{8A6E}{9368}{1000}\GC{8AA4}{93D7}{1000}%
\GC{8AB2}{93F7}{1000}\GC{8AF8}{9496}{1000}\GC{8B58}{9585}{1000}\GC{8B8A}{95FA}{1000}\GC{8CA0}{977A}{1000}%
\GC{8CAB}{978D}{1000}\GC{8CB4}{9798}{1000}\GC{8CBC}{97A2}{1000}\GC{8CE4}{97E2}{1000}\GC{8D77}{F512}{1000}%
\GC{8D85}{98C3}{1000}\GC{8D99}{98E5}{1000}\GC{8DB3}{991D}{1000}\GC{8DCB}{9941}{1000}\GC{8EAB}{9AC3}{1000}%
\GC{8ECD}{9B07}{1000}\GC{8F03}{9B4F}{1000}\GC{8F1D}{9B7A}{1000}\GC{9000}{9D37}{1000}\GC{901A}{9D7D}{1000}%
\GC{9022}{9D99}{1000}\GC{9032}{9DC0}{1000}\GC{904D}{9E07}{1000}\GC{9069}{9E59}{1000}\GC{9084}{9EA9}{1000}%
\GC{914D}{A00C}{1000}\GC{91AE}{A0E6}{1000}\GC{91CB}{A12E}{1000}\GC{91CD}{A130}{1000}\GC{91D1}{A135}{1000}%
\GC{9280}{A22E}{1000}\GC{92CC}{A2A7}{1000}\GC{9304}{A307}{1000}\GC{9310}{A319}{1000}\GC{9322}{A33C}{1000}%
\GC{9326}{A342}{1000}\GC{9396}{A405}{1000}\GC{9577}{A6BC}{1000}\GC{9580}{A6C8}{1000}\GC{958B}{A6D4}{1000}%
\GC{95CA}{A73F}{1000}\GC{962E}{A7BD}{1000}\GC{964D}{A7E7}{1000}\GC{9664}{A809}{1000}\GC{9673}{A823}{1000}%
\GC{9685}{A845}{1000}\GC{9694}{A860}{1000}\GC{96A8}{A884}{1000}\GC{96D9}{A8EB}{1000}\GC{9762}{AA33}{1000}%
\GC{982D}{AB93}{1000}\GC{985E}{ABE2}{1000}\GC{98DC}{ACA8}{1000}\GC{9918}{AD3F}{1000}\GC{9999}{AE46}{1000}%
\GC{99AC}{AE74}{1000}\GC{9E7D}{B678}{1000}\GC{9EA5}{B6EE}{1000}\GC{9EB5}{B71B}{1000}\GC{9EBB}{B72B}{1000}%
\GC{9ECD}{B758}{1000}\GC{9F4A}{B868}{1000}%
\GlyphSourceBegin{TCB}{1}{PFFFDI+Jigmo2}{0 -120 1000 880}{880}{-120}{}
\GlyphSourceData{78DA6364606162606464E40B70737373F1D4F6CA4CCFCD37028908FF9061EA76FB15FDF30EEB65FEEE1F0642D70419981819D9454A8D9C8D9D2D51D5333030B63330014D62E064F4FC55D32DD6D3C3CEF7ABE6E7A204D1FADEBAFEFA490D539AA7B64E6F9BD139BD6B26EBF773F6ECEDE10DFED521E5114531598919E949D9B10591651D93B7AFDCB87AED9AE51B966C99B76DD6AE69FB261EEAD9C9FA9B77E10F3EB603074E86B196FEB6FB7D95BDA71D08BBBABB7ABBFABB26744DEAFACED0BDFABBF8D4EEC6DFE2F3EAA657D45756D4B1FE5660FBEBF45D5ED427BBFB67DEA99CEF15DDAB961C8D2928EFFEF3D4379BF5D4EF0AF6EFDB597E2FBAFB7D11FB29B1DF8BEE01E9DF15DFB78BA20A7D67FC9D295ABF60C2A2A9D3A6CD983263CAECC97326CF99347FD2BC498B262C9AD2D51BCDFA5DF2BB1ADBA986598D354DACBF39BEABB3F7F6F6F42C5F7C34A6B0BAAAA5ABA3A9A1AAA8ACB8A1AEA17E7D2E6BF9EFBFF3BF77B2EF3F30A7B67FE684D95356F4CFEC9F3161266BEFEFE79DEC9DC5EDE5ED656D15CDE5CD958D5565F5AC7C007EF6C2A7}
\GlyphSourceMap{/CIDInit /ProcSet findresource begin
12 dict begin
begincmap
/CIDSystemInfo << /Registry (Adobe) /Ordering (UCS) /Supplement 0 >> def
/CMapName /Adobe-Identity-UCS def
/CMapType 2 def
1 begincodespacerange
<0000> <FFFF>
endcodespacerange
1 beginbfchar
<0001> <D870DFC9>
endbfchar
endcmap
CMapName currentdict /CMap defineresource pop
end
end}
\GlyphSourceEnd
\GC{2C3C9}{0001}{1000}%

\usepackage{bookmark}
\definecolor{Ink}{HTML}{182D3E}\definecolor{Sea}{HTML}{185966}\definecolor{Ochre}{HTML}{88471F}\definecolor{Hairline}{HTML}{A8BCC0}
\hypersetup{pdflinkmargin=0pt,pdftitle={Introduction to Mathematical Studies (Suanxue qimeng). Chinese text and English AI translation},pdfsubject={算學啓蒙. Generated under the coordination of Floris Alderliefste.},
pdfauthor={Zhu Shijie},pdfdisplaydoctitle=true,pdfstartview=FitH,linkcolor=Sea,urlcolor=Sea}
\pdfinfoomitdate=1 \pdftrailerid{} \pdfsuppressptexinfo=15
\newcommand{\BookName}{qimeng-zh-en-}

\makeatletter
\newcommand{\AtKey}[1]{\Hy@raisedlink{\hypertarget{#1}{}}\zref@labelbyprops{#1}{abspage}}
\newcommand{\PageFor}[1]{\zref@extractdefault{#1}{abspage}{--}}
\newcommand{\Go}[2]{\hyperlink{#1}{\textcolor{Sea}{#2}}}
\newcommand{\Drop}[3]{\AtKey{#1}\bookmark[dest=\BookName#1,level=#2]{#3}}
\newcommand{\Rule}{{\color{Hairline}\hrule height .48pt}}
\newcommand{\Series}[1]{{\sffamily\small\bfseries\color{Ochre}\textls[97]{#1}}}
\newcommand{\Banner}[2]{\par\noindent\Series{#1}\par\vspace{7pt}{\huge\color{Ink}\raggedright\hyphenpenalty=10000\noindent #2\par}\vspace{9pt}\Rule\vspace{12pt}}
\newcommand{\Subhead}[1]{\par\addvspace{12pt}\needspace{5\baselineskip}\noindent{\large\bfseries\color{Ink}#1}\par\nobreak\smallskip}
\newcommand{\THead}{\noindent{\sffamily\footnotesize\bfseries\color{Ink}PART\hfill PAGE}\par\vskip 6pt\Rule}
\newcommand{\TFill}{\vfil}
\newcommand{\TRow}[3]{\par\TFill\noindent\hbox to\linewidth{\parbox[t]{.3\linewidth}{\raggedright\Go{ch-#1}{\strut #2}}\parbox[t]{.6\linewidth}{\raggedright\Go{ch-#1}{\strut #3\strut}}\hfill{\sffamily\bfseries\Go{ch-#1}{\PageFor{ch-#1}}}}\par\TFill\Rule}
\newcommand{\ARow}[2]{\par\TFill\noindent\hbox to\linewidth{\hskip .3\linewidth\Go{#1}{#2}\hfil{\sffamily\bfseries\Go{#1}{\PageFor{#1}}}}\par\TFill\Rule}
\newcommand{\PRow}[3]{\par\vskip 2.2pt\noindent\hbox to\linewidth{\hskip.2\linewidth\parbox[t]{.17\linewidth}{\raggedright\Go{pr-#1}{\strut#2}}\parbox[t]{.55\linewidth}{\raggedright\Go{pr-#1}{\strut#3\strut}}\hfill{\sffamily\small\Go{pr-#1}{\PageFor{pr-#1}}}}\par}
\newcommand{\ContentsFoot}{\vskip 12pt\par\noindent{\sffamily\small\Go{cover}{Title}\hfill\thepage}\par}
\newmarks\PlaceMarks \newmarks\ChapterMarks
\newcommand{\ReadHeader}{\begingroup\normalfont\sffamily\footnotesize\color{Ink}%
 \vbox{\hbox to\textwidth{\Go{cover}{\bfseries Zhu Shijie}\quad\firstmarks\ChapterMarks\hfil\Go{list}{Contents}\quad\Go{glossary}{Glossary}\quad\Go{measures}{Measures}\quad\Go{edition}{Edition}}\kern4pt\Rule}\endgroup}
\def\ps@reading{\def\@oddhead{\ReadHeader}\let\@evenhead\@oddhead\def\@oddfoot{\hfil{\normalfont\sffamily\small\color{Ink}\thepage}\hfil}\let\@evenfoot\@oddfoot}
\def\ps@guide{\def\@oddhead{\vbox{\hbox to\textwidth{\sffamily\footnotesize\Go{cover}{\bfseries Zhu Shijie}\quad\textcolor{Ink}{Editorial appendix}\hfil\Go{list}{Contents}\quad\Go{glossary}{Glossary}\quad\Go{measures}{Measures}\quad\Go{edition}{Edition}}\kern4pt\Rule}}\let\@evenhead\@oddhead
 \def\@oddfoot{\hfil{\normalfont\sffamily\small\color{Ink}\thepage}\hfil}\let\@evenfoot\@oddfoot}
\makeatother
\newcommand{\ZhSize}{\fontsize{12}{19.5}\selectfont\lineskiplimit=1pt \lineskip=4pt\relax}
\newcommand{\zhsmall}{\fontsize{10.3}{19.5}\selectfont\color{black!75}\NoteGroup}
\newcommand{\EnSize}{\fontsize{10.7}{15.4}\selectfont}
\newcommand{\UnitNo}[2]{\leavevmode\AtKey{u-#1}\llap{\normalfont\sffamily\scriptsize\color{Ochre}#2\hskip 8pt}}
\newcommand{\Chapter}[5]{\par\addvspace{34pt plus 6pt}\Needspace{16\baselineskip}\marks\ChapterMarks{\unexpanded{#5}}{\noindent\VolumeMark\gdef\VolumeMark{}\Drop{ch-#1}{\ChLevel}{#4}{\fontsize{21}{27}\selectfont\color{Ink}\textbf{#2}\par}\nobreak\vskip 3pt\noindent{\LARGE\color{Ink}\raggedright #3\par}}\nobreak\vskip 7pt\Rule\nobreak\vskip 9pt\relax}
\newcommand{\ChLevel}{1}\newcommand{\VolumeMark}{}\newcommand{\VolBy}{\normalsize}\newcommand{\Gap}{\hskip 1em plus .5em minus .2em\relax}
\newcommand{\Volume}[4]{\gdef\VolumeMark{\noindent\Drop{vol-#1}{1}{#4}{\fontsize{15}{21}\selectfont\color{Ink}#2\par}\nobreak\vskip 2pt\noindent{\large\color{Ink}\raggedright #3\par}\nobreak\vskip 20pt\gdef\ChLevel{2}\noindent}}
\newcommand{\VolumesDone}{\gdef\ChLevel{1}}
\newcommand{\EqLine}[5]{\par\vskip1.4pt\noindent\hbox to\linewidth{\parbox[t]{.08\linewidth}{\raggedright\strut #1}\parbox[t]{.29\linewidth}{\raggedright\strut #2\strut}\hfil\parbox[t]{.41\linewidth}{\raggedright\strut #3\strut}\hfil\parbox[t]{.07\linewidth}{\raggedright\strut #4}\parbox[t]{.13\linewidth}{\raggedright\strut #5\strut}}}
\DeclareUnicodeCharacter{25B3}{\ensuremath{\scriptstyle\triangle}}\newcommand{\Stacked}[2]{\leavevmode\lower.12em\vbox{\offinterlineskip\hbox{\scalebox{1}[.5]{#1}}\hbox{\scalebox{1}[.5]{#2}}}}
\newcommand{\VRow}[3]{\par\TFill\vskip 6pt\noindent\hbox to\linewidth{\parbox[t]{.3\linewidth}{\raggedright\Go{ch-#1}{\strut #2}}\parbox[t]{.6\linewidth}{\raggedright\Go{ch-#1}{\strut\bfseries #3\strut}}\hfill}\par\TFill\Rule}
\newcommand{\UnitMark}[2]{}
\newcommand{\Unit}[4]{\par\addvspace{15pt plus 4pt minus 2pt}\Needspace{5\baselineskip}\noindent\UnitNo{#1}{#2}{\ZhSize\ignorespaces #3\par}\nobreak\vskip 4pt\noindent{\EnSize\ignorespaces #4\par}}
\newcommand{\UnitHead}[4]{\par\addvspace{20pt plus 4pt minus 2pt}\Needspace{8\baselineskip}\noindent\UnitNo{#1}{#2}\ProblemMark\gdef\ProblemMark{}{\color{Ink}\fontsize{13}{19}\selectfont\hyphenpenalty=10000 \textbf{#3}\quad{\large\itshape #4}\par}\nobreak}
\newcommand{\UnitEnd}[4]{\par\nobreak\vskip 16pt plus 4pt minus 4pt\noindent\UnitNo{#1}{#2}\ProblemMark\gdef\ProblemMark{}{\color{Ink}\fontsize{13}{19}\selectfont\hyphenpenalty=10000 \textbf{#3}\quad{\large\itshape #4}\par}\nobreak}
\newcommand{\UnitCont}[2]{\par\addvspace{9pt plus 3pt}\Needspace{4\baselineskip}\noindent{\ZhSize\ignorespaces #1\par}\nobreak\vskip 4pt\noindent{\EnSize\ignorespaces #2\par}}

\newcommand{\BoardTag}{}
\newcommand{\ProblemMark}{}
\newcommand{\Diagram}[2]{\par\nobreak\vskip 9pt plus 2pt\noindent\hbox to\linewidth{\hfil #1\hfil}\par\nobreak\vskip 5pt{\centering\small\interlinepenalty10000\leavevmode\color{Ink}#2\par}\vskip 4pt plus 2pt}
\newcommand{\Pinyin}[2]{\mbox{\pdfliteral direct{/Span<</ActualText<#1>>>BDC}#2\pdfliteral direct{EMC}}}
\newcommand{\GlossHead}[1]{\par\addvspace{15pt}\Needspace{8\baselineskip}\noindent{\large\color{Ink}#1}\par\nobreak\vskip 5pt\Rule\nobreak\vskip 5pt}
\newcommand{\GlossSep}{\hskip .5em plus .1em}
\newcommand{\TermRow}[7]{\par\Needspace{3\baselineskip}\noindent\hbox to\linewidth{%
 \parbox[t]{.27\linewidth}{\raggedright\strut{\fontsize{12.6}{17.5}\selectfont\color{Ink}\textbf{#2}}\par\vskip 1pt{\small\itshape #3}\strut}\hfil
 \parbox[t]{.42\linewidth}{\raggedright\strut #4\ifx\relax#5\relax\else\par\vskip 1pt{\small\color{black!75}#5}\fi\strut}\hfil
 \parbox[t]{.27\linewidth}{\raggedright\strut{\small #6}\par\vskip 1pt{\footnotesize\color{black!75}#7}\strut}}\par\nobreak\vskip 3pt\Rule\vskip 4pt}
\newcommand{\SlipLine}[4]{\par\vskip1.2pt\noindent\hbox to\linewidth{\parbox[t]{.075\linewidth}{\raggedright\strut #1}\hfil\parbox[t]{.255\linewidth}{\raggedright\strut #2\strut}\hfil\parbox[t]{.235\linewidth}{\raggedright\strut #3\strut}\hfil\parbox[t]{.405\linewidth}{\raggedright\strut #4\strut}}}

\newcount\RodPlace \newdimen\RodU \RodU=.21em
\newcommand{\RodStroke}[4]{\hbox to 0pt{\kern#1\vrule width #3 height\dimexpr#2+#4\relax depth-#2\hss}}
\newcommand{\RodUp}[1]{\hbox to 6\RodU{\hss\ifcase#1\relax\hskip 4\RodU\or\RodA1\or\RodA2\or\RodA3\or\RodA4\or\RodA5\or\RodB1\or\RodB2\or\RodB3\or\RodB4\fi\hss}}
\newcommand{\RodA}[1]{\hbox to\dimexpr#1\RodU-.6\RodU\relax{\RodLoop{#1}{0}{0pt}{5.4\RodU}}}
\newcommand{\RodB}[1]{\hbox to 3.6\RodU{\RodStroke{0pt}{4.95\RodU}{3.6\RodU}{.45\RodU}\kern\dimexpr1.8\RodU-.5\dimexpr#1\RodU-.6\RodU\relax\relax\RodLoop{#1}{0}{0pt}{4.95\RodU}}}
\newcommand{\RodLoop}[4]{\ifnum#2<#1\relax\RodStroke{\dimexpr#2\RodU\relax}{#3}{.42\RodU}{#4}\expandafter\RodLoop\expandafter{\number#1\expandafter}\expandafter{\number\numexpr#2+1\relax}{#3}{#4}\fi}
\newcommand{\RodFlat}[1]{\hbox to 6\RodU{\hss\ifcase#1\relax\hskip 4\RodU\or\RodC1\or\RodC2\or\RodC3\or\RodC4\or\RodC5\or\RodD1\or\RodD2\or\RodD3\or\RodD4\fi\hss}}
\newcommand{\RodC}[1]{\hbox to 5\RodU{\RodPile{#1}{0}}}
\newcommand{\RodD}[1]{\hbox to 5\RodU{\RodStroke{2.29\RodU}{\dimexpr#1\RodU-.58\RodU\relax}{.42\RodU}{\dimexpr5.98\RodU-#1\RodU\relax}\RodPile{#1}{0}}}
\newcommand{\RodPile}[2]{\ifnum#2<#1\relax\RodStroke{0pt}{\dimexpr#2\RodU\relax}{5\RodU}{.42\RodU}\expandafter\RodPile\expandafter{\number#1\expandafter}\expandafter{\number\numexpr#2+1\relax}\fi}
\makeatletter
\newcommand{\Rods}[1]{\mbox{\RodPlace=0\relax\@tfor\Rod@d:=#1\do{\advance\RodPlace1\relax}\@tfor\Rod@d:=#1\do{\advance\RodPlace-1\relax\ifodd\RodPlace\RodFlat{\Rod@d}\else\RodUp{\Rod@d}\fi}}}
\makeatother
\newdimen\TU \TU=1.4pt
\makeatletter
\newcommand{\RodBar}[4]{\rlap{\kern#1\TU\raise#2\TU\hbox{\vrule\@width#3\TU\@height#4\TU}}}
\newcommand{\RodForm}[3]{\setbox0\hbox to#2\TU{\vrule\@width\z@\@height5.4\TU\relax#3\hss}\immediate\pdfxform0 \expandafter\xdef\csname rod@#1\endcsname{\noexpand\pdfrefxform\the\pdflastxform\space}\expandafter\gdef\csname rodw@#1\endcsname{#2}}
\newcommand{\RodDigit}[3]{\RodForm{#1}{#2}{#3}}
\edef\RodScale{\strip@pt\dimexpr.99626\TU\relax}
\RodForm{0}{3.4}{\pdfliteral{q \RodScale\space 0 0 \RodScale\space 0 0 cm .42 w 3.19 2.7 m 3.19 3.523 2.523 4.19 1.7 4.19 c .877 4.19 .21 3.523 .21 2.7 c .21 1.877 .877 1.21 1.7 1.21 c 2.523 1.21 3.19 1.877 3.19 2.7 c S Q}}
\RodDigit{u1}{0.44}{\RodBar{0}{0}{0.44}{5.4}}
\RodDigit{f1}{4.3}{\RodBar{0}{2.48}{4.3}{0.44}}
\RodDigit{u2}{1.44}{\RodBar{0}{0}{0.44}{5.4}\RodBar{1}{0}{0.44}{5.4}}
\RodDigit{f2}{4.3}{\RodBar{0}{1.98}{4.3}{0.44}\RodBar{0}{2.98}{4.3}{0.44}}
\RodDigit{u3}{2.44}{\RodBar{0}{0}{0.44}{5.4}\RodBar{1}{0}{0.44}{5.4}\RodBar{2}{0}{0.44}{5.4}}
\RodDigit{f3}{4.3}{\RodBar{0}{1.48}{4.3}{0.44}\RodBar{0}{2.48}{4.3}{0.44}\RodBar{0}{3.48}{4.3}{0.44}}
\RodDigit{u4}{3.44}{\RodBar{0}{0}{0.44}{5.4}\RodBar{1}{0}{0.44}{5.4}\RodBar{2}{0}{0.44}{5.4}\RodBar{3}{0}{0.44}{5.4}}
\RodDigit{f4}{4.3}{\RodBar{0}{0.98}{4.3}{0.44}\RodBar{0}{1.98}{4.3}{0.44}\RodBar{0}{2.98}{4.3}{0.44}\RodBar{0}{3.98}{4.3}{0.44}}
\RodDigit{u5}{4.44}{\RodBar{0}{0}{0.44}{5.4}\RodBar{1}{0}{0.44}{5.4}\RodBar{2}{0}{0.44}{5.4}\RodBar{3}{0}{0.44}{5.4}\RodBar{4}{0}{0.44}{5.4}}
\RodDigit{f5}{4.3}{\RodBar{0}{0.48}{4.3}{0.44}\RodBar{0}{1.48}{4.3}{0.44}\RodBar{0}{2.48}{4.3}{0.44}\RodBar{0}{3.48}{4.3}{0.44}\RodBar{0}{4.48}{4.3}{0.44}}
\RodDigit{u6}{3.4}{\RodBar{0}{4.96}{3.4}{0.44}\RodBar{1.48}{0}{0.44}{4.96}}
\RodDigit{f6}{4.3}{\RodBar{1.93}{0.44}{0.44}{4.96}\RodBar{0}{0}{4.3}{0.44}}
\RodDigit{u7}{3.4}{\RodBar{0}{4.96}{3.4}{0.44}\RodBar{0.98}{0}{0.44}{4.96}\RodBar{1.98}{0}{0.44}{4.96}}
\RodDigit{f7}{4.3}{\RodBar{1.93}{1.44}{0.44}{3.96}\RodBar{0}{0}{4.3}{0.44}\RodBar{0}{1}{4.3}{0.44}}
\RodDigit{u8}{3.64}{\RodBar{0}{4.96}{3.64}{0.44}\RodBar{0.6}{0}{0.44}{4.96}\RodBar{1.6}{0}{0.44}{4.96}\RodBar{2.6}{0}{0.44}{4.96}}
\RodDigit{f8}{4.3}{\RodBar{1.93}{2.44}{0.44}{2.96}\RodBar{0}{0}{4.3}{0.44}\RodBar{0}{1}{4.3}{0.44}\RodBar{0}{2}{4.3}{0.44}}
\RodDigit{u9}{4.64}{\RodBar{0}{4.96}{4.64}{0.44}\RodBar{0.6}{0}{0.44}{4.96}\RodBar{1.6}{0}{0.44}{4.96}\RodBar{2.6}{0}{0.44}{4.96}\RodBar{3.6}{0}{0.44}{4.96}}
\RodDigit{f9}{4.3}{\RodBar{1.93}{3.44}{0.44}{1.96}\RodBar{0}{0}{4.3}{0.44}\RodBar{0}{1}{4.3}{0.44}\RodBar{0}{2}{4.3}{0.44}\RodBar{0}{3}{4.3}{0.44}}
\newif\ifTianNeg \newcount\TianN \newcount\TianI \newcount\TianL \newdimen\TianA \newdimen\TianB
\def\TianCutY#1元#2\TianStop{\def\TianNum{#1}\let\TianSide\@empty\ifx\TianStop#2\TianStop\TianCutT#1太\TianStop\else\def\TianSide{元}\def\TianHex{5143}\fi}
\def\TianCutT#1太#2\TianStop{\ifx\TianStop#2\TianStop\else\def\TianNum{#1}\def\TianSide{太}\def\TianHex{592A}\fi}
\def\TianPoint#1.#2.#3\TianStop{\def\TianWhole{#1}\def\TianPart{#2}}
\newcommand{\TianEach}[2]{\expandafter\@tfor\expandafter\TianD\expandafter:\expandafter=#1\do{#2}}
\newcommand{\TianStroke}[1]{\rlap{\pdfliteral{q \RodScale\space 0 0 \RodScale\space 0 0 cm .5 w 1 J \strip@pt\dimexpr#1pt*5/12-1.2pt\relax\space 4.4 m \strip@pt\dimexpr#1pt+2.2pt\relax\space -.9 l S Q}}}
\newcommand{\TianPut}[1]{\advance\TianI1 \ifnum\TianD=0 \def\TianKey{0}\else\edef\TianKey{#1\TianD}\fi
 \ifTianNeg\ifnum\TianI=\TianL\TianStroke{\csname rodw@\TianKey\endcsname}\fi\fi\csname rod@\TianKey\endcsname\kern1.5\TU}
\def\TianRow#1{\TianNegfalse\@ifnextchar-{\TianNegtrue\TianRowB}{\TianRowB-}#1\TianStop}
\def\TianRowB-#1\TianStop{\TianCutY#1元\TianStop\expandafter\TianPoint\TianNum..\TianStop
 \TianN=0 \TianI=0 \TianL=0 \TianEach\TianWhole{\advance\TianN1 \advance\TianI1 \ifnum\TianD>0 \TianL=\TianI\fi}\TianEach\TianPart{\advance\TianI1 \ifnum\TianD>0 \TianL=\TianI\fi}%
 \setbox0\hbox{\TianI=0 \TianEach\TianWhole{\advance\TianN-1 \ifodd\TianN\TianPut f\else\TianPut u\fi}%
  \ifx\TianPart\@empty\else\raise.3\TU\hbox{\vrule\@width.7\TU\@height.7\TU}\kern1.1\TU \TianN=\ifnum\TianWhole=0 1 \else0 \fi\TianEach\TianPart{\ifodd\TianN\TianPut u\else\TianPut f\fi\advance\TianN1 }\fi\unkern}}
\def\TianRows#1;{\ifx;#1;\else\TianDo{#1}\expandafter\TianRows\fi}
\newcommand{\TianMarkBox}{\ifx\TianSide\@empty\else\kern1.2\TU\raise1.7\TU\hbox{\fontsize{6.4}{7}\selectfont\TianSide}\fi}
\newcommand{\TianMeasure}[1]{\TianRow{#1}\dimen0=.5\wd0 \ifdim\dimen0>\TianA\TianA=\dimen0 \fi\setbox2\hbox{\TianMarkBox}\advance\dimen0\wd2 \ifdim\dimen0>\TianB\TianB=\dimen0 \fi
 \ifx\TianCopy\@empty\else\edef\TianCopy{\TianCopy003B0020}\fi\ifTianNeg\edef\TianCopy{\TianCopy2212}\fi
 \TianEach\TianWhole{\edef\TianCopy{\TianCopy003\TianD}}\ifx\TianPart\@empty\else\edef\TianCopy{\TianCopy002E}\TianEach\TianPart{\edef\TianCopy{\TianCopy003\TianD}}\fi\ifx\TianSide\@empty\else\edef\TianCopy{\TianCopy\TianHex}\fi}
\newcommand{\TianSet}[1]{\TianRow{#1}\hbox to\dimexpr\TianA+\TianB\relax{\kern\dimexpr\TianA-.5\wd0\relax\box0 \TianMarkBox\hss}}
\newcommand{\Tian}[1]{\leavevmode\begingroup\TianA=\z@\TianB=\z@\let\TianCopy\@empty\let\TianDo\TianMeasure\TianRows#1;;%
 \setbox4\vbox{\baselineskip\z@skip\lineskiplimit\maxdimen\lineskip2.4\TU\let\TianDo\TianSet\TianRows#1;;}%
 \hskip.22em plus .08em\relax\pdfliteral direct{/Span<</ActualText<FEFF\TianCopy>>>BDC}\rlap{\pdfliteral direct{3 Tr}.\pdfliteral direct{0 Tr}}\raise1.6pt\hbox{\(\vcenter{\box4}\)}\pdfliteral direct{EMC}\endgroup\hskip.22em plus .08em\relax}
\makeatother
\newdimen\BoardLab \BoardLab=86pt \newcount\BoardNo
\makeatletter
\newcommand{\RodInt}[1]{\TianRow{#1}\ifx\TianPart\@empty\else\TianRow{\TianSign\TianWhole}\fi\edef\TianCopy{}\TianEach\TianWhole{\edef\TianCopy{\TianCopy003\TianD}}\RodSpan}
\newcommand{\RodSpan}{\pdfliteral direct{/Span<</ActualText<FEFF\TianCopy>>>BDC}\rlap{\pdfliteral direct{3 Tr}.\pdfliteral direct{0 Tr}}\box0 \pdfliteral direct{EMC}}
\newcommand{\RodFrac}[1]{\def\TianPart{#1}\TianNegfalse\TianI=0 \TianL=0 \edef\TianCopy{002E}\TianEach\TianPart{\edef\TianCopy{\TianCopy003\TianD}}%
 \setbox0\hbox{\kern1.1\TU\raise.3\TU\hbox{\vrule\@width.7\TU\@height.7\TU}\kern1.1\TU\TianN=0 \TianEach\TianPart{\ifodd\TianN\TianPut u\else\TianPut f\fi\advance\TianN1 }\unkern}\RodSpan}
\newcommand{\BoardZh}[1]{{\fontsize{8.6}{11}\selectfont\color{black!70}#1}}
\newcommand{\BoardEn}[1]{{\fontsize{8.2}{9.8}\selectfont\setbox0\hbox{#1}\ifdim\wd0>\BoardLab\parbox[t]{\BoardLab}{\raggedright\hangindent=6pt #1\strut}\else\box0\fi}}
\newcommand{\BoardStrut}{\vrule\@width\z@\@height9.2pt\@depth3.6pt\relax}
\newcommand{\Frame}[4]{
 \hbox{\setbox4\hbox{\vtop{\offinterlineskip{\color{Hairline}\hrule}\vskip2pt\halign{#1\cr#2}\vskip2pt{\color{Hairline}\hrule}}}\BoardSidefalse
 \if\relax\detokenize{#4}\relax\box4 \else\ifdim\wd4>.44\linewidth\ifdim\wd4<.72\linewidth\BoardSidetrue\fi\fi
 \ifBoardSide\dimen8=\dimexpr\linewidth-\wd4-14pt\relax\box4\hskip14pt\vtop{\hrule\@height\z@\vskip3pt\hbox{\parbox[t]{\dimen8}{\BoardTextSize\strut #4\strut}}}%
 \else\vtop{\offinterlineskip\box4\vskip4pt\hbox{\parbox[t]{#3}{\BoardTextSize #4}}}\fi\fi}}
\newcommand{\FrameTwo}[6]{\hbox{\vtop{\offinterlineskip{\color{Hairline}\hrule}\vskip2pt\halign{#3\cr#4}\vskip2pt{\color{Hairline}\hrule}\vskip2pt\halign{#1\cr#2}\vskip2pt{\color{Hairline}\hrule}%
 \if\relax\detokenize{#6}\relax\else\vskip4pt\hbox{\parbox[t]{#5}{\BoardTextSize #6}}\fi}}}
\newif\ifBoardSide\newcommand{\BoardTextSize}{\BoardTextSkip\fontsize{8.6}{11.4}\selectfont\raggedright}
\newcommand{\BoardTextSkip}{\lineskip1pt\lineskiplimit\z@}
\newcommand{\Board}[3]{\par\nobreak\vskip7pt plus 2pt\begingroup\global\advance\BoardNo1 \small\raggedright\lineskip9pt\lineskiplimit9pt\baselineskip\z@skip\hyphenpenalty10000
 \if\relax\detokenize{#1}\relax\else\noindent\BoardTag\gdef\BoardTag{}{\color{Ink}\normalsize#1}\par\nobreak\fi\noindent\BoardTag\gdef\BoardTag{}#2\par\if\relax\detokenize{#3}\relax\else\nobreak\vskip4pt{\baselineskip11.4pt\lineskip1pt\noindent\fontsize{8.8}{11.4}\selectfont\color{black!75}#3\par}\fi\endgroup\vskip3pt plus 2pt}
\newcommand{\BoardFit}[1]{\setbox6\hbox{#1}\ifdim\wd6>\linewidth\typeout{BOARD \the\BoardNo\space wide \the\wd6\space of \the\linewidth}\resizebox{\linewidth}{!}{\box6}\else\box6 \fi\hskip18pt plus 4pt minus 4pt\relax}
\gdef\BoardAt#1#2#3{\expandafter\gdef\csname bp@#1\endcsname{\dimexpr#2sp\relax}\expandafter\gdef\csname bq@#1\endcsname{\dimexpr#3sp\relax}}
\newcommand{\BoardMark}[1]{\pdfsavepos\edef\BoardKey{\the\BoardNo-#1}\expandafter\BoardWrite\expandafter{\BoardKey}}
\newcommand{\BoardWrite}[1]{\write\@auxout{\string\BoardAt{#1}{\the\pdflastxpos}{\the\pdflastypos}}}
\newcommand{\BoardPt}[1]{\strip@pt\dimexpr.99626\dimexpr#1\relax\relax\space}
\newcommand{\BoardX}[1]{\csname bp@\the\BoardNo-#1\endcsname}\newcommand{\BoardY}[1]{\csname bq@\the\BoardNo-#1\endcsname}
\newcommand{\BoardKnown}[2]{\@ifundefined{bp@\the\BoardNo-#1}{\@gobble}{\@ifundefined{bp@\the\BoardNo-#2}{\@gobble}{\@firstofone}}}

\newcommand{\BoardBend}[3]{\BoardKnown{#1}{#2}{\dimen0=\dimexpr\BoardX{#1}-\BoardX{#3}\relax\dimen2=\dimexpr\BoardX{#2}-\BoardX{#3}\relax\ifdim\dimen0<\dimen2\dimen4=\dimen0\else\dimen4=\dimen2\fi\advance\dimen4-5pt
 \rlap{\pdfliteral{q .45 w .53 .28 .12 RG \BoardPt{\dimen0-1pt}\BoardPt{\BoardY{#1}-\BoardY{#3}+3pt}m \BoardPt{\dimen4}\BoardPt{\BoardY{#1}-\BoardY{#3}+3pt}l \BoardPt{\dimen4}\BoardPt{\BoardY{#2}-\BoardY{#3}+3pt}l \BoardPt{\dimen2-1pt}\BoardPt{\BoardY{#2}-\BoardY{#3}+3pt}l S Q}}}}
\def\TianRow#1{\TianNegfalse\let\TianSign\@empty\@ifnextchar-{\TianNegtrue\def\TianSign{-}\TianRowB}{\TianRowB-}#1\TianStop}
\makeatother
\GlyphFace{TC}
\begin{document}
\Drop{cover}{0}{Introduction to Mathematical Studies}
\noindent\Series{BILINGUAL READING EDITION}\hfill{\sffamily\small\color{Sea}1299}\par
\vspace*{15mm}
\noindent{\Large\color{Ink}\raggedright Zhu Shijie\par}
\vskip 7mm
\noindent{\fontsize{29}{35}\selectfont\color{Ink}\raggedright\hyphenpenalty=10000 Introduction to Mathematical Studies\par}
\vskip 6mm
\noindent{\fontsize{27}{34}\selectfont\color{Ink}\textbf{算學啓蒙}\quad{\Large\itshape Suanxue qimeng}\par}
\vskip 8mm\Rule\vskip 7mm
\noindent{\large\raggedright A textbook in twenty gates with 259 problems, from multiplying by one digit to equations with an unknown: quick reckoning, trade, taxes, fields, grain, building, fractions, heaps, excess and shortfall, linear equations with negative numbers, and the method of the celestial element.\par}
\vskip 14mm
\noindent\Series{READ THE TEXT}\par\vskip 7pt\Rule\vskip 13pt
\noindent\Go{ch-1}{\hbox to\linewidth{\vbox{\hbox{\fontsize{21}{25}\selectfont Chinese text and English translation}\kern 5pt\hbox{\large\color{Ink}The whole work, passage by passage}}\hfil\raisebox{10pt}{\large\sffamily PDF p.~\PageFor{ch-1}\enspace{\Large\(\longrightarrow\)}}}}\par\vskip 12pt\Rule
\vskip 14mm
\noindent\begin{minipage}[t]{.49\linewidth}
\Series{CONTENTS}\par\vskip 7pt\large\raggedright\Go{list}{All parts of the work}\par
\end{minipage}\hfill
\begin{minipage}[t]{.49\linewidth}
\Series{EDITORIAL APPENDIX}\par\vskip 7pt\large\raggedright
\Go{glossary}{Chinese--English Glossary}\par\smallskip
\Go{measures}{Measures, Rods, and Equations}\par\smallskip
\Go{voice}{How the English Was Made}\par\smallskip
\Go{edition}{Text, Sources, and Credits}\par
\end{minipage}\par
\vfill
\noindent\begin{minipage}{.93\linewidth}\raggedright\normalsize \textbf{An English translation of this book came before ours:} \emph{Sinp’y\u{o}n Sanhak kyemong}, made by AI from a Korean print of about 1660 and published in the spring of 2026 on the website \href{https://sourcelibrary.org/book/sinp-yon-sanhak-kyemong-zhu}{Source Library}. \Go{voice}{How the English Was Made} says how the two differ.\par\end{minipage}\par\vskip 9pt
\noindent\begin{minipage}{.93\linewidth}\raggedright\small The Chinese is set in traditional characters with modern punctuation; the old commentaries are in smaller print. The translation gives them in square brackets with their author. The numbers in the margin are those of the edition's data files.\par\end{minipage}
\vskip 6mm\Rule\vskip 4mm
\noindent{\sffamily\small\color{Ink}Generated under the coordination of Floris Alderliefste}\par
\clearpage

\Drop{list}{0}{Contents}
\Banner{CONTENTS}{Introduction to Mathematical Studies}
\THead
\TRow{1}{阮元序}{Ruan Yuan's Preface (1839)}
\TRow{2}{筭學啓蒙序}{Zhao Cheng's Preface (1299)}
\TRow{3}{重刊筭學啓蒙序}{Kim Sijin's Preface to the Korean Print (1660)}
\TRow{4}{新編筭學啓蒙目錄}{Contents of the Print}
\TRow{5}{新編筭學啓蒙總括}{The Essentials}
\VRow{6}{新編筭學啓蒙卷上}{Newly Compiled Introduction to Mathematical Studies, Upper Volume}
\TRow{6}{縱橫因法門{\zhsmall 八問}}{Gate 1. Multiplying by One Digit, with Rods Upright and Lying}
\TRow{7}{身外加法門{\zhsmall 十一問}}{Gate 2. Adding Outside the Body}
\TRow{8}{留頭乘法門{\zhsmall 二十問}}{Gate 3. Multiplying with the Head Held Back}
\TRow{9}{身外減法門{\zhsmall 十一問}}{Gate 4. Taking Away Outside the Body}
\TRow{10}{九歸除法門{\zhsmall 二十九問}}{Gate 5. The Nine Returns and Division}
\TRow{11}{異乘同除門{\zhsmall 八問}}{Gate 6. Multiply by the Unlike, Divide by the Like}
\TRow{12}{庫務解稅門{\zhsmall 十一問}}{Gate 7. Pawnshop and Tax Office: Pledges and Taxes}
\TRow{13}{折變互差門{\zhsmall 十五問}}{Gate 8. Conversion at Unlike Rates}
\VRow{14}{新編筭學啓蒙卷中}{Newly Compiled Introduction to Mathematical Studies, Middle Volume}
\TRow{14}{田畒形段門{\zhsmall 十六問}}{Gate 9. Fields, Their Shapes and Pieces}
\TRow{15}{倉囤積粟門{\zhsmall 九問}}{Gate 10. Grain Stored in Granaries and Bins}
\TRow{16}{雙據互換門{\zhsmall 六問}}{Gate 11. Exchange on Two Grounds}
\TRow{17}{求差分和門{\zhsmall 九問}}{Gate 12. Find the Difference, Divide the Sum}
\TRow{18}{差分均配門{\zhsmall 十問}}{Gate 13. Sharing by Grades and Allotting in Proportion}
\TRow{19}{商功修築門{\zhsmall 十三問}}{Gate 14. Assessing Labor for Building}
\TRow{20}{貴賤反率門{\zhsmall 八問}}{Gate 15. Dear and Cheap, and the Rate Turned Round}
\VRow{21}{新編筭學啓蒙卷下}{Newly Compiled Introduction to Mathematical Studies, Lower Volume}
\TRow{21}{之分齊同門{\zhsmall 九問}}{Gate 16. Fractions, Brought into Step and Made the Same}
\TRow{22}{堆積還源門{\zhsmall 十四問}}{Gate 17. Heaps, and Back to the Source}
\TRow{23}{盈不足術門{\zhsmall 九問}}{Gate 18. Too Much and Not Enough}
\TRow{24}{方程正負門{\zhsmall 九問}}{Gate 19. Measures Side by Side, Positive and Negative}
\TRow{25}{開方釋鎖門{\zhsmall 三十四問}}{Gate 20. Extracting Roots, Opening the Lock}
\TRow{26}{望海島術{\zhsmall 出《楊輝筭法》。}}{Yang Hui's Two Problems on the Sea Island}
\TRow{27}{筭學啓蒙識誤}{Luo Shilin's Notes on Mistakes}
\TRow{28}{坿釋}{Luo Shilin's Added Explanations}
\TRow{29}{羅士琳跋}{Luo Shilin's Afterword (1839)}
\ARow{glossary}{Chinese--English Glossary}
\ARow{measures}{Measures, Rods, and Equations}
\ARow{voice}{How the English Was Made}
\ARow{edition}{Text, Sources, and Credits}
\ContentsFoot\clearpage

\pagestyle{reading}
\Chapter{1}{阮元序}{Ruan Yuan's Preface (1839)}{Ruan Yuan’s Preface (1839)}{Ruan Yuan's Preface (1839)}
\Unit{qimeng-R.1}{R.1}{祖頤序《四元玉鑑》，偁朱氏嘗游廣陵，學者雲集，編集《筭學啟蒙》，趙元鎮先後付梓，謂二書相爲表裏。元昔撫浙時，獲得《玉鑑》舊鈔本，儗演細艸，未果。甘泉羅君茗香得其寫本，補全細艸刊布，而以未見《啟蒙》爲憾。}{In his preface to the Jade Mirror of the Four Unknowns, Zu Yi says that Zhu once went to Guangling, where students flocked to him and he compiled the Introduction to Mathematical Studies. Zhao Yuanzhen put the two books into print one after the other. The two books, Zu Yi says, complement each other. When I was governor of Zhejiang, I got hold of an old manuscript of the Jade Mirror and meant to work out the calculations in full, but never did. Mr. Luo Mingxiang of Ganquan obtained a manuscript copy, supplied all the detailed workings, and published it. His one regret was that he had never seen the Introduction.}
\Unit{qimeng-R.2}{R.2}{近年羅君又從都中人于琉璃廠書肆中得朝鮮重刊本，計三卷。因思《論語皇侃疏》、《七經孟子攷文》傳自日本，皆收録入《四庫全書》，中國刊行已久，今得此書，亦可依例刊行。}{Recently Mr. Luo also obtained a copy of the Joseon reprint, in three volumes, from someone in the capital who had found it in a Liulichang bookshop. It occurred to me that both Huang Kan's Subcommentary on the Analects and Textual Studies on the Seven Classics and Mencius had come to us from Japan. Both were included in the Complete Library of the Four Treasuries and have long been in print in China. Now that we have this book, we can follow that precedent and publish it too.}
\Unit{qimeng-R.3}{R.3}{案此書總二十門，凡二百五十九問，其名術義例，洵多與《玉鑑》相表裏。羅君爲之互斠，其證得七：《玉鑑》首列和較羃積諸圖，始于天元，終于四元，義主精邃，所得甚深。攷大德癸卯莫若序，計後此書四年。此書首列椉除布筭諸例，始于超徑等接之術，終于天元如積開方，由淺近以至通變，循序而進，其理易見，名曰《啟蒙》，實則爲《玉鑑》立術之根，此一證也。《玉鑑》原本十行，行十九字，「今有」氐一格，「術曰」又氐二格，與此書同式，此二證也。《玉鑑》斗斛之斗别用㪷，此假借字，本《漢書·平帝紀》及《管子·椉馬篇》，尚雜見于唐以前之《孫子》、《五曹》、《張邱建》諸筭經。其鈞石之石，《說文》本作柘，《玉鑑》作碩。碩與石古雖互通，然假碩爲鈞石之石，則廑見于《毛詩·甫田》疏引《漢書·食貨志》，而筭書罕見。又若《玉鑑》𬏉田之𬏉，雖見于李籍《九章音義》，而字書所無。此書并同，此三證也。《玉鑑》雖亦三卷，而門則爲二十四，問則爲二百八十八，較多于此書四門、二十九問，然以四字分類，其體裁彼此無異。且如商功修築、方程正負之屬，則又二書互見，此四證也。《玉鑑·如意混和》弟一問，據數知一秤爲十五斤，適合此書之「斤秤起率」，此五證也。《玉鑑·鎖套吞容》弟九問方五斜七八角田，《左右逢元》弟六、弟十三、弟二十諸問有小平、小長，皆向無其術。此書卷首《明乘除段》卽載平除長爲小長、長除平爲小平之例，其《田畮形段》弟十五問復載方五斜七八角田求積通術，此六證也。他如《玉鑑·或問歌彖》弟四問與此書《盈不足術》弟七問，又《玉鑑·果垜疊藏》弟十四問與此書《堆積還源》弟十四問，又《玉鑑·方程正負》弟四問與此書《方程正負》弟五問，其問題約略相同，此七證也。是此書眞朱氏原書，佚而復出，可憙之至矣。}{Note: This book has 20 gates and 259 problems in all. Much in its terminology, methods, principles, and conventions does indeed complement the Jade Mirror. Mr. Luo checked the two books against each other and found seven pieces of evidence. The Jade Mirror opens with diagrams of sums, differences, squares, and products. It starts with the celestial element and ends with four unknowns. It aims at the finer points and gets to considerable depths. Judging by Mo Ruo's preface, dated to the guimao year of Dade, it comes four years after this book. This book opens with examples of how to lay out rods for multiplication and division. It starts with the rules for skipping and going straight, matching and joining places, and ends with using the celestial element to extract a root to fit a given product. It proceeds step by step from simple operations to handling their variations, and the reasoning is easy to follow. It is called an Introduction, but it really lays the foundation for the methods of the Jade Mirror. That is the first point. The original edition of the Jade Mirror has ten columns to a page and 19 characters to a column. ``Suppose there is'' is indented one space and ``Method'' is indented two. This book follows the same layout. That is the second point. For the dou of dou and hu, the Jade Mirror uses 㪷 instead of \mbox{斗.} This borrowed form goes back to the Annals of Emperor Ping in the Book of Han and Horse Teams in the Guanzi. It also turns up here and there in mathematical classics from before the Tang, such as Master Sun's Mathematical Classic, the Mathematical Classic of the Five Offices, and Zhang Qiujian's Mathematical Classic. For the dan of jun and dan, the Shuowen originally has 柘 [this edition: read \mbox{䄷,} with \mbox{禾,} grain, on the left], while the Jade Mirror uses \mbox{碩.} In antiquity 碩 and 石 could be used for each other, but the use of 碩 for the dan of jun and dan is seen only where the subcommentary on The Great Field in the Mao Book of Songs quotes the Treatise on Food and Money in the Book of Han, and it is rare in books of mathematics. Then there is \mbox{𬏉,} the graph for ``domed'' in ``domed field'' in the Jade Mirror. It appears in Li Ji's Pronunciations and Meanings of the Nine Chapters, but the dictionaries do not have it. This book does the same in all these cases. That is the third point. The Jade Mirror also has three volumes, but it has 24 gates and 288 problems, four gates and 29 problems more than this book. Even so, both classify their problems under headings of four characters, and their format is the same. Headings such as Assessing Labor for Building and Measures Side by Side, Positive and Negative appear in both books. That is the fourth point. The numbers in problem 1 of Mixing at Will in the Jade Mirror show that 1 cheng is 15 jin, exactly as in this book's ``Basic Rates for the Jin and Cheng.'' That is the fifth point. The Jade Mirror has an octagonal field reckoned by ``side 5, slant 7'' in problem 9 of Interlocking and Enclosing Figures, and it uses the small breadth and small length in problems 6, 13, and 20 of Meeting Unknowns on the Left and Right. Until now we had no rule for any of these. But Multiplying and Dividing Lengths at the front of this book gives the rule that dividing the length by the breadth gives the small length, and dividing the breadth by the length gives the small breadth. And problem 15 of Fields, Their Shapes and Pieces gives a general rule for finding the area of an octagonal field by ``side 5, slant 7.'' That is the sixth point. There are further examples. Problem 4 of Questions with Judgments in Verse in the Jade Mirror and problem 7 of Too Much and Not Enough in this book are much the same. So are problem 14 of Fruit Piled and Stored in Layers in the Jade Mirror and problem 14 of Heaps, and Back to the Source in this book, and problem 4 of Measures Side by Side, Positive and Negative in the Jade Mirror and problem 5 of the gate of the same name in this book. That is the seventh point. This really is Zhu's own book. It was lost and now has come to light again. There could be no greater cause for rejoicing.}
\Unit{qimeng-R.4}{R.4}{同郡中學人請鳩工，以朝鮮原刻本縮版影刊，并其末所載楊輝《海島筭法》一番，亦爲坿列。閒有魚豕，悉仍其舊，但各標△于誤字㫄，别記刊誤于卷末，示不誣也。}{Scholars from our prefecture asked to bring in craftsmen to make a reduced-size facsimile from the original Joseon printing. We have also appended Yang Hui's piece Sea Island Calculations, which appears at the end of that edition. Here and there one character has been mistaken for another that looks like it. We have left every one as it was, only putting a △ beside each wrong character and listing the printing errors separately at the end of the volume, so that no one is misled about the original.}
\Unit{qimeng-R.5}{R.5}{羅君又以爲此書七證之外，兼有四奇：昔盛德璋太僕儀譔《嘉靖惟揚志》，及此書原序結尾署「惟揚學算趙城元鎮」，「惟揚」二字相同。或疑元至正二十二年壬寅始改揚州爲維揚府，在此書大德三年後，其時不應有惟揚之偁，且惟與維字又各異。不知宋《寶祐志》已據《禹貢》「淮海惟揚州」作惟揚矣，見《嘉靖志》注。至惟、維皆助語辭，古本通用，《韻會》謂：「《毛詩》助辭多用維，《書》及《論語》則用惟。」是趙爲吾鄉人無疑。當元大德時，曾爲朱氏刻梓二書，今吾鄉揚州從事于斯者正復雲集，遺澤未湮，二書又先後爲吾鄉人所校覈刊行，其奇者一也。趙序謂「將見拔茅連茹，以備清朝之選」，在大德時不過尋常頌語，而竟爲我天朝預兆，其奇者二也。此書成于大德己亥七月旣望，乃歴今五百四十年，計都中寄此書到揚州，年月日悉符，其奇者三也。元于嘉慶之初得《玉鑑》，今于道光十九年予告歸惟揚，又見《啟蒙》，且目見羅君等筭斠刊刻，樂觀厥成，其奇者四也。}{Mr. Luo says that besides the seven pieces of evidence there are four remarkable coincidences. Long ago Sheng Yi, styled Dezhang, Minister of the Imperial Stud, compiled the Jiajing Gazetteer of Weiyang. The original preface to this book is signed ``Zhao Cheng, styled Yuanzhen, student of mathematics from Weiyang.'' Both use the same two characters for Weiyang, ``\mbox{惟揚.}'' Some have questioned this: Yangzhou was not renamed Weiyang Prefecture until the renyin year, year 22 of the Yuan Zhizheng era. That was later than year 3 of Dade, when this book was written, so there should have been no such name as Weiyang then. Besides, 惟 and 維 are different characters. What they do not realize is that the Song Baoyou Gazetteer already wrote Weiyang with \mbox{惟,} following the line ``Between the Huai and the sea lies Yangzhou'' in the Tribute of Yu. You can see this in the note in the Jiajing Gazetteer. As for 惟 and \mbox{維,} both are particles, and in old texts they were used interchangeably. The Compendium of Rhymes says, ``The Mao Book of Songs mostly uses 維 as a particle, but the Book of Documents and the Analects use \mbox{惟.}'' There can be no doubt, then, that Zhao was from our own hometown. In the Dade era of the Yuan he had both books printed for Zhu. Now here in our hometown of Yangzhou, people are flocking to the same work again. His legacy has not died out, and once again people from Yangzhou have checked and published the two books one after the other. That is the first coincidence. Zhao's preface says, ``We shall see them come up together, like thatch grass whose roots pull one another up, ready to be chosen for the pure court.'' In the Dade era this was nothing more than an ordinary compliment, but it turned out to be a prophecy of our own Celestial Dynasty. That is the second coincidence. This book was completed on the day after the full moon in the 7th month of the jihai year of Dade. Now 540 years have gone by, and when we reckoned the date the book arrived in Yangzhou from the capital, the year, the month, and the day all matched. That is the third coincidence. I got hold of the Jade Mirror at the beginning of the Jiaqing era. Now, in year 19 of Daoguang, I have retired with imperial leave and come home to Weiyang, and I have seen the Introduction as well. What is more, I have been able to watch Mr. Luo and the others check the calculations, collate the text, and have it printed, and I have had the pleasure of seeing it done. That is the fourth coincidence.}
\Unit{qimeng-R.6}{R.6}{至于庫務解稅、折變互差二門，有中統、至元時市廛日用及市舶司之稅價，尤足以資元初交易之攷證焉。}{The two gates Pawnshop and Tax Office: Pledges and Taxes and Conversion at Unlike Rates give the prices of everyday goods in the markets and the tax rates of the shipping office in the Zhongtong and Zhiyuan eras. That makes them especially valuable as evidence for trade in the early Yuan.}
\Unit{qimeng-R.7}{R.7}{大清道光十九年己亥九月，揚州予告大學士、太子太保、在籍食俸阮元序。}{Preface by Ruan Yuan of Yangzhou, Grand Secretary retired with imperial leave and Grand Guardian of the Heir Apparent, residing at home and still drawing his stipend, in the 9th month of the jihai year, year 19 of Daoguang of the Great Qing.}
\Chapter{2}{筭學啓蒙序}{Zhao Cheng's Preface (1299)}{Zhao Cheng’s Preface (1299)}{Zhao Cheng's Preface (1299)}
\UnitMark{qimeng-Z.0}{Z.0}
\Unit{qimeng-Z.1}{Z.1}{嘗觀水一也，散則千流萬泒；木一也，散則千條萬枝；數一也，散則千變萬化。老子曰：「數者，一也。道之所生，生於一；數之所成，成於九。」昔者黄帝氏定三數爲十等，九章之名立焉。周公制禮，作爲九數，九數之流，《九章》是已。夫筭乃六藝之一，周之賔賢能、敎國子，此九數也。歷代沿襲，設科取士。魏唐間筭學尤専，如劉徽之注《九章》，續撰《重羌》；淳風之解十經，發明補問。博綜精微，一時獨步。自時厥後，科目旣廢，筭法罕傳。信如是也，則計租庸調，何術可憑？步數畸殘，若爲銷豁？米穀正耗，何由剖析？是猶捨重句而欲測海，去寸木而欲量天，多見其不知量也。}{I have noticed that water is one, yet when it spreads there are a thousand streams and ten thousand channels. A tree is one, yet when it spreads there are a thousand boughs and ten thousand branches. Number is one, yet when it unfolds there are a thousand changes and ten thousand forms. Laozi says, ``Number is one. What the Way brings forth is born from one; what number brings to completion is completed at nine.'' Long ago the Yellow Emperor established ten orders of numbers in three systems, and that was when the Nine Chapters got its name. The Duke of Zhou laid down the rites and established the nine branches of mathematics. It is those nine branches that have come down to us as the Nine Chapters. Mathematics is one of the Six Arts. When the Zhou received worthy and able men as honored guests and taught the sons of the nobility, these were the nine branches of mathematics they used. Later dynasties carried on the practice and set examinations to recruit men for office. From the Wei to the Tang, mathematics was studied with particular dedication. Liu Hui, for instance, annotated the Nine Chapters and went on to write Double Qiang [this edition: read \mbox{差:} Double Differences; see M.2]. Li Chunfeng explained the Ten Classics, clarified their meaning, and supplied additional problems. They took in the whole subject and mastered its finest points. In their day they had no equal. Since then the mathematics examination has been dropped, and methods of calculation are seldom passed down. If that is really how things stand, what method can we rely on to reckon the grain tax, the labor dues, and the textile levy? How are we to clear odd remainders in the tally of bu? For hulled grain and grain in the husk, how are we to separate the tax grain itself from the allowance for loss? It is like putting aside the method of paired right triangles and trying to measure across the sea, or throwing away a stick 1 cun long and trying to measure the sky. It just goes to show that we cannot even take our own measure.}
\Unit{qimeng-Z.2}{Z.2}{燕山松庭朱君，篤學《九章》，旁通諸術，於寥寥絕響之餘，出意編撰筭書三卷，分二十門，立二百五十九問，細草備辭，置圖折體，訓爲《筭學啓蒙》。其於會計租庸、田疇經界、盈朏隱互、正負方程、開方之類，已足以貫通古今，發明後學。卷末一門，立天元一筭，包羅筞數，靡有孑遺。明天地之變通，演陰陽之消長，能窮未明之明，克盡不解之解，索數隱微，莫過乎此。是書一出，允爲筭法之標準，四方之學者歸焉。將見拔茅連茹，以備淸朝之選云。}{Mr. Zhu Songting of Yanshan has devoted himself to the Nine Chapters and is thoroughly at home in other methods as well. At a time when there was barely an echo of the old teaching left, he took it upon himself to compile a book of mathematics in three volumes, dividing it into 20 gates and setting 259 problems. He gives the detailed workings and full explanations and uses diagrams to break figures into their parts. He calls it the Introduction to Mathematical Studies. In such matters as reckoning grain taxes and labor dues, laying out field boundaries, untangling the puzzles of excess and shortfall, using positive and negative numbers in measures side by side, and extracting roots, it already does enough to bring old and new together and make the subject clear to those who come after us. In the last gate he sets up one rod for the celestial element. It takes in every kind of calculation without leaving a single one out. It shows how heaven and earth adapt to change and works out how yin and yang wax and wane. It can get right to the bottom of what is still unclear and work out fully what has not been understood. Nothing goes further into the hidden subtleties of number. Once this book comes out, it is sure to set the standard for methods of calculation. Students from every quarter will turn to it. We shall see them come up together, like thatch grass whose roots pull one another up, ready to be chosen for the pure court.}
\Unit{qimeng-Z.3}{Z.3}{大德己亥七月旣望，惟揚學筭趙城亢鎮序。}{Preface by Zhao Cheng, styled Kangzhen [this edition: read \mbox{元鎮,} Yuanzhen; see M.2], student of mathematics from Weiyang, on the day after the full moon in the 7th month of the jihai year of Dade.}
\Chapter{3}{重刊筭學啓蒙序}{Kim Sijin's Preface to the Korean Print (1660)}{Kim Sijin’s Preface to the Korean Print (1660)}{Kim Sijin's Preface to the Korean Print (1660)}
\UnitMark{qimeng-K.0}{K.0}
\Unit{qimeng-K.1}{K.1}{余少也，嘗留意筭學，而東國所傳，不過《詳明》等書淺近之法，如《九章》六觚微妙之術，鮮有解者，無可質問。歲丁酉，居憂抱病，無外事，適得抄本楊輝筭書於今金溝縣令鄭君瀁，又得\Gap 國初印本《筭學啓蒙》於地部會士慶善徵。較其同異，究其源流，則楊輝非但字多豕亥，術亦舍易趨囏，不便初學；《啓蒙》簡而且備，實是筭家之摠要。第其末端二紙漫獘過半，殆不可辨。今大興縣監任君濬於術無所不通，一見而解之，手圖而補其缺。其後偶得一抄本讎之，果不差毫氂。於是乎遂爲成書，而布之不廣，慮益久而絕其傳，更以楊輝《望海島》一章添入卷尾，刊梓而壽之，以遺後之游秇君子云。}{When I was young, I took an interest in mathematics, but here in our country to the east nothing had come down to us beyond the elementary methods in books like Detailed and Clear Methods. Hardly anyone understood the subtler methods, such as the one that starts with a hexagon in the Nine Chapters, and there was no one I could ask. In the dingyou year, I was in mourning and ill, with no outside business to attend to. As it happened, I got a manuscript of Yang Hui's Methods of Calculation from Mr. Jeong Yang, now magistrate of Geumgu, and a copy of the Introduction to Mathematical Studies printed at the beginning of our dynasty from Gyeong Seonjing, an accountant in the Ministry of Revenue. I compared the books for agreements and differences and traced where their methods came from and how they had developed. Not only was Yang Hui's book full of characters mistaken for others that looked like them, but his methods passed over the easy way and went for the hard one, which made them unsuitable for beginners. The Introduction was concise and complete, a true compendium of what a practitioner needs to know. The only trouble was that its last two leaves were more than half worn away and almost unreadable. Mr. Im Jun, now magistrate of Daeheung, knows every method there is. He took one look and understood it, drew the diagrams himself, and filled in what was missing. Later I chanced on a manuscript and checked it against his work. Sure enough, there was not a hair's difference. That gave us a complete book, but it was not widely circulated, and I worried that as time went on it might cease to be handed down. So I added Yang Hui's chapter Surveying a Sea Island by Sight at the end of the last volume and had the book cut on blocks to give it a long life and pass it on to those who will take pleasure in the arts after us.}
\Unit{qimeng-K.2}{K.2}{順治十七年庚子七月下浣，通政大夫、守仝南道觀察使、兼兵馬水軍節度使、廵察使、仝州府尹金始振識。}{Written in the last third of the 7th month of the gengzi year, year 17 of Shunzhi, by Kim Sijin, Grand Master for Thorough Governance, serving as Governor of Dongnam Province and concurrently as Commander of the Army and Navy, Circuit Inspector, and Prefect of Dongju [this edition: read 全 for \mbox{仝,} twice: Jeonnam Province and Jeonju; see M.1].}
\Unit{qimeng-K.3}{K.3}{乙未校正，庚午重刊，藏于本學。}{Corrected in the yiwei year, reprinted in the gengwu year, and kept at this school.}
\Chapter{4}{新編筭學啓蒙目錄}{Contents of the Print}{Contents of the Print}{Contents of the Print}
\UnitMark{qimeng-C.0}{C.0}
\Unit{qimeng-C.1}{C.1}{計三卷共二十門{\zhsmall 凡二百五十九問}}{3 volumes, with 20 gates altogether {\zhsmall 259 problems in all}}
\UnitHead{qimeng-C.2}{C.2}{上卷八門{\zhsmall 一百一十三問}}{Upper Volume, 8 gates {\zhsmall 113 problems}}
\UnitCont{縱橫因法門{\zhsmall 八問}\Gap 身外加法門{\zhsmall 十一問}\Gap 留頭乘法門{\zhsmall 二十問}\Gap 身外減法門{\zhsmall 十一問}\Gap 九歸除法門{\zhsmall 二十九問}\Gap 異乘同除門{\zhsmall 八問}\Gap 庫務解稅門{\zhsmall 十一問}\Gap 折變互差門{\zhsmall 十五問}}{Gate 1. Multiplying by One Digit, with Rods Upright and Lying {\zhsmall 8 problems}; Gate 2. Adding Outside the Body {\zhsmall 11 problems} Gate 3. Multiplying with the Head Held Back {\zhsmall 20 problems}; Gate 4. Taking Away Outside the Body {\zhsmall 11 problems} Gate 5. The Nine Returns and Division {\zhsmall 29 problems}; Gate 6. Multiply by the Unlike, Divide by the Like {\zhsmall 8 problems} Gate 7. Pawnshop and Tax Office: Pledges and Taxes {\zhsmall 11 problems}; Gate 8. Conversion at Unlike Rates {\zhsmall 15 problems}}
\UnitHead{qimeng-C.3}{C.3}{中卷七門{\zhsmall 七十一問}}{Middle Volume, 7 gates {\zhsmall 71 problems}}
\UnitCont{田畒形段門{\zhsmall 十六問}\Gap 倉囤積粟門{\zhsmall 九問}\Gap 雙據互換門{\zhsmall 六問}\Gap 求差分和門{\zhsmall 九問}\Gap 差分均配門{\zhsmall 十問}\Gap 商功修築門{\zhsmall 十三問}\Gap 貴賤反率門{\zhsmall 八問}}{Gate 9. Fields, Their Shapes and Pieces {\zhsmall 16 problems}; Gate 10. Grain Stored in Granaries and Bins {\zhsmall 9 problems} Gate 11. Exchange on Two Grounds {\zhsmall 6 problems}; Gate 12. Find the Difference, Divide the Sum {\zhsmall 9 problems} Gate 13. Sharing by Grades and Allotting in Proportion {\zhsmall 10 problems}; Gate 14. Assessing Labor for Building {\zhsmall 13 problems} Gate 15. Dear and Cheap, and the Rate Turned Round {\zhsmall 8 problems}}
\UnitHead{qimeng-C.4}{C.4}{下卷五門{\zhsmall 七十五問}}{Lower Volume, 5 gates {\zhsmall 75 problems}}
\UnitCont{之分齊同門{\zhsmall 九問}\Gap 堆積還源門{\zhsmall 十四問}\Gap 盈不足術門{\zhsmall 九問}\Gap 方程正負門{\zhsmall 九問}\Gap 開方釋鎖門{\zhsmall 三十四問}}{Gate 16. Fractions, Brought into Step and Made the Same {\zhsmall 9 problems}; Gate 17. Heaps, and Back to the Source {\zhsmall 14 problems} Gate 18. Too Much and Not Enough {\zhsmall 9 problems}; Gate 19. Measures Side by Side, Positive and Negative {\zhsmall 9 problems} Gate 20. Extracting Roots, Opening the Lock {\zhsmall 34 problems}}
\Unit{qimeng-C.5}{C.5}{新編筭學啓蒙目錄{\zhsmall 終}}{Contents of the Newly Compiled Introduction to Mathematical Studies {\zhsmall End}}
\Chapter{5}{新編筭學啓蒙總括}{The Essentials}{The Essentials}{The Essentials}
\UnitMark{qimeng-E.0}{E.0}
\UnitHead{qimeng-E.1}{E.1}{釋九數法}{The Table of Nines}
\UnitCont{一一如一\Gap 一二如二\Gap 二二如四\Gap 一三如三\Gap 二三如六\Gap 三三如九\Gap 一四如四\Gap 二四如八\Gap 三四一十二\Gap 四四一十六\Gap 一五如五\Gap 二五一十\Gap 三五一十五\Gap 四五二十\Gap 五五二十五\Gap 一六如六\Gap 二六一十二\Gap 三六一十八\Gap 四六二十四\Gap 五六三十\Gap 六六三十六\Gap 一七如七\Gap 二七一十四\Gap 三七二十一\Gap 四七二十八\Gap 五七三十五\Gap 六七四十二\Gap 七七四十九\Gap 一八如八\Gap 二八一十六\Gap 三八二十四\Gap 四八三十二\Gap 五八四十\Gap 六八四十八\Gap 七八五十六\Gap 八八六十四\Gap 一九如九\Gap 二九一十八\Gap 三九二十七\Gap 四九三十六\Gap 五九四十五\Gap 六九五十四\Gap 七九六十三\Gap 八九七十二\Gap 九九八十一}{one one makes one; one two makes two; two two makes four; one three makes three; two three makes six; three three makes nine; one four makes four; two four makes eight; three four twelve; four four sixteen; one five makes five; two five ten; three five fifteen; four five twenty; five five twenty-five; one six makes six; two six twelve; three six eighteen; four six twenty-four; five six thirty; six six thirty-six; one seven makes seven; two seven fourteen; three seven twenty-one; four seven twenty-eight; five seven thirty-five; six seven forty-two; seven seven forty-nine; one eight makes eight; two eight sixteen; three eight twenty-four; four eight thirty-two; five eight forty; six eight forty-eight; seven eight fifty-six; eight eight sixty-four; one nine makes nine; two nine eighteen; three nine twenty-seven; four nine thirty-six; five nine forty-five; six nine fifty-four; seven nine sixty-three; eight nine seventy-two; nine nine eighty-one}
\UnitHead{qimeng-E.2}{E.2}{九歸除法}{Division by the Nine Returns}
\UnitCont{{\zhsmall 按古法多用商除，爲初學者難入，則後人以此法代之，卽非正術也。}}{{\zhsmall Note: The old methods mostly used division by trial. Beginners found it hard to get into, so later generations substituted this method. It is not the orthodox method.}}
\UnitCont{一歸如一進\Gap 見一進成十\Gap 二一添作五\Gap 逢二進成十\Gap 三一三十一\Gap 三二六十二\Gap 逢三進成十\Gap 四一二十一\Gap 四二添作五\Gap 四三七十二\Gap 逢四進成十\Gap 五歸添一倍\Gap 逢五進成十\Gap 六一下加四\Gap 六二三十二\Gap 六三添作五\Gap 六四六十四\Gap 六五八十二\Gap 逢六進成十\Gap 七一下加三\Gap 七二下加六\Gap 七三四十二\Gap 七四五十五\Gap 七五七十一\Gap 七六八十四\Gap 逢七進成十\Gap 八一下加二\Gap 八二下加四\Gap 八三下加六\Gap 八四添作五\Gap 八五六十二\Gap 八六七十四\Gap 八七八十六\Gap 逢八進一十\Gap 九歸隨身下\Gap 逢九進成十}{one returns as one, move up; see one, move up and make ten; two one, fill it up to five; meet two, move up and make ten; three one, three, one below; three two, six, two below; meet three, move up and make ten; four one, two, one below [this edition: two below: 10 by 4 is 2, and 2 are left; see M.3]; four two, fill it up to five; four three, seven, two below; meet four, move up and make ten; five returns, add as much again; meet five, move up and make ten; six one, add four below; six two, three, two below; six three, fill it up to five; six four, six, four below; six five, eight, two below; meet six, move up and make ten; seven one, add three below; seven two, add six below; seven three, four, two below; seven four, five, five below; seven five, seven, one below; seven six, eight, four below; meet seven, move up and make ten; eight one, add two below; eight two, add four below; eight three, add six below; eight four, fill it up to five; eight five, six, two below; eight six, seven, four below; eight seven, eight, six below; meet eight, move up one ten; nine returns, down beside the body; meet nine, move up and make ten}
\UnitHead{qimeng-E.3}{E.3}{斤下留法}{How to Keep What Is Below the Jin}
\UnitCont{{\zhsmall 斤下帶兩者，當以十六約之，今則就省，以此代之也。}}{{\zhsmall When the jin are followed by liang, you would normally divide the liang by 16. Use this instead as a shortcut.}}
\UnitCont{一退六二五\Gap 二留一二五\Gap 三留一八七五\Gap 四留二五\Gap 五留三一二五\Gap 六留三七五\Gap 七留四三七五\Gap 八留單五\Gap 九留五六二五\Gap 十留六二五\Gap 十一留六八七五\Gap 十二留七五\Gap 十三留八一二五\Gap 十四留八七五\Gap 十五留九三七五}{1, move back a place to 0.0625; 2, keep 0.125; 3, keep 0.1875; 4, keep 0.25; 5, keep 0.3125; 6, keep 0.375; 7, keep 0.4375; 8, keep just 0.5; 9, keep 0.5625; 10, keep 0.625; 11, keep 0.6875; 12, keep 0.75; 13, keep 0.8125; 14, keep 0.875; 15, keep 0.9375}
\UnitHead{qimeng-E.4}{E.4}{明縱橫訣}{The Rhyme for Upright and Lying Rods}
\UnitCont{一縱十橫，\Gap 百立千僵。\Gap 千十相望，\Gap 萬百相當。\Gap 滿六已上，\Gap 五在上方。\Gap 六不積聚，\Gap 五不單張。\Gap 言十自過，\Gap 不滿自當。\Gap 若明此訣，\Gap 可習九章。}{Units stand upright, tens lie down; hundreds stand, thousands lie; thousands line up with tens; ten thousands match hundreds; for six or more, the five goes on top; do not pile up six rods; do not use a lone rod for five by itself; when the rhyme says ``ten,'' move over a place; below ten, stay in its own place; know this rhyme, and you can study the Nine Chapters.}
\UnitHead{qimeng-E.5}{E.5}{大數之類}{Large Numbers}
\UnitCont{{\zhsmall 凡數之大者，天莫能葢，地莫能載，其數不能極，故謂之大數也。}}{{\zhsmall When numbers grow large, heaven cannot cover them and earth cannot carry them. There is no reaching the end of them, so we call them large numbers.}}
\UnitCont{一、十、百、千、萬、十萬、百萬、千萬，萬萬曰億，萬萬億曰兆。{\zhsmall 如前呼之，一億、十億、百億、千億、萬億、十萬億、百萬億、千萬億，萬萬億曰兆是也。後倣此，更不繁說。}萬萬兆曰京，萬萬京曰陔，萬萬陔曰秭，萬萬秭曰壤，萬萬壤曰溝，萬萬溝曰澗，萬萬澗曰正，萬萬正曰載，萬萬載曰極，萬萬極曰恒河沙，萬萬恒河沙曰阿僧祗，萬萬阿僧祗曰那由他，萬萬那由他曰不可思議，萬萬不可思議曰無量數。}{1, 10, 100, 1,000, 10,000, 100,000, 1,000,000, 10,000,000. 10,000 times 10,000 is called a yi; 10,000 times 10,000 yi is called a zhao. {\zhsmall Say these just as before: 1 yi, 10 yi, 100 yi, 1,000 yi, 10,000 yi, 100,000 yi, 1,000,000 yi, 10,000,000 yi. So 10,000 times 10,000 yi is called a zhao. The same pattern holds from here on, so there is no need to spell it out again.} 10,000 times 10,000 zhao is called a jing; 10,000 times 10,000 jing is called a gai; 10,000 times 10,000 gai is called a zi; 10,000 times 10,000 zi is called a rang; 10,000 times 10,000 rang is called a gou; 10,000 times 10,000 gou is called a jian; 10,000 times 10,000 jian is called a zheng; 10,000 times 10,000 zheng is called a zai; 10,000 times 10,000 zai is called a ji; 10,000 times 10,000 ji is called Ganges Sands; 10,000 times 10,000 Ganges Sands is called an asamkhya; 10,000 times 10,000 asamkhya is called a nayuta; 10,000 times 10,000 nayuta is called the Inconceivable; 10,000 times 10,000 Inconceivable is called Number Without Measure.}
\UnitHead{qimeng-E.6}{E.6}{小數之類}{Small Numbers}
\UnitCont{{\zhsmall 凡數之小者，視之無形，取之無像，數亦不能盡，故謂之小數也。}}{{\zhsmall Look at numbers this small and you see no form; try to take hold of them and there is no shape to grasp. These numbers too go on without end, so we call them small numbers.}}
\UnitCont{一、分、厘、毫、絲、忽、微、纖、沙。萬萬塵曰沙，萬萬埃曰塵，萬萬渺曰埃，萬萬漠曰渺，萬萬糢糊曰漠，萬萬逡廵曰糢糊，萬萬須臾曰逡廵，萬萬瞬息曰須臾，萬萬彈指曰瞬息，萬萬刹那曰彈指，萬萬六德曰刹那，萬萬虛曰六德，萬萬空曰虛，萬萬淸曰空，萬萬淨曰淸，千萬淨、百萬淨、十萬淨、萬淨、千淨、百淨、十淨、一淨。}{1, fen, li, hao, si, hu, wei, xian, Sand. 10,000 times 10,000 Dust is called Sand; 10,000 times 10,000 Mote is called Dust; 10,000 times 10,000 Faintness is called Mote; 10,000 times 10,000 Dimness is called Faintness; 10,000 times 10,000 Blur is called Dimness; 10,000 times 10,000 Wavering is called Blur; 10,000 times 10,000 Moment is called Wavering; 10,000 times 10,000 Blink is called Moment; 10,000 times 10,000 Snap of the Fingers is called Blink; 10,000 times 10,000 Instant is called Snap of the Fingers; 10,000 times 10,000 Six Virtues is called Instant; 10,000 times 10,000 Emptiness is called Six Virtues; 10,000 times 10,000 Void is called Emptiness; 10,000 times 10,000 Clearness is called Void; 10,000 times 10,000 Purity is called Clearness; 10,000,000 Purity, 1,000,000 Purity, 100,000 Purity, 10,000 Purity, 1,000 Purity, 100 Purity, 10 Purity, 1 Purity.}
\UnitHead{qimeng-E.7}{E.7}{求諸率類}{How to Use the Various Rates}
\UnitCont{兩求銖二十四乘\Gap 銖求兩二十四除\Gap 斤求兩身外加六\Gap 兩求斤身外減六\Gap 秤求斤身外加五\Gap 斤求秤身外減五\Gap 據物賣錢而用乘\Gap 據錢買物而用除}{To go from liang to zhu, multiply by 24; from zhu to liang, divide by 24; from jin to liang, add six outside the body; from liang to jin, take away six outside the body; from cheng to jin, add five outside the body; from jin to cheng, take away five outside the body; if you start with goods to sell for money, multiply; if you start with money to buy goods, divide.}
\UnitHead{qimeng-E.8}{E.8}{斛㪷起率}{Basic Rates for the Hu and Dou}
\UnitCont{量起於圭{\zhsmall 六粒之粟。}\Gap 十圭謂之一撮\Gap 十撮謂之一抄\Gap 十抄謂之一勺\Gap 十勺謂之一合\Gap 十合謂之一升\Gap 十升謂之一㪷\Gap 十㪷謂之一斛}{Measures of capacity start with the gui {\zhsmall 6 grains of millet.}; 10 gui are called 1 cuo; 10 cuo are called 1 chao; 10 chao are called 1 shao; 10 shao are called 1 ge; 10 ge are called 1 sheng; 10 sheng are called 1 dou; 10 dou are called 1 hu.}
\UnitHead{qimeng-E.9}{E.9}{斤秤起率}{Basic Rates for the Jin and Cheng}
\UnitCont{衡起於黍{\zhsmall 形大如粟。}\Gap 十黍謂之一絫\Gap 十絫謂之一銖\Gap 六銖謂之一分\Gap 四分謂之一兩\Gap 十六兩謂一斤\Gap 十五斤謂一秤\Gap 三十斤謂一鈞\Gap 四鈞謂之一碩{\zhsmall 重一百二十斤。}}{Weights start with the shu {\zhsmall It is the size of a grain of millet.}; 10 shu are called 1 lei; 10 lei are called 1 zhu; 6 zhu are called 1 fen; 4 fen are called 1 liang; 16 liang are called 1 jin; 15 jin are called 1 cheng; 30 jin are called 1 jun; 4 jun are called 1 dan {\zhsmall It weighs 120 jin.}}
\UnitHead{qimeng-E.10}{E.10}{端匹起率}{Basic Rates for the Duan and Pi}
\UnitCont{度起於忽{\zhsmall 蚕吐之絲。}\Gap 十忽謂之一絲\Gap 十絲謂之一毫\Gap 十毫謂之一厘\Gap 十厘謂之一分\Gap 十分謂之一寸\Gap 十寸謂之一尺\Gap 十尺謂之一丈\Gap 匹率{\zhsmall 或三丈二，或二丈四。}\Gap 端率{\zhsmall 或五丈五，或四丈八。}}{Measures of length start with the hu {\zhsmall A thread spun by a silkworm.}; 10 hu are called 1 si; 10 si are called 1 hao; 10 hao are called 1 li; 10 li are called 1 fen; 10 fen are called 1 cun; 10 cun are called 1 chi; 10 chi are called 1 zhang; the rate for a pi {\zhsmall Either 3 zhang 2 chi or 2 zhang 4 chi.}; the rate for a duan {\zhsmall Either 5 zhang 5 chi or 4 zhang 8 chi.}}
\UnitHead{qimeng-E.11}{E.11}{田畒起率}{Basic Rates for Measuring Fields}
\UnitCont{田起於忽{\zhsmall 闊一寸，長六寸。}\Gap 十忽謂之一絲\Gap 十絲謂之一毫\Gap 十毫謂之一厘\Gap 十厘謂之一分\Gap 十分謂之一畒\Gap 百畒謂之一頃\Gap 三百步謂一里{\zhsmall 按畒法，闊一步，長二百四十步，當自方五尺爲步也。其里法，三百步爲里者，當自方六尺爲步；若三百六十步爲里者，當以自方五尺爲步也。}}{Field measurement starts with the hu {\zhsmall 1 cun wide and 6 cun long.}; 10 hu are called 1 si; 10 si are called 1 hao; 10 hao are called 1 li; 10 li are called 1 fen; 10 fen are called 1 mu; 100 mu are called 1 qing; 300 bu are called 1 li {\zhsmall Note: By the mu divisor, a mu is 1 bu wide and 240 bu long. The bu should be based on a square 5 chi on a side. Under the li rule, where 300 bu make a li, base the bu on a square 6 chi on a side; if 360 bu make a li, base it on a square 5 chi on a side.}}
\UnitHead{qimeng-E.12}{E.12}{古法圓率}{The Old Rate for the Circle}
\UnitCont{周三尺\Gap 徑一尺}{Circumference 3 chi; diameter 1 chi.}
\UnitHead{qimeng-E.13}{E.13}{劉徽新術}{Liu Hui's New Method}
\UnitCont{{\zhsmall 劉徽乃魏人也，立此新術，以究圓之幽微。}}{{\zhsmall Liu Hui was a man of the Wei. He worked out this new method to get to the hidden subtleties of the circle.}}
\UnitCont{周一百五十七尺\Gap 徑五十尺}{Circumference 157 chi; diameter 50 chi.}
\UnitHead{qimeng-E.14}{E.14}{冲之宻率}{Zu Chongzhi's Precise Rate}
\UnitCont{{\zhsmall 冲之姓祖，乃宋南徐州從事史，立此宻率，亦究圓之微也。}}{{\zhsmall Chongzhi's family name was Zu. He was a staff secretary in Southern Xuzhou under the Song. He devised this precise rate, also to get to the finer points of the circle.}}
\UnitCont{周二十二尺\Gap 徑七尺}{Circumference 22 chi; diameter 7 chi.}
\UnitHead{qimeng-E.15}{E.15}{明異名訣}{The Mnemonic for the Special Names}
\UnitCont{{\zhsmall 此乃刻漏之數，以巧呼之。}}{{\zhsmall These are the numbers used for the water clock, with clever names for them.}}
\UnitCont{二分之一爲中半\Gap 三分之一爲少半\Gap 三分之二爲太半\Gap 四分之一爲弱半\Gap 四分之三爲强半}{\(\tfrac{1}{2}\) is called the middle half; \(\tfrac{1}{3}\) is called the lesser half; \(\tfrac{2}{3}\) is called the greater half; \(\tfrac{1}{4}\) is called the weak half; \(\tfrac{3}{4}\) is called the strong half.}
\UnitHead{qimeng-E.16}{E.16}{明正負術}{The Rule for Positive and Negative Numbers}
\UnitCont{其同名相減，\Gap 則異名相加，\Gap 正無人負之，\Gap 負無人正之。\Gap 其異名相減，\Gap 則同名相加，\Gap 正無人正之，\Gap 負無人負之。{\zhsmall 按《九章》註云：「兩筭得失相返，要令正負以名之。正筭赤，負筭黑，不則以邪正爲異。其無人者，爲無對也，無所得減，則使消奪者居位也。」「人」作「入」，非。}}{Subtract those of the same name, and add those of different names; when a positive has nobody across from it, make it negative; when a negative has nobody across from it, make it positive. Subtract those of different names, and add those of the same name; when a positive has nobody across from it, make it positive; when a negative has nobody across from it, make it negative. {\zhsmall Note: The commentary on the Nine Chapters says, ``The two kinds of rods stand for gain and loss, which go opposite ways, so they must be named positive and negative. Positive rods are red and negative rods are black. Otherwise, tell them apart by laying them slanting or straight. Having nobody across from it means it has no counterpart. When there is nothing to subtract from, let the number you are taking away occupy the place.'' Writing \mbox{入,} ``enter,'' for \mbox{人,} ``person,'' is wrong.}}
\UnitHead{qimeng-E.17}{E.17}{明乘除段}{Multiplying and Dividing Lengths}
\UnitCont{長平相併曰和\Gap 長平相減曰較\Gap 長平相乘曰積\Gap 自相乘之曰羃\Gap 同名相乘爲正\Gap 異名相乘爲負\Gap 平除長爲小長\Gap 長除平爲小平\Gap 小長平相併曰小和\Gap 小長平相減餘小較\Gap 小長平相乘得一步爲小積}{Add the length and breadth to get the sum; subtract the breadth from the length to get the difference; multiply the length and breadth to get the area; multiply a number by itself to get a square; multiply numbers of the same name to get a positive; multiply numbers of different names to get a negative; divide the length by the breadth to get the small length; divide the breadth by the length to get the small breadth; add the small length and small breadth to get the small sum; subtract the small breadth from the small length to get the small difference; multiply the small length and small breadth to get 1 bu, the small area.}
\UnitHead{qimeng-E.18}{E.18}{明開方法}{How to Extract Roots}
\UnitCont{置積爲實，及方、廉、隅，同加異減開之。}{Set out the product as the dividend, along with the square, edge, and corner divisors. Extract the root by adding terms of the same name and subtracting terms of different names.}
\Unit{qimeng-E.19}{E.19}{新編筭學啓蒙總括{\zhsmall 終}}{The Essentials of the Newly Compiled Introduction to Mathematical Studies {\zhsmall End}}
\Volume{1}{新編筭學啓蒙卷上\quad {\VolBy 松\Gap 庭\Gap 朱\Gap {\zhsmall 世傑}\Gap 編撰}}{Newly Compiled Introduction to Mathematical Studies, Upper Volume\quad {\VolBy Compiled and written by Zhu Songting {\zhsmall Shijie}}}{Volume 1}
\Chapter{6}{縱橫因法門{\zhsmall 八問}}{Gate 1. Multiplying by One Digit, with Rods Upright and Lying}{Gate 1. Multiplying by One Digit, with Rods Upright and Lying}{Gate 1. Multiplying by One Digit}
\UnitMark{qimeng-G.1}{G.1}
\Unit{qimeng-001.0}{1.0}{此法從來向上因，\Gap 但言十者過其身。\Gap 呼如本位須當作，\Gap 知筭縱橫數目真。}{In this method you always multiply upward by one digit.\unskip\hfil\break Only when the rhyme says ``ten'' do you move a place past the body.\unskip\hfil\break When it says ``makes,'' you must work in its own place.\unskip\hfil\break Know which rods stand and which lie, and the numbers will be right.}
\Unit{qimeng-001.1}{1.1}{今有粟二百一十六㪷，每㪷價錢二文。問：計錢幾何？\Gap 答曰：四百三十二文。}{Suppose there is 216 dou of millet at 2 wen per dou. Question: What is the total price? Answer: 432 wen.}
\Unit{qimeng-001.2}{1.2}{今有絲一百四十四兩，每兩價錢三百文。問：計錢幾何？\Gap 答曰：四十三貫二百文。}{Suppose there is 144 liang of silk thread at 300 wen per liang. Question: What is the total price? Answer: 43 guan 200 wen.}
\Unit{qimeng-001.3}{1.3}{今有羊三百五十四隻，每隻價錢四貫文。問：計錢幾何？\Gap 答曰：一千四百一十六貫。}{Suppose there is a flock of 354 sheep at 4 guan a head. Question: What is the total price? Answer: 1,416 guan.}
\Unit{qimeng-001.4}{1.4}{今有銀五百四十七鋌，每鋌重五十兩。問：爲兩幾何？\Gap 答曰：二萬七千三百五十兩。}{Suppose there is a lot of 547 silver ingots, each weighing 50 liang. Question: How many liang is that? Answer: 27,350 liang.}
\Unit{qimeng-001.5}{1.5}{今有絹七百三十六匹，每匹價錢六貫文。問：計錢幾何？\Gap 答曰：四千四百一十六貫。}{Suppose there is 736 pi of plain silk at 6 guan per pi. Question: What is the total price? Answer: 4,416 guan.}
\Unit{qimeng-001.6}{1.6}{今有麻八百九十二秤，每秤價錢七百文。問：計錢幾何？\Gap 答曰：六百二十四貫四百文。}{Suppose there is 892 cheng of hemp at 700 wen per cheng. Question: What is the total price? Answer: 624 guan 400 wen.}
\Unit{qimeng-001.7}{1.7}{今有布六百三十四尺，每尺價錢八十文。問：計錢幾何？\Gap 答曰：五十貫七百二十文。}{Suppose there is 634 chi of cloth at 80 wen per chi. Question: What is the total price? Answer: 50 guan 720 wen.}
\Unit{qimeng-001.8}{1.8}{今有馬四百二十五匹，每匹價錢九十貫。問：計錢幾何？\Gap 答曰：三萬八千二百五十貫。}{Suppose there is a herd of 425 horses at 90 guan a head. Question: What is the total price? Answer: 38,250 guan.}
\UnitCont{術曰：列物數在上，各以價錢從上因之，卽得。合前問。}{Method: Lay out the quantities of goods above. In each case multiply from the top by the price, using the one-digit method. That gives the result. This agrees with the question above.}
\Chapter{7}{身外加法門{\zhsmall 十一問}}{Gate 2. Adding Outside the Body}{Gate 2. Adding Outside the Body}{Gate 2. Adding Outside the Body}
\UnitMark{qimeng-G.2}{G.2}
\Unit{qimeng-002.0}{2.0}{筭中加法最堪誇，\Gap 言十之時就位加。\Gap 但遇呼如身下列，\Gap 君從法式定無差。}{Of all the rules for reckoning, this way of adding deserves the most praise.\unskip\hfil\break When the rhyme says ``ten,'' add in place.\unskip\hfil\break When it says ``makes,'' lay it out below the body.\unskip\hfil\break Follow the rule, and you are sure not to go wrong.}
\Unit{qimeng-002.1}{2.1}{今有米六碩八㪷四升，每㪷價錢一百一十文。問：計錢幾何？\Gap 答曰：七貫五百二十四文。}{Suppose there is 6 dan 8 dou 4 sheng of rice at 110 wen per dou. Question: What is the total price? Answer: 7 guan 524 wen.}
\Unit{qimeng-002.2}{2.2}{今有羅三十四尺六寸，每尺價錢一百二十文。問：計錢幾何？\Gap 答曰：四貫一百五十二文。}{Suppose there is 34 chi 6 cun of gauze at 120 wen per chi. Question: What is the total price? Answer: 4 guan 152 wen.}
\Unit{qimeng-002.3}{2.3}{今有鹽八百七十三袋，每袋價錢一十三貫文。問：計錢幾何？\Gap 答曰：一萬一千三百四十九貫。}{Suppose there is a lot of 873 sacks of salt at 13 guan per sack. Question: What is the total price? Answer: 11,349 guan.}
\Unit{qimeng-002.4}{2.4}{今有地三頃二十四畒，每畒納粮一升四合。問：計粮幾何？\Gap 答曰：四碩五㪷三升六合。}{Suppose there is 3 qing 24 mu of land, and you pay in 1 sheng 4 ge of grain for each mu. Question: How much grain is that in all? Answer: 4 dan 5 dou 3 sheng 6 ge.}
\Unit{qimeng-002.5}{2.5}{今有木香一百九十八秤，每秤重一十五斤。問：爲斤幾何？\Gap 答曰：二千九百七十斤。}{Suppose there is 198 cheng of costus root, weighing 15 jin per cheng. Question: How many jin is that? Answer: 2,970 jin.}
\Unit{qimeng-002.6}{2.6}{今有黃蠟三千八百五十斤，每斤重一十六兩。問：爲兩幾何？\Gap 答曰：六萬一千六百兩。}{Suppose there is 3,850 jin of yellow wax, with 16 liang to the jin. Question: How many liang is that? Answer: 61,600 liang.}
\Unit{qimeng-002.7}{2.7}{今有柑子四百三十六枚，每枚價錢一十七文。問：計錢幾何？\Gap 答曰：七貫四百一十二文。}{Suppose there is a lot of 436 mandarin oranges at 17 wen each. Question: What is the total price? Answer: 7 guan 412 wen.}
\Unit{qimeng-002.8}{2.8}{今有軍人三千二百七十名，每名支粮一碩八㪷。問：計粮幾何？\Gap 答曰：五千八百八十六碩。}{Suppose there is a force of 3,270 soldiers, and you pay out 1 dan 8 dou of grain to each. Question: How much grain is that in all? Answer: 5,886 dan.}
\Unit{qimeng-002.9}{2.9}{今有雞三百四十五隻，每隻價錢一百九十文。問：計錢幾何？\Gap 答曰：六十五貫五百五十文。}{Suppose there is a lot of 345 chickens at 190 wen each. Question: What is the total price? Answer: 65 guan 550 wen.}
\Unit{qimeng-002.10}{2.10}{今有夫匠共五百三十八人，每人支工食錢一百九十四文。問：計錢幾何？\Gap 答曰：一百四貫三百七十二文。}{Suppose there is a workforce of 538 laborers and craftsmen in all, and you pay out 194 wen to each for wages and food. Question: What is the total payment? Answer: 104 guan 372 wen.}
\Unit{qimeng-002.11}{2.11}{今有木綿三千二百六十匹，每匹價錢一貫七百五文。問：計錢幾何？\Gap 答曰：五千五百五十八貫三百文。}{Suppose there is 3,260 pi of cotton cloth at 1 guan 705 wen per pi. Question: What is the total price? Answer: 5,558 guan 300 wen.}
\UnitCont{術曰：列物數於上，各以價錢依法從下身外加之，卽得。合問。}{Method: Lay out the quantities of goods above. In each case use the price from below and add outside the body as the rule directs. That gives the result. This agrees with the question.}
\Chapter{8}{留頭乘法門{\zhsmall 二十問}}{Gate 3. Multiplying with the Head Held Back}{Gate 3. Multiplying with the Head Held Back}{Gate 3. Multiplying with the Head Held Back}
\UnitMark{qimeng-G.3}{G.3}
\Unit{qimeng-003.0}{3.0}{留頭乘法別規模，\Gap 起首先從次位呼。\Gap 言十靠身如隔位，\Gap 遍臨頭位破身鋪。}{Multiplying with the head held back works differently.\unskip\hfil\break Start the rhyme at the second digit.\unskip\hfil\break At ``ten,'' put it against the body; at ``makes,'' a place farther on.\unskip\hfil\break When you work through the head digit, break up the body and lay out the result.}
\Unit{qimeng-003.1}{3.1}{今有白豆八十四斛，每斛價錢二百一十文。問：計錢幾何？\Gap 答曰：一十七貫六百四十文。}{Suppose there is 84 hu of white beans at 210 wen per hu. Question: What is the total price? Answer: 17 guan 640 wen.}
\UnitCont{術曰：列豆八十四斛於上，以斛價二百一十文乘之。合問。}{Method: Lay out the 84 hu of beans above. Multiply by the price of 210 wen per hu. This agrees with the question.}
\Unit{qimeng-003.2}{3.2}{今有胡椒六十三斤四兩，每斤價錢三百八十文。問：計錢幾何？\Gap 答曰：二十四貫三十五文。}{Suppose there is 63 jin 4 liang of pepper at 380 wen per jin. Question: What is the total price? Answer: 24 guan 35 wen.}
\UnitCont{術曰：列椒數，斤下留兩，得六十三斤二分半於上，以斤價三百八十文乘之。合問。}{Method: Lay out the amount of pepper, keeping the liang below the jin, to get 63.25 jin above. Multiply by the price of 380 wen per jin. This agrees with the question.}
\Unit{qimeng-003.3}{3.3}{今有沈香九斤一十二兩，每斤價錢四貫五百文。問：計錢幾何？\Gap 答曰：四十三貫八百七十五文。}{Suppose there is 9 jin 12 liang of aloeswood at 4 guan 500 wen per jin. Question: What is the total price? Answer: 43 guan 875 wen.}
\UnitCont{術曰：列香數，斤下留兩，得九斤七分五厘於上，以斤價四貫五百文乘之。合問。}{Method: Lay out the amount of aloeswood, keeping the liang below the jin, to get 9.75 jin above. Multiply by the price of 4 guan 500 wen per jin. This agrees with the question.}
\Unit{qimeng-003.4}{3.4}{今有綿子二十三斤六兩，每兩價錢五十四文。問：計錢幾何？\Gap 答曰：二十貫一百九十六文。}{Suppose there is 23 jin 6 liang of silk floss at 54 wen per liang. Question: What is the total price? Answer: 20 guan 196 wen.}
\UnitCont{術曰：列綿子二十三斤，身外加六通兩，答入六兩，共得三百七十四兩於上，以兩價五十四文乘之。合問。}{Method: Lay out the 23 jin of silk floss. Add six outside the body to convert to liang, and add in the 6 liang. Lay out the total, 374 liang, above and multiply by the price of 54 wen per liang. This agrees with the question.}
\Unit{qimeng-003.5}{3.5}{今有茴香五秤八斤四兩，每斤價錢六十八文。問：計錢幾何？\Gap 答曰：五貫六百六十一文。}{Suppose there is 5 cheng 8 jin 4 liang of fennel at 68 wen per jin. Question: What is the total price? Answer: 5 guan 661 wen.}
\UnitCont{術曰：列五秤，身外加五通斤，答入八斤四兩，斤下兩者留之，共得八十三斤二分半於上，以斤價六十八文乘之。合問。}{Method: Lay out the 5 cheng. Add five outside the body to convert to jin, and add in the 8 jin 4 liang. Keep the liang below the jin. Lay out the total, 83.25 jin, above and multiply by the price of 68 wen per jin. This agrees with the question.}
\Unit{qimeng-003.6}{3.6}{今有片腦五斤七兩一十八銖，每銖直銀七厘二毫。問：直銀幾何？\Gap 答曰：一十五兩一錢六分三厘二毫。}{Suppose there is 5 jin 7 liang 18 zhu of borneol, worth 7 li 2 hao of silver per zhu. Question: How much silver is it worth? Answer: 15 liang 1 qian 6 fen 3 li 2 hao.}
\UnitCont{術曰：列五斤，身外加六通兩，內子七，得八十七兩，以二十四乘之，得數加入一十八銖，共得二千一百六銖於上，以七厘二毫乘之。合問。}{Method: Lay out the 5 jin. Add six outside the body to convert to liang, then add in the 7 liang to get 87 liang. Multiply by 24 and add 18 zhu to the result. Lay out the total, 2,106 zhu, above and multiply by 7 li 2 hao. This agrees with the question.}
\Unit{qimeng-003.7}{3.7}{今有官桂一百八十九裹，每兩價錢八十七文。問：計錢幾何？{\zhsmall 裹法二斤四兩。}\Gap 答曰：五百九十一貫九百四十八文。}{Suppose there is cassia bark, 189 parcels of it, at 87 wen per liang. Question: What is the total price? {\zhsmall A parcel is 2 jin 4 liang.} Answer: 591 guan 948 wen.}
\UnitCont{術曰：列共裹，以裹法三十六兩乘之，得六千八百四兩於上，以兩價八十七文乘之，卽得。合前問。}{Method: Lay out the total number of parcels. Multiply by 36 liang, the weight of a parcel, to get 6,804 liang in the upper place. Multiply by the price of 87 wen per liang and you have the answer. This agrees with the question above.}
\Unit{qimeng-003.8}{3.8}{今有粳米八㪷七升四合，每㪷換糯米九升一合。問：糯米幾何？\Gap 答曰：七㪷九升五合三勺四抄。}{Suppose there is 8 dou 7 sheng 4 ge of ordinary rice. Each dou can be exchanged for 9 sheng 1 ge of sticky rice. Question: How much sticky rice do you get? Answer: 7 dou 9 sheng 5 ge 3 shao 4 chao.}
\UnitCont{術曰：列粳米共數於上，以九升一合乘之，卽得。合前問。}{Method: Lay out the total amount of ordinary rice in the upper place. Multiply by 9 sheng 1 ge and you have the answer. This agrees with the question above.}
\Unit{qimeng-003.9}{3.9}{今有芝麻六碩八㪷四升，每㪷壓油三斤一十二兩。問：壓油幾何？\Gap 答曰：二百五十六斤半。}{Suppose there is 6 dan 8 dou 4 sheng of sesame. Each dou yields 3 jin 12 liang of oil when pressed. Question: How much oil do you get? Answer: \(256\tfrac{1}{2}\) jin.}
\UnitCont{術曰：列芝麻共數於上，以三斤七分五厘乘之。{\zhsmall 七分五厘者，乃十二兩留數也。}合問。}{Method: Lay out the total amount of sesame in the upper place and multiply by 3 jin 7 fen 5 li. {\zhsmall 7 fen 5 li is the kept number for 12 liang.} This agrees with the question.}
\Unit{qimeng-003.10}{3.10}{今有小麥五碩九㪷二升，每㪷磨麵六斤一十四兩。問：磨麵幾何？\Gap 答曰：四百單七斤。}{Suppose there is 5 dan 9 dou 2 sheng of wheat. Each dou gives 6 jin 14 liang of flour when milled. Question: How much flour do you get? Answer: 407 jin.}
\UnitCont{術曰：列麥數於上，以六斤八分七厘半乘之。{\zhsmall 八分七厘半者，乃十四兩留數。}合問。}{Method: Lay out the amount of wheat in the upper place and multiply by 6 jin 8 fen \(7\tfrac{1}{2}\) li. {\zhsmall 8 fen \(7\tfrac{1}{2}\) li is the kept number for 14 liang.} This agrees with the question.}
\Unit{qimeng-003.11}{3.11}{今有菉荳三十二碩七㪷三升，每㪷造粉五斤六兩。問：造粉幾何？\Gap 答曰：一千七百五十九斤三兩八錢。}{Suppose there is 32 dan 7 dou 3 sheng of mung beans. Each dou makes 5 jin 6 liang of starch. Question: How much starch can you make? Answer: 1,759 jin 3 liang 8 qian.}
\UnitCont{術曰：列荳數於上，以五斤三分七厘半乘之，{\zhsmall 三分七厘半者，乃六兩留數也。}斤下分者，身外加六爲兩。合問。}{Method: Lay out the amount of beans in the upper place and multiply by 5 jin 3 fen \(7\tfrac{1}{2}\) li. {\zhsmall 3 fen \(7\tfrac{1}{2}\) li is the kept number for 6 liang.} For the fraction below the jin, add six outside the body to get liang. This agrees with the question.}
\Unit{qimeng-003.12}{3.12}{今有甘草九千七百六十五斤一十兩，每斤博絹一尺二分四厘。問：博絹幾何？\Gap 答曰：一萬尺。}{Suppose there is 9,765 jin 10 liang of licorice. Each jin can be bartered for 1 chi 2 fen 4 li of plain silk. Question: How much plain silk do you get? Answer: 10,000 chi.}
\UnitCont{術曰：列甘草共數，斤下留兩於上，以一尺單二分四厘乘之。合問。}{Method: Lay out the total amount of licorice in the upper place, keeping the liang below the jin. Multiply by 1 chi 2 fen 4 li. This agrees with the question.}
\Unit{qimeng-003.13}{3.13}{今有白檀四千八百八十二斤一十三兩，每斤價錢四貫九十六文。問：錢幾何？\Gap 答曰：二萬貫。}{Suppose there is 4,882 jin 13 liang of white sandalwood at 4 guan 96 wen per jin. Question: How much does it cost? Answer: 20,000 guan.}
\UnitCont{術曰：列白檀共數，斤下留兩於上，以四貫九十六文乘之。合問。}{Method: Lay out the total amount of white sandalwood in the upper place, keeping the liang below the jin. Multiply by 4 guan 96 wen. This agrees with the question.}
\Unit{qimeng-003.14}{3.14}{今有黍三千六百六十二碩一㪷九合三勺七抄五撮，每㪷對麥八升一合九勺二抄。問：對麥幾何？\Gap 答曰：三萬㪷。}{Suppose there is 3,662 dan 1 dou 9 ge 3 shao 7 chao 5 cuo of broomcorn millet. Each dou matches 8 sheng 1 ge 9 shao 2 chao of wheat. Question: How much wheat does it match? Answer: 30,000 dou.}
\UnitCont{術曰：列共黍於上，以八升一合九勺二抄乘之。合問。}{Method: Lay out the total amount of broomcorn millet in the upper place and multiply by 8 sheng 1 ge 9 shao 2 chao. This agrees with the question.}
\Unit{qimeng-003.15}{3.15}{今有粟七萬八千一百二十五碩，每㪷爲御米五升一合二勺。問：米幾何？\Gap 答曰：四萬碩。}{Suppose there is 78,125 dan of millet. Each dou yields 5 sheng 1 ge 2 shao of imperial hulled grain. Question: How much hulled grain do you get? Answer: 40,000 dan.}
\UnitCont{術曰：列共粟於上，以五升一合二勺乘之。合前問。}{Method: Lay out the total amount of millet in the upper place and multiply by 5 sheng 1 ge 2 shao. This agrees with the question above.}
\Unit{qimeng-003.16}{3.16}{今有降眞二十四萬四千一百四十斤一十兩，每斤直銀二錢四厘八毫。問：直銀幾何？\Gap 答曰：五萬兩。}{Suppose there is 244,140 jin 10 liang of lakawood. Each jin is worth 2 qian 4 li 8 hao of silver. Question: How much silver is it worth? Answer: 50,000 liang.}
\UnitCont{術曰：列降眞共數，斤下留兩於上，以二錢四厘八毫乘之。合問。}{Method: Lay out the total amount of lakawood in the upper place, keeping the liang below the jin. Multiply by 2 qian 4 li 8 hao. This agrees with the question.}
\Unit{qimeng-003.17}{3.17}{今有鹽一千九百二十引，每引換黄蠟三十一斤四兩。問：換黄蠟幾何？\Gap 答曰：六萬斤。}{Suppose there is 1,920 yin of salt. Each yin can be exchanged for 31 jin 4 liang of yellow wax. Question: How much yellow wax do you get in exchange? Answer: 60,000 jin.}
\UnitCont{術曰：列共鹽引數於上，以三十一斤二分半乘之。合問。}{Method: Lay out the total number of yin of salt in the upper place and multiply by 31 jin \(2\tfrac{1}{2}\) fen. This agrees with the question.}
\Unit{qimeng-003.18}{3.18}{今有細絲一千九百五十三斤二兩，每斤直銀一兩一十一銖八絫四黍。問：直銀幾銖？\Gap 答曰：七萬銖。}{Suppose there is 1,953 jin 2 liang of fine silk thread. Each jin is worth 1 liang 11 zhu 8 lei 4 shu of silver. Question: How many zhu of silver is it worth? Answer: 70,000 zhu.}
\UnitCont{術曰：列細絲共數，斤下留兩於上，列一兩，以二十四銖通之，內子，共得三十五銖八絫四黍，乘之。合問。}{Method: Lay out the total amount of fine silk thread in the upper place, keeping the liang below the jin. Lay out 1 liang, convert it at 24 zhu per liang, and add in the smaller units to get 35 zhu 8 lei 4 shu in all. Multiply by that. This agrees with the question.}
\Unit{qimeng-003.19}{3.19}{今有黄金一萬二千八百兩，每兩買地六畒二分五厘。問：買地幾何？\Gap 答曰：八萬畒。}{Suppose there is 12,800 liang of gold. Each liang buys 6 mu 2 fen 5 li of land. Question: How much land can you buy? Answer: 80,000 mu.}
\UnitCont{術曰：列金數於上，以六畒二分五厘乘之。合前問。}{Method: Lay out the amount of gold in the upper place and multiply by 6 mu 2 fen 5 li. This agrees with the question above.}
\Unit{qimeng-003.20}{3.20}{今有田一百五十六頃二十五畒，每畒收稻五斛七㪷六升。問：收稻幾何？\Gap 答曰：九萬斛。}{Suppose there is 156 qing 25 mu of farmland. Each mu yields 5 hu 7 dou 6 sheng of rice in the husk. Question: How much rice do you harvest? Answer: 90,000 hu.}
\UnitCont{術曰：列田畒數於上，以五斛七㪷六升乘之。{\zhsmall 通前之問，還源於除法內，訓導初學，務要演熟乘除加減，引而伸之。}}{Method: Lay out the number of mu in the upper place and multiply by 5 hu 7 dou 6 sheng. {\zhsmall For all the questions above, the division methods take you back to the source. When teaching beginners, make sure they practice multiplication, division, addition, and subtraction until they are fluent, then draw out these methods and carry them further.}}
\Chapter{9}{身外減法門{\zhsmall 十一問}}{Gate 4. Taking Away Outside the Body}{Gate 4. Taking Away Outside the Body}{Gate 4. Taking Away Outside the Body}
\UnitMark{qimeng-G.4}{G.4}
\Unit{qimeng-004.0}{4.0}{減法根源必要知，\Gap 卽同求一一般推。\Gap 呼如身下須當減，\Gap 言十從身本位除。}{You must know where this method of taking away comes from.\unskip\hfil\break It works just like making it one.\unskip\hfil\break When the rhyme says ``makes,'' take away below the body.\unskip\hfil\break When it says ``ten,'' take away from the body's own place.}
\Unit{qimeng-004.1}{4.1}{今有錢七貫五百二十四文，欲糴芝麻，每㪷價錢一百一十文。問：得幾何？\Gap 答曰：六碩八㪷四升。}{Suppose there is 7 guan 524 wen to buy sesame at 110 wen per dou. Question: How much do you get? Answer: 6 dan 8 dou 4 sheng.}
\Unit{qimeng-004.2}{4.2}{今有錢四貫一百五十二文，欲截紅綾，每尺價錢一百二十文。問：得幾何？\Gap 答曰：三十四尺六寸。}{Suppose there is 4 guan 152 wen to spend on red twill, cut at 120 wen per chi. Question: How much do you get? Answer: 34 chi 6 cun.}
\Unit{qimeng-004.3}{4.3}{今有錢一萬一千三百四十九貫，欲買高茶，每引價錢一十三貫文。問：得幾何？\Gap 答曰：八百七十三引。}{Suppose there is 11,349 guan to buy high-grade tea at 13 guan per yin. Question: How much do you get? Answer: 873 yin.}
\Unit{qimeng-004.4}{4.4}{今有地不記畒數，只云每畒納稅粮一升四合，今共納四碩五㪷三升六合。問：地幾何？\Gap 答曰：三頃二十四畒。}{Suppose there is some land, but there is no record of how many mu it measures. All you are told is that the grain tax is 1 sheng 4 ge per mu and that 4 dan 5 dou 3 sheng 6 ge has been paid in all. Question: How much land is there? Answer: 3 qing 24 mu.}
\Unit{qimeng-004.5}{4.5}{今有梔子二千九百七十斤，每秤重一十五斤。問：爲秤幾何？\Gap 答曰：一百九十八秤。}{Suppose there is 2,970 jin of gardenia fruit, with 15 jin to the cheng. Question: How many cheng is that? Answer: 198 cheng.}
\Unit{qimeng-004.6}{4.6}{今有絲六萬一千六百兩，每斤重一十六兩。問：爲斤幾何？\Gap 答曰：三千八百五十斤。}{Suppose there is 61,600 liang of silk thread, with 16 liang to the jin. Question: How many jin is that? Answer: 3,850 jin.}
\Unit{qimeng-004.7}{4.7}{今有錢七貫四百一十二文，欲令一十七人分之。問：人得幾何？\Gap 答曰：四百三十六文。}{Suppose there is 7 guan 412 wen to be shared among 17 people. Question: How much does each person get? Answer: 436 wen.}
\Unit{qimeng-004.8}{4.8}{今有粮五千八百八十六碩，欲給貧難，每戶一碩八㪷。問：戶給幾何？\Gap 答曰：三千二百七十戶。}{Suppose there is 5,886 dan of grain to give out to people in need, at 1 dan 8 dou per household. Question: How many households can you supply? Answer: 3,270 households.}
\Unit{qimeng-004.9}{4.9}{今有錢六十五貫五百五十文，欲買苧絲，每尺價錢一百九十文。問：得苧絲幾何？\Gap 答曰：三百四十五尺。}{Suppose there is 65 guan 550 wen to buy satin at 190 wen per chi. Question: How much satin do you get? Answer: 345 chi.}
\Unit{qimeng-004.10}{4.10}{今有錢一百四貫三百七十二文，欲買麻布，每匹價錢一百九十四文。問：買布幾何？\Gap 答曰：五百三十八匹。}{Suppose there is 104 guan 372 wen to buy hemp cloth at 194 wen per pi. Question: How much cloth can you buy? Answer: 538 pi.}
\Unit{qimeng-004.11}{4.11}{今有錢五千五百五十八貫三百文，欲買松木，每株價錢一貫七百五文。問：買木幾何？\Gap 答曰：三千二百六十株。}{Suppose there is 5,558 guan 300 wen to buy pine trees at 1 guan 705 wen per tree. Question: How many trees can you buy? Answer: 3,260 trees.}
\UnitCont{術曰：列錢物於上爲實，各以價錢爲法，從上身外減之，卽得。合問。{\zhsmall 此術卽是求一除法。}}{Method: Lay out the amount of money or goods in the upper place as the dividend. In each case, take the price as the divisor and take away outside the body from the upper number. That gives the answer. This agrees with the question. {\zhsmall This is division by making it one.}}
\Chapter{10}{九歸除法門{\zhsmall 二十九問}}{Gate 5. The Nine Returns and Division}{Gate 5. The Nine Returns and Division}{Gate 5. The Nine Returns and Division}
\UnitMark{qimeng-G.5}{G.5}
\Unit{qimeng-005.0}{5.0}{實少法多從法歸，\Gap 實多滿法進前居。\Gap 常存除數專心記，\Gap 法實相停九十餘。\Gap 但遇無除還頭位，\Gap 然將釋九數呼除。\Gap 流傳故泄眞消息，\Gap 求一穿韜總不如。}{If the dividend is smaller than the divisor, make the return by the divisor.\unskip\hfil\break If it is big enough to hold it, move up into the place ahead.\unskip\hfil\break Keep the divisor always in mind.\unskip\hfil\break When divisor and dividend stand even, make it ninety-odd.\unskip\hfil\break But when there is nothing you can take away, give back to the head place.\unskip\hfil\break Then call out the table of nines as you divide.\unskip\hfil\break I pass this on to let you in on the real secret.\unskip\hfil\break Making it one, threading and sheathing: none of them is a match for this.}
\Unit{qimeng-005.1}{5.1}{今有錢四貫三百二十文，欲糴白荳，每㪷價錢二十文。問：得幾何？\Gap 答曰：二百一十六㪷。}{Suppose there is 4 guan 320 wen to buy white beans at 20 wen per dou. Question: How much do you get? Answer: 216 dou.}
\Unit{qimeng-005.2}{5.2}{今有錢四十三貫二百文，欲買細絲，每斤價錢三百文。問：得幾何？\Gap 答曰：一百四十四斤。}{Suppose there is 43 guan 200 wen to buy fine silk thread at 300 wen per jin. Question: How much do you get? Answer: 144 jin.}
\Unit{qimeng-005.3}{5.3}{今有錢一千四百一十六貫，欲買絹子，每匹價錢四貫文。問：得幾何？\Gap 答曰：三百五十四匹。}{Suppose there is 1,416 guan to buy plain silk at 4 guan per pi. Question: How much do you get? Answer: 354 pi.}
\Unit{qimeng-005.4}{5.4}{今有銀二萬七千三百五十兩，欲爲課銀，每鋌五十兩。問：爲幾鋌？\Gap 答曰：五百四十七鋌。}{Suppose there is 27,350 liang of silver to be made into tax ingots, at 50 liang per ingot. Question: How many ingots is that? Answer: 547 ingots.}
\Unit{qimeng-005.5}{5.5}{今有錢四千四百一十六貫，欲買大羅，每匹價錢六貫文。問：得幾何？\Gap 答曰：七百三十六匹。}{Suppose there is 4,416 guan to buy wide gauze at 6 guan per pi. Question: How much do you get? Answer: 736 pi.}
\Unit{qimeng-005.6}{5.6}{今有錢六百二十四貫四百文，欲買甘草，每秤價錢七百文。問：得幾何？\Gap 答曰：八百九十二秤。}{Suppose there is 624 guan 400 wen to buy licorice at 700 wen per cheng. Question: How much do you get? Answer: 892 cheng.}
\Unit{qimeng-005.7}{5.7}{今有錢五十貫七百二十文，欲買細布，每尺價錢八十文。問：得幾何？\Gap 答曰：六百三十四尺。}{Suppose there is 50 guan 720 wen to buy fine cloth at 80 wen per chi. Question: How much do you get? Answer: 634 chi.}
\Unit{qimeng-005.8}{5.8}{今有錢三萬八千二百五十貫，欲買良馬，每匹價錢九十貫。問：得幾何？\Gap 答曰：四百二十五匹。}{Suppose there is 38,250 guan to buy good horses at 90 guan each. Question: How many do you get? Answer: 425 horses.}
\UnitCont{術曰：列錢數爲實，以價錢爲法而一。合問。}{Method: Lay out the amount of money as the dividend. Use the price as the divisor and divide. This agrees with the question.}
\Unit{qimeng-005.9}{5.9}{今有錢一十七貫七百四十五文，欲糴黑荳，斛價二百一十文。問：糴荳幾何？\Gap 答曰：八十四斛半。}{Suppose there is 17 guan 745 wen to buy black beans at 210 wen per hu. Question: How many beans can you buy? Answer: \(84\tfrac{1}{2}\) hu.}
\UnitCont{術曰：列錢數爲實，以斛價二百一十文爲法，實如法而一。合問。}{Method: Lay out the amount of money as the dividend. Take the price of 210 wen per hu as the divisor and divide the dividend by it. This agrees with the question.}
\Unit{qimeng-005.10}{5.10}{今有錢二十四貫三十五文，欲買白蜜，斤價三百八十文。問：得幾何？\Gap 答曰：六十三斤四兩。}{Suppose there is 24 guan 35 wen to buy white honey at 380 wen per jin. Question: How much do you get? Answer: 63 jin 4 liang.}
\UnitCont{術曰：列錢數爲實，以斤價三百八十文爲法除之，斤下分者，身外加六爲兩。合問。}{Method: Lay out the amount of money as the dividend. Divide by the price of 380 wen per jin as the divisor. For the fraction below the jin, add six outside the body to get liang. This agrees with the question.}
\Unit{qimeng-005.11}{5.11}{今有錢四十三貫八百七十五文，欲買水銀，斤價四貫五百文。問：買幾何？\Gap 答曰：九斤一十二兩。}{Suppose there is 43 guan 875 wen to buy mercury at 4 guan 500 wen per jin. Question: How much can you buy? Answer: 9 jin 12 liang.}
\UnitCont{術曰：列錢數爲實，以四貫五百文爲法，實如法而一，斤下分者，身外加六爲兩。合問。}{Method: Lay out the amount of money as the dividend. Take 4 guan 500 wen as the divisor and divide the dividend by it. For the fraction below the jin, add six outside the body to get liang. This agrees with the question.}
\Unit{qimeng-005.12}{5.12}{今有錢二十貫一百九十六文，欲買丁香，兩價五十四文。問：得幾何？\Gap 答曰：二十三斤六兩。}{Suppose there is 20 guan 196 wen to buy cloves at 54 wen per liang. Question: How much do you get? Answer: 23 jin 6 liang.}
\UnitCont{術曰：列錢數爲實，以五十四文爲法，實如法而一，得三百七十四兩，以斤率十六約之。合問。}{Method: Lay out the amount of money as the dividend. Take 54 wen as the divisor and divide the dividend by it to get 374 liang. Divide by 16 liang to the jin. This agrees with the question.}
\Unit{qimeng-005.13}{5.13}{今有錢五貫六百六十一文，欲買陳皮，斤價六十八文。問：得幾何？\Gap 答曰：八十三斤四兩。}{Suppose there is 5 guan 661 wen to buy dried tangerine peel at 68 wen per jin. Question: How much do you get? Answer: 83 jin 4 liang.}
\UnitCont{術曰：列錢數爲實，以六十八文爲法，實如法而一，斤下分者，身外加六爲兩。合問。}{Method: Lay out the amount of money as the dividend. Take 68 wen as the divisor and divide the dividend by it. For the fraction below the jin, add six outside the body to get liang. This agrees with the question.}
\Unit{qimeng-005.14}{5.14}{今有銀一十五兩一錢六分三厘二毫，每銀七厘二毫換片腦一銖。問：得幾何？\Gap 答曰：五斤七兩一十八銖。}{Suppose there is 15 liang 1 qian 6 fen 3 li 2 hao of silver. Every 7 li 2 hao of silver can be exchanged for 1 zhu of borneol. Question: How much do you get? Answer: 5 jin 7 liang 18 zhu.}
\UnitCont{術曰：列銀數爲實，以七厘二毫爲法除之，得二千一百六銖，以斤銖法三百八十四約之，得五斤，不滿法者，以兩銖法二十四約之，得七兩，不滿法者命之。合問。}{Method: Lay out the amount of silver as the dividend and divide by 7 li 2 hao as the divisor to get 2,106 zhu. Divide by 384 zhu to the jin to get 5 jin. Divide what does not fill the divisor by 24 zhu to the liang to get 7 liang. Name what does not fill this divisor. This agrees with the question.}
\Unit{qimeng-005.15}{5.15}{今有錢五百九十一貫九百四十八文，欲買銀朱，兩價八十七文。問：得幾褁？\Gap 答曰：一百八十九褁。}{Suppose there is 591 guan 948 wen to buy vermilion at 87 wen per liang. Question: How many parcels do you get? Answer: 189 parcels.}
\UnitCont{術曰：列錢數爲實，以八十七文爲法，實如法而一，得六千八百四兩，以褁法三十六約之。合問。}{Method: Lay out the amount of money as the dividend. Take 87 wen as the divisor and divide the dividend by it to get 6,804 liang. Divide by 36 liang to the parcel. This agrees with the question.}
\Unit{qimeng-005.16}{5.16}{今有細米七㪷九升五合三勺四抄，每九升一合準糲米一㪷。問：得幾何？\Gap 答曰：八㪷七升四合。}{Suppose there is 7 dou 9 sheng 5 ge 3 shao 4 chao of fine rice. Every 9 sheng 1 ge counts as 1 dou of coarse hulled grain. Question: How much do you get? Answer: 8 dou 7 sheng 4 ge.}
\UnitCont{術曰：列米數爲實，以九升一合爲法，實如法而一。合問。}{Method: Lay out the amount of rice as the dividend. Take 9 sheng 1 ge as the divisor and divide the dividend by it. This agrees with the question.}
\Unit{qimeng-005.17}{5.17}{今有香油二百五十六斤半，每三斤一十二兩用芝麻一㪷。問：用芝麻幾何？\Gap 答曰：六碩八㪷四升。}{Suppose there is \(256\tfrac{1}{2}\) jin of sesame oil. Every 3 jin 12 liang takes 1 dou of sesame. Question: How much sesame does it take? Answer: 6 dan 8 dou 4 sheng.}
\UnitCont{術曰：列油數爲實，以三斤七分半爲法除之。合問。}{Method: Lay out the amount of oil as the dividend and divide by 3 jin \(7\tfrac{1}{2}\) fen as the divisor. This agrees with the question.}
\Unit{qimeng-005.18}{5.18}{今有麵四百零七斤，每六斤一十四兩用麥一㪷。問：用麥幾何？\Gap 答曰：五碩九㪷二升。}{Suppose there is 407 jin of flour. Every 6 jin 14 liang takes 1 dou of wheat. Question: How much wheat does it take? Answer: 5 dan 9 dou 2 sheng.}
\UnitCont{術曰：列麵數爲實，以六斤八分七厘半除之。{\zhsmall 八分七厘半者，乃十四兩留數。}合問。}{Method: Lay out the amount of flour as the dividend and divide by 6 jin 8 fen \(7\tfrac{1}{2}\) li. {\zhsmall 8 fen \(7\tfrac{1}{2}\) li is the kept number for 14 liang.} This agrees with the question.}
\Unit{qimeng-005.19}{5.19}{今有鹽二千四百六十引，每引四百五斤爲率，今每引外多附餘三十斤。問：共爲引數幾何？\Gap 答曰：二千六百四十二引九十斤。}{Suppose there is 2,460 yin of salt, with a standard load of 405 jin per yin. Now there is an extra 30 jin on each yin. Question: How many yin is that in all? Answer: 2,642 yin 90 jin.}
\UnitCont{術曰：列鹽引數於上，併率數、附餘，共得四百三十五斤，乘之，得一百七萬一百斤爲實，以四百五斤爲法除之，不滿法者命之。合前問。}{Method: Lay out the number of yin of salt in the upper place. Add the standard load and the extra amount to get 435 jin in all. Multiply by that to get 1,070,100 jin as the dividend. Divide by 405 jin as the divisor and name what does not fill the divisor. This agrees with the question above.}
\Unit{qimeng-005.20}{5.20}{今有荳粉一千七百五十九斤三兩八錢，每五斤六兩用荳一㪷。問：荳幾何？\Gap 答曰：三十二碩七㪷三升。}{Suppose there is 1,759 jin 3 liang 8 qian of bean starch. Every 5 jin 6 liang takes 1 dou of beans. Question: How many beans does it take? Answer: 32 dan 7 dou 3 sheng.}
\UnitCont{術曰：列粉數，斤下留兩爲實，以五斤三分七厘半爲法，實如法而一。合問。}{Method: Lay out the amount of starch as the dividend, keeping the liang below the jin. Take 5 jin 3 fen \(7\tfrac{1}{2}\) li as the divisor and divide the dividend by it. This agrees with the question.}
\Unit{qimeng-005.21}{5.21}{今有紬一萬尺，每一尺二分四厘換麻一斤。問：換麻幾何？\Gap 答曰：九千七百六十五斤一十兩。}{Suppose there is 10,000 chi of pongee. Every 1 chi 2 fen 4 li can be exchanged for 1 jin of hemp. Question: How much hemp do you get in exchange? Answer: 9,765 jin 10 liang.}
\UnitCont{術曰：列紬數爲實，以一尺二分四厘爲法，實如法而一，斤下分者，身外加六爲兩。合前問。}{Method: Lay out the amount of pongee as the dividend. Take 1 chi 2 fen 4 li as the divisor and divide the dividend by it. For the fraction below the jin, add six outside the body to get liang. This agrees with the question above.}
\Unit{qimeng-005.22}{5.22}{今有錢二萬貫，欲買細絲，斤價四貫九十六文。問：得絲幾何？\Gap 答曰：四千八百八十二斤一十三兩。}{Suppose there is 20,000 guan to buy fine silk thread at 4 guan 96 wen per jin. Question: How much silk thread do you get? Answer: 4,882 jin 13 liang.}
\UnitCont{術曰：列錢數爲實，以斤價四貫九十六文爲法除之，斤下分者，身外加六爲兩。合問。}{Method: Lay out the amount of money as the dividend and divide by the price of 4 guan 96 wen per jin as the divisor. For the fraction below the jin, add six outside the body to get liang. This agrees with the question.}
\Unit{qimeng-005.23}{5.23}{今有米三萬㪷，每八升一合九勺二抄折荳一㪷。問：折荳幾何？\Gap 答曰：三千六百六十二碩一㪷九合三勺七抄五撮。}{Suppose there is 30,000 dou of rice. Every 8 sheng 1 ge 9 shao 2 chao converts into 1 dou of beans. Question: How many beans does it convert into? Answer: 3,662 dan 1 dou 9 ge 3 shao 7 chao 5 cuo.}
\UnitCont{術曰：列米數爲實，以八升一合九勺二抄爲法，實如法而一。合問。}{Method: Lay out the amount of rice as the dividend. Take 8 sheng 1 ge 9 shao 2 chao as the divisor and divide the dividend by it. This agrees with the question.}
\Unit{qimeng-005.24}{5.24}{今有芝麻四萬碩，每五升一合二勺對粟一㪷。問：對粟幾何？\Gap 答曰：七萬八千一百二十五碩。}{Suppose there is 40,000 dan of sesame. Every 5 sheng 1 ge 2 shao matches 1 dou of millet. Question: How much millet does it match? Answer: 78,125 dan.}
\UnitCont{術曰：列芝麻數爲實，以五升一合二勺爲法除之。合問。}{Method: Lay out the amount of sesame as the dividend and divide by 5 sheng 1 ge 2 shao as the divisor. This agrees with the question.}
\Unit{qimeng-005.25}{5.25}{今有錢五百貫，欲糴小麥，每斛價錢一貫二百八十文。問：糴麥幾何？\Gap 答曰：三百九十斛六㪷二升半。}{Suppose there is 500 guan to buy wheat at 1 guan 280 wen per hu. Question: How much wheat can you buy? Answer: 390 hu 6 dou \(2\tfrac{1}{2}\) sheng.}
\UnitCont{術曰：列錢數爲實，以一貫二百八十文爲法，實如法而一。合問。}{Method: Lay out the amount of money as the dividend. Take 1 guan 280 wen as the divisor and divide the dividend by it. This agrees with the question.}
\Unit{qimeng-005.26}{5.26}{今有人叄六萬斤，每三十一斤四兩換茶一引。問：換茶幾何？\Gap 答曰：一千九百二十引。}{Suppose there is 60,000 jin of ginseng. Every 31 jin 4 liang can be exchanged for 1 yin of tea. Question: How much tea do you get in exchange? Answer: 1,920 yin.}
\UnitCont{術曰：列人叄數爲實，以三十一斤二分半爲法，實如法而一。合問。}{Method: Lay out the amount of ginseng as the dividend. Take 31 jin \(2\tfrac{1}{2}\) fen as the divisor and divide the dividend by it. This agrees with the question.}
\Unit{qimeng-005.27}{5.27}{今有金七萬銖，每三十五銖八絫四黍易片腦一斤。問：易䐉幾何？\Gap 答曰：一千九百五十三斤二兩。}{Suppose there is 70,000 zhu of gold. Every 35 zhu 8 lei 4 shu can be exchanged for 1 jin of borneol. Question: How much borneol [this edition: the print has \mbox{䐉,} ``fat,'' for \mbox{腦;} see M.4] do you get in exchange? Answer: 1,953 jin 2 liang.}
\UnitCont{術曰：列金數爲實，以三十五銖八絫四黍爲法，實如法而一，得一千九百五十三斤，斤下一分二厘五毫，以斤率十六乘之，得二兩。合問。}{Method: Lay out the amount of gold as the dividend. Take 35 zhu 8 lei 4 shu as the divisor and divide the dividend by it to get 1,953 jin, with 1 fen 2 li 5 hao below the jin. Multiply that fraction by 16, the number of liang to a jin, to get 2 liang. This agrees with the question.}
\Unit{qimeng-005.28}{5.28}{今有地八萬畒，每六畒二分五厘直銀一斤。問：直銀幾何？\Gap 答曰：一萬二千八百斤。}{Suppose there is 80,000 mu of land. Every 6 mu 2 fen 5 li is worth 1 jin of silver. Question: How much silver is the land worth? Answer: 12,800 jin.}
\UnitCont{術曰：列地畒數爲實，以六畒二分五厘爲法，實如法而一。合問。}{Method: Lay out the number of mu of land as the dividend. Take 6 mu 2 fen 5 li as the divisor and divide the dividend by it. This agrees with the question.}
\Unit{qimeng-005.29}{5.29}{今有稻九萬斛，每田一畒收稻五斛七㪷六升。問：田幾何？\Gap 答曰：一百五十六頃二十五畒。}{Suppose there is 90,000 hu of rice in the husk. Each mu of farmland yields 5 hu 7 dou 6 sheng. Question: How much farmland is there? Answer: 156 qing 25 mu.}
\UnitCont{術曰：列稻數爲實，以五斛七㪷六升爲法，實如法而一。合問。}{Method: Lay out the amount of rice as the dividend. Take 5 hu 7 dou 6 sheng as the divisor and divide the dividend by it. This agrees with the question.}
\Chapter{11}{異乘同除門{\zhsmall 八問}}{Gate 6. Multiply by the Unlike, Divide by the Like}{Gate 6. Multiply by the Unlike, Divide by the Like}{Gate 6. Multiply by the Unlike}
\UnitMark{qimeng-G.6}{G.6}
\Unit{qimeng-006.1}{6.1}{今有錢九貫八百七十九文，糴米五碩三㪷四升。只有米三十六碩九㪷，問：直錢幾何？\Gap 答曰：六十八貫二百六十五文。}{Suppose there is 9 guan 879 wen, which buys 5 dan 3 dou 4 sheng of rice. Now you have only 36 dan 9 dou of rice. Question: How much is it worth? Answer: 68 guan 265 wen.}
\UnitCont{術曰：列只有米數，以九貫八百七十九文乘之爲實，以五碩三㪷四升爲法除之。{\zhsmall 市廛日用，而今有之。}合問。}{Method: Lay out the amount of rice you have. Multiply by 9 guan 879 wen to get the dividend and divide by 5 dan 3 dou 4 sheng as the divisor. {\zhsmall This is everyday practice in the markets, and it is still done today.} This agrees with the question.}
\Unit{qimeng-006.2}{6.2}{今有米五十三㪷四升，直錢九貫八百七十九文。只有錢六十八貫二百六十五文，問：得米幾何？\Gap 答曰：三百六十九㪷。}{Suppose there is 53 dou 4 sheng of rice worth 9 guan 879 wen. Now you have only 68 guan 265 wen. Question: How much rice do you get? Answer: 369 dou.}
\UnitCont{術曰：列只有錢數，以五十三㪷四升乘之爲實，以九貫八百七十九文爲法，實如法而一。合問。}{Method: Lay out the amount of money you have. Multiply by 53 dou 4 sheng to get the dividend. Take 9 guan 879 wen as the divisor and divide the dividend by it. This agrees with the question.}
\Unit{qimeng-006.3}{6.3}{今有銀二十二兩五錢二分半，倒絲六斤一十兩。只有絲三百四斤一十二兩，問：倒銀幾何？\Gap 答曰：一千三十六兩一錢半。}{Suppose there is 22 liang 5 qian \(2\tfrac{1}{2}\) fen of silver, which you can change for 6 jin 10 liang of silk thread. Now you have only 304 jin 12 liang of silk thread. Question: How much silver can you get for it? Answer: 1,036 liang \(1\tfrac{1}{2}\) qian.}
\UnitCont{術曰：列只有絲數，斤下留兩，以二十二兩五錢二分半乘之爲實，以六斤六分二厘半爲法，實如法而一。{\zhsmall 六分二厘半者，乃「十留六二五」。}合問。}{Method: Lay out the amount of silk thread you have, keeping the liang below the jin. Multiply by 22 liang 5 qian \(2\tfrac{1}{2}\) fen to get the dividend. Take 6 jin 6 fen \(2\tfrac{1}{2}\) li as the divisor and divide the dividend by it. {\zhsmall 6 fen \(2\tfrac{1}{2}\) li is ``for ten, keep six two five.''} This agrees with the question.}
\Unit{qimeng-006.4}{6.4}{今有絲六斤一十兩，直銀二十二兩五錢二分半。只有銀一千三十六兩一錢半，問：得絲幾何？\Gap 答曰：三百四斤一十二兩。}{Suppose there is 6 jin 10 liang of silk thread worth 22 liang 5 qian \(2\tfrac{1}{2}\) fen of silver. Now you have only 1,036 liang \(1\tfrac{1}{2}\) qian of silver. Question: How much silk thread do you get? Answer: 304 jin 12 liang.}
\UnitCont{術曰：列只有錢數，以六斤六分二厘半乘之爲實，以二十二兩五錢二分半爲法除之，斤下分者，身外加六爲兩。合問。}{Method: Lay out the amount of money [this edition: the silver: the print has \mbox{錢,} ``coins,'' for \mbox{銀]} you have. Multiply by 6 jin 6 fen \(2\tfrac{1}{2}\) li to get the dividend and divide by 22 liang 5 qian \(2\tfrac{1}{2}\) fen as the divisor. For the fraction below the jin, add six outside the body to get liang. This agrees with the question.}
\Unit{qimeng-006.5}{6.5}{今有人借絹一匹一丈四尺，闊一尺八寸，今還絹闊二尺五寸。問：還長幾何？{\zhsmall 匹法三十二尺。}\Gap 答曰：一匹一尺一寸二分。}{Suppose there is someone who borrowed 1 pi 1 zhang 4 chi of plain silk that was 1 chi 8 cun wide. The silk they are returning is 2 chi 5 cun wide. Question: What length should they return? {\zhsmall A pi is 32 chi.} Answer: 1 pi 1 chi 1 cun 2 fen.}
\UnitCont{術曰：列絹通尺，內子，得四十六尺，以闊一尺八寸乘之爲實，以二尺五寸爲法除之，仍以匹法約之。合問。}{Method: Lay out the length of silk, convert to chi, and add in the remaining chi to get 46 chi. Multiply by the width of 1 chi 8 cun to get the dividend. Divide by 2 chi 5 cun as the divisor, then divide by the length of a pi. This agrees with the question.}
\Unit{qimeng-006.6}{6.6}{今有人借絹一匹一尺一寸二分，闊二尺五寸，今還絹闊一尺八寸。問：還長幾何？{\zhsmall 匹法同前。}\Gap 答曰：一匹一丈四尺。}{Suppose there is someone who borrowed 1 pi 1 chi 1 cun 2 fen of plain silk that was 2 chi 5 cun wide. The silk they are returning is 1 chi 8 cun wide. Question: What length should they return? {\zhsmall The length of a pi is the same as above.} Answer: 1 pi 1 zhang 4 chi.}
\UnitCont{術曰：列絹通尺，內子，得三十三尺一寸二分，以二尺五寸乘之爲實，以一尺八寸爲法，實如法而一，仍以匹法約之。合問。}{Method: Lay out the length of silk, convert to chi, and add in the remaining units to get 33 chi 1 cun 2 fen. Multiply by 2 chi 5 cun to get the dividend. Take 1 chi 8 cun as the divisor and divide the dividend by it. Then divide by the length of a pi. This agrees with the question.}
\Unit{qimeng-006.7}{6.7}{今有織錦七匹六尺五寸，用絲八斤二兩二十一銖。欲織八十四匹一丈五尺，問：用絲幾何？{\zhsmall 匹法二十四尺。}\Gap 答曰：九十五斤三兩六銖。}{Suppose there is 7 pi 6 chi 5 cun of brocade that takes 8 jin 2 liang 21 zhu of silk thread to weave. You want to weave 84 pi 1 zhang 5 chi. Question: How much silk thread will you need? {\zhsmall A pi is 24 chi.} Answer: 95 jin 3 liang 6 zhu.}
\UnitCont{術曰：列八斤通兩，內子二，得一百三十兩，以二十四銖通之，內子二十一，得三千一百四十一銖於上位。又列八十四匹，以匹法通之，內子，得二千三十一尺，以乘上位，得六百三十七萬九千三百七十一爲實。又列七匹通尺，內子，得一百七十四尺五寸爲法，除之，得三萬六千五百五十八銖，以斤銖法三百八十四約之爲斤，不滿法者，以兩銖法二十四約之爲兩，不滿法者命之。合問。}{Method: Lay out 8 jin, convert to liang, and add in the 2 liang to get 130 liang. Convert at 24 zhu per liang and add in the 21 zhu to get 3,141 zhu in the upper place. Next lay out 84 pi, convert by the length of a pi, and add in the rest to get 2,031 chi. Multiply the number in the upper place by this to get 6,379,371 as the dividend. Then lay out 7 pi, convert to chi, and add in the rest to get 174 chi 5 cun as the divisor. Divide to get 36,558 zhu. Divide by 384 zhu to the jin to get jin. Divide what does not fill the divisor by 24 zhu to the liang to get liang. Name what does not fill this divisor. This agrees with the question.}
\Unit{qimeng-006.8}{6.8}{今有絲八斤二兩二十一銖，織錦七匹六尺五寸。只有絲九十五斤三兩六銖，問：織錦幾何？{\zhsmall 匹法同前。}\Gap 答曰：八十四匹一丈五尺。}{Suppose there is 8 jin 2 liang 21 zhu of silk thread, enough to weave 7 pi 6 chi 5 cun of brocade. Now you have only 95 jin 3 liang 6 zhu of silk thread. Question: How much brocade can you weave? {\zhsmall The length of a pi is the same as above.} Answer: 84 pi 1 zhang 5 chi.}
\UnitCont{術曰：列只有絲通兩，內子，得一千五百二十三兩，以二十四銖通之，內子六，共得三萬六千五百五十八銖於上位。又列七匹通尺，內子，得一百七十四尺五寸，以乘上位，得六百三十七萬九千三百七十一爲實。又列八斤通兩，內子，得一百三十兩，以二十四銖通之，內子二十一，共得三千一百四十一爲法，實如法而一，得二千三十一尺，以匹法約之。合問。}{Method: Lay out the amount of silk thread you have, convert to liang, and add in the liang to get 1,523 liang. Convert at 24 zhu per liang and add in the 6 zhu to get a total of 36,558 zhu in the upper place. Next lay out 7 pi, convert to chi, and add in the rest to get 174 chi 5 cun. Multiply the number in the upper place by this to get 6,379,371 as the dividend. Then lay out 8 jin, convert to liang, and add in the 2 liang to get 130 liang. Convert at 24 zhu per liang and add in the 21 zhu to get a total of 3,141 as the divisor. Divide the dividend by it to get 2,031 chi, then divide by the length of a pi. This agrees with the question.}
\Chapter{12}{庫務解稅門{\zhsmall 十一問}}{Gate 7. Pawnshop and Tax Office: Pledges and Taxes}{Gate 7. Pawnshop and Tax Office: Pledges and Taxes}{Gate 7. Pawnshop and Tax Office: Pledges and Taxes}
\UnitMark{qimeng-G.7}{G.7}
\Unit{qimeng-007.1}{7.1}{今有人典錢八十五貫七百文，每貫月利三十文，今八箇月。問：利錢幾何？\Gap 答曰：二十貫五百六十八文。}{Suppose there is someone who raises 85 guan 700 wen on a pledge. The monthly interest is 30 wen per guan, and it has now been 8 months. Question: How much interest is due? Answer: 20 guan 568 wen.}
\UnitCont{術曰：列本錢八十五貫七百於上位，置八箇月，以三十文乘之，得二百四十文，以乘上位，卽得。{\zhsmall 而今有之。}合問。}{Method: Lay out the principal of 85 guan 700 wen in the upper place. Set out 8 months and multiply by 30 wen to get 240 wen. Multiply the number in the upper place by this and you have the answer. {\zhsmall It is still done today.} This agrees with the question.}
\Unit{qimeng-007.2}{7.2}{今有人典錢二百三十六貫，每貫月利三十五文，今七箇月九日。問：利錢幾何？\Gap 答曰：四十三貫七十文。}{Suppose there is someone who raises 236 guan on a pledge. The monthly interest is 35 wen [this edition: 25: the method and the answer are for 25] per guan, and it has now been 7 months 9 days. Question: How much interest is due? Answer: 43 guan 70 wen.}
\UnitCont{術曰：列九日，以三十日除之，得三分，加入七箇月，共得七箇月三分，以二十五文乘之，得數以乘本錢二百三十六貫。合問。}{Method: Lay out the 9 days and divide by 30 days to get 3 fen. Add that to the 7 months to get 7 months 3 fen in all. Multiply by 25 wen, then multiply the principal of 236 guan by the result. This agrees with the question.}
\Unit{qimeng-007.3}{7.3}{今有人借銀二十五兩，每兩月利二分五厘。問：幾何日而本利適等？\Gap 答曰：四十箇月。}{Suppose there is someone who borrows 25 liang of silver at a monthly interest of 2 fen 5 li per liang. Question: After how many days [this edition: months: the interest and the answer go by the month] will the interest exactly equal the principal? Answer: 40 months.}
\UnitCont{術曰：列借銀爲實，以六錢二分五厘爲法，實如法而一。{\zhsmall 爲法之數，乃是二分五厘乘借銀，故爲法。}合問。}{Method: Lay out the silver borrowed as the dividend. Take 6 qian 2 fen 5 li as the divisor and divide the dividend by it. {\zhsmall The number for the divisor comes from multiplying the silver borrowed by 2 fen 5 li, so use that as the divisor.} This agrees with the question.}
\UnitCont{又術曰：列銀一兩爲實，以二分半爲法，實如法而一。亦合前問。}{Another method: Lay out 1 liang of silver as the dividend. Take \(2\tfrac{1}{2}\) fen as the divisor and divide the dividend by it. This also agrees with the question above.}
\Unit{qimeng-007.4}{7.4}{今有人借錢，共還本利九百九十六貫六百五十六文，只云每貫月利三十五文，今九箇月一十八日。問：元借錢幾何？\Gap 答曰：七百四十六貫。}{Suppose there is someone who borrowed money and paid back 996 guan 656 wen in principal and interest together. All you are told is that the monthly interest is 35 wen per guan and that it has now been 9 months 18 days. Question: How much money was borrowed in the first place? Answer: 746 guan.}
\UnitCont{術曰：置共還錢爲實，列九箇月六分，{\zhsmall 六分者，乃三十日除一十八日。}以三十五文乘之，得數加本錢一貫，共得一貫三百三十六文爲法，實如法而一，得元借錢數。合問。}{Method: Set out the total repayment as the dividend. Lay out 9 months 6 fen, {\zhsmall The 6 fen comes from dividing 18 days by 30 days.} and multiply by 35 wen. Add the result to a principal of 1 guan to get 1 guan 336 wen in all as the divisor. Divide the dividend by it to get the amount originally borrowed. This agrees with the question.}
\Unit{qimeng-007.5}{7.5}{今有人借銀九十兩，月利二兩，只云今共還四千三百五十六兩，經三箇月一十二日。問：本利幾何？\Gap 答曰：\Gap 本銀四千五十兩，\Gap 利銀三百六兩。}{Suppose there is someone who borrows silver at a monthly interest of 2 liang for every 90 liang borrowed. All you are told is that 4,356 liang has now been paid back in all, after 3 months 12 days. Question: How much is principal and how much is interest? Answer: 4,050 liang of silver in principal and 306 liang of silver in interest.}
\UnitCont{術曰：置共還銀，以九十兩乘之，得三十九萬二千四十爲實，三箇月四分以二兩因之，得數加入九十兩，共得九十六兩八錢爲法，實如法而一，得本銀。反減共還銀數，餘卽利銀也。合問。}{Method: Set out the total silver repaid and multiply by 90 liang to get 392,040 as the dividend. Multiply 3 months 4 fen by 2 liang. Add the result to 90 liang to get 96 liang 8 qian in all as the divisor. Divide the dividend by it to get the principal. Subtract that in turn from the total silver repaid. What is left is the interest. This agrees with the question.}
\Unit{qimeng-007.6}{7.6}{今有官倉共收粮一千八百一十一碩三㪷一升四勺，每㪷帶耗七合五勺六抄。問：正粮幾何？\Gap 答曰：一千六百八十四碩。}{Suppose there is a government granary that takes in 1,811 dan 3 dou 1 sheng 4 shao of grain in all. Each dou of tax grain comes with 7 ge 5 shao 6 chao as an allowance for loss. Question: How much is the tax grain itself? Answer: 1,684 dan.}
\UnitCont{術曰：列共收粮爲實，併正耗粮，得一㪷七合五勺六抄爲法，實如法而一。合問。}{Method: Lay out the total grain received as the dividend. Add together the tax grain and the allowance for loss to get 1 dou 7 ge 5 shao 6 chao as the divisor. Divide the dividend by it. This agrees with the question.}
\Unit{qimeng-007.7}{7.7}{今有稅務，法則三十貫納稅一貫。客持絲六百四十斤，斤價三貫二百五十二文。問：納稅錢幾何？\Gap 答曰：六十九貫三百七十六文。}{Suppose there is a tax office where the rule is to pay 1 guan in tax for every 30 guan. A merchant brings 640 jin of silk thread worth 3 guan 252 wen per jin. Question: How much tax must the merchant pay? Answer: 69 guan 376 wen.}
\UnitCont{術曰：列絲數，以斤價乘之，得二千八十一貫二百八十文，又以一貫乘之爲實，以三十貫爲法，實如法而一。{\zhsmall 而今有之。}合問。}{Method: Lay out the amount of silk thread and multiply by the price per jin to get 2,081 guan 280 wen. Multiply that by 1 guan to get the dividend. Take 30 guan as the divisor and divide the dividend by it. {\zhsmall It is still done today.} This agrees with the question.}
\Unit{qimeng-007.8}{7.8}{今有客持香七百八十四斤，舶司稅之，八而取一。今稅一百斤，却貼與客錢一貫七百三十文。問：斤價幾何？\Gap 答曰：八百六十五文。}{Suppose there is a merchant who brings 784 jin of aromatics. The shipping office taxes the goods, taking 1 part in 8. This time it takes 100 jin and pays the merchant back 1 guan 730 wen. Question: What is the price per jin? Answer: 865 wen.}
\UnitCont{術曰：列客持香數，以八而一，得九十八斤，{\zhsmall 乃合稅之香數。}以減一百斤，餘二斤爲法，列貼與客錢爲實，實如法而一，得斤價也。合問。}{Method: Lay out the amount of aromatics the merchant brings and divide by 8 to get 98 jin. {\zhsmall This is the amount of aromatics due in tax.} Subtract that from 100 jin and use the remaining 2 jin as the divisor. Lay out the money paid back to the merchant as the dividend and divide the dividend by the divisor to get the price per jin. This agrees with the question.}
\Unit{qimeng-007.9}{7.9}{今有客持珍珠三千七百六十顆，舶司稅之，四十分取三。今稅訖三百顆，貼與客錢一十貫三百五十文，欲買一百五十顆。問：與錢幾何？\Gap 答曰：八十六貫二百五十文。}{Suppose there is a merchant who brings 3,760 pearls. The shipping office taxes them, taking 3 parts in 40. It has now taken 300 pearls in tax and paid the merchant back 10 guan 350 wen. You want to buy 150 pearls. Question: How much do you pay? Answer: 86 guan 250 wen.}
\UnitCont{術曰：列客持珠數，三之，四十而一，得二百八十二顆，{\zhsmall 乃合稅之珠數。}以減三百顆，餘一十八爲法，列一百五十顆，以貼與客錢乘之爲實，實如法而一，卽得。合問。}{Method: Lay out the number of pearls the merchant brings. Multiply by 3 and divide by 40 to get 282 pearls. {\zhsmall This is the number of pearls due in tax.} Subtract that from 300 pearls and use the remaining 18 as the divisor. Lay out 150 pearls and multiply by the money paid back to the merchant to get the dividend. Divide the dividend by the divisor and you have the answer. This agrees with the question.}
\Unit{qimeng-007.10}{7.10}{今有客持胡椒，兩務稅之，先稅十分取一，次稅三十分取一，今共稅訖三十五斤一兩六錢。問：客元持椒幾何？\Gap 答曰：二百七十斤。}{Suppose there is a merchant carrying pepper. The pepper is taxed at 2 offices: the first takes \(\tfrac{1}{10}\), and the second then takes \(\tfrac{1}{30}\). In all, they have taken 35 jin 1 liang 6 qian in tax. Question: How much pepper did the merchant have to begin with? Answer: 270 jin.}
\UnitCont{術曰：列共稅訖椒數通兩，內子，得五百六十一兩六錢，十之爲實，以一兩三錢爲法，實如法而一，{\zhsmall 爲法之數，以十兩爲率，兩次官合稅一兩三錢，故爲法也。}以斤率十六約之。{\zhsmall 今市舶司有之。}合問。}{Method: Lay out the total pepper taken in tax. Convert the jin to liang and add in the liang and qian to get 561 liang 6 qian. Multiply by 10 for the dividend. Take 1 liang 3 qian as the divisor and divide the dividend by it. {\zhsmall To get the divisor, take 10 liang as the standard. The officials take 1 liang 3 qian in the 2 rounds of tax together, so that is the divisor.} Divide by the jin rate of 16. {\zhsmall The shipping office does this nowadays.} This agrees with the question.}
\Unit{qimeng-007.11}{7.11}{今有客持降眞，兩務稅之，先稅三十分取一，次稅五十分取三，餘有三千斤。問：客元持降眞幾何？\Gap 答曰：三千三百一斤{\zhsmall 一千三百六十三分斤之七百三十七。}}{Suppose there is a merchant carrying lakawood. The wood is taxed at 2 offices: first \(\tfrac{1}{30}\) is taken, then \(\tfrac{3}{50}\), leaving 3,000 jin. Question: How much lakawood did the merchant have to begin with? Answer: 3,301 jin {\zhsmall and \(\tfrac{737}{1{,}363}\) of a jin.}}
\UnitCont{術曰：置三千斤，以所稅者三十乘之，又以五十乘之，得四百五十萬爲實，以不稅者二十九、四十七相乘，得一千三百六十三爲法，實如法而一，不滿法者，命分。合問。}{Method: Set out the 3,000 jin. Multiply by the tax denominators, first by 30 and then by 50, to get 4,500,000 for the dividend. Multiply the untaxed parts, 29 and 47, to get 1,363 for the divisor. Divide the dividend by the divisor. Give what falls short of the divisor as a fraction. This agrees with the question.}
\Chapter{13}{折變互差門{\zhsmall 十五問}}{Gate 8. Conversion at Unlike Rates}{Gate 8. Conversion at Unlike Rates}{Gate 8. Conversion at Unlike Rates}
\UnitMark{qimeng-G.8}{G.8}
\Unit{qimeng-008.1}{8.1}{今有香油三兩，折菜油四兩，只云香油斤價四百文，却有菜油八十四斤一十二兩。問：直錢幾何？\Gap 答曰：二十五貫四百二十五文。}{Suppose there is an exchange rate of 3 liang of sesame oil for 4 liang of rapeseed oil. All you are told is that sesame oil costs 400 wen per jin. Now you have 84 jin 12 liang of rapeseed oil. Question: What is it worth? Answer: 25 guan 425 wen.}
\UnitCont{術曰：列香油斤價，以三兩因之，十六而一，得七十五文，{\zhsmall 乃香油三兩折菜油四兩之價。}列菜油通兩，內子，得一千三百五十六兩，以七十五文乘之爲實，以四兩爲法除之。合問。}{Method: Lay out the price of a jin of sesame oil. Multiply by 3 liang and divide by 16 to get 75 wen. {\zhsmall That is the price of the 3 liang of sesame oil that exchange for 4 liang of rapeseed oil.} Lay out the rapeseed oil, convert it to liang, and add in the extra liang to get 1,356 liang. Multiply by 75 wen for the dividend. Use 4 liang as the divisor and divide. This agrees with the question.}
\Unit{qimeng-008.2}{8.2}{今有人欠錢一萬一千二百五十貫，欲還錢、銀適等，其銀每兩折錢五貫文。問：各還幾何？\Gap 答曰：\Gap 錢一千八百七十五貫，\Gap 銀一千八百七十五兩。}{Suppose there is someone who owes 11,250 guan and wants to pay it back with as many guan in cash as liang in silver. Each liang of silver counts as 5 guan in cash. Question: How much should be paid in each? Answer: 1,875 guan in cash and 1,875 liang in silver.}
\UnitCont{術曰：列欠錢數，五之，得五萬六千二百五十貫爲實，以三十爲法，實如法而一。合問。}{Method: Lay out the amount owed and multiply by 5 to get 56,250 guan for the dividend. Take 30 as the divisor and divide the dividend by it. This agrees with the question.}
\UnitCont{又術曰：列欠錢數爲實，以六除之，卽得錢、銀適等也。{\zhsmall 而今有之，中統、至元是也。}}{Another method: Lay out the amount owed as the dividend and divide by 6. That gives equal numbers for the cash and the silver. {\zhsmall We have this nowadays with Zhongtong and Zhiyuan notes.}}
\Unit{qimeng-008.3}{8.3}{今有人欠錢一千九百五十八貫，欲還二分銀、一分錢，其銀每兩折錢五貫。問：各還幾何？\Gap 答曰：\Gap 錢一百七十八貫，\Gap 銀三百五十六兩。}{Suppose there is someone who owes 1,958 guan and wants to pay it back in the ratio of 2 liang of silver to 1 guan in cash. Each liang of silver counts as 5 guan. Question: How much should be paid in each? Answer: 178 guan in cash and 356 liang in silver.}
\UnitCont{術曰：列欠錢數，五之，得九千七百九十貫爲實，以五十五爲法，實如法而一，得錢數，倍之爲銀數也。合問。}{Method: Lay out the amount owed and multiply by 5 to get 9,790 guan for the dividend. Take 55 as the divisor and divide the dividend by it to get the amount of cash. Double that to get the amount of silver. This agrees with the question.}
\UnitCont{又術：列欠錢爲實，身外減一，得錢也。{\zhsmall 倍之爲銀。}}{Another method: Lay out the amount owed as the dividend. Take away 1 outside the body to get the cash. {\zhsmall Double it for the silver.}}
\Unit{qimeng-008.4}{8.4}{今有錢七十三貫五百八十四文，欲買油、麵、粉三色適等，油斤價三百四十八文，麵斤價一百二十四文，粉斤價一百一十二文。問：各等重幾何？\Gap 答曰：各一百二十六斤。}{Suppose there is 73 guan 584 wen to spend on equal weights of 3 goods: oil, flour, and starch. Oil costs 348 wen per jin, flour 124 wen per jin, and starch 112 wen per jin. Question: What is the weight of each? Answer: 126 jin each.}
\UnitCont{術曰：列錢數爲實，併三色斤價，得五百八十四文爲法，實如法而一，得等重也。合問。}{Method: Lay out the money as the dividend. Add the prices per jin of the 3 goods to get 584 wen for the divisor. Divide the dividend by the divisor to get the common weight. This agrees with the question.}
\Unit{qimeng-008.5}{8.5}{今有錢七千四百九十一貫八百九十文，欲買綾、羅、絹，綾匹價一十二貫七百六十文，羅匹價九貫八百九十四文，絹匹價七百六十六文，須要綾一、羅二、絹三買之。問：三色各幾何？\Gap 答曰：\Gap 綾二百一十五匹，\Gap 羅四百三十匹，\Gap 絹六百四十五匹。}{Suppose there is 7,491 guan 890 wen to spend on twill, gauze, and plain silk. A pi of twill costs 12 guan 760 wen, a pi of gauze 9 guan 894 wen, and a pi of plain silk 766 wen. You must buy them in the ratio of 1 pi of twill to 2 pi of gauze to 3 pi of plain silk. Question: How much of each of the 3 goods? Answer: 215 pi of twill, 430 pi of gauze, and 645 pi of plain silk.}
\UnitCont{術曰：列錢數爲實，二之羅價，三之絹價，加入綾價，共併得三十四貫八百四十六文爲法，實如法而一，得綾。副置，上位倍之爲羅，下位三之爲絹。合問。}{Method: Lay out the money as the dividend. Double the price of gauze, triple the price of plain silk, and add in the price of twill. The total, 34 guan 846 wen, is the divisor. Divide the dividend by the divisor to get the amount of twill. Set it out twice. Double it in the upper place to get the gauze, and triple it in the lower place to get the plain silk. This agrees with the question.}
\Unit{qimeng-008.6}{8.6}{今有羅一十匹二丈六尺，欲染大紅，只云內出羅四尺五寸換花，染得一丈五尺五寸。問：出羅、染羅各幾何？{\zhsmall 匹法三十二尺。}\Gap 答曰：\Gap 染羅八匹一丈二尺一寸半，\Gap 出羅二匹一丈三尺八寸半。}{Suppose there is 10 pi 2 zhang 6 chi of gauze that you want dyed bright red. All you are told is that for every 4 chi 5 cun you give up out of the gauze in exchange for dye flowers, you get 1 zhang 5 chi 5 cun dyed. Question: How much gauze do you give up and how much do you get dyed? {\zhsmall A pi is 32 chi.} Answer: 8 pi 1 zhang 2 chi \(1\tfrac{1}{2}\) cun dyed; 2 pi 1 zhang 3 chi \(8\tfrac{1}{2}\) cun given up.}
\UnitCont{術曰：置今有羅通尺，內子，得三百四十六尺，以一丈五尺五寸乘之，得五千三百六十三尺爲實，併出、染羅，得二十尺爲法，實如法而一，得染羅，以減三百四十六尺，餘卽出羅。各以匹法約之。合問。}{Method: Set out the gauze, convert it to chi, and add in the rest to get 346 chi. Multiply by 1 zhang 5 chi 5 cun to get 5,363 chi for the dividend. Add the gauze given up and the gauze dyed to get 20 chi for the divisor. Divide the dividend by the divisor to get the gauze dyed. Subtract it from 346 chi. The remainder is the gauze given up. Divide each amount by the length of a pi. This agrees with the question.}
\Unit{qimeng-008.7}{8.7}{今有客糴米六百五十三碩，㪷價一百二十八文，雇車裝載，每㪷脚錢三十二文，止於米內依元價折還。問：各幾何？\Gap 答曰：\Gap 客米五百二十二碩四㪷，\Gap 脚米一百三十碩六㪷。}{Suppose there is a merchant who has bought 653 dan of rice at 128 wen per dou. He hires carts to haul it. Carriage costs 32 wen per dou, and he pays it entirely out of the rice at the original price. Question: How much rice goes to each? Answer: 522 dan 4 dou for the merchant; 130 dan 6 dou for carriage.}
\UnitCont{術曰：列米數於上，以㪷價乘之，得八百三十五貫八百四十文爲實，併㪷價、脚錢，共得一百六十文爲法，實如法而一，得客米。反減共米，餘卽脚米也。合問。}{Method: Lay out the quantity of rice in the upper place. Multiply by the price per dou to get 835 guan 840 wen for the dividend. Add the price per dou and the carriage charge to get 160 wen for the divisor. Divide the dividend by the divisor to get the merchant's rice. Subtract it in turn from the total rice. The remainder is the rice for carriage. This agrees with the question.}
\Unit{qimeng-008.8}{8.8}{今有人欲納粟八百八十九碩四㪷七升半，只云每粟一㪷準米六升，菉豆八升折粟一㪷，本粟一㪷止納一㪷，須令三色適等納之。問：各停納幾何？\Gap 答曰：各二百二十七碩一㪷。}{Suppose there is someone who wants to pay in 889 dan 4 dou \(7\tfrac{1}{2}\) sheng of millet. All you are told is that 6 sheng of rice count as 1 dou of millet, that 8 sheng of mung beans can be paid in place of 1 dou of millet, and that 1 dou of millet itself counts as just 1 dou. The 3 grains are to be paid in equal quantities. Question: How much of each is to be paid in? Answer: 227 dan 1 dou of each.}
\UnitCont{術曰：列共粟，以米六升乘之，得五千三百三十六㪷八升五合爲實，以二㪷三升五合爲法，實如法而一。{\zhsmall 爲法數者，各以六升爲率，米折粟一㪷，豆折粟七升五合，本粟六升，三位併之，共得二㪷三升半，爲法也。}合問。}{Method: Lay out the total millet and multiply by 6 sheng of rice to get 5,336 dou 8 sheng 5 ge for the dividend. Take 2 dou 3 sheng 5 ge as the divisor and divide the dividend by it. {\zhsmall To get the divisor, take 6 sheng as the standard for each grain. The rice counts as 1 dou of millet, the beans as 7 sheng 5 ge of millet, and millet itself as 6 sheng. Add the 3 entries to get 2 dou \(3\tfrac{1}{2}\) sheng for the divisor.} This agrees with the question.}
\Unit{qimeng-008.9}{8.9}{今有足色金五十兩，欲爲八分金。問：入銀幾何？\Gap 答曰：一十二兩五錢。}{Suppose there is 50 liang of gold of full color, and you want to make it into gold of 8 parts. Question: How much silver do you add? Answer: 12 liang 5 qian.}
\UnitCont{術曰：列金數爲實，以八分爲法而一，得六十二兩五錢，內減五十兩，餘卽入銀。合問。}{Method: Lay out the amount of gold as the dividend. Divide by 8 parts in 10 to get 62 liang 5 qian. Subtract the 50 liang. The remainder is the silver to add. This agrees with the question.}
\Unit{qimeng-008.10}{8.10}{今有銀一十二兩五錢，足色金五十兩，併而同煉。問：爲顔色分數幾何？\Gap 答曰：八分色。}{Suppose there is 12 liang 5 qian of silver and 50 liang of gold of full color, and you melt them together. Question: How many parts fine is the result? Answer: 8 parts fine.}
\UnitCont{術曰：列金五十兩爲實，併金、銀，得六十二兩五錢爲法，實如法而一。合問。}{Method: Lay out the 50 liang of gold as the dividend. Add the gold and silver to get 62 liang 5 qian for the divisor. Divide the dividend by the divisor. This agrees with the question.}
\Unit{qimeng-008.11}{8.11}{今有絲六十二斤半，換金一十兩，內八分半金五兩，七分半金五兩。問：二色金每兩直絲幾何？\Gap 答曰：\Gap 八分半直六斤{\zhsmall 一十兩二錢五分。}\Gap 七分半直五斤{\zhsmall 一十三兩七錢五分。}}{Suppose there is \(62\tfrac{1}{2}\) jin of silk thread to exchange for 10 liang of gold, of which 5 liang is gold of \(8\tfrac{1}{2}\) parts and 5 liang is gold of \(7\tfrac{1}{2}\) parts. Question: How much silk thread is each kind of gold worth per liang? Answer: The gold of \(8\tfrac{1}{2}\) parts is worth 6 jin {\zhsmall 10 liang 2 qian 5 fen.} The gold of \(7\tfrac{1}{2}\) parts is worth 5 jin {\zhsmall 13 liang 7 qian 5 fen.}}
\UnitCont{術曰：置絲通兩爲實，列五兩，以八分半乘之，又列五兩，以七分半乘之，得數併之，得八兩，{\zhsmall 乃是十分金數。}爲法，實如法而一，得一百二十五兩。{\zhsmall 乃一兩金之絲數也。}副置，上以八分半乘之，下以七分半乘之，又各以斤率約之。合問。}{Method: Set out the silk thread and convert it to liang for the dividend. Lay out 5 liang and multiply by \(8\tfrac{1}{2}\) parts in 10. Lay out another 5 liang and multiply by \(7\tfrac{1}{2}\) parts in 10. Add the results to get 8 liang {\zhsmall This is the amount of gold of the full 10 parts.} for the divisor. Divide the dividend by the divisor to get 125 liang. {\zhsmall This is the amount of silk thread for 1 liang of gold.} Set this out twice. Multiply the upper entry by \(8\tfrac{1}{2}\) parts in 10 and the lower entry by \(7\tfrac{1}{2}\) parts in 10. Then divide each by the jin rate. This agrees with the question.}
\Unit{qimeng-008.12}{8.12}{今有粟一十九碩六㪷八合，欲爲糙、細二米，糙米八升用粟一㪷，細米五升一合二勺用粟一㪷，須令糙米倍之細米之數。問：各幾何？\Gap 答曰：\Gap 細米四碩四㪷三合二勺，\Gap 糙米八碩八㪷六合四勺。}{Suppose there is 19 dan 6 dou 8 ge of millet, and you want to turn it into brown rice and fine rice. It takes 1 dou of millet to get 8 sheng of brown rice, and 1 dou to get 5 sheng 1 ge 2 shao of fine rice. You want twice as much brown rice as fine rice. Question: How much of each? Answer: 4 dan 4 dou 3 ge 2 shao of fine rice and 8 dan 8 dou 6 ge 4 shao of brown rice.}
\UnitCont{術曰：列粟數，以五升一合二勺乘之，得一百㪷三升九合二勺九抄六撮爲實，以二㪷二升八合爲法，實如法而一，{\zhsmall 爲法之數，各以五升一合二勺爲率，細米一停，折粟一㪷，糙米二停，折粟一㪷二升八合，二位併之，共得二㪷二升八合，故爲法也。}得細米數，倍之爲糙米。合問。}{Method: Lay out the millet and multiply by 5 sheng 1 ge 2 shao to get 100 dou 3 sheng 9 ge 2 shao 9 chao 6 cuo for the dividend. Take 2 dou 2 sheng 8 ge as the divisor and divide the dividend by it. {\zhsmall To get the divisor, take 5 sheng 1 ge 2 shao as the standard for each. For 1 share of fine rice, count 1 dou of millet; for 2 shares of brown rice, count 1 dou 2 sheng 8 ge of millet. Add the 2 entries to get 2 dou 2 sheng 8 ge, which is the divisor.} This gives the amount of fine rice. Double it for the brown rice. This agrees with the question.}
\Unit{qimeng-008.13}{8.13}{今有鹽五千七百引，欲令大船一停、小船二停載之，只云大船三隻載五百引，小船四隻載三百引。問：各幾何？\Gap 答曰：\Gap 大船一十八隻，\Gap 小船三十六隻。}{Suppose there is 5,700 yin of salt to carry, and you want to use 2 small boats for every large boat. All you are told is that 3 large boats carry 500 yin and 4 small boats carry 300 yin. Question: How many boats of each kind? Answer: 18 large boats and 36 small boats.}
\UnitCont{術曰：列三隻、四隻於左行，五百、三百於右行，母互乘子，{\zhsmall 右上得二千，石下倍之得一千八百。}二位併之，得三千八百爲法，左行分母相乘，得一十二，以乘五千七百引，得六萬八千四百爲實，實如法而一，得大船，倍之卽小船。合問。}{Method: Lay out 3 boats and 4 boats in the left column, and 500 and 300 in the right column. Cross-multiply the numerators by the denominators. {\zhsmall The upper right gives 2,000. Double what is below the stone [this edition: read 右 for \mbox{石:} at the lower right; see M.5] to get 1,800.} Add the 2 entries to get 3,800 for the divisor. Multiply the denominators in the left column to get 12. Multiply the 5,700 yin by this to get 68,400 for the dividend. Divide the dividend by the divisor to get the number of large boats. Double it to get the number of small boats. This agrees with the question.}
\Unit{qimeng-008.14}{8.14}{今有馬軍七人，給腿裙絹二匹二丈，步軍六人，給胖襖絹四匹三丈二尺。今共有絹六千六百二十二匹四尺，欲給馬、步軍人適等。問：各幾何？{\zhsmall 匹法三十八尺。}\Gap 答曰：各五千六百七十人。}{Suppose there is an allotment of plain silk: 7 horsemen get 2 pi 2 zhang for leg skirts, and 6 foot soldiers get 4 pi 3 zhang 2 chi for padded jackets. There is now a total of 6,622 pi 4 chi of plain silk to give out to equal numbers of horsemen and foot soldiers. Question: How many of each? {\zhsmall A pi is 38 chi.} Answer: 5,670 of each.}
\UnitCont{術曰：先列七人於左上，六人於左下，又列九十六尺於右上，一百八十四尺於右下，以左行互乘右行，右上得五百七十六，右下得一千二百八十八，二位相併，得一千八百六十四爲法，左行分母相乘，得齊四十二。{\zhsmall 乃是馬軍四十二人得腿裙絹五百七十六尺，步軍四十二人得胖襖絹一千二百八十八尺。}列絹六千六百二十二匹，以三十八乘之，得數搭入四尺，共得二十五萬一千六百四十尺，以分母四十二乘之，得一千五十六萬八千八百八十爲實，以一千八百六十四爲法，實如法而一，各得五千六百七十人。合問。}{Method: First lay out 7 men at the upper left and 6 men at the lower left. Lay out 96 chi at the upper right and 184 chi at the lower right. Use the left column to cross-multiply the right column. This gives 576 at the upper right and 1,288 at the lower right. Add the 2 entries to get 1,864 for the divisor. Multiply the denominators in the left column together to get 42, which brings them into step. {\zhsmall This means that 42 horsemen get 576 chi of plain silk for leg skirts and 42 foot soldiers get 1,288 chi of plain silk for padded jackets.} Lay out the 6,622 pi of plain silk. Multiply by 38 and add in the 4 chi to get a total of 251,640 chi. Multiply by the denominator, 42, to get 10,568,880 for the dividend. Take 1,864 as the divisor and divide the dividend by it. You get 5,670 men of each kind. This agrees with the question.}
\Unit{qimeng-008.15}{8.15}{今有粮一萬三千四百七十七碩一㪷三分㪷之一，欲給軍人，只云馬軍六人給粮五十三㪷，水軍七人給粮五十四㪷，步軍九人給粮五十五㪷，其馬軍如水軍中半，步軍多如馬軍太半。問：三色軍及各給粮幾何？\Gap 答曰：\Gap 馬軍三千一百六十四人{\zhsmall 粮二千七百九十四碩八㪷三分㪷之二。}\Gap 水軍六千三百二十八人{\zhsmall 粮四千八百八十一碩六㪷。}\Gap 步軍九千四百九十二人{\zhsmall 粮五千八百碩六㪷三分㪷之二。}}{Suppose there is 13,477 dan \(1\tfrac{1}{3}\) dou of grain to issue to the troops. All you are told is that 6 horsemen get 53 dou of grain, 7 sailors get 54 dou, and 9 foot soldiers get 55 dou. There are half as many horsemen as sailors, and the foot soldiers outnumber the horsemen by the greater half. Question: How many men are there in each of the 3 kinds of troops, and how much grain does each kind get? Answer: 3,164 horsemen {\zhsmall 2,794 dan \(8\tfrac{2}{3}\) dou of grain.} 6,328 sailors {\zhsmall 4,881 dan 6 dou of grain.} 9,492 foot soldiers {\zhsmall 5,800 dan \(6\tfrac{2}{3}\) dou of grain.}}
\UnitCont{術曰：列六人、七人、九人於左行，五十三㪷、五十四㪷、五十五㪷於右行，左行互乘右行訖，左上得三千三百三十九，倍左中，得五千八百三十二，三因左下，得六千九百三十，共併，又三因之，得四萬八千三百三爲法，左行相乘，得三百七十八，列共粮，通分內子，以三百七十八乘之，得一億五千二百八十三萬六百九十二爲實，以四萬八千三百三爲法，實如法而一，得馬軍，倍之爲水軍，三之卽步軍也。求各粮者，列三色軍數，各以本色給粮乘之爲實，以各軍率除之。合問。}{Method: Lay out 6 men, 7 men, and 9 men in the left column, and 53 dou, 54 dou, and 55 dou in the right column. Use the left column to cross-multiply the right column. This gives 3,339 at the upper left. Double the middle left to get 5,832, and multiply the lower left by 3 to get 6,930 [this edition: read ``right'' for ``left'' in all three places; see M.6]. Add them all and multiply by 3 to get 48,303 for the divisor. Multiply the entries in the left column together to get 378. Lay out the total grain, convert it into parts, and add in the numerator. Multiply by 378 to get 152,830,692 for the dividend. Take 48,303 as the divisor and divide the dividend by it to get the number of horsemen. Double that to get the sailors, and triple it to get the foot soldiers. To find the grain for each kind, lay out the numbers of men of the 3 kinds. Multiply each by the grain allotment for that kind to get a dividend, and divide by the corresponding number of men for that allotment. This agrees with the question.}
\UnitEnd{qimeng-V.1}{V.1}{新編筭學啓蒙卷上}{Newly Compiled Introduction to Mathematical Studies, Upper Volume}
\Volume{2}{新編筭學啓蒙卷中\quad {\VolBy 松\Gap 庭\Gap 朱\Gap {\zhsmall 世傑}\Gap 編撰}}{Newly Compiled Introduction to Mathematical Studies, Middle Volume\quad {\VolBy Compiled and written by Zhu Songting {\zhsmall Shijie}}}{Volume 2}
\Chapter{14}{田畒形段門{\zhsmall 十六問}}{Gate 9. Fields, Their Shapes and Pieces}{Gate 9. Fields, Their Shapes and Pieces}{Gate 9. Fields, Their Shapes and Pieces}
\UnitMark{qimeng-G.9}{G.9}
\Unit{qimeng-009.1}{9.1}{今有方田一段，自方九十六步。問：爲田幾何？\Gap 答曰：三十八畒四分。}{Suppose there is a square field, 96 bu on a side. Question: What is its area? Answer: 38 mu 4 fen.}
\UnitCont{術曰：列九十六步，自乘，得九千二百一十六步，爲田積也，以畒法二百四十步除之。合問。}{Method: Lay out 96 bu and multiply it by itself to get an area of 9,216 square bu. Divide by the mu divisor, 240 square bu. This agrees with the question.}
\Unit{qimeng-009.2}{9.2}{今有直田一段，長四十九步，闊二十四步。問：爲田幾何？\Gap 答曰：四畒九分。}{Suppose there is a rectangular field, 49 bu long and 24 bu wide. Question: What is its area? Answer: 4 mu 9 fen.}
\UnitCont{術曰：列長四十九步，以闊二十四步乘之，得一千一百七十六步，爲田積也，以畒法二百四十步除之。合問。}{Method: Lay out the length, 49 bu, and multiply by the width, 24 bu, to get an area of 1,176 square bu. Divide by the mu divisor, 240 square bu. This agrees with the question.}
\Unit{qimeng-009.3}{9.3}{今有勾股田一段，勾三十六步，{\zhsmall 卽闊。}股六十二步。{\zhsmall 卽長。}問：爲田幾何？\Gap 答曰：四畒六分五厘。}{Suppose there is a base-and-altitude field. The base is 36 bu, {\zhsmall That is the width.} and the altitude is 62 bu. {\zhsmall That is the length.} Question: What is its area? Answer: 4 mu 6 fen 5 li.}
\Diagram{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round,every node/.style={inner sep=0pt,outer sep=0pt,font=\fontsize{9}{9}\selectfont}]
\draw[line width=.8pt] (0,0) -- (62,0) -- (62,36) -- cycle;
\node at (57.5,17) {勾};
\node[rotate=-90] at (33,3.6) {股};
\node[rotate=30.1414] at (27,11.4) {弦};
\end{tikzpicture}}{The base-and-altitude field: 勾 base, 股 altitude, 弦 hypotenuse.}
\UnitCont{術曰：列股六十二步，以勾三十六步乘之，折半，得一千一百一十六步，爲田積也，以畒法而一。合問。}{Method: Lay out the altitude, 62 bu, multiply by the base, 36 bu, and halve the result to get an area of 1,116 square bu. Divide by the mu divisor. This agrees with the question.}
\Unit{qimeng-009.4}{9.4}{今有梯田一段，東闊四十六步，西闊八十六步，長一百二十五步。問：爲田幾何？\Gap 答曰：三十四畒三分七厘半。}{Suppose there is a ladder field, 46 bu wide at the east end, 86 bu wide at the west end, and 125 bu long. Question: What is its area? Answer: 34 mu 3 fen \(7\tfrac{1}{2}\) li.}
\Diagram{\begin{tikzpicture}[x=0.62mm,y=0.62mm,line cap=round,line join=round,every node/.style={inner sep=0pt,outer sep=0pt,font=\fontsize{9}{9}\selectfont}]
\draw[line width=.8pt] (0,20) -- (125,0) -- (125,86) -- (0,66) -- cycle;
\end{tikzpicture}}{The ladder field.}
\UnitCont{術曰：列東闊，併入西闊，半之，得六十六步爲停闊，以長步乘之，得八千二百五十，爲田積步，以畒法而一。合問。}{Method: Lay out the east width and add the west width. Halve the sum to get 66 bu for the level width. Multiply by the length in bu to get 8,250 square bu for the area. Divide by the mu divisor. This agrees with the question.}
\Unit{qimeng-009.5}{9.5}{今有圭田一段，長九十三步，闊三十四步。問：爲田幾何？\Gap 答曰：六畒五分八厘七毫半。}{Suppose there is a jade-tablet field, 93 bu long and 34 bu wide. Question: What is its area? Answer: 6 mu 5 fen 8 li \(7\tfrac{1}{2}\) hao.}
\Diagram{\begin{tikzpicture}[x=0.8mm,y=0.8mm,line cap=round,line join=round,every node/.style={inner sep=0pt,outer sep=0pt,font=\fontsize{9}{9}\selectfont}]
\draw[line width=.8pt] (0,0) -- (0,34) -- (93,17) -- cycle;
\end{tikzpicture}}{The jade-tablet field.}
\UnitCont{術曰：列長九十三步，以闊三十四步乘之，折半，得一千五百八十一，爲田積步，以畒法而一。合問。}{Method: Lay out the length, 93 bu. Multiply by the width, 34 bu, and halve the result to get 1,581 square bu for the area. Divide by the mu divisor. This agrees with the question.}
\Unit{qimeng-009.6}{9.6}{今有圓田一段，周八十四步，徑二十八步。問：爲田幾何？\Gap 答曰：二畒四分五厘。}{Suppose there is a round field with a circumference of 84 bu and a diameter of 28 bu. Question: What is its area? Answer: 2 mu 4 fen 5 li.}
\UnitCont{術曰：列周八十四步，以徑二十八步乘之，得二千三百五十二，以四而一，得五百八十八，爲田積步，以畒法而一。合問。}{Method: Lay out the circumference, 84 bu. Multiply by the diameter, 28 bu, to get 2,352. Divide by 4 to get 588 square bu for the area. Divide by the mu divisor. This agrees with the question.}
\Unit{qimeng-009.7}{9.7}{今有圓田一段，不記周步，只云徑一十六步。問：爲田幾何？\Gap 答曰：八分。}{Suppose there is a round field whose circumference was not recorded. All you are told is that its diameter is 16 bu. Question: What is its area? Answer: 8 fen.}
\UnitCont{術曰：列徑一十六步，自乘，得二百五十六，三之，四而一，得一百九十二，爲田積步，以畒法除之。合問。}{Method: Lay out the diameter, 16 bu, and multiply it by itself to get 256. Triple that and divide by 4 to get 192 square bu for the area. Divide by the mu divisor. This agrees with the question.}
\Unit{qimeng-009.8}{9.8}{今有圓田一段，不記徑步，只云周五十四步。問：爲田幾何？\Gap 答曰：一畒一厘二毫半。}{Suppose there is a round field whose diameter was not recorded. All you are told is that its circumference is 54 bu. Question: What is its area? Answer: 1 mu 1 li \(2\tfrac{1}{2}\) hao.}
\UnitCont{術曰：列周五十四步，自乘，得二千九百一十六，以十二而一，得二百四十三步，爲田積也，以畒法而一。合問。}{Method: Lay out the circumference, 54 bu, and multiply it by itself to get 2,916. Divide by 12 to get 243 square bu for the area. Divide by the mu divisor. This agrees with the question.}
\Unit{qimeng-009.9}{9.9}{今有𬏉田一段，下周六十四步，徑三十三步。問：爲田幾何？\Gap 答曰：二畒二分。}{Suppose there is a domed field with a circumference at the base of 64 bu and a diameter of 33 bu. Question: What is its area? Answer: 2 mu 2 fen.}
\UnitCont{術曰：列周六十四步，以徑三十三步乘之，得二千一百一十二，以四而一，得五百二十八，爲田積步，以畒法二百四十步除之。{\zhsmall 𬏉田、窊田同，圓田法一也。}合問。}{Method: Lay out the circumference, 64 bu, and multiply by the diameter, 33 bu, to get 2,112. Divide by 4 to get 528 square bu for the area. Divide by the mu divisor, 240 square bu. {\zhsmall Domed fields and hollow fields are alike: the rule is the same as for a round field.} This agrees with the question.}
\Unit{qimeng-009.10}{9.10}{今有弧田一段，矢闊一十四步，弦長二十八步。問：爲田幾何？\Gap 答曰：一畒二分二厘半。}{Suppose there is a bow field with an arrow of 14 bu and a string of 28 bu. Question: What is its area? Answer: 1 mu 2 fen \(2\tfrac{1}{2}\) li.}
\Diagram{\begin{tikzpicture}[x=1.9mm,y=1.9mm,line cap=round,line join=round,every node/.style={inner sep=0pt,outer sep=0pt,font=\fontsize{9}{9}\selectfont}]
\draw[line width=.8pt] (14,0) arc[start angle=0,end angle=180,radius=14] -- cycle;
\draw[line width=.3pt] (0,0) -- (0,14);
\node at (1.7,7) {矢};
\node at (1.7,-2) {弦};
\end{tikzpicture}}{The bow field: 矢 arrow, 弦 string. With these numbers it is exactly half a circle.}
\UnitCont{術曰：列弦長二十八步，加入矢濶一十四步，共得四十二步，以矢濶一十四步乘之，折半，得二百九十四步，爲田積也，以畒法二百四十步約之。合問。}{Method: Lay out the string length of 28 bu and add the arrow of 14 bu to get 42 bu. Multiply by the arrow of 14 bu and halve the result to get 294 square bu for the area. Divide by the mu divisor, 240 square bu. This agrees with the question.}
\Unit{qimeng-009.11}{9.11}{今有錢田一段，外周一百八步，內池方九步。問：爲田幾何？\Gap 答曰：三畒七分一厘二毫半。}{Suppose there is a coin field with an outer circumference of 108 bu and a square pond inside, 9 bu on a side. Question: What is the field's area? Answer: 3 mu 7 fen 1 li \(2\tfrac{1}{2}\) hao.}
\Diagram{\begin{tikzpicture}[x=1.35mm,y=1.35mm,line cap=round,line join=round,every node/.style={inner sep=0pt,outer sep=0pt,font=\fontsize{8.6}{8.6}\selectfont}]
\draw[line width=.8pt] (0,0) circle [radius=18];
\draw[line width=.8pt] (-4.5,-4.5) -- (4.5,-4.5) -- (4.5,4.5) -- (-4.5,4.5) -- cycle;
\node at (2,2) {池};
\node at (2,-2) {方};
\node at (-2,2) {九};
\node at (-2,-2) {步};
\node at (22,8) {周};
\node at (22,4) {一};
\node at (22,0) {百};
\node at (22,-4) {八};
\node at (22,-8) {步};
\end{tikzpicture}}{The coin field: 周一百八步 circumference 108 bu, 池方九步 side of the pool 9 bu.}
\UnitCont{術曰：列外周，自乘，得一萬一千六百六十四，以十二除之，得九百七十二步，寄位。又列池方九步，自乘，得八十一，以減寄位，餘八百九十一，爲田積步，以畒法二百四十步約之。合問。}{Method: Lay out the outer circumference and multiply it by itself to get 11,664. Divide by 12 to get 972 square bu and leave it in its place. Then lay out the 9 bu side of the pond and multiply it by itself to get 81. Subtract this from the number left in place. The remaining 891 square bu are the field's area. Divide by the mu divisor, 240 square bu. This agrees with the question.}
\Unit{qimeng-009.12}{9.12}{今有方田一段，自方八十四步，內有圓池，周一百四十四步。問：爲田幾何？\Gap 答曰：二十二畒二分。}{Suppose there is a square field, 84 bu on a side, with a round pond inside whose circumference is 144 bu. Question: What is the field's area? Answer: 22 mu 2 fen.}
\UnitCont{術曰：列八十四步，自乘，得七千五十六步，寄位。又列池周步，自乘，得二萬七百三十六，以十二而一，得一千七百二十八步，爲池積，以減寄位，餘五千三百二十八，爲田積步，以畒法除之。合問。}{Method: Lay out 84 bu and multiply it by itself to get 7,056 square bu. Leave it in its place. Then lay out the pond's circumference in bu and multiply it by itself to get 20,736. Divide by 12 to get 1,728 square bu for the pond's area. Subtract this from the number left in place, leaving 5,328 square bu for the field's area. Divide by the mu divisor. This agrees with the question.}
\Unit{qimeng-009.13}{9.13}{今有三斜田一段，大斜七十五步，中斜六十步，小斜四十五步，中股長三十六步。問：爲田幾何？\Gap 答曰：五畒六分二厘半。}{Suppose there is a field with three slanting sides. The long slant is 75 bu, the middle slant 60 bu, and the short slant 45 bu. The altitude inside is 36 bu. Question: What is its area? Answer: 5 mu 6 fen \(2\tfrac{1}{2}\) li.}
\Diagram{\begin{tikzpicture}[x=1.15mm,y=1.15mm,line cap=round,line join=round,every node/.style={inner sep=0pt,outer sep=0pt,font=\fontsize{9}{9}\selectfont}]
\draw[line width=.8pt] (0,0) -- (75,0) -- (48,36) -- cycle;
\draw[line width=.3pt] (48,36) -- (48,0);
\node at (45.2,17) {中};
\node at (45.2,12.8) {股};
\node[rotate=-53.1301] at (25.6,14.6) {中};
\node[rotate=-53.1301] at (22.24,12.08) {斜};
\node[rotate=36.8699] at (59.8,15.2) {小};
\node[rotate=36.8699] at (62.32,11.84) {斜};
\node[rotate=-90] at (28,3) {大};
\node[rotate=-90] at (23.8,3) {斜};
\node[rotate=90] at (17,-3.4) {四};
\node[rotate=90] at (21.2,-3.4) {十};
\node[rotate=90] at (25.4,-3.4) {八};
\node[rotate=90] at (29.6,-3.4) {步};
\node[rotate=90] at (55.2,-3.4) {二};
\node[rotate=90] at (59.4,-3.4) {十};
\node[rotate=90] at (63.6,-3.4) {七};
\node[rotate=90] at (67.8,-3.4) {步};
\end{tikzpicture}}{The field with three slanting sides: 大斜 long slant, 中斜 middle slant, 小斜 short slant, 中股 the altitude inside. It cuts the long slant into \mbox{四十八步,} 48 bu, and \mbox{二十七步,} 27 bu.}
\UnitCont{術曰：列大斜七十五步，以中股長三十六步乘之，得二千七百步，折半，得一千三百五十，爲田積步，以畒法而一。合問。}{Method: Lay out the long slant, 75 bu, and multiply by the altitude inside, 36 bu, to get 2,700 square bu. Halve that to get 1,350 square bu for the area. Divide by the mu divisor. This agrees with the question.}
\Unit{qimeng-009.14}{9.14}{今有梭田一段，中濶三十四步，長一百八十六步。問：爲田幾何？\Gap 答曰：一十三畒一分七厘半。}{Suppose there is a shuttle field, 34 bu wide at the middle and 186 bu long. Question: What is its area? Answer: 13 mu 1 fen \(7\tfrac{1}{2}\) li.}
\Diagram{\begin{tikzpicture}[x=0.55mm,y=0.55mm,line cap=round,line join=round,every node/.style={inner sep=0pt,outer sep=0pt,font=\fontsize{9}{9}\selectfont}]
\draw[line width=.8pt] (0,17) -- (93,0) -- (186,17) -- (93,34) -- cycle;
\draw[line width=.3pt] (93,0) -- (93,34);
\end{tikzpicture}}{The shuttle field with its middle width. In the print the line runs lengthwise; Luo Shilin remarks that it should go across, as here.}
\UnitCont{術曰：列中濶，折半，得一十七步，以長一百八十六步乘之，得三千一百六十二，爲田積步，以畒法而一。合問。}{Method: Lay out the middle width and halve it to get 17 bu. Multiply by the length, 186 bu, to get 3,162 square bu for the area. Divide by the mu divisor. This agrees with the question.}
\Unit{qimeng-009.15}{9.15}{今有方五斜七八角田一段，只云每面濶二十八步。問：爲田幾何？\Gap 答曰：一十六畒。}{Suppose there is an octagonal field of the side 5, slant 7 kind. All you are told is that each side measures 28 bu. Question: What is its area? Answer: 16 mu.}
\Diagram{\begin{tikzpicture}[x=0.95mm,y=0.95mm,line cap=round,line join=round,every node/.style={inner sep=0pt,outer sep=0pt,font=\fontsize{9}{9}\selectfont}]
\draw[line width=.8pt] (20,0) -- (48,0) -- (68,20) -- (68,48) -- (48,68) -- (20,68) -- (0,48) -- (0,20) -- cycle;
\draw[line width=.3pt] (20,0) -- (20,68);
\draw[line width=.3pt] (48,0) -- (48,68);
\draw[line width=.3pt] (0,20) -- (68,20);
\draw[line width=.3pt] (0,48) -- (68,48);
\end{tikzpicture}}{The field with eight corners. When a side of 28 bu is taken as the slant of a square, side 5 and slant 7 give 20 bu for the legs of the four corners.}
\UnitCont{術曰：副置濶二十八步，上位六之爲長，下位倍之爲廣，乃長廣相乘，得九千四百八步，{\zhsmall 乃是二箇四分半積。}以二箇四分半除之，得三千八百四十，爲田積步，以畒法二百四十步除之。合問。}{Method: Set out the width, 28 bu, twice. Multiply the upper entry by 6 for the length and double the lower entry for the breadth. Multiply the length by the breadth to get 9,408. {\zhsmall This is 2.45 times the area.} Divide by 2.45 to get 3,840 square bu for the area. Divide by the mu divisor, 240 square bu. This agrees with the question.}
\Unit{qimeng-009.16}{9.16}{今有環田一段，外周一百四十四步，內周五十四步，實徑一十五步。問：爲古、徽、宻率田各幾何？\Gap 答曰：\Gap 古法六畒一分八厘七毫半，\Gap 徽術五畒九分二步{\zhsmall 一百五十七分步之一百二十四。}\Gap 宻率五畒九分一步{\zhsmall 二十二分步之十一。}}{Suppose there is a ring field with an outer circumference of 144 bu, an inner circumference of 54 bu, and an actual width of 15 bu. Question: What is its area by the old method, Liu Hui's method, and the precise rate? Answer: By the old method, 6 mu 1 fen 8 li \(7\tfrac{1}{2}\) hao; by Liu Hui's method, 5 mu 9 fen 2 square bu {\zhsmall and \(\tfrac{124}{157}\) of a square bu.} By the precise rate, 5 mu 9 fen 1 square bu {\zhsmall and \(\tfrac{11}{22}\) of a square bu.}}
\Diagram{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round,every node/.style={inner sep=0pt,outer sep=0pt,font=\fontsize{9}{9}\selectfont}]
\draw[line width=.8pt] (0,0) circle [radius=24];
\draw[line width=.8pt] (0,0) circle [radius=9];
\node at (0,6) {不};
\node at (0,2) {食};
\node at (0,-2) {之};
\node at (0,-6) {地};
\end{tikzpicture}}{The ring field. In the middle: \mbox{不食之地,} land that yields no food.}
\UnitCont{古法曰：併內、外周，折半，得九十九步，以實徑一十五步乘之，得一千四百八十五，爲田積步，以畒法除之。合問。}{Old method: Add the inner and outer circumferences and halve the sum to get 99 bu. Multiply by the actual width of 15 bu to get 1,485 square bu for the area. Divide by the mu divisor. This agrees with the question.}
\UnitCont{徽術曰：內、外周相減，餘半之，得四十五步，又五十乘之，以一百五十七而一，得一十四步一百五十七分步之五十二，爲徽徑也。通分內子，得二千二百五十於上位。併內、外周而半之，得九十九，以乘上位，得二十二萬二千七百五十，以分母一百五十七而一，得一千四百一十八步一百五十七分步之一百二十四，爲田積也，以畒法除之。合問。}{Liu Hui's method: Subtract the inner circumference from the outer and halve the difference to get 45 bu. Multiply by 50 and divide by 157 to get \(14\tfrac{52}{157}\) bu for Liu Hui's width. Convert the whole number into parts and add in the numerator to get 2,250 in the upper place. Add the inner and outer circumferences and halve the sum to get 99. Multiply this by the number in the upper place to get 222,750. Divide by the denominator, 157, to get \(1{,}418\tfrac{124}{157}\) square bu for the area. Divide by the mu divisor. This agrees with the question.}
\UnitCont{宻率曰：內、外周相減，餘半之，得四十五步，七之，得三百一十五，以二十二而一，得一十四步二十二分步之七，爲宻徑也。通分內子，得三百一十五於上位。亦併內、外周而半之，得九十九，以乘上位，得三萬一千一百八十五，以二十二而一，得一千四百一十七步二十二分步之一十一，爲田積也，以畒法除之。合問。}{Precise rate: Subtract the inner circumference from the outer and halve the difference to get 45 bu. Multiply by 7 to get 315 and divide by 22 to get \(14\tfrac{7}{22}\) bu for the close-rate width. Convert the whole number into parts and add in the numerator to get 315 in the upper place. Again, add the inner and outer circumferences and halve the sum to get 99. Multiply this by the number in the upper place to get 31,185. Divide by 22 to get \(1{,}417\tfrac{11}{22}\) square bu for the area. Divide by the mu divisor. This agrees with the question.}
\Chapter{15}{倉囤積粟門{\zhsmall 九問}}{Gate 10. Grain Stored in Granaries and Bins}{Gate 10. Grain Stored in Granaries and Bins}{Gate 10. Grain Stored in Granaries and Bins}
\UnitMark{qimeng-G.10}{G.10}
\Unit{qimeng-010.1}{10.1}{今有倉一所，長三丈八尺，濶一丈二尺五寸，㴱一丈六尺四寸。問：粟幾何？\Gap 答曰：三千一百一十六斛。}{Suppose there is a granary 3 zhang 8 chi long, 1 zhang 2 chi 5 cun wide, and 1 zhang 6 chi 4 cun deep. Question: How much millet does it hold? Answer: 3,116 hu.}
\UnitCont{術曰：列長三丈八尺，以濶乘之，得四百七十五，又以㴱乘之，得七千七百九十，爲積尺也，以斛法二尺五寸約之。{\zhsmall 此依唐時斛法。以今斛考之有異，緣各朝代尺法不同，不可爲定法也。}合問。}{Method: Lay out the length, 3 zhang 8 chi. Multiply by the width to get 475, then by the depth to get 7,790 cubic chi for the volume. Divide by the hu divisor, 2 chi 5 cun. {\zhsmall This follows the hu divisor used in Tang times. If you check it against today's hu, it comes out differently. The standard for a chi varies from dynasty to dynasty, so this cannot be made a fixed rule.} This agrees with the question.}
\Unit{qimeng-010.2}{10.2}{今有平地聚粟，下周三丈六尺，高八尺六寸。問：粟幾何？\Gap 答曰：一百二十三斛八㪷四升。}{Suppose there is millet heaped on level ground, with a circumference at the base of 3 zhang 6 chi and a height of 8 chi 6 cun. Question: How much millet is there? Answer: 123 hu 8 dou 4 sheng.}
\UnitCont{術曰：列下周，自乘，得一千二百九十六尺，以高乘之，得一萬一千一百四十五尺六寸，以三十六除之，得三百九尺六寸，爲積也，以斛法約之。合問。}{Method: Lay out the circumference at the base and multiply it by itself to get 1,296 square chi. Multiply by the height to get 11,145 chi 6 cun. Divide by 36 to get 309 chi 6 cun for the volume. Divide by the hu divisor. This agrees with the question.}
\Unit{qimeng-010.3}{10.3}{今有倉一所，自方二丈四尺，㴱一丈。問：粟幾何？\Gap 答曰：二千三百四斛。}{Suppose there is a square granary, 2 zhang 4 chi on a side and 1 zhang deep. Question: How much millet does it hold? Answer: 2,304 hu.}
\UnitCont{術曰：列方尺，自乘，得五百七十六尺，又以㴱乘之，得五千七百六十尺，爲積也，以斛法約之。合問。}{Method: Lay out the side in chi and multiply it by itself to get 576 square chi. Multiply by the depth to get 5,760 cubic chi for the volume. Divide by the hu divisor. This agrees with the question.}
\Unit{qimeng-010.4}{10.4}{今有倚壁聚粟，下周一丈八尺，高八尺四寸。問：粟幾何？\Gap 答曰：六十斛四㪷八升。}{Suppose there is millet heaped against a wall, with a circumference at the base of 1 zhang 8 chi and a height of 8 chi 4 cun. Question: How much millet is there? Answer: 60 hu 4 dou 8 sheng.}
\UnitCont{術曰：列下周，自乘，得三百二十四尺，又以高乘之，得二千七百二十一尺六寸，以十八而一，得一百五十一尺二寸，爲積也，以斛法約之。合問。}{Method: Lay out the circumference at the base and multiply it by itself to get 324 square chi. Multiply by the height to get 2,721 chi 6 cun. Divide by 18 to get 151 chi 2 cun for the volume. Divide by the hu divisor. This agrees with the question.}
\Unit{qimeng-010.5}{10.5}{今有內角聚粟，下周九尺六寸，高六尺二寸。問：粟幾何？\Gap 答曰：二十五斛三㪷九升五合二勺。}{Suppose there is millet heaped in an inner corner, with a circumference at the base of 9 chi 6 cun and a height of 6 chi 2 cun. Question: How much millet is there? Answer: 25 hu 3 dou 9 sheng 5 ge 2 shao.}
\UnitCont{術曰：列下周，自乘，得九十二尺一寸六分，又以高乘之，得五百七十一尺三寸九分二厘，以九而一，得六十三尺四寸八分八厘，爲積也，以斛法約之。合問。}{Method: Lay out the circumference at the base and multiply it by itself to get 92 chi 1 cun 6 fen. Multiply by the height to get 571 chi 3 cun 9 fen 2 li. Divide by 9 to get 63 chi 4 cun 8 fen 8 li for the volume. Divide by the hu divisor. This agrees with the question.}
\Unit{qimeng-010.6}{10.6}{今有圓囤一所，周一丈九尺，高八尺七寸。問：粟幾何？\Gap 答曰：一百四斛六㪷九升。}{Suppose there is a round bin, 1 zhang 9 chi in circumference and 8 chi 7 cun high. Question: How much millet does it hold? Answer: 104 hu 6 dou 9 sheng.}
\UnitCont{術曰：列周，自乘，得三百六十一尺，又以高乘之，得三千一百四十尺七寸，以圓法十二而一，得二百六十一尺七寸二分半，爲積也，以斛法約之。合問。}{Method: Lay out the circumference and multiply it by itself to get 361 square chi. Multiply by the height to get 3,140 chi 7 cun. Divide by 12, the circle divisor, to get 261 chi 7 cun \(2\tfrac{1}{2}\) fen for the volume. Divide by the hu divisor. This agrees with the question.}
\Unit{qimeng-010.7}{10.7}{今有方倉一所，上方四尺，下方六尺，高一丈二尺。問：粟幾何？\Gap 答曰：一百二十一碩六㪷。}{Suppose there is a square granary, 4 chi on a side at the top, 6 chi on a side at the bottom, and 1 zhang 2 chi high. Question: How much millet does it hold? Answer: 121 dan 6 dou.}
\UnitCont{術曰：上方自乘，下方亦自乘，又上、下方相乘，三位併之，得七十六尺，以高乘之，得九百一十二尺，三而一，得三百四尺，爲積也，以斛法約之。合問。}{Method: Multiply the top side by itself, the bottom side by itself, and the top and bottom sides by each other. Add the 3 entries to get 76 square chi. Multiply by the height to get 912 cubic chi. Divide by 3 to get 304 cubic chi for the volume. Divide by the hu divisor. This agrees with the question.}
\Unit{qimeng-010.8}{10.8}{今有圓囤一所，上周三丈六尺，下周七丈二尺，高二丈。問：粟幾何？\Gap 答曰：二千一十六斛。}{Suppose there is a round bin with a top circumference of 3 zhang 6 chi, a bottom circumference of 7 zhang 2 chi, and a height of 2 zhang. Question: How much millet does it hold? Answer: 2,016 hu.}
\UnitCont{術曰：上周自乘，下周亦自乘，又上、下周相乘，三位併之，得九千七十二尺，以高乘之，得一十八萬一千四百四十，以三十六而一，得五千四十尺，以斛法約之。合問。}{Method: Multiply the top circumference by itself, the bottom circumference by itself, and the top and bottom circumferences by each other. Add the 3 entries to get 9,072 square chi. Multiply by the height to get 181,440. Divide by 36 to get 5,040 cubic chi. Divide by the hu divisor. This agrees with the question.}
\Unit{qimeng-010.9}{10.9}{今有粟一百四碩六㪷九升，欲作圓囤貯之，滿中而粟適盡，令高八尺七寸。問：周幾何？\Gap 答曰：一丈九尺。}{Suppose there is 104 dan 6 dou 9 sheng of millet, and you want to make a round bin to store it. The millet must fill the bin with none left over. Make the bin 8 chi 7 cun high. Question: What is its circumference? Answer: 1 zhang 9 chi.}
\UnitCont{術曰：列米，以斛法二尺五寸乘之，又以十二乘之，得三千一百四十尺七寸，以高八尺七寸除之，得三百六十一爲實，以一爲廉法，平方開之，得周。合問。}{Method: Lay out the hulled grain [this edition: the millet: the print has 米 for \mbox{粟].} Multiply by the hu divisor, 2 chi 5 cun, then by 12 to get 3,140 chi 7 cun. Divide by the height, 8 chi 7 cun, to get 361 for the dividend. Take 1 as the edge divisor and extract the square root to get the circumference. This agrees with the question.}
\Chapter{16}{雙據互換門{\zhsmall 六問}}{Gate 11. Exchange on Two Grounds}{Gate 11. Exchange on Two Grounds}{Gate 11. Exchange on Two Grounds}
\UnitMark{qimeng-G.11}{G.11}
\Unit{qimeng-011.1}{11.1}{今有織匠二十四人，一百九十二日織錦一千一百五十二匹。欲令六十二人織三百六十日，問：織錦幾何？\Gap 答曰：五千五百八十匹。}{Suppose there is a crew of 24 weavers who weave 1,152 pi of brocade in 192 days. You want 62 weavers to work for 360 days. Question: How much brocade will they weave? Answer: 5,580 pi.}
\UnitCont{術曰：列三百六十日，以六十二人乘之，又以織錦匹數乘之，得二千五百七十一萬二千六百四十爲實，列一百九十二日，以二十四人乘之，得四千六百八爲法，實如法而一。合問。}{Method: Lay out the 360 days, multiply by the 62 weavers, and then multiply by the number of pi of brocade woven. Take the result, 25,712,640, as the dividend. Lay out the 192 days and multiply by the 24 weavers to get 4,608 as the divisor. Divide the dividend by the divisor. This agrees with the question.}
\Unit{qimeng-011.2}{11.2}{今有織匠一十二人，九十六日織錦五百七十六匹。欲令三十一人織二千七百九十匹，問：幾日畢？\Gap 答曰：一百八十日。}{Suppose there is a crew of 12 weavers who weave 576 pi of brocade in 96 days. You want 31 weavers to weave 2,790 pi. Question: How many days will it take them to finish? Answer: 180 days.}
\UnitCont{術曰：列二千七百九十匹，以九十六日乘之，又以十二人乘之，得三百二十一萬四千八十爲實，五百七十六匹以三十一人乘之，得一萬七千八百五十六爲法，實如法而一。合問。}{Method: Lay out the 2,790 pi, multiply by the 96 days, and then multiply by the 12 weavers to get 3,214,080 as the dividend. Multiply the 576 pi by the 31 weavers to get 17,856 as the divisor. Divide the dividend by the divisor. This agrees with the question.}
\Unit{qimeng-011.3}{11.3}{今有織匠一十二人，九十六日織錦五百七十六匹。今一百八十日織二千七百九十匹，問：織匠幾何？\Gap 答曰：三十一人。}{Suppose there is a crew of 12 weavers who weave 576 pi of brocade in 96 days. Now 2,790 pi are to be woven in 180 days. Question: How many weavers will it take? Answer: 31 weavers.}
\UnitCont{術曰：列二千七百九十匹，以九十六日乘之，又以十二人乘之，得三百二十一萬四千八十爲實，一百八十日以五百七十六匹乘之，得一十萬三千六百八十爲法，實如法而一。合問。}{Method: Lay out the 2,790 pi, multiply by the 96 days, and then multiply by the 12 weavers to get 3,214,080 as the dividend. Multiply the 180 days by the 576 pi to get 103,680 as the divisor. Divide the dividend by the divisor. This agrees with the question.}
\Unit{qimeng-011.4}{11.4}{今有鹽丁九人，七日煎鹽五十五引五十斤。今增一百八十五人，煎四十八日，問：得鹽幾何？\Gap 答曰：八千一百四十八引。}{Suppose there is a crew of 9 salt workers who boil brine for 7 days and get 55 yin 50 jin of salt. Now add 185 workers and have them boil brine for 48 days. Question: How much salt will they get? Answer: 8,148 yin.}
\UnitCont{術曰：列一百八十五人，答入九人，得一百九十四人，以四十八日乘之，又以五十五引一分二厘半乘之，{\zhsmall 引下分者，乃四百斤約之。}得五十一萬三千三百二十四爲實，列九人，以七日乘之，得六十三爲法，實如法而一。合問。}{Method: Lay out the 185 workers and add in the 9 workers to get 194. Multiply by the 48 days, then by 55 yin 1 fen \(2\tfrac{1}{2}\) li. {\zhsmall To get the fractional part of a yin, divide by 400 jin.} Take the result, 513,324, as the dividend. Lay out the 9 workers and multiply by the 7 days to get 63 as the divisor. Divide the dividend by the divisor. This agrees with the question.}
\Unit{qimeng-011.5}{11.5}{今有船載物，裝重五百斤，行路八十里，脚錢一百五十文。今載八萬六千斤，欲行三千四百里，問：與脚錢幾何？\Gap 答曰：一千九十六貫五百文。}{Suppose there is a boat carrying a load of 500 jin for 80 li, with a carriage charge of 150 wen. Now you want to carry 86,000 jin for 3,400 li. Question: How much do you pay for carriage? Answer: 1,096 guan 500 wen.}
\UnitCont{術曰：列八萬六千斤，以三千四百里乘之，又以一百五十文乘之，得四百三十八億六千萬爲實，又列五百斤，以八十里乘之，得四萬爲法，實如法而一。合問。{\zhsmall 雙據互換之法，學者少識所乘所除之理。前問織錦三術，返復還源備矣。此問與煎鹽義同，而今有之，及雇車行道相類也，故引草證，使習筭者無疑矣。}}{Method: Lay out the 86,000 jin, multiply by the 3,400 li, and then multiply by the 150 wen to get 43,860,000,000 as the dividend. Then lay out the 500 jin and multiply by the 80 li to get 40,000 as the divisor. Divide the dividend by the divisor. This agrees with the question. {\zhsmall Few learners see why exchange on two grounds calls for those particular multiplications and divisions. The 3 methods in the brocade problems above show in full how to work back and forth and go back to the source. This problem works on the same principle as boiling salt; it is still done today, and it is like hiring a cart for a journey. That is why I give the working as a check, so that those learning to calculate need have no doubts.}}
\Unit{qimeng-011.6}{11.6}{今有黍一碩五㪷，變米八㪷四升，每米四㪷五升，造酒七㪷八升。今欲造酒二十五碩七㪷七十五分㪷之一十七，問：用黍幾何？\Gap 答曰：二十六碩五㪷。}{Suppose there is 1 dan 5 dou of broomcorn millet. It yields 8 dou 4 sheng of hulled grain, and every 4 dou 5 sheng of hulled grain makes 7 dou 8 sheng of wine. Suppose you want to make 25 dan \(7\tfrac{17}{75}\) dou of wine. Question: How much broomcorn millet will you need? Answer: 26 dan 5 dou.}
\UnitCont{術曰：列二十五碩七㪷，通分，內子一十七，得一萬九千二百九十二，以一碩五㪷乘之，又以四㪷五升乘之，得一百三十萬二千二百一十爲實，列米八㪷四升，以酒七㪷八升乘之，又以分母七十五乘之，得四千九百一十四爲法，實如法而一。合問。}{Method: Lay out the 25 dan 7 dou, convert to parts, and add the numerator 17 to get 19,292. Multiply by 1 dan 5 dou and then by 4 dou 5 sheng to get 1,302,210 as the dividend. Lay out the 8 dou 4 sheng of hulled grain, multiply by the 7 dou 8 sheng of wine, and then multiply by the denominator, 75, to get 4,914 as the divisor. Divide the dividend by the divisor. This agrees with the question.}
\Chapter{17}{求差分和門{\zhsmall 九問}}{Gate 12. Find the Difference, Divide the Sum}{Gate 12. Find the Difference, Divide the Sum}{Gate 12. Find the Difference, Divide the Sum}
\UnitMark{qimeng-G.12}{G.12}
\Unit{qimeng-012.1}{12.1}{今有雞、兔一百，共足二百七十二隻，只云雞足二，兔足四。問：雞、兔各幾何？\Gap 答曰：\Gap 雞六十四隻，\Gap 兔三十六箇。}{Suppose there is a group of 100 chickens and rabbits with 272 legs in all. All you are told is that a chicken has 2 legs and a rabbit has 4. Question: How many are there of each? Answer: 64 chickens; 36 rabbits.}
\UnitCont{術曰：列一百，以兔足乘之，得數內減共足，餘一百二十八爲實，列雞、兔足，以少減多，餘二爲法而一，得雞，反減一百，卽兔。合問。}{Method: Lay out 100 and multiply by the number of legs on a rabbit. Subtract the total number of legs from the result, leaving 128 as the dividend. Lay out the numbers of legs on a chicken and on a rabbit, and subtract the smaller from the larger. Use the difference, 2, as the divisor and divide to get the number of chickens. Subtract that in turn from 100 to get the number of rabbits. This agrees with the question.}
\UnitCont{又術曰：倍一百，以減共足，餘半之，卽兔也。}{Another method: Double 100 and subtract the result from the total number of legs. Halve what is left to get the number of rabbits.}
\Unit{qimeng-012.2}{12.2}{今有錢二十九貫六百八十七文五分，共買蜜、蠟一百四十六斤六兩，只云蠟斤價三百八十文，蜜斤價六十八文。問：各幾何？\Gap 答曰：\Gap 蜜八十三斤二兩，\Gap 蠟六十三斤四兩。}{Suppose there is a sum of 29 guan 687 wen 5 fen, which buys 146 jin 6 liang of honey and wax together. All you are told is that wax costs 380 wen per jin and honey costs 68 wen per jin. Question: How much of each is bought? Answer: 83 jin 2 liang of honey; 63 jin 4 liang of wax.}
\UnitCont{術曰：列蜜、蠟共數，斤下留兩，以蠟斤價乘之，得五十五貫六百二十二文五分，內減今有錢，餘二十五貫九百三十五文爲實，列蜜、蠟斤價相減，餘三百一十二文爲法，實如法而一，得蜜，斤下分者，身外加六爲兩。反減共數，餘卽蠟也。合問。}{Method: Lay out the total amount of honey and wax, keeping the liang as a fraction of a jin. Multiply by the price of wax per jin to get 55 guan 622 wen 5 fen. Subtract the money you have, leaving 25 guan 935 wen as the dividend. Lay out the prices per jin for honey and wax and subtract one from the other, leaving 312 wen as the divisor. Divide the dividend by the divisor to get the amount of honey. For the fraction below the jin, add six outside the body to get liang. Subtract the honey in turn from the total to get the wax. This agrees with the question.}
\Unit{qimeng-012.3}{12.3}{今有粟、米一十七碩三升，直錢一十九貫四百三文，只云粟㪷價七十五文，米㪷價一百六十四文。問：各幾何？\Gap 答曰：\Gap 米七碩四㪷五升，\Gap 粟九碩五㪷八升。}{Suppose there is a lot of millet and hulled grain, 17 dan 3 sheng in all, worth 19 guan 403 wen. All you are told is that millet costs 75 wen per dou and hulled grain costs 164 wen per dou. Question: How much of each is there? Answer: 7 dan 4 dou 5 sheng of hulled grain; 9 dan 5 dou 8 sheng of millet.}
\UnitCont{術曰：列粟、米共數，以粟㪷價乘之，得一十二貫七百七十二文五分，以減直錢，餘六貫六百三十文五分爲實，列粟、米㪷價相減，餘八十九文爲法，實如法而一，得米，反減共數，餘卽粟也。合問。}{Method: Lay out the total amount of millet and hulled grain and multiply by the price of millet per dou to get 12 guan 772 wen 5 fen. Subtract that from the total value, leaving 6 guan 630 wen 5 fen as the dividend. Lay out the prices per dou for millet and hulled grain and subtract one from the other, leaving 89 wen as the divisor. Divide the dividend by the divisor to get the amount of hulled grain. Subtract that in turn from the total to get the millet. This agrees with the question.}
\Unit{qimeng-012.4}{12.4}{今有金瓶一十二隻，銀瓶一十五隻，秤之，重適等，交換一隻而秤之，金輕五兩七錢半。問：二色各一重幾何？\Gap 答曰：\Gap 金瓶一隻重二十八兩七錢半，\Gap 銀瓶一隻重二十三兩。}{Suppose there is a set of 12 gold bottles and a set of 15 silver bottles. Weigh them and they balance exactly. Swap one bottle [this edition: read ``take one from each'': swapping would make the difference twice as great; see M.19] and weigh them: the gold side is now 5 liang \(7\tfrac{1}{2}\) qian lighter. Question: What does a bottle of each kind weigh? Answer: A gold bottle weighs 28 liang \(7\tfrac{1}{2}\) qian; a silver bottle weighs 23 liang.}
\UnitCont{術曰：副置五兩七錢半，上位十五乘之，下位十二乘之，各自爲實，列金、銀瓶，以少減多，餘三隻爲法，各實如法而一，上爲金瓶重，下爲銀瓶重。合問。}{Method: Set out 5 liang \(7\tfrac{1}{2}\) qian twice. Multiply the upper entry by 15 and the lower entry by 12, taking each result as a dividend. Lay out the numbers of gold and silver bottles and subtract the smaller from the larger, leaving 3 bottles as the divisor. Divide each dividend by the divisor. The upper result is the weight of a gold bottle, the lower the weight of a silver bottle. This agrees with the question.}
\Unit{qimeng-012.5}{12.5}{今有羅七尺，綾九尺，其價適等，只云綾尺價不及羅尺價三十六文。問：二色尺價各幾何？\Gap 答曰：\Gap 羅尺價一百六十二文，\Gap 綾尺價一百二十六文。}{Suppose there is a piece of gauze 7 chi long and a piece of twill 9 chi long, worth exactly the same. All you are told is that twill costs 36 wen less per chi than gauze. Question: What is the price per chi of each? Answer: Gauze, 162 wen per chi; twill, 126 wen per chi.}
\UnitCont{術曰：置綾九尺，以三十六文乘之，得三百二十四文爲實，列綾、羅尺數相減，餘二尺爲法，實如法而一，得羅尺價，內減不及，餘卽綾尺價也。合問。}{Method: Lay out the 9 chi of twill and multiply by 36 wen to get 324 wen as the dividend. Lay out the lengths of twill and gauze in chi and subtract one from the other, leaving 2 chi as the divisor. Divide the dividend by the divisor to get the price of gauze per chi. Subtract the amount by which the twill falls short to get its price per chi. This agrees with the question.}
\Unit{qimeng-012.6}{12.6}{今有良馬日行二百四十里，駑馬日行一百五十里，駑馬先行一十二日。問：良馬幾何日追及之？\Gap 答曰：二十日。}{Suppose there is a fine horse that goes 240 li a day and a nag that goes 150 li a day. The nag has a 12-day head start. Question: How many days will it take the fine horse to catch up? Answer: 20 days.}
\UnitCont{術曰：列一十二日，以一百五十里乘之，得一千八百里爲實，列良、駑馬日行里數相減，餘九十里爲法，實如法而一。合問。}{Method: Lay out the 12 days and multiply by 150 li to get 1,800 li as the dividend. Lay out the distances the fine horse and the nag go each day and subtract one from the other, leaving 90 li as the divisor. Divide the dividend by the divisor. This agrees with the question.}
\Unit{qimeng-012.7}{12.7}{今有金、銀一百鋌，直錢一千七百二貫七百五十文，只云金一鋌之價買銀七鋌，二色兩價差七百五十文。問：金、銀及兩價各幾何？{\zhsmall 鋌率各五十兩。}\Gap 答曰：\Gap 金二十八鋌三十七兩{\zhsmall 每兩價錢八百七十五文。}\Gap 銀七十一鋌一十三兩{\zhsmall 每兩價錢一百二十五文。}}{Suppose there is a stock of 100 ingots of gold and silver worth 1,702 guan 750 wen. All you are told is that the price of a gold ingot buys 7 silver ingots, and that their prices per liang differ by 750 wen. Question: How much gold and silver is there, and what is the price per liang of each? {\zhsmall The ingot rate is 50 liang for either metal.} Answer: Gold, 28 ingots 37 liang {\zhsmall Price per liang: 875 wen.}; silver, 71 ingots 13 liang {\zhsmall Price per liang: 125 wen.}}
\UnitCont{術曰：列銀七鋌，以鋌率通之，得三百五十兩，以差七百五十乘之，得二十六萬二千五百爲實，以三百兩爲法，實如法而一，得金兩價也。{\zhsmall 爲法之數，乃銀三百五十兩，內減金五十而餘數也。}內減差，卽銀兩價。又列一百鋌通兩，以金兩價乘之，得數內減直錢，餘二千六百七十二貫二百五十文爲差實，以差七百五十文爲法除之，得銀兩數。反減五千兩，餘卽金兩數也。各以鋌率約之。合問。}{Method: Lay out the 7 silver ingots and convert at the ingot rate to get 350 liang. Multiply by the difference, 750, to get 262,500 as the dividend. Take 300 liang as the divisor. Divide the dividend by the divisor to get the price of gold per liang. {\zhsmall The divisor is what is left when you subtract the 50 liang of gold from the 350 liang of silver.} Subtract the difference from that price to get the price of silver per liang. Then lay out the 100 ingots, convert to liang, and multiply by the price of gold per liang. Subtract the total value from the result, leaving 2,672 guan 250 wen as the dividend of the difference. Take the difference of 750 wen as the divisor and divide to get the number of liang of silver. Subtract that in turn from 5,000 liang to get the number of liang of gold. Divide each by the ingot rate. This agrees with the question.}
\Unit{qimeng-012.8}{12.8}{今有油一秤二斤三兩半，欲點醮燈，只云四盞用油三兩，三甌用油五兩，須令盞數倍之甌數。問：甌、盞及油各幾何？\Gap 答曰：\Gap 甌八十七隻{\zhsmall 油九斤一兩。}\Gap 盞一百七十四隻{\zhsmall 油八斤二兩半。}}{Suppose there is 1 cheng 2 jin \(3\tfrac{1}{2}\) liang of oil, and you want to light lamps for a \emph{jiao} offering. All you are told is that 4 lamp cups use 3 liang of oil and 3 lamp bowls use 5 liang. There must be twice as many cups as bowls. Question: How many bowls and cups are there, and how much oil goes to each kind? Answer: 87 bowls {\zhsmall 9 jin 1 liang of oil.}; 174 cups {\zhsmall 8 jin \(2\tfrac{1}{2}\) liang of oil.}}
\UnitCont{術曰：依圖布筭，}{Method: Lay out the rods as in the diagram:}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{4}&&\kern4pt\BoardZh{四盞}&\RodInt{3}&&\kern4pt\BoardZh{三兩}&4&&\kern4pt\BoardEn{cups}&3&&\kern4pt\BoardEn{liang}\cr
\RodInt{3}&&\kern4pt\BoardZh{三甌}&\RodInt{5}&&\kern4pt\BoardZh{五兩}&3&&\kern4pt\BoardEn{bowls}&5&&\kern4pt\BoardEn{liang}\cr
}{190pt}{}}%
}{}
\UnitCont{左行互乘右行，左上倍之，得一十八，左下得二十，併之，得三十八爲法，左行相乘，得十二爲乘法，列共油通兩，內子，得二百七十五兩半，以十二乘之，得三千三百六爲實，實如法而一，得甌數，倍之爲盞數也。{\zhsmall 求油者，以異乘同除求之。}合問。}{Cross-multiply the left column with the right. Double the upper left result to get 18; the lower left gives 20. Add them to get 38 as the divisor. Multiply the entries in the left column together to get 12 as the multiplier. Lay out the total oil, convert to liang, and add in the loose liang to get \(275\tfrac{1}{2}\) liang. Multiply by 12 to get 3,306 as the dividend. Divide the dividend by the divisor to get the number of bowls. Double that to get the number of cups. {\zhsmall To find how much oil, multiply by the unlike, divide by the like.} This agrees with the question.}
\Unit{qimeng-012.9}{12.9}{今有竹七節，下二節容米三升，上三節容米二升。問：中二節及逐節各容幾何？\Gap 答曰：\Gap 下初一升二十七分升之十六，\Gap 次一升二十七分升之十一，\Gap 次一升二十七分升之六，\Gap 次一升二十七分升之一，\Gap 次二十七分升之二十三，\Gap 次二十七分升之十八，\Gap 次二十七分升之十三。}{Suppose there is a length of bamboo with 7 sections. The bottom 2 hold 3 sheng of rice, and the top 3 hold 2 sheng. Question: How much do the middle 2 hold between them, and how much does each section hold? Answer: The bottom section holds \(1\tfrac{16}{27}\) sheng; the next, \(1\tfrac{11}{27}\) sheng; the next, \(1\tfrac{6}{27}\) sheng; the next, \(1\tfrac{1}{27}\) sheng; the next, \(\tfrac{23}{27}\) sheng; the next, \(\tfrac{18}{27}\) sheng; the next, \(\tfrac{13}{27}\) sheng.}
\UnitCont{術曰：依圖布筭，}{Method: Lay out the rods as in the diagram:}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{2}&&\kern4pt\BoardZh{二節}&\RodInt{3}&&\kern4pt\BoardZh{三升}&2&&\kern4pt\BoardEn{sections}&3&&\kern4pt\BoardEn{sheng}\cr
\RodInt{3}&&\kern4pt\BoardZh{三節}&\RodInt{2}&&\kern4pt\BoardZh{二升}&3&&\kern4pt\BoardEn{sections}&2&&\kern4pt\BoardEn{sheng}\cr
}{190pt}{}}%
}{}
\UnitCont{左行互乘右行，得數以少減多，餘五爲差實。{\zhsmall 乃逐節差數也。}分母相乘，得六爲乘法。又併三節、二節，半之，得二節半，以減七節，餘四節半，以分母六乘之，得二十七爲法，{\zhsmall 乃一升之分母。}實如法而一，得一升，卽衰相去也。列二十七，以三升乘之，得八十一，加差五，得八十六，半之，得一升二十七分升之十六，乃是下初節所容之數，遆減逐節差，卽得。合問。}{Cross-multiply the left column with the right. Subtract the smaller result from the larger, leaving 5 as the dividend of the difference. {\zhsmall This is the difference from one section to the next.} Multiply the denominators together to get 6 as the multiplier. Add the 3 sections and the 2 sections and halve the sum to get \(2\tfrac{1}{2}\) sections. Subtract that from the 7 sections, leaving \(4\tfrac{1}{2}\) sections. Multiply this by the denominator 6 to get 27 as the divisor. {\zhsmall This is the denominator for a sheng.} Divide the dividend by the divisor, counting in sheng, and that is the step from grade to grade. Lay out 27 and multiply by 3 sheng to get 81. Add the difference of 5 to get 86, then halve it to get \(1\tfrac{16}{27}\) sheng. This is how much the bottom section holds. Subtract the difference at each step to get the rest. This agrees with the question.}
\Chapter{18}{差分均配門{\zhsmall 十問}}{Gate 13. Sharing by Grades and Allotting in Proportion}{Gate 13. Sharing by Grades and Allotting in Proportion}{Gate 13. Sharing by Grades and Allotting in Proportion}
\UnitMark{qimeng-G.13}{G.13}
\Unit{qimeng-013.1}{13.1}{今有甲乙丙共分息錢四十五貫三十六文，甲元錢五十八貫，乙元錢四十五貫，丙元錢三十六貫。問：各分息錢幾何？\Gap 答曰：\Gap 甲一十八貫七百九十二文，\Gap 乙一十四貫五百八十文，\Gap 丙一十一貫六百六十四文。}{Suppose there is 45 guan 36 wen in interest to be shared by A, B, and C. A put in 58 guan, B 45 guan, and C 36 guan. Question: How much interest does each get? Answer: A, 18 guan 792 wen; B, 14 guan 580 wen; C, 11 guan 664 wen.}
\UnitCont{術曰：列甲元錢五十八貫，以息錢四十五貫三十六文乘之，得二千六百一十二貫八十八文，又列乙元錢四十五貫，以四十五貫三十六文乘之，得二千二十六貫六百二十文，又列丙元錢三十六貫，亦以四十五貫三十六文乘之，得一千六百二十一貫二百九十六文，各爲列實，併各人元錢，共得一百三十九貫爲法，實如法而一，各得分錢之數。合問。}{Method: Lay out A's principal of 58 guan and multiply by the 45 guan 36 wen of interest to get 2,612 guan 88 wen. Lay out B's principal of 45 guan and multiply by 45 guan 36 wen to get 2,026 guan 620 wen. Lay out C's principal of 36 guan and multiply it too by 45 guan 36 wen to get 1,621 guan 296 wen. Take these as the respective dividends. Add the amounts they each put in to get a total of 139 guan as the divisor. Divide each dividend by the divisor to get the amount of money each gets. This agrees with the question.}
\Unit{qimeng-013.2}{13.2}{今有甲乙丙出絲織羅五十四匹二丈四尺，甲絲九斤八兩，乙絲八斤一十兩，丙絲七斤六兩。問：各分羅幾何？{\zhsmall 匹法二十六尺。}\Gap 答曰：\Gap 甲二十匹一丈二尺，\Gap 乙一十八匹一丈五尺，\Gap 丙一十五匹二丈三尺。}{Suppose there is 54 pi 2 zhang 4 chi of gauze woven from silk thread contributed by A, B, and C. A contributed 9 jin 8 liang, B 8 jin 10 liang, and C 7 jin 6 liang. Question: How much gauze does each get? {\zhsmall A pi is 26 chi.} Answer: A, 20 pi 1 zhang 2 chi; B, 18 pi 1 zhang 5 chi; C, 15 pi 2 zhang 3 chi.}
\UnitCont{術曰：置羅全匹通尺，內子，得一千四百二十八丈，各以元絲通兩，內子乘之，甲得二十一萬七千五十六，乙得一十九萬七千六十四，丙得一十六萬八千五百四，各爲列實，併各人絲，得四百八兩爲法，各實如法而一，卽得。各以匹法約之。合問。}{Method: Lay out the full pi of gauze, convert to chi, and add in the extra length to get 1,428 zhang [this edition: chi]. For each person, convert the original amount of silk thread to liang, add in the loose liang, and multiply the gauze amount by that number. For A this gives 217,056, for B 197,064, and for C 168,504. Take these as the respective dividends. Add together everyone's silk thread to get 408 liang as the divisor. Divide each dividend by the divisor to get the shares. Divide each share by the length of a pi. This agrees with the question.}
\Unit{qimeng-013.3}{13.3}{今有甲乙丙共分米三十三碩八升，須令甲四、乙三、丙一分之。問：各幾何？\Gap 答曰：\Gap 甲一十六碩五㪷四升，\Gap 乙一十二碩四㪷五合，\Gap 丙四碩一㪷三升五合。}{Suppose there is 33 dan 8 sheng of rice to be shared by A, B, and C. A is to get 4 parts, B 3, and C 1. Question: How much does each get? Answer: A, 16 dan 5 dou 4 sheng; B, 12 dan 4 dou 5 ge; C, 4 dan 1 dou 3 sheng 5 ge.}
\UnitCont{術曰：各以分率乘共米，甲得一千三百二十三分二厘，乙得九百九十二分四厘，丙得三百三十分八厘，各爲列實，併各人分率，得八爲法，各實如法而一，得。合問。}{Method: Multiply the total amount of rice by each share rate. For A this gives 1,323 fen 2 li, for B 992 fen 4 li, and for C 330 fen 8 li. Take these as the respective dividends. Add the rates of the shares to get 8 as the divisor. Divide each dividend by the divisor to get the shares. This agrees with the question.}
\Unit{qimeng-013.4}{13.4}{今有甲乙丙共分錢七十一貫九百文，只云乙如甲五分之三，却多如丙錢一貫八百文。問：各得幾何？\Gap 答曰：\Gap 甲三十三貫五百文，\Gap 乙二十貫一百文，\Gap 丙一十八貫三百文。}{Suppose there is 71 guan 900 wen to be shared by A, B, and C. All you are told is that B gets \(\tfrac{3}{5}\) as much as A, but 1 guan 800 wen more than C. Question: How much does each get? Answer: A, 33 guan 500 wen; B, 20 guan 100 wen; C, 18 guan 300 wen.}
\UnitCont{術曰：列共分錢，內虛加一貫八百，得七十三貫七百爲實，併各人分率，得一十一爲法而一，得六貫七百，爲一分之率。副置，上位五之，得甲錢，下位三之，得乙錢，乙錢內減一貫八百，餘卽丙錢。合問。}{Method: Lay out the total to be shared. Add a notional 1 guan 800 wen to get 73 guan 700 wen as the dividend. Add the rates of the shares to get 11 as the divisor and divide, getting 6 guan 700 wen as the rate for a single share. Set this out twice. Multiply the upper entry by 5 to get A's money and the lower entry by 3 to get B's money. Subtract 1 guan 800 wen from B's money to get C's money. This agrees with the question.}
\Unit{qimeng-013.5}{13.5}{今有甲乙丙相合查鹽，甲三千六百五十引，乙二千一百五十引，丙一千九百五十引，今鹽不敷，止查得四千六百五十引。問：各人分鹽幾何？\Gap 答曰：\Gap 甲二千一百九十引，\Gap 乙一千二百九十引，\Gap 丙一千一百七十引。}{Suppose there is a joint claim on salt by A, B, and C: A for 3,650 yin, B for 2,150 yin, and C for 1,950 yin. Now the salt falls short, and they find only 4,650 yin. Question: How much salt does each get? Answer: A, 2,190 yin; B, 1,290 yin; C, 1,170 yin.}
\UnitCont{術曰：各列元引，以止查鹽數乘之，甲得一千六百九十七萬二千五百，乙得九百九十九萬七千五百，丙得九百六萬七千五百，各爲列實，併各人元引，得七千七百五十爲法，各實如法而一。合問。}{Method: Lay out each person's original number of yin and multiply by the amount of salt actually found. For A this gives 16,972,500, for B 9,997,500, and for C 9,067,500. Take these as the respective dividends. Add their original numbers of yin to get 7,750 as the divisor. Divide each dividend by the divisor. This agrees with the question.}
\Unit{qimeng-013.6}{13.6}{今有銀一秤一斤十兩，令甲乙丙從上作折半差分之。問：各得幾何？\Gap 答曰：\Gap 甲一百五十二兩，\Gap 乙七十六兩，\Gap 丙三十八兩。}{Suppose there is 1 cheng 1 jin 10 liang of silver. Have A, B, and C share it by halves from the top down. Question: How much does each get? Answer: A, 152 liang; B, 76 liang; C, 38 liang.}
\UnitCont{術曰：置銀通兩，內子，得二百六十六兩爲實，併各人分數，得七爲法，實如法而一，得丙銀，倍之爲乙銀，又倍卽甲銀。合問。}{Method: Lay out the silver, convert to liang, and add in the loose liang to get 266 liang as the dividend. Add the rates of the shares to get 7 as the divisor. Divide the dividend by the divisor to get C's silver. Double that for B's silver, and double again for A's. This agrees with the question.}
\Unit{qimeng-013.7}{13.7}{今有甲乙丙丁分絲五百四十四斤，從上作四六差分之。問：各得幾何？\Gap 答曰：\Gap 甲二百五十斤，\Gap 乙一百五十斤，\Gap 丙九十斤，\Gap 丁五十四斤。}{Suppose there is 544 jin of silk thread to be shared by A, B, C, and D. Share it by four and six from the top down. Question: How much does each get? Answer: A, 250 jin; B, 150 jin; C, 90 jin; D, 54 jin.}
\UnitCont{術曰：置甲率一千，以六因之，得六百爲乙率，又六因，得三百六十爲丙率，又六因，得二百一十六爲丁率，四位共併，得二千一百七十六爲法，列共絲通兩，以一千乘之，得八百七十萬四千爲實，實如法而一，得四千兩爲甲絲，六之，得乙絲二千四百兩，又六之，得丙絲一千四百四十兩，又六之，得丁絲八百六十四兩。各斤率約之。合問。}{Method: Set out 1,000 as A's rate. Multiply by \(\tfrac{6}{10}\) to get 600 as B's rate, by \(\tfrac{6}{10}\) again to get 360 as C's rate, and once more by \(\tfrac{6}{10}\) to get 216 as D's rate. Add the 4 entries to get 2,176 as the divisor. Lay out the total silk thread, convert to liang, and multiply by 1,000 to get 8,704,000 as the dividend. Divide the dividend by the divisor to get 4,000 liang for A. Take \(\tfrac{6}{10}\) of that to get 2,400 liang for B, \(\tfrac{6}{10}\) of B's amount to get 1,440 liang for C, and \(\tfrac{6}{10}\) of C's amount to get 864 liang for D. Divide each by the number of liang in a jin. This agrees with the question.}
\Unit{qimeng-013.8}{13.8}{今有官紬絲四千八百六十斤，欲織西錦，令甲乙丙丁戊己六局從上作二八差分之，其錦每匹用絲二斤四兩。問：分絲、織錦各幾何？{\zhsmall 匹法三十二尺。}\Gap 答曰：\Gap 甲\Gap 絲一千三百一十七斤{\zhsmall 四百二十七分斤之一百四十一。}\Gap 錦五百八十五匹一丈五尺{\zhsmall 四百二十七分尺之一百五十五。}\Gap 乙\Gap 絲一千五十三斤{\zhsmall 四百二十七分斤之三百六十九。}\Gap 錦四百六十八匹一丈二尺{\zhsmall 四百二十七分尺之一百二十四。}\Gap 丙\Gap 絲八百四十三斤{\zhsmall 四百二十七分斤之三十九。}\Gap 錦三百七十四匹二丈二尺{\zhsmall 四百二十七分尺之二百七十。}\Gap 丁\Gap 絲六百七十四斤{\zhsmall 四百二十七分斤之二百二。}\Gap 錦二百九十九匹二丈四尺{\zhsmall 四百二十七分尺之二百一十六。}\Gap 戊\Gap 絲五百三十九斤{\zhsmall 四百二十七分斤之二百四十七。}\Gap 錦二百三十九匹二丈六尺{\zhsmall 四百二十七分尺之二。}\Gap 己\Gap 絲四百三十一斤{\zhsmall 四百二十七分斤之二百八十三。}\Gap 錦一百九十一匹二丈七尺{\zhsmall 四百二十七分尺之八十七。}}{Suppose there is a government stock of 4,860 jin of pongee silk thread, and you want to weave western brocade. Have the 6 workshops, A, B, C, D, E, and F, share the thread by two and eight from the top down. The brocade takes 2 jin 4 liang of thread per pi. Question: How much thread does each get, and how much brocade does each weave? {\zhsmall A pi is 32 chi.} Answer: A: 1,317 jin of thread {\zhsmall and \(\tfrac{141}{427}\) of a jin.} 585 pi 1 zhang 5 chi of brocade {\zhsmall and \(\tfrac{155}{427}\) of a chi.} B: 1,053 jin of thread {\zhsmall and \(\tfrac{369}{427}\) of a jin.} 468 pi 1 zhang 2 chi of brocade {\zhsmall and \(\tfrac{124}{427}\) of a chi.} C: 843 jin of thread {\zhsmall and \(\tfrac{39}{427}\) of a jin.} 374 pi 2 zhang 2 chi of brocade {\zhsmall and \(\tfrac{270}{427}\) of a chi.} D: 674 jin of thread {\zhsmall and \(\tfrac{202}{427}\) of a jin.} 299 pi 2 zhang 4 chi of brocade {\zhsmall and \(\tfrac{216}{427}\) of a chi.} E: 539 jin of thread {\zhsmall and \(\tfrac{247}{427}\) of a jin.} 239 pi 2 zhang 6 chi of brocade {\zhsmall and \(\tfrac{2}{427}\) of a chi.} F: 431 jin of thread {\zhsmall and \(\tfrac{283}{427}\) of a jin.} 191 pi 2 zhang 7 chi of brocade {\zhsmall and \(\tfrac{87}{427}\) of a chi.}}
\UnitCont{術曰：置甲率一十萬，乙率八萬，丙率六萬四千，丁率五萬一千二百，戊率四萬九百六十，己率三萬二千七百六十八，爲差，副併，得三十六萬八千九百二十八爲法，以絲四千八百六十斤乘未併者，甲得四億八千六百萬，乙得三億八千八百八十萬，丙得三億一千一百四萬，丁得二億四千八百八十三萬二千，戊得一億九千九百六萬五千六百，己得一億五千九百二十五萬二千四百八十，各爲列實，各實如法而一，不滿法者，各以八百六十四約之，各得分絲之數也。求錦者，置二斤通兩，內子，得三十六兩，以分母四百二十七乘之，得一萬五千三百七十二爲法，各列絲，通分內子，得數各以十六乘之，甲得九百萬，乙得七百二十萬，丙得五百七十六萬，丁得四百六十萬八千，戊得三百六十八萬六千四百，己得二百九十四萬九千一百二十，各自爲實，實如法而一，得匹，實不滿法，以匹法三十二乘之，如前法而一，得尺，不滿法者，各以三十六約之。合問。}{Method: Set out the rates for the grades: A, 100,000; B, 80,000; C, 64,000; D, 51,200; E, 40,960; F, 32,768. Add them up on the side to get 368,928 as the divisor. Multiply each of the rates kept separate by the 4,860 jin of silk thread. For A this gives 486,000,000; for B, 388,800,000; for C, 311,040,000; for D, 248,832,000; for E, 199,065,600; for F, 159,252,480. Take these as the respective dividends. Divide each dividend by the divisor and reduce each fractional remainder by 864. This gives each allotment of silk thread. To find the brocade, lay out the 2 jin, convert to liang, and add in the loose liang to get 36 liang. Multiply by the denominator, 427, to get 15,372 as the divisor. Lay out each amount of silk thread, convert to parts, add in the numerator, and multiply each result by 16. For A this gives 9,000,000; for B, 7,200,000; for C, 5,760,000; for D, 4,608,000; for E, 3,686,400; for F, 2,949,120. Take these as the respective dividends. Divide the dividends by the divisor to get pi. Multiply what does not fill the divisor by the length of a pi, 32, and divide by the same divisor to get chi. Reduce each fractional remainder by 36. This agrees with the question.}
\Unit{qimeng-013.9}{13.9}{今有某州所管九等稅戶，甲等三百六十四戶，乙等三百九十六戶，丙等四百三十二戶，丁等五百七十戶，戊等五百八十四戶，己等六百七十六戶，庚等八百五十戶，辛等九百二十戶，壬等一千六百八戶，今科糧六萬五千六百六十四碩，今作等數，各差一碩六㪷配之。問：每戶及逐等各幾何？\Gap 答曰：\Gap 甲每戶一十八碩五㪷三升二合半{\zhsmall 三百六十四戶，共六萬七千四百五十八㪷三升。}\Gap 乙每戶一十六碩九㪷三升二合半{\zhsmall 三百九十六戶，共六萬七千五十二㪷七升。}\Gap 丙每戶一十五碩三㪷三升二合半{\zhsmall 四百三十二戶，共六萬六千二百三十六㪷四升。}\Gap 丁每戶一十三碩七㪷三升二合半{\zhsmall 五百七十戶，共七萬八千二百七十五㪷二升半。}\Gap 戊每戶一十二碩一㪷三升二合半{\zhsmall 五百八十四戶，共七萬八百五十三㪷八升。}\Gap 己每戶一十碩五㪷三升二合半{\zhsmall 六百七十六戶，共七萬一千一百九十九㪷七升。}\Gap 庚每戶八碩九㪷三升二合半{\zhsmall 八百五十戶，共七萬五千九百二十六㪷二升半。}\Gap 辛每戶七碩三㪷三升二合半{\zhsmall 九百二十戶，共六萬七千四百五十九㪷。}\Gap 壬每戶五碩七㪷三升二合半{\zhsmall 一千六百八戶，共九萬二千一百七十八㪷六升。}}{Suppose there is a prefecture with 9 grades of taxpaying households under its administration: 364 households in grade A, 396 in B, 432 in C, 570 in D, 584 in E, 676 in F, 850 in G, 920 in H, and 1,608 in J. There is a grain levy of 65,664 dan to be allotted by grade, with a difference of 1 dan 6 dou from one grade to the next. Question: How much is due from each household and from each grade in all? Answer: A: 18 dan 5 dou 3 sheng \(2\tfrac{1}{2}\) ge per household {\zhsmall 364 households, 67,458 dou 3 sheng in all.} B: 16 dan 9 dou 3 sheng \(2\tfrac{1}{2}\) ge per household {\zhsmall 396 households, 67,052 dou 7 sheng in all.} C: 15 dan 3 dou 3 sheng \(2\tfrac{1}{2}\) ge per household {\zhsmall 432 households, 66,236 dou 4 sheng in all.} D: 13 dan 7 dou 3 sheng \(2\tfrac{1}{2}\) ge per household {\zhsmall 570 households, 78,275 dou \(2\tfrac{1}{2}\) sheng in all.} E: 12 dan 1 dou 3 sheng \(2\tfrac{1}{2}\) ge per household {\zhsmall 584 households, 70,853 dou 8 sheng in all.} F: 10 dan 5 dou 3 sheng \(2\tfrac{1}{2}\) ge per household {\zhsmall 676 households, 71,199 dou 7 sheng in all.} G: 8 dan 9 dou 3 sheng \(2\tfrac{1}{2}\) ge per household {\zhsmall 850 households, 75,926 dou \(2\tfrac{1}{2}\) sheng in all.} H: 7 dan 3 dou 3 sheng \(2\tfrac{1}{2}\) ge per household {\zhsmall 920 households, 67,459 dou in all.} J: 5 dan 7 dou 3 sheng \(2\tfrac{1}{2}\) ge per household {\zhsmall 1,608 households, 92,178 dou 6 sheng in all.}}
\UnitCont{術曰：列甲等戶三百六十四，八之，得二千九百一十二；列乙等戶三百九十六，七之，得二千七百七十二；列丙等戶四百三十二，六之，得二千五百九十二；列丁等戶五百七十，五之，得二千八百五十；列戊等戶五百八十四，四之，得二千三百三十六；列己等戶六百七十六，三之，得二千二十八；列庚等戶八百五十，倍之，得一千七百；列辛等戶九百二十，以一因之，得九百二十；共併八位，得一萬八千一百一十，以差一碩六㪷乘之，得二十八萬九千七百六十爲抛差。併共戶，得六千四百，以率戶糧一十碩二㪷六升乘之，{\zhsmall 若是均科，每戶得一十碩二㪷六升也。}得六十五萬六千六百四十，內減抛差，餘三十六萬六千八百八十爲實，以共戶六千四百爲法，實如法而一，得壬等每戶之數，各加差一碩六㪷，得逐等每戶之糧數。求各等共粮者，以各戶粮數乘其各等之戶。合問。}{Method: Lay out the 364 households in grade A and multiply by 8 to get 2,912; lay out the 396 households in grade B and multiply by 7 to get 2,772; lay out the 432 households in grade C and multiply by 6 to get 2,592; lay out the 570 households in grade D and multiply by 5 to get 2,850; lay out the 584 households in grade E and multiply by 4 to get 2,336; lay out the 676 households in grade F and multiply by 3 to get 2,028; lay out the 850 households in grade G and double it to get 1,700; lay out the 920 households in grade H and multiply by 1 to get 920. Add all 8 entries to get 18,110. Multiply by the difference of 1 dan 6 dou to get 289,760 as the differences thrown out. Add the numbers of households to get 6,400. Multiply by the per-household grain rate of 10 dan 2 dou 6 sheng. {\zhsmall If the levy were shared equally, each household would owe 10 dan 2 dou 6 sheng.} This gives 656,640. Subtract the differences thrown out, leaving 366,880 as the dividend. Take the total of 6,400 households as the divisor. Divide the dividend by the divisor to get the amount for each household in grade J. Add the difference of 1 dan 6 dou at each step to get the grain due per household in each grade. To find the total grain for a grade, multiply the amount per household by the number of households in that grade. This agrees with the question.}
\Unit{qimeng-013.10}{13.10}{今有某縣配粟一萬八百七十碩八升於上、中、下三鄉，從上作折半差配之，{\zhsmall 謂如上鄉六碩，中鄉三碩，下鄉一碩五㪷。}又上鄉三等作九一折，中鄉三等作二八折，下鄉三等作三七折。上鄉上等五十六戶，中等七十四戶，下等九十八戶；中鄉上等八十二戶，中等一百二十戶，下等一百六十戶；下鄉上等九十五戶，中等一百七十二戶，下等一百八十戶。問：三鄉九等各粟幾何？\Gap 答曰：\Gap 上鄉{\zhsmall 二百二十八戶，共五千二百五十一碩四㪷八升。}\Gap 上等每戶二十六碩{\zhsmall 五十六戶，共一千四百五十六碩。}\Gap 中等每戶二十三碩四㪷{\zhsmall 七十四戶，共一千七百三十一碩六㪷。}\Gap 下等每戶二十一碩六升{\zhsmall 九十八戶，共二千六十三碩八㪷八升。}\Gap 中鄉{\zhsmall 三百六十二戶，共三千六百四十五碩二㪷。}\Gap 上等每戶一十三碩{\zhsmall 八十二戶，共一千六十六碩。}\Gap 中等每戶一十碩四㪷{\zhsmall 一百二十戶，共一千二百四十八碩。}\Gap 下等每戶八碩三㪷二升{\zhsmall 一百六十戶，共一千三百三十一碩二㪷。}\Gap 下鄉{\zhsmall 四百四十七戶，共一千九百七十三碩四㪷。}\Gap 上等每戶六碩五㪷{\zhsmall 九十五戶，共六百一十七碩五㪷。}\Gap 中等每戶四碩五㪷五升{\zhsmall 一百七十二戶，共七百八十二碩六㪷。}\Gap 下等每戶三碩一㪷八升半{\zhsmall 一百八十戶，共五百七十三碩三㪷。}}{Suppose there is a county with 10,870 dan 8 sheng of millet to allot among its upper, middle, and lower townships. Start with the upper township and halve the rate at each step. {\zhsmall For instance, if the rate for the upper township is 6 dan, the middle township gets 3 dan and the lower township gets 1 dan 5 dou.} Within the 3 grades of each township, take \(\tfrac{9}{10}\) of the preceding rate at each step in the upper township, \(\tfrac{8}{10}\) in the middle township, and \(\tfrac{7}{10}\) in the lower township. In the upper township there are 56 households in the top grade, 74 in the middle grade, and 98 in the bottom grade; in the middle township there are 82 in the top grade, 120 in the middle grade, and 160 in the bottom grade; in the lower township there are 95 in the top grade, 172 in the middle grade, and 180 in the bottom grade. Question: How much millet goes to each of the 9 grades in the 3 townships? Answer: Upper township {\zhsmall 228 households, total 5,251 dan 4 dou 8 sheng.} Top grade: 26 dan per household {\zhsmall 56 households, total 1,456 dan.} Middle grade: 23 dan 4 dou per household {\zhsmall 74 households, total 1,731 dan 6 dou.} Bottom grade: 21 dan 6 sheng per household {\zhsmall 98 households, total 2,063 dan 8 dou 8 sheng.} Middle township {\zhsmall 362 households, total 3,645 dan 2 dou.} Top grade: 13 dan per household {\zhsmall 82 households, total 1,066 dan.} Middle grade: 10 dan 4 dou per household {\zhsmall 120 households, total 1,248 dan.} Bottom grade: 8 dan 3 dou 2 sheng per household {\zhsmall 160 households, total 1,331 dan 2 dou.} Lower township {\zhsmall 447 households, total 1,973 dan 4 dou.} Top grade: 6 dan 5 dou per household {\zhsmall 95 households, total 617 dan 5 dou.} Middle grade: 4 dan 5 dou 5 sheng per household {\zhsmall 172 households, total 782 dan 6 dou.} Bottom grade: 3 dan 1 dou \(8\tfrac{1}{2}\) sheng per household {\zhsmall 180 households, total 573 dan 3 dou.}}
\UnitCont{術曰：列配粟，以一萬乘之，得一十億八千七百萬八千爲實，併九等戶分數，得四百一十八萬八百爲法，實如法而一，得上鄉上等每戶之數，折半，得中鄉上等每戶之數，又折半，得下鄉上等每戶之數。上鄉遆用九因，中鄉遆用八因，下鄉遆用七因，各得逐等每戶之數也。}{Method: Lay out the millet to be allotted and multiply by 10,000 to get 1,087,008,000 as the dividend. Add the weighted household counts for the 9 grades to get 4,180,800 as the divisor. Divide the dividend by the divisor to get the amount per top-grade household in the upper township. Halve it to get the amount per top-grade household in the middle township, then halve that to get the amount per top-grade household in the lower township. Multiply by \(\tfrac{9}{10}\) at each step in the upper township, by \(\tfrac{8}{10}\) in the middle township, and by \(\tfrac{7}{10}\) in the lower township to get the amount per household in each successive grade.}
\UnitCont{草曰：先列上鄉上等五十六戶，以一萬乘之，得五十六萬；又列中等七十四戶，以九千乘之，得六十六萬六千；又列下等九十八戶，以八千一百乘之，得七十九萬三千八百；又列中鄉上等八十二戶，以五千乘之，得四十一萬；又列中等一百二十戶，以四千乘之，得四十八萬；又列下等一百六十戶，以三千二百乘之，得五十一萬二千；又列下鄉上等九十五戶，以二千五百乘之，得二十三萬七千五百；又列中等一百七十二戶，以一千七百五十乘之，得三十萬一千；又列下等一百八十戶，以一千二百二十五乘之，得二十二萬五百；九位共併，得四百一十八萬八百爲法。列配粟一萬八百七十碩八升，以一萬乘之，得一十億八千七百萬八千爲實，實如法而一，得二十六碩，乃上鄉上等每戶之數，九因，得二十三碩四㪷，乃中等每戶之數，又九因，得二十一碩六升，乃下等每戶之數。又列上鄉上等每戶粟二十六碩，折半，得一十三碩，乃中鄉上等每戶之數，八因，得一十碩四㪷，乃中等每戶之數，又八因，得八碩三㪷二升，乃下等每戶之數。又列中鄉上等每戶粟一十三碩，折半，得六碩五㪷，乃下鄉上等每戶之數，七因，得四碩五㪷五升，乃中等每戶之數，又七因，得三碩一㪷八升五合，乃下等每戶之數。各以每戶之率乘其各等之戶，卽得共粟。合問。}{Working: First lay out the 56 top-grade households in the upper township and multiply by 10,000 to get 560,000. Then lay out the 74 middle-grade households and multiply by 9,000 to get 666,000; lay out the 98 bottom-grade households and multiply by 8,100 to get 793,800. Then lay out the 82 top-grade households in the middle township and multiply by 5,000 to get 410,000; lay out the 120 middle-grade households and multiply by 4,000 to get 480,000; lay out the 160 bottom-grade households and multiply by 3,200 to get 512,000. Then lay out the 95 top-grade households in the lower township and multiply by 2,500 to get 237,500; lay out the 172 middle-grade households and multiply by 1,750 to get 301,000; lay out the 180 bottom-grade households and multiply by 1,225 to get 220,500. Add the 9 entries together to get 4,180,800 as the divisor. Lay out the 10,870 dan 8 sheng of millet to be allotted and multiply by 10,000 to get 1,087,008,000 as the dividend. Divide the dividend by the divisor to get 26 dan, the amount per top-grade household in the upper township. Multiply by \(\tfrac{9}{10}\) to get 23 dan 4 dou per middle-grade household, then multiply by \(\tfrac{9}{10}\) again to get 21 dan 6 sheng per bottom-grade household. Next lay out the 26 dan of millet per top-grade household in the upper township and halve it to get 13 dan per top-grade household in the middle township. Multiply by \(\tfrac{8}{10}\) to get 10 dan 4 dou per middle-grade household, then multiply by \(\tfrac{8}{10}\) again to get 8 dan 3 dou 2 sheng per bottom-grade household. Next lay out the 13 dan of millet per top-grade household in the middle township and halve it to get 6 dan 5 dou per top-grade household in the lower township. Multiply by \(\tfrac{7}{10}\) to get 4 dan 5 dou 5 sheng per middle-grade household, then multiply by \(\tfrac{7}{10}\) again to get 3 dan 1 dou 8 sheng 5 ge per bottom-grade household. For each grade, multiply the rate per household by the number of households in that grade to get its total millet. This agrees with the question.}
\Chapter{19}{商功修築門{\zhsmall 十三問}}{Gate 14. Assessing Labor for Building}{Gate 14. Assessing Labor for Building}{Gate 14. Assessing Labor for Building}
\UnitMark{qimeng-G.14}{G.14}
\Unit{qimeng-014.1}{14.1}{今有穿地積三百六十尺。問：爲堅、壤各幾何？\Gap 答曰：\Gap 堅二百七十尺，\Gap 壤四百五十尺。}{Suppose there is dug ground measuring 360 cubic chi in volume. Question: How much packed earth and how much loose earth will it make? Answer: 270 cubic chi of packed earth; 450 cubic chi of loose earth.}
\UnitCont{術曰：列三百六十尺，以築堅三尺因之，得一千八十尺，以穿地四尺除之，得二百七十尺，爲堅也。又列三百六十尺，以壤五尺因之，得一千八百尺，亦以穿地四尺除之，得壤也。合問。}{Method: Lay out the 360 cubic chi. Multiply by the 3 chi for packed earth to get 1,080 cubic chi, then divide by the 4 chi for dug ground to get 270 cubic chi of packed earth. Lay out the 360 cubic chi again. Multiply by the 5 chi for loose earth to get 1,800 cubic chi, then divide again by the 4 chi for dug ground to get the amount of loose earth. This agrees with the question.}
\Unit{qimeng-014.2}{14.2}{今有城高四丈六尺，下廣三丈六尺，上廣一丈八尺，袤六十四里。問：積幾何？\Gap 答曰：一億四千三百七萬八千四百尺。}{Suppose there is a city wall 4 zhang 6 chi high, 3 zhang 6 chi wide at the bottom, 1 zhang 8 chi wide at the top, and 64 li long. Question: What is its volume? Answer: 143,078,400 cubic chi.}
\UnitCont{術曰：併上、下廣而半之，得二十七尺，{\zhsmall 上下停也。}以高四丈六尺乘之，得一千二百四十二尺於上位。又列袤六十四里，以尺里法一千八百通之，得一十一萬五千二百尺，以乘上位，得城積尺也。合問。}{Method: Add the top and bottom widths and halve the sum to get 27 chi. {\zhsmall This is the level width for the top and bottom.} Multiply by the height, 4 zhang 6 chi, to get 1,242 square chi in the upper place. Then lay out the length, 64 li, and convert at 1,800 chi per li to get 115,200 chi. Multiply by the number in the upper place to get the volume of the city wall in chi. This agrees with the question.}
\Unit{qimeng-014.3}{14.3}{今有牆下廣四尺，上廣三尺，高九尺，袤二里五十步。問：積幾何？\Gap 答曰：一十二萬一千二百七十五尺。}{Suppose there is a wall 4 chi wide at the bottom, 3 chi wide at the top, 9 chi high, and 2 li 50 bu long. Question: What is its volume? Answer: 121,275 cubic chi.}
\UnitCont{術曰：列下廣，併入上廣，折半，得三尺五寸，{\zhsmall 乃上下停濶也。}以高九尺乘之，得三十一尺五寸，寄位。又列袤二里，以三百六十步通之，內子，得七百七十步，以五尺因之，得三千八百五十尺，以乘寄位，得牆積尺也。合問。}{Method: Lay out the bottom width, add in the top width, and halve the sum to get 3 chi 5 cun. {\zhsmall This is the level width for the top and bottom.} Multiply by the height, 9 chi, to get 31 chi 5 cun, and leave that in its place. Then lay out the 2 li of length, convert at 360 bu per li, and add in the extra bu to get 770 bu. Multiply by 5 chi to get 3,850 chi. Multiply by the number left in place to get the volume of the wall in chi. This agrees with the question.}
\Unit{qimeng-014.4}{14.4}{今有垣積六萬八千八百八十六尺，只云上廣二尺二寸，下廣三尺八寸，袤一里一百四十五步。問：高幾何？\Gap 答曰：八尺六寸。}{Suppose there is a wall with a volume of 68,886 cubic chi. All you are told is that it is 2 chi 2 cun wide at the top, 3 chi 8 cun wide at the bottom, and 1 li 145 bu long. Question: How high is it? Answer: 8 chi 6 cun.}
\UnitCont{術曰：置積爲實，列袤一里，以古法三百步通之，內子，得四百四十五步，又以步尺法六因之，得二千六百七十尺爲法，實如法而一，得二十五尺八寸。又併上、下廣，折半，得三尺，除之，卽高。合問。}{Method: Set out the volume as the dividend. Set out the 1 li of length, convert it at the old rate of 300 bu per li, and add in the extra bu to get 445 bu. Then multiply by the rate of 6 chi per bu to get 2,670 chi as the divisor. Divide the dividend by the divisor to get 25 chi 8 cun. Then add the top and bottom widths and halve the sum to get 3 chi. Divide by that to get the height. This agrees with the question.}
\Unit{qimeng-014.5}{14.5}{今要開河，下廣一丈八尺七寸，上廣二丈六尺三寸，深一丈五尺，袤三十六里二百八十五步，春程人功五百九十八尺，除出土功七分之二。問：用徒幾何？\Gap 答曰：五萬二千五百五十一人{\zhsmall 五百九十八分人之四百七十七。}}{Suppose you want to dig a canal 1 zhang 8 chi 7 cun wide at the bottom, 2 zhang 6 chi 3 cun wide at the top, 1 zhang 5 chi deep, and 36 li 285 bu long. The spring norm for one man's labor is 598 cubic chi, with \(\tfrac{2}{7}\) deducted for hauling out the earth. Question: How many laborers will it take? Answer: 52,551 laborers {\zhsmall and \(\tfrac{477}{598}\) of a laborer.}}
\UnitCont{術曰：列程功五百九十八尺，五之，七而一，得定功四百二十七尺七分尺之一也。併上、下廣而半之，得二丈二尺五寸，以深一丈五尺乘之，得三百三十七尺五寸，寄位。列袤三十六里，以古法三百步通之，內子，得一萬一千八十五步，六之通尺，得六萬六千五百一十尺，以乘寄位，得二千二百四十四萬七千一百二十五尺，爲河積也。以分母七之，得一億五千七百一十二萬九千八百七十五爲實。又列定功四百二十七尺，通分內子，得二千九百九十爲法，實如法而一，不滿法者，各以五約之。合問。}{Method: Lay out the labor norm of 598 cubic chi. Multiply by 5 and divide by 7 to get \(427\tfrac{1}{7}\) cubic chi as the labor that counts. Add the top and bottom widths and halve the sum to get 2 zhang 2 chi 5 cun. Multiply by the depth, 1 zhang 5 chi, to get 337 chi 5 cun, and leave that in its place. Lay out the 36 li of length, convert at the old rate of 300 bu per li, and add in the extra bu to get 11,085 bu. Multiply by 6 to convert to 66,510 chi. Multiply by the number left in place to get 22,447,125 cubic chi as the volume of the canal. Multiply by the denominator, 7, to get 157,129,875 as the dividend. Then lay out the 427 cubic chi of labor that counts, convert it into parts and add in the numerator to get 2,990 as the divisor. Divide the dividend by the divisor. If anything is left over, divide both the remainder and the divisor by 5. This agrees with the question.}
\Unit{qimeng-014.6}{14.6}{今要築堤，上廣六尺四寸，下廣一丈五尺六寸，高六尺，袤三里七十四步，冬程人功三百六十四尺。問：共用徒幾何？\Gap 答曰：一千五十九人{\zhsmall 九十一分人之五十七。}}{Suppose you want to build a dike 6 chi 4 cun wide at the top, 1 zhang 5 chi 6 cun wide at the bottom, 6 chi high, and 3 li 74 bu long. The winter norm for one man's labor is 364 cubic chi. Question: How many laborers will it take in all? Answer: 1,059 laborers {\zhsmall and \(\tfrac{57}{91}\) of a laborer.}}
\UnitCont{術曰：併兩廣而半之，得一丈一尺，{\zhsmall 爲停濶也。}以高六尺乘之，得六十六尺於上位。又列袤三里，以古法三百步通之，內子，得九百七十四步，又以尺法六因之，得五千八百四十四尺，以乘上位，得三十八萬五千七百四尺，爲堤積也。以人功三百六十四尺爲法，實如法而一，不滿法者，各以四約之，卽得。合問。}{Method: Add the two widths and halve the sum to get 1 zhang 1 chi. {\zhsmall This is the level width.} Multiply by the height, 6 chi, to get 66 square chi in the upper place. Then lay out the 3 li of length, convert at the old rate of 300 bu per li, and add in the extra bu to get 974 bu. Multiply by the rate of 6 chi per bu to get 5,844 chi. Multiply by the number in the upper place to get 385,704 cubic chi as the volume of the dike. Take the 364 cubic chi of one man's labor as the divisor and divide the dividend by it. If anything is left over, divide both the remainder and the divisor by 4, and you have the answer. This agrees with the question.}
\Unit{qimeng-014.7}{14.7}{今有方堡壔，自方二十四尺，高二丈一尺。問：積尺幾何？\Gap 答曰：一萬二千九十六尺。}{Suppose there is a square fort 24 chi on a side and 2 zhang 1 chi high. Question: What is its volume in chi? Answer: 12,096 cubic chi.}
\UnitCont{術曰：列方二十四尺，自乘，得五百七十六尺，又以高二丈一尺乘之，得一萬二千九十六尺，爲積也。合問。}{Method: Lay out the side, 24 chi, and multiply it by itself to get 576 square chi. Then multiply by the height, 2 zhang 1 chi, to get 12,096 cubic chi as the volume. This agrees with the question.}
\Unit{qimeng-014.8}{14.8}{今有圓堡壔，周三丈七尺，高一丈四尺。問：積尺幾何？\Gap 答曰：一千五百九十七尺{\zhsmall 六分尺之一。}}{Suppose there is a round fort with a circumference of 3 zhang 7 chi and a height of 1 zhang 4 chi. Question: What is its volume? Answer: 1,597 cubic chi {\zhsmall and \(\tfrac{1}{6}\) of a chi.}}
\UnitCont{術曰：列周三丈七尺，自乘，得一千三百六十九尺，又以高一丈四尺乘之，得一萬九千一百六十六尺，以圓法十二而一，不滿法者，各半之。合問。}{Method: Lay out the circumference, 3 zhang 7 chi, and multiply it by itself to get 1,369 square chi. Then multiply by the height, 1 zhang 4 chi, to get 19,166 cubic chi. Divide by the circle divisor, 12. If anything is left over, halve both the remainder and the divisor. This agrees with the question.}
\Unit{qimeng-014.9}{14.9}{今有方亭臺一所，上方二丈八尺，下方三丈二尺，高四丈六尺。問：積尺幾何？\Gap 答曰：四萬一千四百六十一尺{\zhsmall 少半尺。}}{Suppose there is a square pavilion terrace 2 zhang 8 chi on a side at the top, 3 zhang 2 chi on a side at the bottom, and 4 zhang 6 chi high. Question: What is its volume in chi? Answer: 41,461 cubic chi {\zhsmall and the lesser half of a chi.}}
\UnitCont{術曰：上方自乘，下方亦自乘，又上、下方相乘，三位併之，共得二千七百四尺，又以高四丈六尺乘之，得一十二萬四千三百八十四尺，以三而一，不滿法者命之。合問。}{Method: Multiply the top side by itself and the bottom side by itself, then multiply the top and bottom sides together. Add the 3 entries to get 2,704 square chi in all. Then multiply by the height, 4 zhang 6 chi, to get 124,384 cubic chi. Divide by 3 and express what is left over as a fraction. This agrees with the question.}
\Unit{qimeng-014.10}{14.10}{今有圓亭臺一所，下周四丈二尺，上周二丈九尺，高三丈八尺。問：積幾何？\Gap 答曰：四千三十五尺{\zhsmall 一十八分尺之七。}}{Suppose there is a round pavilion terrace with a bottom circumference of 4 zhang 2 chi, a top circumference of 2 zhang 9 chi, and a height of 3 zhang 8 chi. Question: What is its volume? Answer: 4,035 cubic chi {\zhsmall and \(\tfrac{7}{18}\) of a chi.}}
\UnitCont{術曰：下周自乘，上周亦自乘，又上、下周相乘，三位併之，共得三千八百二十三尺，又以高三丈八尺乘之，得一十四萬五千二百七十四尺，以三十六而一，不滿法者，各半之。合問。}{Method: Multiply the bottom circumference by itself and the top circumference by itself, then multiply the bottom and top circumferences together. Add the 3 entries to get 3,823 square chi in all. Then multiply by the height, 3 zhang 8 chi, to get 145,274 cubic chi. Divide by 36. If anything is left over, halve both the remainder and the divisor. This agrees with the question.}
\Unit{qimeng-014.11}{14.11}{今有方錐，下方二丈五尺，高二丈八尺。問：積尺幾何？\Gap 答曰：五千八百三十三尺{\zhsmall 少半尺。}}{Suppose there is a square pyramid 2 zhang 5 chi on a side at the base and 2 zhang 8 chi high. Question: What is its volume in chi? Answer: 5,833 cubic chi {\zhsmall and the lesser half of a chi.}}
\UnitCont{術曰：列下方二丈五尺，自乘，得六百二十五尺，又以高二丈八尺乘之，得一萬七千五百尺，以三而一，不滿法者命之。合問。}{Method: Lay out the side of the base, 2 zhang 5 chi, and multiply it by itself to get 625 square chi. Then multiply by the height, 2 zhang 8 chi, to get 17,500 cubic chi. Divide by 3 and express what is left over as a fraction. This agrees with the question.}
\Unit{qimeng-014.12}{14.12}{今有圓錐，下周五丈四尺，高三丈七尺。問：爲古、徽、宻三積各幾何？\Gap 答曰：\Gap 古積二千九百九十七尺，\Gap 徽積二千八百六十三尺{\zhsmall 一百五十七分尺之五十九。}\Gap 宻積二千八百六十尺{\zhsmall 二十二分尺之一十七。}}{Suppose there is a circular cone with a base circumference of 5 zhang 4 chi and a height of 3 zhang 7 chi. Question: What are the 3 volumes by the old method, Liu Hui's method, and the precise rate, respectively? Answer: By the old method, 2,997 cubic chi. By Liu Hui's method, 2,863 cubic chi {\zhsmall and \(\tfrac{59}{157}\) of a cubic chi.} By the precise rate, 2,860 cubic chi {\zhsmall and \(\tfrac{17}{22}\) of a cubic chi.}}
\UnitCont{古法曰：列下周五丈四尺，自乘，得二千九百一十六尺，以高三丈七尺乘之，得一十萬七千八百九十二尺爲實，以三十六爲法，實如法而一，得古積。合問。}{Old method: Lay out the base circumference, 5 zhang 4 chi, and multiply it by itself to get 2,916 square chi. Multiply by the height, 3 zhang 7 chi, to get 107,892 cubic chi as the dividend. Take 36 as the divisor. Divide the dividend by the divisor to get the volume by the old method. This agrees with the question.}
\UnitCont{徽術曰：下周自乘，又高乘之，又以二十五乘之，得二百六十九萬七千三百爲實，以九百四十二爲法，實如法而一，{\zhsmall 爲法數者，乃圓法十二乘半徽周七十八分半，故爲法也。}不滿法者，各以六約之，得徽積。合問。}{Liu Hui's method: Multiply the base circumference by itself, then multiply by the height, then by 25, to get 2,697,300 as the dividend. Take 942 as the divisor and divide the dividend by it. {\zhsmall The divisor comes from multiplying the circle divisor, 12, by half the circumference in Liu Hui's rate, \(78\tfrac{1}{2}\) parts. That is how the divisor is obtained.} If anything is left over, divide both the remainder and the divisor by 6 to get the volume by Liu Hui's method. This agrees with the question.}
\UnitCont{宻術曰：下周自乘，又高乘之，又以七因之，得七十五萬五千二百四十四爲實，以二百六十四爲法，實如法而一，{\zhsmall 爲法之數，乃圓法十二乘宻周二十二，故爲法。}不滿法者，各以十二約之。合問。}{Close-rate method: Multiply the base circumference by itself, then multiply by the height, then by 7, to get 755,244 as the dividend. Take 264 as the divisor and divide the dividend by it. {\zhsmall The divisor comes from multiplying the circle divisor, 12, by 22, the circumference in the precise rate. That is how the divisor is obtained.} If anything is left over, divide both the remainder and the divisor by 12. This agrees with the question.}
\Unit{qimeng-014.13}{14.13}{今欲築圓城一座，內周二十六里二百一十九步，厚三步半，除水門四處，各濶四步，旱門四處，各濶二步四尺，只云從城外邊每二步二尺安乳頭三枚。問：共安乳頭幾何？{\zhsmall 里步尺率，各依古法。}\Gap 答曰：一萬三百二枚{\zhsmall 七分枚之六。}}{Suppose you want to build a circular city wall with an inside circumference of 26 li 219 bu and a thickness of \(3\tfrac{1}{2}\) bu, leaving openings for 4 water gates, each 4 bu wide, and 4 land gates, each 2 bu 4 chi wide. All you are told is that along the outside of the wall you are to set 3 merlons for every 2 bu 2 chi. Question: How many merlons will there be in all? {\zhsmall Use the old rates for li, bu, and chi throughout.} Answer: 10,302 merlons {\zhsmall and \(\tfrac{6}{7}\) of a merlon.}}
\UnitCont{術曰：列內周通里，內子，得八千一十九步於上位，倍厚步，三之，加上位，以六尺因之，得四萬八千二百四十尺，{\zhsmall 乃城外周之數。}寄位。列水門濶四步，六之，又四之，得九十六尺，以減寄位。又列旱門濶二步，以六因之，內子四，又四之，得六十四尺，又減寄位，餘四萬八千八十尺，{\zhsmall 乃城外周合安乳頭之數。}三之，得一十四萬四千二百四十爲實。又列二步，六之，內子二，得一十四尺爲法，實如法而一，不滿法者，各半之。合問。}{Method: Lay out the inside circumference, convert the li to bu, and add in the extra bu to get 8,019 bu in the upper place. Double the thickness in bu, multiply by 3, and add that to the number in the upper place. Multiply by 6 chi to get 48,240 chi. {\zhsmall That is the outside circumference of the city wall.} Leave it in its place. Lay out the width of a water gate, 4 bu. Multiply by 6, then by 4, to get 96 chi, and subtract that from the number left in place. Then lay out the 2 bu of the width of a land gate. Multiply by 6, add in the 4 chi, and multiply by 4 to get 64 chi. Subtract that too from the number left in place, leaving 48,080 chi. {\zhsmall That is the length along the outside of the city wall where merlons are to go.} Multiply by 3 to get 144,240 as the dividend. Then lay out 2 bu, multiply by 6, and add in the 2 chi to get 14 chi as the divisor. Divide the dividend by the divisor. If anything is left over, halve both the remainder and the divisor. This agrees with the question.}
\Chapter{20}{貴賤反率門{\zhsmall 八問}}{Gate 15. Dear and Cheap, and the Rate Turned Round}{Gate 15. Dear and Cheap, and the Rate Turned Round}{Gate 15. Dear and Cheap}
\UnitMark{qimeng-G.15}{G.15}
\Unit{qimeng-015.1}{15.1}{今有錢三百四十五文，共買檀、乳香一百四十兩，只云乳香兩價貴如檀香兩價一文。問：二色各幾何？\Gap 答曰：\Gap 檀香七十五兩{\zhsmall 兩價二文。}\Gap 乳香六十五兩{\zhsmall 兩價三文。}}{Suppose there is 345 wen to buy a total of 140 liang of sandalwood and frankincense. All you are told is that frankincense costs 1 wen more per liang than sandalwood. Question: How much is there of each kind? Answer: 75 liang of sandalwood {\zhsmall at 2 wen per liang.} 65 liang of frankincense {\zhsmall at 3 wen per liang.}}
\UnitCont{術曰：列錢數爲實，以一百四十兩爲法，實如法而一，得二文，乃檀香兩價，加一文，卽乳香兩價，餘實六十五，爲乳香數也，反減下法，餘七十五，卽檀香數也。合問。{\zhsmall 按此其率者，以錢爲實，物爲法，實如法而一，所得爲賤率價，加一文，卽貴率價，餘實則貴物數，反減下法，餘法爲賤物數也。其積銖，當以石、鈞、秤、斤、兩、銖法約之。其反率者，以物爲實，錢爲法，實如法而一，所得爲貴物，加一，卽賤物，不滿法者，餘實則化爲錢，乃賤價也，反減下法，餘法爲貴價，餘實、餘法相併，得共錢也。}}{Method: Lay out the money as the dividend and take 140 liang as the divisor. Divide the dividend by the divisor to get 2 wen, the price per liang of sandalwood. Add 1 wen to get the price per liang of frankincense. The 65 left over from the dividend is the amount of frankincense. Subtract it in turn from the divisor below. The 75 left is the amount of sandalwood. This agrees with the question. {\zhsmall Note: For the rate as it stands, take the money as the dividend and the goods as the divisor. Divide the dividend by the divisor to get the price at the cheap rate. Add 1 wen to get the price at the dear rate. The remainder of the dividend is the amount of the dearer goods. Subtract it in turn from the divisor below. What is left of the divisor is the amount of the cheaper goods. For a total in zhu, use the divisors for dan, jun, cheng, jin, liang, and zhu to convert it. When the rate is turned round, take the goods as the dividend and the money as the divisor. Divide the dividend by the divisor to get how much a wen buys at the dear rate. Add 1 to get how much a wen buys at the cheap rate. If anything is left over, turn the remainder of the dividend into money: that is what is paid at the cheap rate. Subtract it in turn from the divisor below. What is left of the divisor is what is paid at the dear rate. Add the remainder of the dividend and what is left of the divisor to get the total money.}}
\Unit{qimeng-015.2}{15.2}{今有錢八百四十文，買核桃七千二百九十枚，欲其貴賤率之。問：各幾何？\Gap 答曰：\Gap 其二千一百六十枚{\zhsmall 八枚直錢一文。}\Gap 其五千一百三十枚{\zhsmall 九枚直錢一文。}}{Suppose there is 840 wen to buy 7,290 walnuts, and you want to divide them between the dear and cheap rates. Question: How many at each rate? Answer: 2,160 walnuts {\zhsmall at 8 for 1 wen.} 5,130 walnuts {\zhsmall at 9 for 1 wen.}}
\UnitCont{術曰：列核桃爲實，以錢八百四十爲法，實如法而一，得八枚直錢一文，就加一枚，乃九枚直錢一文，餘實五百七十，反減下法，餘二百七十，八之，得貴物數，其不盡五百七十，九之，得賤物數。合問。}{Method: Lay out the number of walnuts as the dividend and take the 840 wen as the divisor. Divide the dividend by the divisor to get 8 walnuts worth 1 wen. Add 1 walnut to get 9 walnuts worth 1 wen. The remainder of the dividend is 570. Subtract it in turn from the divisor below. Multiply the 270 left by 8 to get the number at the dear rate. Multiply the 570 left over from the dividend by 9 to get the number at the cheap rate. This agrees with the question.}
\Unit{qimeng-015.3}{15.3}{今有錢一十六貫五百文，買漆一石三鈞一秤四斤五兩六銖，欲其貴賤石率之。問：各幾何？\Gap 答曰：\Gap 其一石三鈞四兩一十八銖{\zhsmall 石價八千六百三十四文。}\Gap 其一秤四斤一十二銖{\zhsmall 石價八千六百三十三文。}}{Suppose there is 16 guan 500 wen to buy 1 dan 3 jun 1 cheng 4 jin 5 liang 6 zhu of lacquer, and you want to price it at dear and cheap rates per dan. Question: How much at each rate? Answer: 1 dan 3 jun 4 liang 18 zhu {\zhsmall at 8,634 wen per dan.} 1 cheng 4 jin 12 zhu {\zhsmall at 8,633 wen per dan.}}
\UnitCont{術曰：列漆通銖，得八萬八千六十二爲法，列錢，以四萬六千八十乘之，得七億六千三十二萬爲實，實如法而一，得八千六百三十三文，爲賤石價，加一文，卽貴石價，不盡八萬七百五十四，反減下法，餘七千三百八，以秤斤銖法除之，得一秤四斤一十二銖，爲賤數，其不盡八萬七百五十四，以石鈞兩銖法除之，得貴數。合問。}{Method: Lay out the lacquer and convert it to zhu to get 88,062 as the divisor. Lay out the money and multiply by 46,080 to get 760,320,000 as the dividend. Divide the dividend by the divisor to get 8,633 wen, the cheap price per dan. Add 1 wen to get the dear price per dan. There are 80,754 left over. Subtract this in turn from the divisor below to leave 7,308. Divide by the divisors for cheng, jin, and zhu to get 1 cheng 4 jin 12 zhu as the amount at the cheap rate. Divide the 80,754 left over by the divisors for dan, jun, liang, and zhu to get the amount at the dear rate. This agrees with the question.}
\Unit{qimeng-015.4}{15.4}{今有錢二十五貫三百文，買絲二石二鈞一秤三斤四兩八銖，欲其貴賤鈞率之。問：各幾何？\Gap 答曰：\Gap 其二石二斤五兩八銖{\zhsmall 鈞價二貫三百八十五文。}\Gap 其二鈞一秤一十五兩{\zhsmall 鈞價二貫三百八十四文。}}{Suppose there is 25 guan 300 wen to buy 2 dan 2 jun 1 cheng 3 jin 4 liang 8 zhu of silk thread, and you want to price it at dear and cheap rates per jun. Question: How much at each rate? Answer: 2 dan 2 jin 5 liang 8 zhu {\zhsmall at 2 guan 385 wen per jun.} 2 jun 1 cheng 15 liang {\zhsmall at 2 guan 384 wen per jun.}}
\UnitCont{術曰：列錢，以一萬一千五百二十乘之，得二億九千一百四十五萬六千爲實，列絲通銖，得一十二萬二千二百一十六爲法，實如法而一，得二千三百八十四，爲賤鈞價，內加一文，卽貴鈞價，不盡九萬三千五十六，反減下法，餘二萬九千一百六十，以鈞秤兩銖法除之，得二鈞一秤一十五兩，爲賤數，其不盡九萬三千五十六，以石斤兩銖法除之，得二石二斤五兩八銖，卽貴數。合問。}{Method: Lay out the money and multiply by 11,520 to get 291,456,000 as the dividend. Lay out the silk thread and convert it to zhu to get 122,216 as the divisor. Divide the dividend by the divisor to get 2,384 as the cheap price per jun. Add 1 wen to get the dear price per jun. There are 93,056 left over. Subtract this in turn from the divisor below to leave 29,160. Divide by the divisors for jun, cheng, liang, and zhu to get 2 jun 1 cheng 15 liang as the amount at the cheap rate. Divide the 93,056 left over by the divisors for dan, jin, liang, and zhu to get 2 dan 2 jin 5 liang 8 zhu as the amount at the dear rate. This agrees with the question.}
\Unit{qimeng-015.5}{15.5}{今有錢一百貫，買胡椒二十七石一鈞一秤三斤一十二兩一十八銖，欲其貴賤秤率之。問：得幾何？\Gap 答曰：\Gap 其二石二鈞八斤一十兩{\zhsmall 秤價四百五十七文。}\Gap 其二十四石三鈞一十斤二兩一十八銖{\zhsmall 秤價四百五十六文。}}{Suppose there is 100 guan to buy 27 dan 1 jun 1 cheng 3 jin 12 liang 18 zhu of pepper, and you want to price it at dear and cheap rates per cheng. Question: What amounts do you get? Answer: 2 dan 2 jun 8 jin 10 liang {\zhsmall at 457 wen per cheng.} 24 dan 3 jun 10 jin 2 liang 18 zhu {\zhsmall at 456 wen per cheng.}}
\UnitCont{術曰：列椒通銖，得一百二十六萬二千八百九十八爲法，列錢，以五千七百六十乘之，得五億七千六百爲實，實如法而一，得四百五十六文，爲賤秤價，內加一文，卽貴秤價，不盡一十一萬八千五百一十二，反減下法，餘一百一十四萬四千三百八十六，以石鈞斤兩銖法除之，得二十四石三鈞一十斤二兩一十八銖，爲賤數，其不盡一十一萬八千五百一十二，以石鈞斤兩銖法除之，得二石二鈞八斤一十兩，卽貴數。合問。}{Method: Lay out the pepper and convert it to zhu to get 1,262,898 as the divisor. Lay out the money and multiply by 5,760 to get 500,007,600 [this edition: 576,000,000: the print leaves out 萬 at the end] as the dividend. Divide the dividend by the divisor to get 456 wen, the cheap price per cheng. Add 1 wen to get the dear price per cheng. There are 118,512 left over. Subtract this in turn from the divisor below to leave 1,144,386. Divide by the divisors for dan, jun, jin, liang, and zhu to get 24 dan 3 jun 10 jin 2 liang 18 zhu as the amount at the cheap rate. Divide the 118,512 left over by the divisors for dan, jun, jin, liang, and zhu to get 2 dan 2 jun 8 jin 10 liang as the amount at the dear rate. This agrees with the question.}
\Unit{qimeng-015.6}{15.6}{今有錢二百五十貫，買桂花一十二石三鈞一秤一十三斤九兩四銖，欲其貴賤斤率之。問：各幾何？\Gap 答曰：\Gap 其五石一秤一十三斤五兩八銖{\zhsmall 斤價一百六十一文。}\Gap 其七石三鈞三兩二十銖{\zhsmall 斤價一百六十文。}}{Suppose there is 250 guan to buy 12 dan 3 jun 1 cheng 13 jin 9 liang 4 zhu of osmanthus flowers, and you want to price them at dear and cheap rates per jin. Question: How much at each rate? Answer: 5 dan 1 cheng 13 jin 5 liang 8 zhu {\zhsmall at 161 wen per jin.} 7 dan 3 jun 3 liang 20 zhu {\zhsmall at 160 wen per jin.}}
\UnitCont{術曰：列錢，以三百八十四乘之，得九千六百萬爲實，列桂花通銖，得五十九萬八千四百九十二爲法，實如法而一，得一百六十文，爲賤斤價，內加一文，卽貴斤價，不盡二十四萬一千二百八十，反減下法，餘三十五萬七千二百一十二，以石鈞兩銖法除之，得七石三鈞三兩二十銖，爲賤數，其不盡二十四萬一千二百八十，以石秤斤兩銖法除之，得五石一秤一十三斤五兩八銖，卽貴數。合問。}{Method: Lay out the money and multiply by 384 to get 96,000,000 as the dividend. Lay out the osmanthus flowers and convert them to zhu to get 598,492 as the divisor. Divide the dividend by the divisor to get 160 wen, the cheap price per jin. Add 1 wen to get the dear price per jin. There are 241,280 left over. Subtract this in turn from the divisor below to leave 357,212. Divide by the divisors for dan, jun, liang, and zhu to get 7 dan 3 jun 3 liang 20 zhu as the amount at the cheap rate. Divide the 241,280 left over by the divisors for dan, cheng, jin, liang, and zhu to get 5 dan 1 cheng 13 jin 5 liang 8 zhu as the amount at the dear rate. This agrees with the question.}
\Unit{qimeng-015.7}{15.7}{今有錢三十八貫四百文，買木香一石二鈞一十四斤一十四兩八銖，欲其貴賤兩率。問：各幾何？\Gap 答曰：\Gap 其二鈞一斤四兩{\zhsmall 兩價一十三文。}\Gap 其一石一十三斤一十兩八銖{\zhsmall 兩價一十二文。}}{Suppose there is 38 guan 400 wen to buy 1 dan 2 jun 14 jin 14 liang 8 zhu of costus root, and you want to price it at dear and cheap rates per liang. Question: How much at each rate? Answer: 2 jun 1 jin 4 liang {\zhsmall at 13 wen per liang.} 1 dan 13 jin 10 liang 8 zhu {\zhsmall at 12 wen per liang.}}
\UnitCont{術曰：列木香通銖，得七萬四千八百四十爲法，列錢，以二十四乘之，得九十二萬一千六百爲實，實如法而一，得一十二文，爲賤兩價，內加一文，卽貴兩價，不盡二萬三千五百二十，反減下法，餘五萬一千三百二十，以石斤兩銖法除之，得一石一十三斤一十兩八銖，爲賤數，其不盡二萬三千五百二十，以鈞斤兩銖法除之，得二鈞一斤四兩，卽貴數。合問。}{Method: Lay out the costus root and convert it to zhu to get 74,840 as the divisor. Lay out the money and multiply by 24 to get 921,600 as the dividend. Divide the dividend by the divisor to get 12 wen, the cheap price per liang. Add 1 wen to get the dear price per liang. There are 23,520 left over. Subtract this in turn from the divisor below to leave 51,320. Divide by the divisors for dan, jin, liang, and zhu to get 1 dan 13 jin 10 liang 8 zhu as the amount at the cheap rate. Divide the 23,520 left over by the divisors for jun, jin, liang, and zhu to get 2 jun 1 jin 4 liang as the amount at the dear rate. This agrees with the question.}
\Unit{qimeng-015.8}{15.8}{今有錢二十八貫六百八十文，買黄蠟二石三鈞一秤三斤六兩八銖，欲其貴賤銖率之。問：各幾何？\Gap 答曰：\Gap 其三鈞一十斤二兩一十六銖{\zhsmall 四銖直錢一文。}\Gap 其二石八斤三兩一十六銖{\zhsmall 五銖直錢一文。}}{Suppose there is 28 guan 680 wen to buy 2 dan 3 jun 1 cheng 3 jin 6 liang 8 zhu of yellow wax, and you want to set dear and cheap rates in zhu. Question: How much at each rate? Answer: 3 jun 10 jin 2 liang 16 zhu {\zhsmall at 4 zhu for 1 wen.} 2 dan 8 jin 3 liang 16 zhu {\zhsmall at 5 zhu for 1 wen.}}
\UnitCont{術曰：列蠟通銖，得一十三萬三千七百八十四爲實，以錢爲法，實如法而一，得四銖直錢一文，乃貴物也，內加一銖，卽賤物也，不盡一萬九千六十四，乃賤價也，反減下法，餘九千六百一十六，卽貴價，四之，得三萬八千四百六十四，以鈞斤兩銖法約之，得三鈞一十斤二兩一十六銖，其不盡一萬九千六十四，五之，得九萬五千三百二十，以石斤兩銖法除之，得二石八斤三兩一十六銖。合問。}{Method: Lay out the wax and convert it to zhu to get 133,784 as the dividend. Take the money as the divisor and divide the dividend by it to get 4 zhu worth 1 wen. That is the amount at the dear rate. Add 1 zhu to get the amount at the cheap rate. The 19,064 left over is the money paid at the cheap rate. Subtract it in turn from the divisor below. The 9,616 left is the money paid at the dear rate. Multiply it by 4 to get 38,464, and use the divisors for jun, jin, liang, and zhu to get 3 jun 10 jin 2 liang 16 zhu. Multiply the 19,064 left over by 5 to get 95,320, and divide by the divisors for dan, jin, liang, and zhu to get 2 dan 8 jin 3 liang 16 zhu. This agrees with the question.}
\UnitEnd{qimeng-V.2}{V.2}{新編筭學啓蒙卷中}{Newly Compiled Introduction to Mathematical Studies, Middle Volume}
\Volume{3}{新編筭學啓蒙卷下\quad {\VolBy 松\Gap 庭\Gap 朱\Gap {\zhsmall 世傑}\Gap 編撰}}{Newly Compiled Introduction to Mathematical Studies, Lower Volume\quad {\VolBy Compiled and written by Zhu Songting {\zhsmall Shijie}}}{Volume 3}
\Chapter{21}{之分齊同門{\zhsmall 九問}}{Gate 16. Fractions, Brought into Step and Made the Same}{Gate 16. Fractions, Brought into Step and Made the Same}{Gate 16. Fractions}
\UnitMark{qimeng-G.16}{G.16}
\Unit{qimeng-016.1}{16.1}{今有五十六分之二十一。問：約之幾何？\Gap 答曰：八分之三。}{Suppose there is the fraction \(\tfrac{21}{56}\). Question: What is it when reduced? Answer: \(\tfrac{3}{8}\).}
\UnitCont{術曰：先列分母五十六於上位，次列分子二十一於下位，以子兩次減其母，餘一十四，母復減其子，餘七，子又減其母，亦餘七，乃得等數，爲約法。別列分母五十六、分子二十一，各以法約之。合問。{\zhsmall 但有除分者，餘不盡之數，不可棄之，棄之則不合其源，可以爲之分言之。之分者，乃乘除往來之數，還源則不失其本也。故《九章》設諸分於篇首者爲何？謂之分者，乃開筭之戶𦟛也，緣其義閎遠，其術奥妙，是以學者造之鮮矣。故張丘建有云：「不患乘除之爲難，而患通分之爲難」是也。且合、減、課分之術，乃羣其母而齊其子，母法子實而一。平分者，母互乘子，副併爲平實，母相乘爲法，以列數乘未併者，各爲列實，以列數乘法，減多益少而平。經分者，錢爲實，人爲法而一，重有分者，同而通之。乘分者，子相乘爲實，母相乘爲法而一。約分者，治數之繁也，設有四分之二，減而言之，卽二分之一也，可約則約，可半則半。比類前問：欲買馬五十六匹，已買二十一匹。問：幾分中買訖幾分？答曰：八分中買三分也。}}{Method: First set out the denominator, 56, in the upper place, then the numerator, 21, in the lower place. Subtract the numerator from the denominator twice, leaving 14. Take the new denominator in turn from the numerator, leaving 7. Take the new numerator from the denominator, again leaving 7. You now have the common measure, the divisor that reduces the fraction. Set out the denominator, 56, and the numerator, 21, afresh and divide each by that divisor. This agrees with the question. {\zhsmall Whenever division leaves a remainder, you cannot throw it away. If you do, you will not get back to the number you started with. You can express it as a fraction. Fractions are numbers that go back and forth in multiplication and division. When you go back to the source, you do not lose the original number. Why, then, does the Nine Chapters put fractions at the start? Fractions are the doors and windows [this edition: the print has 𦟛 for \mbox{牖,} ``window''; see M.8] that let you into calculation. The ideas behind them are wide-ranging and far-reaching, and their methods are deep and subtle. That is why few learners master them. That is what Zhang Qiujian meant when he said, ``It is not multiplying and dividing you have to worry about; it is making fractions pass into one another.'' Now, to add, subtract, or compare fractions, bring their denominators together and bring their numerators into step. Take the denominator as the divisor and the numerator as the dividend, and divide. To level fractions, cross-multiply the denominators with the numerators. Add the products on the side to get the leveling dividend, and multiply the denominators together to get the divisor. Multiply each entry you have not added by the number of entries to get its own dividend. Multiply the divisor by the number of entries. Take from the greater and add to the lesser to make them level. To share fractions, take the money as the dividend and the number of people as the divisor, and divide. If both have fractions, make the denominators the same and convert both amounts into those parts. To multiply fractions, multiply the numerators together as the dividend and the denominators together as the divisor, and divide. Reducing fractions is a way to simplify unwieldy numbers. Suppose you have \(\tfrac{2}{4}\). In reduced terms that is \(\tfrac{1}{2}\). If you can reduce, reduce; if you can halve, halve. Take a case like the question above: you want to buy 56 horses and have already bought 21. Question: How many parts out of how many have you bought? Answer: You have bought 3 parts out of 8.}}
\Unit{qimeng-016.2}{16.2}{今有甲絲八分兩之七，乙絲七分兩之六，丙絲六分兩之五。問：合之得幾何？\Gap 答曰：二兩{\zhsmall 一百六十八分兩之九十五。}}{Suppose there is \(\tfrac{7}{8}\) liang of silk thread in lot A, \(\tfrac{6}{7}\) liang in lot B, and \(\tfrac{5}{6}\) liang in lot C. Question: How much is there altogether? Answer: 2 liang {\zhsmall and \(\tfrac{95}{168}\) liang.}}
\UnitCont{術曰：依圖布筭，}{Method: Lay out the rods as in the diagram:}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{8}&&\kern4pt\BoardZh{八分}&\RodInt{7}&&\kern4pt\BoardZh{之七}&8&&\kern4pt\BoardEn{parts}&7&&\kern4pt\BoardEn{of them}\cr
\RodInt{7}&&\kern4pt\BoardZh{七分}&\RodInt{6}&&\kern4pt\BoardZh{之六}&7&&\kern4pt\BoardEn{parts}&6&&\kern4pt\BoardEn{of them}\cr
\RodInt{6}&&\kern4pt\BoardZh{六分}&\RodInt{5}&&\kern4pt\BoardZh{之五}&6&&\kern4pt\BoardEn{parts}&5&&\kern4pt\BoardEn{of them}\cr
}{190pt}{}}%
}{}
\UnitCont{母互乘子，右上得二百九十四，右中得二百八十八，右下得二百八十，三位併之，共得八百六十二爲實，左行分母相乘，得三百三十六爲法，實如法而一，不滿法者，各半之。合問。}{Cross-multiply the denominators and numerators to get 294 at the top right, 288 at the middle right, and 280 at the bottom right. Add all 3 entries to get 862 for the dividend. Multiply the denominators in the left column together to get 336 for the divisor. Divide the dividend by the divisor, then halve both the remainder and the divisor. This agrees with the question.}
\Unit{qimeng-016.3}{16.3}{今有甲錢九分錢之五，減其乙錢七分錢之三。問：餘幾何？\Gap 答曰：六十三分錢之八。}{Suppose there is \(\tfrac{5}{9}\) qian of A's money. Subtract B's \(\tfrac{3}{7}\) qian. Question: How much is left? Answer: \(\tfrac{8}{63}\) qian.}
\UnitCont{術曰：依圖布筭，}{Method: Lay out the rods as in the diagram:}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{9}&&\kern4pt\BoardZh{九分}&\RodInt{5}&&\kern4pt\BoardZh{之五}&9&&\kern4pt\BoardEn{parts}&5&&\kern4pt\BoardEn{of them}\cr
\RodInt{7}&&\kern4pt\BoardZh{七分}&\RodInt{3}&&\kern4pt\BoardZh{之三}&7&&\kern4pt\BoardEn{parts}&3&&\kern4pt\BoardEn{of them}\cr
}{190pt}{}}%
}{}
\UnitCont{母互乘子，右上得三十五，右下得二十七，以小減多，餘八爲實，左行分毋相乘，得六十三爲法，實如法而一，不滿法者命之。合問。}{Cross-multiply the denominators and numerators to get 35 at the top right and 27 at the bottom right. Subtract the smaller from the larger, leaving 8 for the dividend. Multiply the denominators in the left column together to get 63 for the divisor. Divide the dividend by the divisor and name the remainder as a fraction. This agrees with the question.}
\Unit{qimeng-016.4}{16.4}{今有甲持絹七分尺之五，乙持絹四分尺之三。問：孰多？多幾何？\Gap 答曰：乙絹多，多二十八分尺之一。}{Suppose there is plain silk: A has \(\tfrac{5}{7}\) chi and B has \(\tfrac{3}{4}\) chi. Question: Who has more, and by how much? Answer: B has more plain silk, by \(\tfrac{1}{28}\) chi.}
\UnitCont{術曰：依圖布筭，}{Method: Lay out the rods as in the diagram:}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{7}&&\kern4pt\BoardZh{七分}&\RodInt{5}&&\kern4pt\BoardZh{之五}&7&&\kern4pt\BoardEn{parts}&5&&\kern4pt\BoardEn{of them}\cr
\RodInt{4}&&\kern4pt\BoardZh{四分}&\RodInt{3}&&\kern4pt\BoardZh{之三}&4&&\kern4pt\BoardEn{parts}&3&&\kern4pt\BoardEn{of them}\cr
}{190pt}{}}%
}{}
\UnitCont{毋互乘子，右上得二十，右下得二十一，以小減多，餘一爲實，分毋相乘，得二十八爲法，實如法而一，不滿法者命之。合問。}{Cross-multiply the denominators and numerators to get 20 at the top right and 21 at the bottom right. Subtract the smaller from the larger, leaving 1 for the dividend. Multiply the denominators together to get 28 for the divisor. Divide the dividend by the divisor and name the remainder as a fraction. This agrees with the question.}
\Unit{qimeng-016.5}{16.5}{今有甲米六分㪷之五，乙米五分㪷之四，丙米四分㪷之三。問：減多益小，各幾何而平？\Gap 答曰：各平一百八十分之一百四十三。}{Suppose there is rice: \(\tfrac{5}{6}\) dou in lot A, \(\tfrac{4}{5}\) dou in lot B, and \(\tfrac{3}{4}\) dou in lot C. Question: If you take from the greater and add to the small [this edition: read \mbox{少,} the lesser; see M.9] to level them, how much will each have? Answer: Each levels out at \(\tfrac{143}{180}\).}
\UnitCont{術曰：依圖布筭，}{Method: Lay out the rods as in the diagram:}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{6}&&\kern4pt\BoardZh{六分}&\RodInt{5}&&\kern4pt\BoardZh{之五}&6&&\kern4pt\BoardEn{parts}&5&&\kern4pt\BoardEn{of them}\cr
\RodInt{5}&&\kern4pt\BoardZh{五分}&\RodInt{4}&&\kern4pt\BoardZh{之四}&5&&\kern4pt\BoardEn{parts}&4&&\kern4pt\BoardEn{of them}\cr
\RodInt{4}&&\kern4pt\BoardZh{四分}&\RodInt{3}&&\kern4pt\BoardZh{之三}&4&&\kern4pt\BoardEn{parts}&3&&\kern4pt\BoardEn{of them}\cr
}{190pt}{}}%
}{}
\UnitCont{母互乘子，右上得一百，右中得九十六，右下得九十，各爲列實，副併，得二百八十六爲平實，左行分母相乘，得一百二十爲法，又三之，得三百六十，亦三因右行未併者，平實、法、實各半之，得數，減右上七，減右中一，而益右下，得各平也。合問。}{Cross-multiply the denominators and numerators to get 100 at the top right, 96 at the middle right, and 90 at the bottom right. Take each as a separate dividend. Add them up on the side to get 286 for the leveling dividend. Multiply the denominators in the left column together to get 120 for the divisor, then triple it to get 360. Multiply the unadded entries in the right column by 3 as well. Halve the leveling dividend, the divisor, and each separate dividend. From the resulting numbers, take 7 from the top right and 1 from the middle right and add them to the bottom right. This makes them all level. This agrees with the question.}
\Unit{qimeng-016.6}{16.6}{今有六人五分人之四，分銀八兩七分兩之三、六分兩之五。問：人得幾何？\Gap 答曰：一兩{\zhsmall 一千四百二十八分兩之五百一十七。}}{Suppose there is silver to share among \(6\tfrac{4}{5}\) people: 8 liang plus \(\tfrac{3}{7}\) liang and \(\tfrac{5}{6}\) liang. Question: How much does each person get? Answer: 1 liang {\zhsmall and \(\tfrac{517}{1{,}428}\) liang.}}
\UnitCont{術曰：依圖布筭，}{Method: Lay out the rods as in the diagram:}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{7}&&\kern4pt\BoardZh{七分}&\RodInt{3}&&\kern4pt\BoardZh{之三}&7&&\kern4pt\BoardEn{parts}&3&&\kern4pt\BoardEn{of them}\cr
\RodInt{6}&&\kern4pt\BoardZh{六分}&\RodInt{5}&&\kern4pt\BoardZh{之五}&6&&\kern4pt\BoardEn{parts}&5&&\kern4pt\BoardEn{of them}\cr
}{190pt}{}}%
}{}
\UnitCont{母互乘子，併之，得五十三，寄位。左行相乘，得四十二，以乘銀八兩，得三百三十六，併入寄位，共得三百八十九，以人分母五因之，得一千九百四十五爲實。又列六人，通分內子，得三十四，以銀分母四十二乘之，得一千四百二十八爲法，實如法而一，得一兩，不滿法者命之。合問。}{Cross-multiply the denominators and numerators and add the products to get 53. Leave it in its place. Multiply the entries in the left column together to get 42. Use this to multiply the 8 liang of silver and get 336. Add it to the number left in place, making 389 in all. Multiply by 5, the denominator for the people, to get 1,945 for the dividend. Now lay out the 6 people, convert into parts, and add in the numerator to get 34. Multiply this by 42, the denominator for the silver, to get 1,428 for the divisor. Divide the dividend by the divisor to get 1 liang, and name the remainder as a fraction. This agrees with the question.}
\Unit{qimeng-016.7}{16.7}{今有田，濶一十三分步之九，長一十八分步之十一。問：爲田幾何？\Gap 答曰：二十六分步之十一。}{Suppose there is a field \(\tfrac{9}{13}\) bu wide and \(\tfrac{11}{18}\) bu long. Question: What is its area? Answer: \(\tfrac{11}{26}\) square bu.}
\UnitCont{術曰：依圖布筭，}{Method: Lay out the rods as in the diagram:}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{13}&&\kern4pt\BoardZh{右行}&\RodInt{9}&&\kern4pt\BoardZh{右行}&13&&\kern4pt\BoardEn{right column}&9&&\kern4pt\BoardEn{right column}\cr
\RodInt{18}&&\kern4pt\BoardZh{母相乘}&\RodInt{11}&&\kern4pt\BoardZh{子相乘}&18&&\kern4pt\BoardEn{the denominators multiplied}&11&&\kern4pt\BoardEn{the numerators multiplied}\cr
}{190pt}{}}%
}{}
\UnitCont{列分母相乘，得二百三十四爲法，分子相乘，得九十九爲實，實如法而一，不滿法者，各九約之。合問。}{[this edition: the column with 13 and 18 is the left one; the print has ``right column'' beside both] Lay out the denominators and multiply them together to get 234 for the divisor. Multiply the numerators together to get 99 for the dividend. Divide the dividend by the divisor, then divide both the remainder and the divisor by 9. This agrees with the question.}
\Unit{qimeng-016.8}{16.8}{今有錢三百四十六貫八百文，買絲二百九十八斤。問：斤價幾何？\Gap 答曰：一貫一百六十三文{\zhsmall 一百四十九分文之一百一十三。}}{Suppose there is 346 guan 800 wen, which buys 298 jin of silk thread. Question: What is the price per jin? Answer: 1 guan 163 wen {\zhsmall and \(\tfrac{113}{149}\) of a wen.}}
\UnitCont{術曰：列錢數於上爲實，以絲數爲法，實如法而一，不滿法者，各半之。合問。}{Method: Lay out the amount of money above as the dividend, and take the amount of silk thread as the divisor. Divide the dividend by the divisor, then halve both the remainder and the divisor. This agrees with the question.}
\Unit{qimeng-016.9}{16.9}{今有絲二百九十八斤，斤價一貫一百六十三文一百四十九分文之一百一十三。問：直錢幾何？\Gap 答曰：三百四十六貫八百文。}{Suppose there is 298 jin of silk thread at 1 guan \(163\tfrac{113}{149}\) wen per jin. Question: How much money is it worth? Answer: 346 guan 800 wen.}
\UnitCont{術曰：列共絲於上，斤價通分內子，得一十七萬三千四百，以乘上位，得五千一百六十七萬三千二百，以分母一百四十九約之。合問。}{Method: Lay out the total amount of silk thread in the upper place. Convert the price per jin into parts and add in the numerator to get 173,400. Multiply the upper number by this to get 51,673,200, then divide by the denominator, 149. This agrees with the question.}
\Chapter{22}{堆積還源門{\zhsmall 十四問}}{Gate 17. Heaps, and Back to the Source}{Gate 17. Heaps, and Back to the Source}{Gate 17. Heaps, and Back to the Source}
\UnitMark{qimeng-G.17}{G.17}
\Unit{qimeng-017.1}{17.1}{今有茭草，底子每面五十四束。問：積幾何？\Gap 答曰：一千四百八十五束。}{Suppose there is a stack of hay with 54 bundles in the bottom row on each side. Question: How many bundles are in the stack? Answer: 1,485 bundles.}
\UnitCont{術曰：副置五十四束，下位添一束，以乘上位，得二千九百七十，半之，得積。合問。}{Method: Set out 54 bundles twice. Add 1 bundle in the lower place and use the result to multiply the upper number, giving 2,970. Halve this to get the total in the stack. This agrees with the question.}
\Unit{qimeng-017.2}{17.2}{今有圓箭一束，外周五十四隻。問：積幾何？\Gap 答曰：二百七十一隻。}{Suppose there is a round bundle of arrows with 54 arrows around the outside. Question: How many arrows are there altogether? Answer: 271 arrows.}
\UnitCont{術曰：副置五十四隻，上位添六隻，以下位乘之，得三千二百四十爲實，以圓法十二而一，加心箭一隻。合問。}{Method: Set out 54 arrows twice. Add 6 arrows in the upper place and multiply by the lower number to get 3,240 for the dividend. Divide by 12, the divisor for round bundles, and add 1 for the arrow in the middle. This agrees with the question.}
\Unit{qimeng-017.3}{17.3}{今有方箭一束，外周四十四隻。問：積幾何？\Gap 答曰：一百四十四隻。}{Suppose there is a square bundle of arrows with 44 arrows around the outside. Question: How many arrows are there altogether? Answer: 144 arrows.}
\UnitCont{術曰：副置四十四隻，各添四隻，相乘，得二千三百四爲實，以一十六爲法而一。合問。}{Method: Set out 44 arrows twice. Add 4 arrows to each number and multiply them together to get 2,304 for the dividend. Take 16 for the divisor and divide. This agrees with the question.}
\Unit{qimeng-017.4}{17.4}{今有三角垜果子，每面底子四十四箇。問：共積幾何？\Gap 答曰：一萬五千一百八十箇。}{Suppose there is a three-cornered pile of fruit with 44 pieces along each side at the bottom. Question: How many pieces are in the pile altogether? Answer: 15,180 pieces.}
\UnitCont{術曰：列底子，添三，以底子乘之，得數又添二，又以底子乘之，得九萬一千八十爲實，以六爲法，實如法而一。合問。}{Method: Lay out the bottom-row count and add 3. Multiply by the bottom-row count, add 2 to the result, and multiply by the bottom-row count again. This gives 91,080 for the dividend. Take 6 for the divisor and divide the dividend by it. This agrees with the question.}
\Unit{qimeng-017.5}{17.5}{今有四角垜果子，每面底子四十四箇。問：共積幾何？\Gap 答曰：二萬九千三百七十箇。}{Suppose there is a four-cornered pile of fruit with 44 pieces along each side at the bottom. Question: How many pieces are in the pile altogether? Answer: 29,370 pieces.}
\UnitCont{術曰：列底子，添一箇半，以底子乘之，得數又添半箇，又以底子乘之，得八萬八千一百一十爲實，以三爲法，實如法而一。合問。}{Method: Lay out the bottom-row count and add \(1\tfrac{1}{2}\) pieces. Multiply by the bottom-row count, add \(\tfrac{1}{2}\) piece to the result, and multiply by the bottom-row count again. This gives 88,110 for the dividend. Take 3 for the divisor and divide the dividend by it. This agrees with the question.}
\Unit{qimeng-017.6}{17.6}{今有圓毬一隻，徑一尺六寸。問：積幾何？\Gap 答曰：二千三百四寸。}{Suppose there is a ball 1 chi 6 cun in diameter. Question: What is its volume? Answer: 2,304 cubic cun.}
\UnitCont{術曰：列一尺六寸，再自乘，又九因，得三萬六千八百六十四寸，以十六而一。合問。}{Method: Lay out 1 chi 6 cun and cube it. Multiply by 9 to get 36,864 cubic cun, then divide by 16. This agrees with the question.}
\Unit{qimeng-017.7}{17.7}{今有金毬一隻，周三尺六寸，厚四分。問：重幾何？\Gap 答曰：一百八十一斤{\zhsmall 一十一兩六錢四分八厘。}}{Suppose there is a gold ball with a circumference of 3 chi 6 cun and a wall 4 fen thick. Question: How much does it weigh? Answer: 181 jin {\zhsmall 11 liang 6 qian 4 fen 8 li.}}
\UnitCont{術曰：列三尺六寸，以三而一，得一尺二寸，爲虛實之徑，再自乘，得一千七百二十八寸，又九之，十六而一，得九百七十二寸，{\zhsmall 乃虛實共積也。}寄位。又列徑一尺二寸，減上、下厚八分，餘一尺一寸二分，再自乘，得一千四百四寸九分二厘八毫，又九因，十六而一，得七百九十寸二分七厘二毫，{\zhsmall 乃虛積數。}以減寄位，餘金積寸也。寸下分者，身外加六爲兩。{\zhsmall 金自方一寸，重一斤。}合問。}{Method: Lay out 3 chi 6 cun and divide by 3 to get 1 chi 2 cun, the diameter of the hollow and solid together. Cube it to get 1,728 cubic cun. Multiply by 9 and divide by 16 to get 972 cubic cun. {\zhsmall This is the volume of the hollow and solid together.} Leave it in its place. Now lay out the diameter of 1 chi 2 cun again. Take away 8 fen for the thickness at the top and bottom, leaving 1 chi 1 cun 2 fen. Cube this to get 1,404 cubic cun 9 fen 2 li 8 hao. Multiply by 9 and divide by 16 to get 790 cubic cun 2 fen 7 li 2 hao. {\zhsmall This is the hollow volume.} Subtract it from the number left in place. What remains is the volume of the gold in cubic cun. For the fraction below a cubic cun, add six outside the body to get liang. {\zhsmall A cube of gold 1 cun on a side weighs 1 jin.} This agrees with the question.}
\Unit{qimeng-017.8}{17.8}{今有茭草，積一千四百八十五束。問：底面幾何？\Gap 答曰：五十四束。}{Suppose there is a stack of hay totaling 1,485 bundles. Question: How many bundles are in the bottom row on each side? Answer: 54 bundles.}
\UnitCont{術曰：列積，倍之，得二千九百七十爲實，以一爲從方，一爲廉法，開平方除之。合問。}{Method: Lay out the total and double it to get 2,970 for the dividend. Take 1 for the appended square and 1 for the edge divisor. Divide by square-root extraction. This agrees with the question.}
\Unit{qimeng-017.9}{17.9}{今有圓箭二百七十一隻。問：外周幾何？\Gap 答曰：五十四隻。}{Suppose there is a round bundle of 271 arrows. Question: How many arrows are around the outside? Answer: 54 arrows.}
\UnitCont{術曰：列積，減一，餘以十二乘之，得三千二百四十爲實，以六爲從方，一爲廉法，開平方除之。合問。}{Method: Lay out the total and subtract 1. Multiply what is left by 12 to get 3,240 for the dividend. Take 6 for the appended square and 1 for the edge divisor. Divide by square-root extraction. This agrees with the question.}
\Unit{qimeng-017.10}{17.10}{今有方箭一百四十四隻。問：外周幾何？\Gap 答曰：四十四隻。}{Suppose there is a square bundle of 144 arrows. Question: How many arrows are around the outside? Answer: 44 arrows.}
\UnitCont{術曰：列積，減一，餘以十六乘之，得二千二百八十八爲實，以八爲從方，一爲廉法，開平方除之。合問。}{Method: Lay out the total and subtract 1. Multiply what is left by 16 to get 2,288 for the dividend. Take 8 for the appended square and 1 for the edge divisor. Divide by square-root extraction. This agrees with the question.}
\Unit{qimeng-017.11}{17.11}{今有三角垜果子，積一萬五千一百八十箇。問：底子一面幾何？\Gap 答曰：四十四箇。}{Suppose there is a three-cornered pile of 15,180 pieces of fruit. Question: How many pieces are along a side at the bottom? Answer: 44 pieces.}
\UnitCont{術曰：列積，六之，得九萬一千八十爲實，以二爲從方，三爲從廉，一爲隅法，開立方除之。合問。}{Method: Lay out the total and multiply by 6 to get 91,080 for the dividend. Take 2 for the appended square, 3 for the appended edge, and 1 for the corner divisor. Divide by cube-root extraction. This agrees with the question.}
\Unit{qimeng-017.12}{17.12}{今有四角垜果子，積二萬九千三百七十箇。問：底子一面幾何？\Gap 答曰：四十四箇。}{Suppose there is a four-cornered pile of 29,370 pieces of fruit. Question: How many pieces are along a side at the bottom? Answer: 44 pieces.}
\UnitCont{術曰：列積，三之，得八萬八千一百一十爲實，以半箇爲從方，一箇半爲從廉，一爲隅法，開立方除之。合問。}{Method: Lay out the total and triple it to get 88,110 for the dividend. Take \(\tfrac{1}{2}\) piece for the appended square, \(1\tfrac{1}{2}\) pieces for the appended edge, and 1 for the corner divisor. Divide by cube-root extraction. This agrees with the question.}
\Unit{qimeng-017.13}{17.13}{今有立圓，積二千三百四寸。問：爲立圓徑幾何？\Gap 答曰：一尺六寸。}{Suppose there is a sphere with a volume of 2,304 cubic cun. Question: What is its diameter? Answer: 1 chi 6 cun.}
\UnitCont{術曰：列積寸，以十六乘之，九而一，得四千九十六寸爲實，以一爲隅法，開立方除之，卽得。合問。}{Method: Lay out the volume in cubic cun. Multiply by 16 and divide by 9 to get 4,096 cubic cun for the dividend. Take 1 for the corner divisor and divide by cube-root extraction to get the diameter. This agrees with the question.}
\Unit{qimeng-017.14}{17.14}{今有三角、四角果子各一所，共積六百八十五箇，只云三角底子一面不及四角底子一面七箇。問：二色底子一面各幾何？\Gap 答曰：\Gap 三角底面五箇，\Gap 四角底面一十二箇。}{Suppose there is a three-cornered pile of fruit and a four-cornered one, with 685 pieces altogether. All you are told is that a side at the bottom of the three-cornered pile has 7 pieces fewer than a side at the bottom of the four-cornered pile. Question: How many pieces are along a side at the bottom of each kind? Answer: At the bottom, 5 pieces to a side for the three-cornered pile and 12 for the four-cornered pile.}
\UnitCont{術曰：六之共積，得四千一百一十於上位。列不及七箇，張三位，上位倍之，加一，得一十五，中位加一，得八，下位得七，三位互乘，得八百四十，以減上位，餘三千二百七十爲實。倍不及七，加一，得一十五，自之，得二百二十五於上位，又列不及七，加一，倍之，得一十六，以不及七乘之，得一百一十二，又加二，併入上位，共得三百三十九爲從方。又列不及七，加一，得八，六之，得四十八爲從廉，以三爲隅法，開立方除之，得三角底子一面五箇，加不及七箇，卽四角底子一面一十二箇。合問。}{Method: Multiply the total by 6 and set the resulting 4,110 in the upper place. Set out the difference of 7 pieces, writing it in 3 places. In the upper place, double it and add 1 to get 15. In the middle place, add 1 to get 8. In the lower place, leave 7. Multiply the numbers in the 3 places together to get 840. Subtract this from the first upper number, leaving 3,270 for the dividend. Double the difference of 7 and add 1 to get 15. Multiply it by itself and set the resulting 225 in the upper place. Set out the difference of 7 again, add 1, and double the result to get 16. Multiply by the difference of 7 to get 112. Add 2, then add the result to the upper number, giving 339 in all for the appended square. Set out the difference of 7 again and add 1 to get 8. Multiply by 6 to get 48 for the appended edge. Take 3 for the corner divisor and divide by cube-root extraction. This gives 5 pieces to a side at the bottom of the three-cornered pile. Add the difference of 7 pieces to get 12 pieces to a side at the bottom of the four-cornered pile. This agrees with the question.}
\Chapter{23}{盈不足術門{\zhsmall 九問}}{Gate 18. Too Much and Not Enough}{Gate 18. Too Much and Not Enough}{Gate 18. Too Much and Not Enough}
\UnitMark{qimeng-G.18}{G.18}
\Unit{qimeng-018.1}{18.1}{今有人分銀，不知其數，只云人分四兩，剩一十二兩，人分七兩，少六十兩。問：銀及人各幾何？\Gap 答曰：\Gap 銀一百八兩，\Gap 人二十四。}{Suppose there is silver to share out, but you do not know how much. All you are told is that if each person gets 4 liang, there are 12 liang left over, and if each gets 7 liang, there is a shortfall of 60 liang. Question: How much silver is there, and how many people? Answer: 108 liang of silver and 24 people.}
\UnitCont{術曰：依圖布筭，}{Method: Lay out the rods as in the diagram:}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{4}&&\kern4pt\BoardZh{四兩}&\RodInt{7}&&\kern4pt\BoardZh{七兩}&4&&\kern4pt\BoardEn{liang}&7&&\kern4pt\BoardEn{liang}\cr
\RodInt{12}&&\kern4pt\BoardZh{剩}&\RodInt{60}&&\kern4pt\BoardZh{少}&12&&\kern4pt\BoardEn{left over}&60&&\kern4pt\BoardEn{short}\cr
}{190pt}{}}%
}{}
\UnitCont{以盈、不足維乘之，右上得八十四，左上得二百四十，併之，得三百二十四爲實，盈、不足相併，得七十二爲法，列七兩、四兩，以少減多，餘三兩，約法、實，實爲銀數，法爲人數。合問。}{Cross-multiply by the excess and shortfall to get 84 at the top right and 240 at the top left. Add these to get 324 for the dividend. Add the excess and shortfall to get 72 for the divisor. Lay out 7 liang and 4 liang and subtract the smaller from the larger, leaving 3 liang. Divide both the divisor and the dividend by this. The dividend is the amount of silver and the divisor is the number of people. This agrees with the question.}
\Unit{qimeng-018.2}{18.2}{今有人買羊，不知其數，只云人出四百，盈一貫七百四十，人出三百，盈八百四十。問：羊價及人各幾何？\Gap 答曰：\Gap 羊價一貫八百六十文，\Gap 九人。}{Suppose there is a group of people buying a sheep, but you do not know the figures. All you are told is that if each person puts in 400 wen, the excess is 1 guan 740 wen, and if each puts in 300 wen, the excess is 840 wen. Question: What is the price of the sheep, and how many people are there? Answer: 1 guan 860 wen for the sheep and 9 people.}
\UnitCont{術曰：依圖布筭，}{Method: Lay out the rods as in the diagram:}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{400}&&\kern4pt\BoardZh{四百}&\RodInt{300}&&\kern4pt\BoardZh{三百}&400&&\kern4pt\BoardEn{wen}&300&&\kern4pt\BoardEn{wen}\cr
\RodInt{1740}&&\kern4pt\BoardZh{盈}&\RodInt{840}&&\kern4pt\BoardZh{盈}&1,740&&\kern4pt\BoardEn{excess}&840&&\kern4pt\BoardEn{excess}\cr
}{190pt}{}}%
}{}
\UnitCont{以兩盈維乘所出率，左上得三百三十六貫，右上得五百二十二貫，以少減多，餘一百八十六貫爲實，兩盈相減，餘九百爲法，列四百、三百相減，餘一百，約法、實，實爲羊價，法爲人數。合問。{\zhsmall 問兩不足者，同此術。}}{Cross-multiply the contribution rates by the two excesses to get 336 guan at the top left and 522 guan at the top right. Subtract the smaller from the larger, leaving 186 guan for the dividend. Subtract one excess from the other, leaving 900 for the divisor. Lay out 400 and 300, subtract one from the other, and divide the divisor and the dividend by the difference of 100. The dividend is the price of the sheep and the divisor is the number of people. This agrees with the question. {\zhsmall Use the same method when the question gives two shortfalls.}}
\Unit{qimeng-018.3}{18.3}{今有人買牛，不知其數，只云人出五百，盈五千，人出三百，適足。問：牛價及人各幾何？\Gap 答曰：\Gap 牛價七貫五百文，\Gap 人二十五。}{Suppose there is a group of people buying an ox, but you do not know the figures. All you are told is that if each person puts in 500 wen, there is an excess of 5,000 wen, and if each puts in 300 wen, there is exactly enough. Question: What is the price of the ox, and how many people are there? Answer: 7 guan 500 wen for the ox and 25 people.}
\UnitCont{術曰：列盈五千爲實，列所出率，以少減多，餘二百爲法，實如法而一，得人數，以適足三百乘之，卽牛價。合問。{\zhsmall 問不足、適足者，同此術也。}}{Method: Lay out the excess of 5,000 as the dividend. Lay out the contribution rates and subtract the smaller from the larger, leaving 200 for the divisor. Divide the dividend by the divisor to get the number of people. Multiply this by 300, the rate that gives exactly enough, to get the price of the ox. This agrees with the question. {\zhsmall Use the same method when the question gives a shortfall and a rate that gives exactly enough.}}
\Unit{qimeng-018.4}{18.4}{今有人持錢買絲，不知其數，只云買一斤，不足五十七文，買一十二兩，盈一十五文。問：人持錢及絲斤價幾何？\Gap 答曰：\Gap 人持錢二百三十一文，\Gap 絲斤價二百八十八文。}{Suppose there is someone with money to buy silk thread, but you do not know how much they have. All you are told is that for 1 jin they are 57 wen short, and for 12 liang they have 15 wen left over. Question: How much money do they have, and what is the price of the silk thread per jin? Answer: They have 231 wen, and the silk thread costs 288 wen per jin.}
\UnitCont{術曰：依圖布筭，}{Method: Lay out the rods as in the diagram:}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{16}&&\kern4pt\BoardZh{十六兩}&\RodInt{12}&&\kern4pt\BoardZh{十二兩}&16&&\kern4pt\BoardEn{liang}&12&&\kern4pt\BoardEn{liang}\cr
\RodInt{57}&&\kern4pt\BoardZh{不足}&\RodInt{15}&&\kern4pt\BoardZh{盈}&57&&\kern4pt\BoardEn{shortfall}&15&&\kern4pt\BoardEn{excess}\cr
}{190pt}{}}%
}{}
\UnitCont{以盈、不足維乘之，左上得二百四十，右上得六百八十四，併之，得九百二十四爲實，盈、不足相併，得七十二爲法，又列十六兩，內減十二兩，餘四兩，約法、實，實爲人持錢，法爲絲兩價，身外加六，卽斤價。合問。}{Cross-multiply by the excess and shortfall to get 240 at the top left and 684 at the top right. Add these to get 924 for the dividend. Add the excess and shortfall to get 72 for the divisor. Now lay out 16 liang and take away 12 liang, leaving 4 liang. Divide the divisor and the dividend by this. The dividend is the money the person has and the divisor is the price of the silk thread per liang. Add six outside the body to get the price per jin. This agrees with the question.}
\Unit{qimeng-018.5}{18.5}{今有人買馬，不知其數，只云九人出七貫，不足四貫七百，七人出八貫，盈一十八貫三百。問：馬價及人各幾何？\Gap 答曰：\Gap 馬價五十三貫七百文，\Gap 人六十三。}{Suppose there is a group of people buying a horse, but you do not know the figures. All you are told is that if they put in 7 guan for every 9 people, there is a shortfall of 4 guan 700 wen, and if they put in 8 guan for every 7 people, there is an excess of 18 guan 300 wen. Question: What is the price of the horse, and how many people are there? Answer: 53 guan 700 wen for the horse and 63 people.}
\UnitCont{術曰：依圖布筭，}{Method: Lay out the rods as in the diagram:}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{7000}&&\kern4pt\BoardZh{七千}&\RodInt{8000}&&\kern4pt\BoardZh{八千}&7,000&&\kern4pt\BoardEn{wen}&8,000&&\kern4pt\BoardEn{wen}\cr
\RodInt{9}&&\kern4pt\BoardZh{九人}&\RodInt{7}&&\kern4pt\BoardZh{七人}&9&&\kern4pt\BoardEn{people}&7&&\kern4pt\BoardEn{people}\cr
\RodInt{4700}&&\kern4pt\BoardZh{不足}&\RodInt{18300}&&\kern4pt\BoardZh{盈}&4,700&&\kern4pt\BoardEn{shortfall}&18,300&&\kern4pt\BoardEn{excess}\cr
}{190pt}{}}%
}{}
\UnitCont{以人數維乘所出率，左上得四萬九千，右上得七萬二千，副置相減，得二萬三千爲約法。又以盈、不足維乘之，左上得八億九千六百七十萬，右上得三億三千八百四十萬，併之，得一十二億三千五百一十萬爲實。人數互乘，各得六十三，亦以盈、不足維乘之，左中得一百一十五萬二千九百，右中得二十九萬六千一百，併之，得一百四十四萬九千爲法。各以二萬三千約之，實爲馬價，法爲人數。合問。}{Cross-multiply the contribution rates by the numbers of people to get 49,000 at the top left and 72,000 at the top right. Set out copies of these and subtract one from the other to get 23,000 for the divisor that reduces. Now cross-multiply by the excess and shortfall to get 896,700,000 at the top left and 338,400,000 at the top right. Add these to get 1,235,100,000 for the dividend. Cross-multiply the numbers of people to get 63 in each place. Cross-multiply these by the excess and shortfall as well to get 1,152,900 at the middle left and 296,100 at the middle right. Add these to get 1,449,000 for the divisor. Divide both the dividend and the divisor by 23,000. The dividend is the price of the horse and the divisor is the number of people. This agrees with the question.}
\Unit{qimeng-018.6}{18.6}{今有甲米，不知其數，貯於四碩五㪷囤中，乙悞入粟滿而相和，今變爲糲米，共量得三碩四㪷四升。問：甲米、乙粟各幾何？{\zhsmall 糲米六升折粟一斗。}\Gap 答曰：\Gap 甲米一碩八㪷五升，\Gap 乙粟二碩六㪷五升。}{Suppose there is an unknown amount of A's hulled grain stored in a bin that holds 4 dan 5 dou. B pours in millet by mistake, filling the bin and mixing the two. Now the mixture is turned into coarse hulled grain and measures 3 dan 4 dou 4 sheng in all. Question: How much hulled grain did A have, and how much millet did B put in? {\zhsmall 6 sheng of coarse hulled grain count as 1 dou of millet.} Answer: A's hulled grain, 1 dan 8 dou 5 sheng; B's millet, 2 dan 6 dou 5 sheng.}
\UnitCont{術曰：假令甲米二碩一㪷，有餘一㪷；令之一碩五㪷，不足一㪷四升。盈不足術求之，依圖布筭，}{Method: Suppose A's hulled grain is 2 dan 1 dou. There is an excess of 1 dou. Let it be 1 dan 5 dou. There is a shortfall of 1 dou 4 sheng. Find the amount by the method of excess and shortfall. Lay out the rods as in the diagram:}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{21}&&\kern4pt\BoardZh{甲米}&\RodInt{15}&&\kern4pt\BoardZh{甲米}&21&&\kern4pt\BoardEn{A's rice}&15&&\kern4pt\BoardEn{A's rice}\cr
\RodInt{1}&&\kern4pt\BoardZh{盈}&\RodInt{14}&&\kern4pt\BoardZh{不足}&1&&\kern4pt\BoardEn{excess}&14&&\kern4pt\BoardEn{shortfall}\cr
}{190pt}{}}%
}{}
\UnitCont{維乘上二位，相併，得四碩四㪷四升爲實，以盈、不足相併，得二㪷四升爲法，實如法而一，得甲米，反減四碩五㪷，餘卽乙粟。{\zhsmall 按此甲米二碩一㪷，乙粟二碩四㪷，以六因之，得米一碩四㪷四升，併之，得三碩五㪷四升，課於三碩四㪷四升，外多一㪷，故曰有餘。若令甲米一碩五㪷，乙粟三碩，以六因之，得米一碩八㪷，併之，得三碩三㪷，課於三碩四㪷四升，外少一㪷四升，故曰不足。}合問。}{Cross-multiply into both upper places and add the products to get 4 dan 4 dou 4 sheng for the dividend. Add the excess and shortfall to get 2 dou 4 sheng for the divisor. Divide the dividend by the divisor to get A's hulled grain. Take that in turn from 4 dan 5 dou, and what is left is B's millet. {\zhsmall Note: Here A's hulled grain is 2 dan 1 dou and B's millet is 2 dan 4 dou. Multiply the millet by 6 to get 1 dan 4 dou 4 sheng of hulled grain. Add the two amounts to get 3 dan 5 dou 4 sheng. Check this against 3 dan 4 dou 4 sheng: it is 1 dou too much, so we say there is an excess. If you let A's hulled grain be 1 dan 5 dou, B's millet is 3 dan. Multiply it by 6 to get 1 dan 8 dou of hulled grain. Add the two amounts to get 3 dan 3 dou. Check this against 3 dan 4 dou 4 sheng: it is 1 dou 4 sheng short, so we say there is a shortfall.} This agrees with the question.}
\Unit{qimeng-018.7}{18.7}{今有人携酒遊春，不知其數，只云遇務而添酒一倍，逢花而飲三㪷四升，今遇務逢花俱各四次，酒盡壷空。問：元携酒幾何？\Gap 答曰：三㪷一升八合七勺半。}{Suppose there is someone carrying wine on a spring outing, but you do not know how much. All you are told is that whenever they come to a wine shop, they add as much wine again, and whenever they come across flowers, they drink 3 dou 4 sheng. They come to wine shops and to flowers 4 times each, and now the wine is gone and the jug is empty. Question: How much wine were they carrying to begin with? Answer: 3 dou 1 sheng 8 ge \(7\tfrac{1}{2}\) shao.}
\UnitCont{術曰：假令元酒三㪷二升，有餘二升；令之元酒三㪷，不足三㪷。乃以盈不足術求之，依圖布筭，}{Method: Suppose the starting amount of wine is 3 dou 2 sheng. There is an excess of 2 sheng. Let the starting amount be 3 dou. There is a shortfall of 3 dou. Find the amount by the method of excess and shortfall. Lay out the rods as in the diagram:}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{32}&&\kern4pt\BoardZh{元酒}&\RodInt{3}&&\kern4pt\BoardZh{元酒}&32&&\kern4pt\BoardEn{wine at first}&3&&\kern4pt\BoardEn{wine at first}\cr
\RodInt{2}&&\kern4pt\BoardZh{有餘}&\RodInt{3}&&\kern4pt\BoardZh{不足}&2&&\kern4pt\BoardEn{too much}&3&&\kern4pt\BoardEn{shortfall}\cr
}{190pt}{}}%
}{}
\UnitCont{維乘上二位，相併，得一碩二升爲實，以盈、不足相併，得三㪷二升爲法，實如法而一。{\zhsmall 按元酒三㪷二升，倍之，內減三㪷四升，餘三㪷，又倍之，又減三㪷四升，餘二㪷六升，又倍，又減三㪷四升，餘一㪷八升，又倍，又減三㪷四升，外多二升，故曰有餘。令之三㪷，倍之，減二㪷四升，餘二㪷六升，又倍，又減三㪷四升，餘一㪷八升，又倍，又減三㪷四升，餘二升，又倍，得四升，反減三㪷四升，外少三㪷，故曰不足。}合問。}{Cross-multiply into both upper places and add the products to get 1 dan 2 sheng for the dividend. Add the excess and shortfall to get 3 dou 2 sheng for the divisor. Divide the dividend by the divisor. {\zhsmall Note: With 3 dou 2 sheng of wine to begin with, double it and take away 3 dou 4 sheng, leaving 3 dou. Double it again and subtract 3 dou 4 sheng again, leaving 2 dou 6 sheng. Double it again and subtract 3 dou 4 sheng again, leaving 1 dou 8 sheng. Double it again and subtract 3 dou 4 sheng again. The result is 2 sheng too much, so we say there is an excess. Let the starting amount be 3 dou. Double it and subtract 2 dou [this edition: 3 dou] 4 sheng, leaving 2 dou 6 sheng. Double it again and subtract 3 dou 4 sheng again, leaving 1 dou 8 sheng. Double it again and subtract 3 dou 4 sheng again, leaving 2 sheng. Double it again to get 4 sheng, and take that in turn from 3 dou 4 sheng. It is 3 dou short, so we say there is a shortfall.} This agrees with the question.}
\Unit{qimeng-018.8}{18.8}{今有松竹並生，只云松初日長五尺，竹長二尺，松日自半，竹日自倍。問：松竹幾何日而長等？\Gap 答曰：\Gap 二日九分日之二，\Gap 各長七尺七寸九分寸之七。}{Suppose there is a pine growing alongside a bamboo. All you are told is that on the first day the pine grows 5 chi and the bamboo grows 2 chi. Each day after that, the pine grows half as much as the day before and the bamboo grows twice as much as the day before. Question: After how many days will the pine and bamboo be the same height? Answer: \(2\tfrac{2}{9}\) days; each will be 7 chi \(7\tfrac{7}{9}\) cun tall.}
\UnitCont{術曰：假令二日，不足一尺五寸；令之三日，有餘五尺二寸五分。乃以盈不足術求之，依圖布筭，}{Method: Suppose it has been 2 days. There is a shortfall of 1 chi 5 cun. Let it be 3 days. There is an excess of 5 chi 2 cun 5 fen. Find the number of days by the method of excess and shortfall. Lay out the rods as in the diagram:}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{2}&&\kern4pt\BoardZh{二日}&\RodInt{3}&&\kern4pt\BoardZh{三日}&2&&\kern4pt\BoardEn{days}&3&&\kern4pt\BoardEn{days}\cr
\RodInt{150}&&\kern4pt\BoardZh{不足}&\RodInt{525}&&\kern4pt\BoardZh{有餘}&150&&\kern4pt\BoardEn{shortfall}&525&&\kern4pt\BoardEn{too much}\cr
}{190pt}{}}%
}{}
\UnitCont{維乘上二位，併，得一丈五尺爲實，併盈、不足，得六尺七寸半爲法，實如法而一，不滿法者，各以七寸半約之，得日數也。求長者，各以第三日所長，以日分子乘之，如日分母而一，各得日分子之長，又各增二日長數，得松竹等長也。{\zhsmall 按此二日，松長七尺五寸，竹長六尺，乃竹不及松長一尺五寸，故曰不足。令之三日，松長八尺七寸半，竹長一丈四尺，乃竹却過松五尺二寸半，故曰有餘。}合問。}{Cross-multiply into both upper places and add the products to get 1 zhang 5 chi for the dividend. Add the excess and shortfall to get 6 chi \(7\tfrac{1}{2}\) cun for the divisor. Divide the dividend by the divisor, then divide both the remainder and the divisor by \(7\tfrac{1}{2}\) cun. This gives the number of days. To find the heights, take what each grows on the third day, multiply by the numerator of the fraction of a day, and divide by its denominator. This gives how much each grows in that fraction of a day. Add to each what it grew in the first 2 days to get the equal heights of the pine and the bamboo. {\zhsmall Note: After 2 days the pine is 7 chi 5 cun tall and the bamboo is 6 chi tall. The bamboo falls 1 chi 5 cun short of the pine, so we say there is a shortfall. Let it be 3 days: the pine is 8 chi \(7\tfrac{1}{2}\) cun tall and the bamboo is 1 zhang 4 chi tall. Now the bamboo is 5 chi \(2\tfrac{1}{2}\) cun taller than the pine, so we say there is an excess.} This agrees with the question.}
\Unit{qimeng-018.9}{18.9}{今有鵝、鴨九十九隻，直錢九百三文，只云鵝九隻直錢一百二十三文，鴨六隻直錢四十六文。問：二色及各價幾何？\Gap 答曰：\Gap 鵝二十四隻{\zhsmall 直錢三百二十八文。}\Gap 鴨七十五隻{\zhsmall 直錢五百七十五文。}}{Suppose there is a total of 99 geese and ducks, worth 903 wen. All you are told is that 9 geese are worth 123 wen and 6 ducks are worth 46 wen. Question: How many are there of each kind, and what is each lot worth? Answer: 24 geese {\zhsmall worth 328 wen.} 75 ducks {\zhsmall worth 575 wen.}}
\UnitCont{術曰：假令鵝二十七隻，鴨七十二隻，有餘錢一十八文；若令鵝二十一隻，鴨七十八隻，不足錢一十八文。乃以盈不足術求之，依圖布筭，}{Method: Suppose there are 27 geese and 72 ducks. There is an excess of 18 wen. If you let there be 21 geese and 78 ducks, there is a shortfall of 18 wen. Find the numbers by the method of excess and shortfall. Lay out the rods as in the diagram:}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{27}&&\kern4pt\BoardZh{鵞}&\RodInt{21}&&&27&&\kern4pt\BoardEn{geese}&21&&\cr
\RodInt{72}&&\kern4pt\BoardZh{鴨}&\RodInt{78}&&&72&&\kern4pt\BoardEn{ducks}&78&&\cr
\RodInt{18}&&\kern4pt\BoardZh{錢}&\RodInt{18}&&&18&&\kern4pt\BoardEn{wen}&18&&\cr
}{190pt}{}}%
}{}
\UnitCont{維乘，左上得四百八十六，右上得三百七十八，併之，得八百六十四，左中得一千二百九十六，右中得一千四百四，併之，得二千七百，各自爲實，併盈、不足，得三十六爲法而一，上爲鵝數，中爲鴨數。{\zhsmall 按此鵞二十七隻，直錢三百六十九文，鴨七十二隻，直錢五百五十二文，併之，共得九百二十一文，課於九百三文，外多一十八文，故曰有餘。若令鵞二十一隻，直錢二百八十七文，鴨七十八隻，直錢五百九十八文，併之，共得八百八十五文，課於九百三文，外少一十八文，故曰不足。}合問。}{Cross-multiply to get 486 at the top left and 378 at the top right. Add these to get 864. In the middle you get 1,296 on the left and 1,404 on the right. Add these to get 2,700. Take each sum as its own dividend. Add the excess and shortfall to get 36 for the divisor, and divide. The upper result is the number of geese, and the middle result is the number of ducks. {\zhsmall Note: Here 27 geese are worth 369 wen, and 72 ducks are worth 552 wen. Add these to get 921 wen in all. Check this against 903 wen: it is 18 wen too much, so we say there is an excess. If you let there be 21 geese, they are worth 287 wen, and 78 ducks are worth 598 wen. Add these to get 885 wen in all. Check this against 903 wen: it is 18 wen short, so we say there is a shortfall.} This agrees with the question.}
\Chapter{24}{方程正負門{\zhsmall 九問}}{Gate 19. Measures Side by Side, Positive and Negative}{Gate 19. Measures Side by Side, Positive and Negative}{Gate 19. Measures Side by Side}
\UnitMark{qimeng-G.19}{G.19}
\Unit{qimeng-019.1}{19.1}{今有羅四尺，綾五尺，絹六尺，直錢一貫二百一十九文；羅五尺，綾六尺，絹四尺，直錢一貫二百六十八文；羅六尺，綾四尺，絹五尺，直錢一貫二百六十三文。問：羅、綾、絹尺價各幾何？\Gap 答曰：\Gap 羅九十八文，\Gap 綾八十五文，\Gap 絹六十七文。}{Suppose there is 4 chi of gauze together with 5 chi of twill and 6 chi of plain silk, worth 1 guan 219 wen in all; 5 chi of gauze with 6 chi of twill and 4 chi of plain silk, worth 1 guan 268 wen in all; and 6 chi of gauze with 4 chi of twill and 5 chi of plain silk, worth 1 guan 263 wen in all. Question: What is the price per chi of gauze, twill, and plain silk? Answer: Gauze, 98 wen; twill, 85 wen; plain silk, 67 wen.}
\UnitCont{術曰：依圖布筭，}{Method: Lay out the rods as in the diagram:}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{6}&&\kern4pt\BoardZh{羅}&\RodInt{5}&&\kern4pt\BoardZh{羅}&\RodInt{4}&&\kern4pt\BoardZh{羅}&6&&\kern4pt\BoardEn{gauze}&5&&\kern4pt\BoardEn{gauze}&4&&\kern4pt\BoardEn{gauze}\cr
\RodInt{4}&&\kern4pt\BoardZh{綾}&\RodInt{6}&&\kern4pt\BoardZh{綾}&\RodInt{5}&&\kern4pt\BoardZh{綾}&4&&\kern4pt\BoardEn{twill}&6&&\kern4pt\BoardEn{twill}&5&&\kern4pt\BoardEn{twill}\cr
\RodInt{5}&&\kern4pt\BoardZh{絹}&\RodInt{4}&&\kern4pt\BoardZh{絹}&\RodInt{6}&&\kern4pt\BoardZh{絹}&5&&\kern4pt\BoardEn{plain silk}&4&&\kern4pt\BoardEn{plain silk}&6&&\kern4pt\BoardEn{plain silk}\cr
\RodInt{1263}&&&\RodInt{1268}&&&\RodInt{1219}&&&1,263&&&1,268&&&1,219&&\cr
}{190pt}{}}%
}{}
\UnitCont{便以右行直減中、左二行，中行羅正一，綾正一，絹負二，錢正四十九，左行羅正二，綾負一，絹負一，錢正四十四。又以右上羅四尺遍因中、左二行，仍用右行同減異加，中行羅空，綾正一，絹正十四，錢正一貫二十三文。又以右行二次同減異加，左行羅空，綾正十四，絹正十六，錢正二貫二百六十二文。又以中行綾十四次直減左行，羅、綾空，餘絹一百八十尺，錢一十二貫六十文，上法下實而一，得絹尺價，以乘中行絹，就減中行錢，餘卽綾尺價，就乘右行綾五尺，得四百二十五，以減右下錢，又以絹尺價乘右行絹六尺，得四百二文，又減右下錢，餘三百九十二文，以四約之，得羅尺價。合問。}{Start by subtracting the right column directly from both the middle and left columns. The middle column has positive 1 for gauze, positive 1 for twill, negative 2 for plain silk, and positive 49 for money. The left column has positive 2 for gauze, negative 1 for twill, negative 1 for plain silk, and positive 44 for money. Now use the 4 chi of gauze at the top right to multiply both the middle and left columns all through. Use the right column again to subtract entries of the same sign and add entries of different signs in the middle column. The gauze place is empty, with positive 1 for twill, positive 14 for plain silk, and positive 1 guan 23 wen for money. Then use the right column twice to subtract entries of the same sign and add entries of different signs in the left column. The gauze place is empty, with positive 14 for twill, positive 16 for plain silk, and positive 2 guan 262 wen for money. For the twill, subtract 14 times the middle column directly from the left column. The gauze and twill places are empty, leaving 180 chi of plain silk and 12 guan 60 wen. Take the upper number for the divisor and the lower for the dividend, and divide to get the price per chi of plain silk. Multiply the plain silk in the middle column by this price and subtract the product from the money in that column. What is left is the price per chi of twill. Use this to multiply the 5 chi of twill in the right column to get 425, and subtract it from the money at the bottom right. Multiply the 6 chi of plain silk in the right column by its price per chi to get 402 wen, and subtract that too from the money at the bottom right. This leaves 392 wen. Divide by 4 to get the price per chi of gauze. This agrees with the question.}
\Unit{qimeng-019.2}{19.2}{今有二馬、三牛、四羊，價各不滿一萬，若馬添牛一，牛添羊一，羊添馬一，各滿一萬。問：三色各一價錢幾何？\Gap 答曰：\Gap 馬三千六百文，\Gap 牛二千八百文，\Gap 羊一千六百文。}{Suppose there is a group of 2 horses, another of 3 oxen, and another of 4 sheep. Each group is worth less than 10,000 wen. If you add 1 ox to the horses, 1 sheep to the oxen, and 1 horse to the sheep, each group comes to exactly 10,000 wen. Question: What is the price per animal for each of the 3 kinds? Answer: A horse costs 3,600 wen, an ox 2,800 wen, and a sheep 1,600 wen.}
\UnitCont{術曰：依圖布筭，}{Method: Lay out the rods as in the diagram:}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{1}&&\kern4pt\BoardZh{借馬}&\RodInt{0}&&&\RodInt{2}&&\kern4pt\BoardZh{馬二}&1&&\kern4pt\BoardEn{horse, borrowed}&0&&&2&&\kern4pt\BoardEn{horses}\cr
\RodInt{0}&&&\RodInt{3}&&\kern4pt\BoardZh{牛三}&\RodInt{1}&&\kern4pt\BoardZh{借牛}&0&&&3&&\kern4pt\BoardEn{oxen}&1&&\kern4pt\BoardEn{ox, borrowed}\cr
\RodInt{4}&&\kern4pt\BoardZh{羊四}&\RodInt{1}&&\kern4pt\BoardZh{借羊}&\RodInt{0}&&&4&&\kern4pt\BoardEn{sheep}&1&&\kern4pt\BoardEn{sheep, borrowed}&0&&\cr
\RodInt{1}&&\kern4pt\BoardZh{錢万}&\RodInt{1}&&\kern4pt\BoardZh{錢万}&\RodInt{1}&&\kern4pt\BoardZh{錢万}&1&&\kern4pt\BoardEn{× 10,000 wen}&1&&\kern4pt\BoardEn{× 10,000 wen}&1&&\kern4pt\BoardEn{× 10,000 wen}\cr
}{190pt}{}}%
}{}
\UnitCont{以右上馬二遍因左行，以右行直減之，馬空，牛負一，羊正八，錢正一萬。又以中行牛三遍因左行，以中行異減同加，左行馬、牛位空，餘羊二十五，錢四萬，上法下實而一，得羊價，中行錢內減一羊價，餘以三約之，得牛價，右行錢內減一牛價，餘半之，卽馬價。合問。}{Use the 2 horses at the top right to multiply the left column all through, then subtract the right column directly from it. The horse place is empty, with negative 1 for oxen, positive 8 for sheep, and positive 10,000 for money. Now use the 3 oxen in the middle column to multiply the left column all through. Use the middle column to subtract entries of different signs and add entries of the same sign. The horse and ox places in the left column are empty, leaving 25 sheep and 40,000 wen. Take the upper number for the divisor and the lower for the dividend, and divide to get the price of a sheep. Take the price of 1 sheep from the money in the middle column and divide what is left by 3 to get the price of an ox. Take the price of 1 ox from the money in the right column and halve what is left to get the price of a horse. This agrees with the question.}
\Unit{qimeng-019.3}{19.3}{今有四兔三雞，價過一千，多半兔之價；三兔四雞，價不滿一千，少半雞之價。問：雞、兔各一直錢幾何？\Gap 答曰：\Gap 兔二百二十二文{\zhsmall 二十七分文之六。}\Gap 雞七十四文{\zhsmall 二十七分文之二。}}{Suppose there is a group of 4 rabbits and 3 chickens worth more than 1,000 wen, by half the price of a rabbit. A group of 3 rabbits and 4 chickens is worth less than 1,000 wen, by half the price of a chicken. Question: What is the price of a chicken and of a rabbit? Answer: A rabbit, 222 wen {\zhsmall and \(\tfrac{6}{27}\) wen.} A chicken, 74 wen {\zhsmall and \(\tfrac{2}{27}\) wen.}}
\UnitCont{術曰：依圖布筭，}{Method: Lay out the rods as in the diagram:}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{6}&&\kern4pt\BoardZh{兔}&\RodInt{7}&&&6&&\kern4pt\BoardEn{rabbits}&7&&\cr
\RodInt{9}&&\kern4pt\BoardZh{雞}&\RodInt{6}&&&9&&\kern4pt\BoardEn{chickens}&6&&\cr
\RodInt{2000}&&\kern4pt\BoardZh{錢}&\RodInt{2000}&&&2,000&&\kern4pt\BoardEn{wen}&2,000&&\cr
}{190pt}{}}%
}{}
\UnitCont{{\zhsmall 乃七兔六雞，直錢二千，六兔九雞，亦直錢二千。}先以左行直減右行訖，却以左上六遍因右行，仍以左行同減異加右行，{\zhsmall 右下錢位空，正無人負之。}右上兔空，餘雞二十七，錢二千，上法下實而一，得雞價，就通分內子，得二千，以乘左行雞九，得一萬八千，寄位。又分母二十七通左行錢，得五萬四千，內減寄位，餘三萬六千，以六而一，得六千，以分母二十七約之，得兔價。合問。}{{\zhsmall That is, 7 rabbits and 6 chickens are worth 2,000 wen, and 6 rabbits and 9 chickens are also worth 2,000 wen.} First subtract the left column directly from the right. Then use the 6 at the top left to multiply the right column all through. Use the left column again to subtract entries of the same sign and add entries of different signs in the right column. {\zhsmall The money place at the bottom right is empty. If a positive entry has no counterpart, make it negative.} The rabbit place at the top right is empty, leaving 27 chickens and 2,000 wen. Take the upper number for the divisor and the lower for the dividend, and divide to get the price of a chicken. Convert it into parts and add in the numerator to get 2,000. Use this to multiply the 9 chickens in the left column to get 18,000. Leave it in its place. Now convert the money in the left column into parts using the denominator, 27, to get 54,000. Take away the number left in place, leaving 36,000. Divide by 6 to get 6,000, then divide by the denominator, 27, to get the price of a rabbit. This agrees with the question.}
\Unit{qimeng-019.4}{19.4}{今有五雞四兔，共重十斤半，兔重雞輕，交換其一，秤之重適等。問：雞、兔各一重幾何？\Gap 答曰：\Gap 雞一十五兩{\zhsmall 一十一分兩之三。}\Gap 兔一斤六兩{\zhsmall 一十一分兩之十。}}{Suppose there are 5 chickens and 4 rabbits weighing \(10\tfrac{1}{2}\) jin in all. The rabbits are heavier and the chickens lighter. Exchange one of each and weigh the two lots: they weigh exactly the same. Question: How much does a chicken weigh, and how much does a rabbit weigh? Answer: A chicken weighs 15 liang {\zhsmall and \(\tfrac{3}{11}\) of a liang.} A rabbit weighs 1 jin 6 liang {\zhsmall and \(\tfrac{10}{11}\) of a liang.}}
\UnitCont{術曰：依圖布筭，}{Method: Lay out the rods as in the diagram:}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{1}&&\kern4pt\BoardZh{雞}&\RodInt{4}&&&1&&\kern4pt\BoardEn{chickens}&4&&\cr
\RodInt{3}&&\kern4pt\BoardZh{兔}&\RodInt{1}&&&3&&\kern4pt\BoardEn{rabbits}&1&&\cr
\RodInt{84}&&\kern4pt\BoardZh{重}&\RodInt{84}&&&84&&\kern4pt\BoardEn{liang in weight}&84&&\cr
}{190pt}{}}%
}{}
\UnitCont{{\zhsmall 乃四雞一兔重八十四兩，一雞三兔亦重八十四兩。}以右上雞四遍因左行，仍以右行直減之，左上雞空，餘兔十一，重二百五十二兩，上法下實而一，得兔重，通分內子，得二百五十二，寄位。以分母十一通右下重，得九百二十四，以減寄位，餘六百七十二，以四而一，得一百六十八，又以分母十一約之，得雞重，不滿法者命之。合問。}{{\zhsmall That is, 4 chickens and 1 rabbit weigh 84 liang, and 1 chicken and 3 rabbits also weigh 84 liang.} Multiply all through the left column by the 4 for chickens at the top of the right column, then subtract the right column directly from it. The chicken place at the top left is empty, leaving 11 rabbits weighing 252 liang. Divide, with the upper number as divisor and the lower as dividend, to get the weight of a rabbit. Convert into parts and add in the numerator, giving 252, and leave it in its place. Convert the weight at the bottom right into parts with the denominator 11 to get 924. Subtract the number left in its place, leaving 672. Divide by 4 to get 168, then divide by the denominator 11 to get the weight of a chicken. Give any remainder as a fraction of the divisor. This agrees with the question.}
\Unit{qimeng-019.5}{19.5}{今有甲乙丙持絲，不知其數，甲云得乙絲強半、丙絲弱半，滿一百四十八斤，乙云得甲絲弱半、丙絲強半，滿一百二十八斤，丙云得甲絲強半、乙絲弱半，滿一百三十二斤。問：甲乙丙各絲幾何？\Gap 答曰：\Gap 甲八十四斤，\Gap 乙六十八斤，\Gap 丙五十二斤。}{Suppose there are 3 people, A, B, and C, with unknown amounts of silk thread. A says, ``If I get the strong half of B's thread and the weak half of C's, I'll have 148 jin in all.'' B says, ``If I get the weak half of A's thread and the strong half of C's, I'll have 128 jin in all.'' C says, ``If I get the strong half of A's thread and the weak half of B's, I'll have 132 jin in all.'' Question: How much silk thread does each have? Answer: A, 84 jin; B, 68 jin; C, 52 jin.}
\UnitCont{術曰：依圖布筭，}{Method: Lay out the rods as in the diagram:}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{3}&&\kern4pt\BoardZh{強半}&\RodInt{1}&&\kern4pt\BoardZh{弱半}&\RodInt{4}&&\kern4pt\BoardZh{甲分母}&3&&\kern4pt\BoardEn{strong half}&1&&\kern4pt\BoardEn{weak half}&4&&\kern4pt\BoardEn{A's denominator}\cr
\RodInt{1}&&\kern4pt\BoardZh{弱半}&\RodInt{4}&&\kern4pt\BoardZh{乙分母}&\RodInt{3}&&\kern4pt\BoardZh{強半}&1&&\kern4pt\BoardEn{weak half}&4&&\kern4pt\BoardEn{B's denominator}&3&&\kern4pt\BoardEn{strong half}\cr
\RodInt{4}&&\kern4pt\BoardZh{丙分母}&\RodInt{3}&&\kern4pt\BoardZh{強半}&\RodInt{1}&&\kern4pt\BoardZh{弱半}&4&&\kern4pt\BoardEn{C's denominator}&3&&\kern4pt\BoardEn{strong half}&1&&\kern4pt\BoardEn{weak half}\cr
\RodInt{132}&&\kern4pt\BoardZh{絲}&\RodInt{128}&&\kern4pt\BoardZh{絲}&\RodInt{148}&&\kern4pt\BoardZh{絲}&132&&\kern4pt\BoardEn{jin of silk}&128&&\kern4pt\BoardEn{jin of silk}&148&&\kern4pt\BoardEn{jin of silk}\cr
}{190pt}{}}%
}{}
\UnitCont{以左行直減右行，餘甲正一，乙正二，丙負三，絲正一十六。又以左上三遍乘中、右二行，仍以左行減之，中上甲空，乙正十一，丙正五，絲正二百五十二，右上甲空，乙正五，丙負十三，絲負八十四。又以中行乙十一遍乘右行，仍以中行五次同減異加，甲、乙空，餘丙一百六十八，絲二千一百八十四，上法下實而一，得一十三斤，{\zhsmall 乃一分之率也。}四之，卽丙絲。以十三乘中行丙五，以減中行絲，餘者十一除之，四因，得乙絲。又十三乘左行丙四，以減左行絲，又減乙一十七斤，餘以三約之，四因，卽甲絲。合問。}{Subtract the left column directly from the right, leaving positive 1 for A, positive 2 for B, negative 3 for C, and positive 16 for the thread. Multiply all through the middle and right columns by the 3 at the top left, then subtract the left column from each. At the top of the middle column A's place is empty, and there is positive 11 for B, positive 5 for C, and positive 252 for the thread. At the top of the right column A's place is empty, and there is positive 5 for B, negative 13 for C, and negative 84 for the thread. Multiply all through the right column by the 11 for B in the middle column, then use the middle column 5 times, subtracting for like signs and adding for unlike signs. A's and B's places are empty, leaving 168 for C and 2,184 for the thread. Divide, with the upper number as divisor and the lower as dividend, to get 13 jin. {\zhsmall That is the amount for one part.} Multiply by 4 to get C's thread. Multiply 13 by the 5 for C in the middle column and subtract the result from the thread in that column. Divide the remainder by 11 and multiply by 4 to get B's thread. Then multiply 13 by the 4 for C in the left column, subtract the result from the thread in that column, and subtract another 17 jin for B. Divide the remainder by 3 and multiply by 4 to get A's thread. This agrees with the question.}
\Unit{qimeng-019.6}{19.6}{今有紅錦四尺，青錦五尺，黄錦六尺，價皆過三百文，只云紅錦四尺價過青錦一尺，青錦五尺價過黄錦一尺，黄錦六尺價過紅錦一尺。問：三色各一尺錢幾何？\Gap 答曰：\Gap 紅錦九十三文{\zhsmall 一百一十九分文之三十三。}\Gap 青錦七十三文{\zhsmall 一百一十九分文之一十三。}\Gap 黄錦六十五文{\zhsmall 一百一十九分文之六十五。}}{Suppose there are 4 chi of red brocade, 5 chi of blue brocade, and 6 chi of yellow brocade. Each lot costs more than 300 wen. All you are told is that the price of the 4 chi of red is over by the price of 1 chi of blue, the 5 chi of blue by the price of 1 chi of yellow, and the 6 chi of yellow by the price of 1 chi of red. Question: What does 1 chi of each color cost? Answer: Red brocade, 93 wen {\zhsmall and \(\tfrac{33}{119}\) of a wen.} Blue brocade, 73 wen {\zhsmall and \(\tfrac{13}{119}\) of a wen.} Yellow brocade, 65 wen {\zhsmall and \(\tfrac{65}{119}\) of a wen.}}
\UnitCont{術曰：依圖布筭，}{Method: Lay out the rods as in the diagram:}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{-1}&&\kern4pt\BoardZh{負}&\RodInt{0}&&\kern4pt\BoardZh{空}&\RodInt{4}&&\kern4pt\BoardZh{紅}&\(-\)1&&\kern4pt\BoardEn{negative}&0&&\kern4pt\BoardEn{empty}&4&&\kern4pt\BoardEn{red}\cr
\RodInt{0}&&\kern4pt\BoardZh{空}&\RodInt{5}&&\kern4pt\BoardZh{青}&\RodInt{-1}&&\kern4pt\BoardZh{負}&0&&\kern4pt\BoardEn{empty}&5&&\kern4pt\BoardEn{blue}&\(-\)1&&\kern4pt\BoardEn{negative}\cr
\RodInt{6}&&\kern4pt\BoardZh{黄}&\RodInt{-1}&&\kern4pt\BoardZh{負}&\RodInt{0}&&\kern4pt\BoardZh{空}&6&&\kern4pt\BoardEn{yellow}&\(-\)1&&\kern4pt\BoardEn{negative}&0&&\kern4pt\BoardEn{empty}\cr
\RodInt{300}&&\kern4pt\BoardZh{三百}&\RodInt{300}&&\kern4pt\BoardZh{三百}&\RodInt{300}&&\kern4pt\BoardZh{三百}&300&&\kern4pt\BoardEn{wen}&300&&\kern4pt\BoardEn{wen}&300&&\kern4pt\BoardEn{wen}\cr
}{190pt}{}}%
}{}
\UnitCont{以右上紅四遍乘左行，仍用右行異減同加，{\zhsmall 負毋人負。}左上空，青負一，黄正二十四，錢正一千五百。又以中行五遍乘左行，亦以中行直減之，餘黄錦一百一十九尺，錢七千八百文，上法下實而一，得黄錦尺價，通分內子，得七千八百，寄左。又以一百一十九通中行錢，得三萬五千七百，加入寄左，共得四萬三千五百，以五而一，得八千七百，以分母約之，得青錦尺價。又以分母通右行錢，又加入八千七百，共得四萬四千四百，以四而一，得一萬一千一百，以分母約之，得紅錦尺價也。合問。}{Multiply all through the left column by the 4 for red at the top of the right column. Then use the right column, subtracting for unlike signs and adding for like signs. {\zhsmall A negative with no counterpart is made negative.} The top left place is empty, leaving negative 1 for blue, positive 24 for yellow, and positive 1,500 for the money. Multiply all through the left column by the 5 in the middle column, then likewise subtract the middle column directly from it. This leaves 119 chi of yellow brocade and 7,800 wen. Divide, with the upper number as divisor and the lower as dividend, to get the price of 1 chi of yellow brocade. Convert into parts and add in the numerator, giving 7,800, and set it aside on the left. Convert the money in the middle column into parts with 119 to get 35,700, and add that to what was set aside on the left, making 43,500. Divide by 5 to get 8,700, then divide by the denominator to get the price of 1 chi of blue brocade. Convert the money in the right column into parts with the denominator and add 8,700, making 44,400. Divide by 4 to get 11,100, then divide by the denominator to get the price of 1 chi of red brocade. This agrees with the question.}
\Unit{qimeng-019.7}{19.7}{今有人賣綾三、羅五，以買十二絹，餘錢一萬；賣綾四、絹四，以買七羅，適足；賣羅二、絹四，以買六綾，少錢一萬。問：綾、羅、絹價各幾何？\Gap 答曰：\Gap 綾二千八百，\Gap 羅二千，\Gap 絹七百。}{Suppose there is someone who sells 3 pieces of twill and 5 of gauze to buy 12 of plain silk, and has 10,000 in cash left over. Selling 4 of twill and 4 of plain silk to buy 7 of gauze brings in exactly enough. Selling 2 of gauze and 4 of plain silk to buy 6 of twill leaves them 10,000 short. Question: What is the price of each kind of silk? Answer: Twill, 2,800; gauze, 2,000; plain silk, 700.}
\UnitCont{術曰：依圖布筭，}{Method: Lay out the rods as in the diagram:}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{-6}&&\kern4pt\BoardZh{綾}&\RodInt{4}&&\kern4pt\BoardZh{綾}&\RodInt{3}&&\kern4pt\BoardZh{綾}&\(-\)6&&\kern4pt\BoardEn{twill}&4&&\kern4pt\BoardEn{twill}&3&&\kern4pt\BoardEn{twill}\cr
\RodInt{2}&&\kern4pt\BoardZh{羅}&\RodInt{-7}&&\kern4pt\BoardZh{羅}&\RodInt{5}&&\kern4pt\BoardZh{羅}&2&&\kern4pt\BoardEn{gauze}&\(-\)7&&\kern4pt\BoardEn{gauze}&5&&\kern4pt\BoardEn{gauze}\cr
\RodInt{4}&&\kern4pt\BoardZh{絹}&\RodInt{4}&&\kern4pt\BoardZh{絹}&\RodInt{-12}&&\kern4pt\BoardZh{絹}&4&&\kern4pt\BoardEn{plain silk}&4&&\kern4pt\BoardEn{plain silk}&\(-\)12&&\kern4pt\BoardEn{plain silk}\cr
\RodInt{-1}&&\kern4pt\BoardZh{少錢}&\RodInt{0}&&&\RodInt{1}&&\kern4pt\BoardZh{餘錢}&\(-\)1&&\kern4pt\BoardEn{× 10,000 wen short}&0&&&1&&\kern4pt\BoardEn{× 10,000 wen left over}\cr
}{190pt}{}}%
}{}
\UnitCont{以右行直減中行，{\zhsmall 同減異加，依正負術入之。}却三之，又以右行減之，綾空，餘羅正四十一，絹負六十，錢正四萬。又以右行二度直減左行，綾空。又以中行羅四十一遍乘左行，仍以中行十二度減之，綾、羅空，餘絹一百，錢七萬，上法下實而一，得絹價。以乘中行絹六十，得數加入四萬，共得八萬二千，以四十一除之，得羅價。以絹價乘右行絹十二，得數加入一萬，共得一萬八千四百，內減五羅價一萬，餘以三約之，得綾價。合問。}{Subtract the right column directly from the middle column. {\zhsmall Subtract for like signs and add for unlike signs, entering the numbers by the rule for positives and negatives.} Then triple the middle column and subtract the right column from it again. The twill place is empty, leaving positive 41 for gauze, negative 60 for plain silk, and positive 40,000 for the money. Next subtract the right column directly from the left column twice. The twill place is empty. Multiply all through the left column by the 41 for gauze in the middle column, then subtract the middle column from it 12 times. The twill and gauze places are empty, leaving 100 for plain silk and 70,000 for the money. Divide, with the upper number as divisor and the lower as dividend, to get the price of plain silk. Multiply that price by the 60 for plain silk in the middle column and add the result to 40,000, making 82,000. Divide by 41 to get the price of gauze. Multiply the price of plain silk by the 12 for plain silk in the right column and add the result to 10,000, making 18,400. Take away 10,000 for the price of 5 pieces of gauze, and divide the remainder by 3 to get the price of twill. This agrees with the question.}
\Unit{qimeng-019.8}{19.8}{今有直田，句弦和取二分之一，股弦和取九分之二，共得五十四步，又句弦和取六分之一，減股弦和三分之二，餘有四十二步。問：句、股、弦各幾何？\Gap 答曰：\Gap 句二十七步，\Gap 股三十六步，\Gap 弦四十五步。}{Suppose there is a rectangular field. Take \(\tfrac{1}{2}\) of the sum of the base and hypotenuse and \(\tfrac{2}{9}\) of the sum of the altitude and hypotenuse. Together they make 54 bu. Then take \(\tfrac{1}{6}\) of the base-and-hypotenuse sum away from \(\tfrac{2}{3}\) of the altitude-and-hypotenuse sum, leaving 42 bu. Question: What are the base, altitude, and hypotenuse? Answer: The base is 27 bu, the altitude 36 bu, and the hypotenuse 45 bu.}
\UnitCont{術曰：前分母十八乘共步，得九百七十二。{\zhsmall 乃是九箇句弦和、四箇股弦和。}又後分母乘餘數，得七百五十六。{\zhsmall 是三句弦和減十二股弦和數。}如方程正負入之，依圖布筭，}{Method: Multiply the total in bu by 18, the first denominator, to get 972. {\zhsmall That is 9 times the base-and-hypotenuse sum and 4 times the altitude-and-hypotenuse sum.} Then multiply the remainder by the second denominator to get 756. {\zhsmall That is what is left when 3 base-and-hypotenuse sums are taken from 12 altitude-and-hypotenuse sums.} Enter the numbers by the rule for measures side by side with positives and negatives, and lay out the rods as in the diagram:}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{9}&&\kern4pt\BoardZh{句弦和}&\RodInt{-3}&&&9&&\kern4pt\BoardEn{base + hypotenuse}&\(-\)3&&\cr
\RodInt{4}&&\kern4pt\BoardZh{股弦和}&\RodInt{12}&&&4&&\kern4pt\BoardEn{altitude + hypotenuse}&12&&\cr
\RodInt{972}&&\kern4pt\BoardZh{步數}&\RodInt{756}&&&972&&\kern4pt\BoardEn{bu}&756&&\cr
}{190pt}{}}%
}{}
\UnitCont{以右行三次異減同加左行，左中得股弦和四十箇，左下得三千二百四十步，上法下實而一，得股弦和八十一步。就以十二乘之，得數以減右下七百五十六，餘二百一十六，以三約之，得句弦和七十二步也。以股弦和乘而倍之，得一萬一千六百六十四爲實，{\zhsmall 乃弦和和羃也。}以一爲廉，平方開之，得一百八步，{\zhsmall 卽弦和和。}副置，上位減股弦和，卽句，下位減句弦和，卽股，又句弦和內減句，餘卽弦。合問。}{Use the right column 3 times on the left, subtracting for unlike signs and adding for like signs. The middle place in the left column gives 40 altitude-and-hypotenuse sums, and the bottom place gives 3,240 bu. Divide, with the upper number as divisor and the lower as dividend, to get 81 bu for the altitude-and-hypotenuse sum. Multiply it by 12 and take away the 756 at the bottom right. Divide the remaining 216 by 3 to get 72 bu for the base-and-hypotenuse sum. Multiply this by the altitude-and-hypotenuse sum and double the product to get 11,664 as the dividend. {\zhsmall That is the square of the sum of the hypotenuse and the leg sum.} Use 1 as the edge and extract the square root to get 108 bu. {\zhsmall That is the sum of the hypotenuse and the leg sum.} Set out 2 copies. In the upper place subtract the altitude-and-hypotenuse sum to get the base; in the lower place subtract the base-and-hypotenuse sum to get the altitude. Then subtract the base from the base-and-hypotenuse sum, leaving the hypotenuse. This agrees with the question.}
\Unit{qimeng-019.9}{19.9}{今有直田，句弦和取七分之四，股弦和取七分之六，二數相減，餘二十二步，又股弦和取三分之一，不及句弦和八分之五，一十四步。問：句、股、弦各幾何？\Gap 答曰：\Gap 句二十一步，\Gap 股二十八步，\Gap 弦三十五步。}{Suppose there is a rectangular field. Take \(\tfrac{4}{7}\) of the sum of the base and hypotenuse and \(\tfrac{6}{7}\) of the sum of the altitude and hypotenuse. Subtract one from the other, leaving 22 bu. Also, \(\tfrac{1}{3}\) of the altitude-and-hypotenuse sum falls short of \(\tfrac{5}{8}\) of the base-and-hypotenuse sum by 14 bu. Question: What are the base, altitude, and hypotenuse? Answer: The base is 21 bu, the altitude 28 bu, and the hypotenuse 35 bu.}
\UnitCont{術曰：以前分母四十九乘餘數，得一千七十八。{\zhsmall 乃是四十二箇股弦和內減二十八箇句弦和餘數。}又以後分母二十四乘不及步數，得三百三十六。{\zhsmall 乃是八箇股弦和減一十五箇句弦和餘數也。}如方程正負術入之，依圖布筭，}{Method: Multiply the remainder by 49, the first denominator, to get 1,078. {\zhsmall That is what remains when 28 base-and-hypotenuse sums are taken from 42 altitude-and-hypotenuse sums.} Then multiply the shortfall in bu by 24, the second denominator, to get 336. {\zhsmall That is what remains when 8 altitude-and-hypotenuse sums are taken from 15 base-and-hypotenuse sums.} Enter the numbers by the rule for measures side by side with positives and negatives, and lay out the rods as in the diagram:}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{-28}&&\kern4pt\BoardZh{句弦和}&\RodInt{15}&&&\(-\)28&&\kern4pt\BoardEn{base + hypotenuse}&15&&\cr
\RodInt{42}&&\kern4pt\BoardZh{股弦和}&\RodInt{-8}&&&42&&\kern4pt\BoardEn{altitude + hypotenuse}&\(-\)8&&\cr
\RodInt{1078}&&\kern4pt\BoardZh{步數}&\RodInt{336}&&&1,078&&\kern4pt\BoardEn{bu}&336&&\cr
}{190pt}{}}%
}{}
\UnitCont{以右上遍乘左行，仍以右行異減同加左行，左中餘四百六，左下二萬五千五百七十八，上法下實而一，得六十三步，{\zhsmall 乃股弦和。}八之，加入右下，得數以十五約之，得五十六步。{\zhsmall 卽句弦和。}立天元一爲弦\Tian{0;1}，以減股弦和，餘爲股，以減句弦和，餘爲句\Tian{56;-1}，自之，爲句羃\Tian{3136;-112;1}。又列股自乘，爲股羃\Tian{3969;-126;1}，併入句羃，與弦羃相消，得開方式\Tian{7105;-238;1}，平方開之，得弦，減股弦和，卽股，減勾弦和，卽勾。合問。}{Multiply all through the left column by the number at the top right, then use the right column on the left, subtracting for unlike signs and adding for like signs. This leaves 406 in the middle of the left column and 25,578 at the bottom. Divide, with the upper number as divisor and the lower as dividend, to get 63 bu. {\zhsmall That is the altitude-and-hypotenuse sum.} Multiply it by 8, add the number at the bottom right, and divide the result by 15 to get 56 bu. {\zhsmall That is the base-and-hypotenuse sum.} Set up one celestial element as the hypotenuse \(x\). Subtract it from the altitude-and-hypotenuse sum to get the altitude, and from the base-and-hypotenuse sum to get the base \(56-x\). Multiply the base by itself to get its square \(3{,}136-112x+x^{2}\). Then lay out the altitude and multiply it by itself to get its square \(3{,}969-126x+x^{2}\). Add it to the square of the base and cancel against the square of the hypotenuse to get the expression whose root is to be extracted \(7{,}105-238x+x^{2}\). Extract the root by the square method to get the hypotenuse. Subtract it from the altitude-and-hypotenuse sum to get the altitude, and from the base-and-hypotenuse sum to get the base. This agrees with the question.}
\Chapter{25}{開方釋鎖門{\zhsmall 三十四問}}{Gate 20. Extracting Roots, Opening the Lock}{Gate 20. Extracting Roots, Opening the Lock}{Gate 20. Extracting Roots, Opening the Lock}
\UnitMark{qimeng-G.20}{G.20}
\Unit{qimeng-020.1}{20.1}{今有平方羃四千九十六步。問：爲方面幾何？\Gap 答曰：六十四步。}{Suppose there is a square with an area of 4,096 square bu. Question: What is the side of the square? Answer: 64 bu.}
\UnitCont{術曰：列羃四千九十六步爲實，借一筭於六步之下，名曰廉法，常超一位，至百步下止。乃上商六十，於廉法之上、實數之下亦置六百，名曰方法，乃命上商，除實三千六百，實餘四百九十六。倍方法，得一千二百，一退，得一百二十，廉法再退，又上商四步，於廉法之上、實數之下亦置四步，方法得一百二十四，乃命上商，除實恰盡。合問。}{Method: Lay out the square, 4,096 square bu, as the dividend. Borrow one rod and put it under the 6 in the units place. Call it the edge divisor. Skip one place at a time until it is under the hundreds place. Set up 60 as the quotient. Above the edge divisor and below the dividend set out 600 as well, and call it the square divisor. Call out the upper quotient and take 3,600 away from the dividend, leaving 496. Double the square divisor to get 1,200 and move it back one place to get 120. Move the edge divisor back 2 places. Set up 4 bu as the next quotient. Set out 4 bu above the edge divisor and below the dividend as well, bringing the square divisor to 124. Call out the upper quotient and take away the rest of the dividend exactly. This agrees with the question.}
\Unit{qimeng-020.2}{20.2}{今有立方羃一萬七千五百七十六尺。問：爲方面幾何？\Gap 答曰：二十六尺。}{Suppose there is a cube with a volume of 17,576 cubic chi. Question: What is the side of the cube? Answer: 26 chi.}
\UnitCont{術曰：列羃一萬七千五百七十六尺爲實，借一筭於六尺之下，名曰隅法，常超二位，約實至千尺下止。乃上商二十，以隅法因上商二十，得二千，於隅法之上、方法之下，名曰廉法，又廉法因上商二十，得四千，於廉法之上、實數之下，名曰方法，乃命上商，除實八千，實餘九千五百七十六。以隅法因上商二十，加入廉法，又廉法因上商二十，加入方法，又隅法因上商二十，加入廉法，方法得一萬二千，廉法得六千，方法一退，廉法再退，隅法三退。續又上商六尺，以隅法因上商六尺，加入廉法，又廉法因上商六尺，加入方法，得一千五百九十六，乃命上商，除實恰盡。合問。}{Method: Lay out the cube, 17,576 cubic chi, as the dividend. Borrow one rod and put it under the 6 in the units place. Call it the corner divisor. Skip 2 places at a time, gauging the dividend, and stop under the thousands place. Set up 20 as the quotient. Multiply the corner divisor by the quotient digit for 20 to get 2,000. Put it above the corner divisor and below the square divisor, and call it the edge divisor. Then multiply the edge divisor by the quotient digit for 20 to get 4,000. Put it above the edge divisor and below the dividend, and call it the square divisor. Call out the upper quotient and take 8,000 away from the dividend, leaving 9,576. Multiply the corner divisor by the quotient digit for 20 and add the result to the edge divisor. Then multiply the edge divisor by the quotient digit for 20 and add the result to the square divisor. Multiply the corner divisor by the quotient digit for 20 once more and add the result to the edge divisor. The square divisor is now 12,000 and the edge divisor 6,000. Move the square divisor back one place, the edge divisor 2 places, and the corner divisor 3 places. Set up 6 chi as the next quotient. Multiply the corner divisor by the 6 just set up and add the result to the edge divisor. Then multiply the edge divisor by that 6 and add the result to the square divisor, giving 1,596. Call out the upper quotient and take away the rest of the dividend exactly. This agrees with the question.}
\Unit{qimeng-020.3}{20.3}{今有積五萬九千四百一十四步一十六分步之一。問：爲平方面幾何？\Gap 答曰：二百四十三步四分步之三。}{Suppose there is an area of \(59{,}414\tfrac{1}{16}\) square bu. Question: What is the side of the square? Answer: \(243\tfrac{3}{4}\) bu.}
\UnitCont{術曰：列全步，通分內子，得九十五萬六百二十五爲實，以一爲廉，平方開之，得九百七十五，{\zhsmall 乃每面積分也。}又列分母爲實，一爲廉，平方開之，得四，報除，得二百四十三步，不滿法者命之。合問。}{Method: Lay out the whole number of bu, convert into parts and add in the numerator, and take the resulting 950,625 as the dividend. Use 1 as the edge and extract the square root to get 975. {\zhsmall That is the number of parts along each side.} Then lay out the denominator as the dividend. Use 1 as the edge and extract the square root to get 4. Go back and divide by this to get 243 bu, and give the remainder as a fraction of the divisor. This agrees with the question.}
\Unit{qimeng-020.4}{20.4}{今有積一十三萬三千七百六十八尺三百四十三分尺之二百八十八。問：爲立方面幾何？\Gap 答曰：五十一尺七分尺之一。}{Suppose there is a volume of \(133{,}768\tfrac{288}{343}\) cubic chi. Question: What is the side of the cube? Answer: \(51\tfrac{1}{7}\) chi.}
\UnitCont{術曰：列全步，通分內子，得四千五百八十八萬二千七百一十二爲實，以一爲隅，立方開之，得三百五十八，{\zhsmall 乃每面方積分。}又列分母爲實，一爲隅，立方開之，得七，報除，不滿法者，命分。合問。}{Method: Lay out the whole number of bu [this edition: chi], convert into parts and add in the numerator, and take the resulting 45,882,712 as the dividend. Use 1 as the corner and extract the cube root to get 358. {\zhsmall That is the number of parts along each side of the cube.} Then lay out the denominator as the dividend. Use 1 as the corner and extract the cube root to get 7. Go back and divide by this, and give the remainder as a fraction. This agrees with the question.}
\Unit{qimeng-020.5}{20.5}{今有積一百一十二萬九千四百五十八尺六百二十五分尺之五百一十一。問：爲三乘方幾何？\Gap 答曰：三十二尺五分尺之三。}{Suppose there is a product of \(1{,}129{,}458\tfrac{511}{625}\) chi. Question: What is its third-multiplication root? Answer: \(32\tfrac{3}{5}\) chi.}
\UnitCont{術曰：列全步，通分內子，得七億五百九十一萬一千七百六十一爲實，以一爲隅，三乘方開之，得一百六十三，{\zhsmall 乃每面方積分。}又列分母爲實，以一爲隅，開三乘方而一，得五，報除。合問。}{Method: Lay out the whole number of bu [this edition: chi], convert into parts and add in the numerator, and take the resulting 705,911,761 as the dividend. Use 1 as the corner and extract the third-multiplication root to get 163. {\zhsmall That is the number of parts along each side of the figure.} Then lay out the denominator as the dividend. Use 1 as the corner and extract the third-multiplication root to get 5. Go back and divide by this. This agrees with the question.}
\Unit{qimeng-020.6}{20.6}{今有積五百八十八步。問：爲圓田徑幾何？\Gap 答曰：二十八步。}{Suppose there is an area of 588 square bu. Question: What is the diameter of the round field? Answer: 28 bu.}
\UnitCont{術曰：列積，四之，三而一，得七百八十四爲實，以一爲廉，平方開之，得圓徑。合問。}{Method: Lay out the area, multiply by 4, and divide by 3 to get 784 as the dividend. Use 1 as the edge and extract the square root to get the diameter of the circle. This agrees with the question.}
\Unit{qimeng-020.7}{20.7}{今有積四百六十八步強半步。問：爲圓周幾何？\Gap 答曰：七十五步。}{Suppose there is an area of 468 square bu and a strong half of a square bu. Question: What is the circumference of the circle? Answer: 75 bu.}
\UnitCont{術曰：列全步，通分內子，得一千八百七十五，以十二乘之，得二萬二千五百，又分母四再自乘，得六十四，乘之，得一百四十四萬爲實，以一爲廉，平方開之，得一千二百，又分母自乘，得十六而一。合問。}{Method: Lay out the whole number of bu, convert into parts and add in the numerator to get 1,875. Multiply by 12 to get 22,500. Then cube the denominator 4 to get 64, and multiply by this to get 1,440,000 as the dividend. Use 1 as the edge and extract the square root to get 1,200. Then square the denominator to get 16 and divide by it. This agrees with the question.}
\Unit{qimeng-020.8}{20.8}{今有直田八畆五分五釐，只云長平和得九十二步。問：長、平各幾何？\Gap 答曰：\Gap 平三十八步，\Gap 長五十四步。}{Suppose there is a rectangular field of 8 mu, 5 fen, and 5 li. All you are told is that its length and breadth add up to 92 bu. Question: What are the length and breadth? Answer: Breadth, 38 bu; length, 54 bu.}
\UnitCont{術曰：立天元一爲平\Tian{0;1}，以減云數，餘爲長，用平乘起爲積\Tian{0;92;-1}，寄左。列畆通步，與寄左相消，得開方式\Tian{2052;92;-1}，平方開之，得平，以減和步，卽長。合問。{\zhsmall 按此以古法演之，和步自乘，得八千四百六十四，乃是四段直積、一段較羃也。列積，四之，得八千二百八，減之，餘有較羃二百五十六爲實，以一爲廉，平方開之，得較一十六步，加和，半之，得長，長內減較，卽平也。今以天元演之，明源活法，省功數倍。假立一筭於太極之下，如意求之，得方、廉、隅、從正負之段，乃演其虛積，相消相長，而脫其真積也。予故於逐問備立細草，圖其縱橫，明其正負，使學者粲然易曉也。}}{Method: Set up one celestial element as the breadth \(x\). Subtract it from the number you are told, leaving the length. Multiply by the breadth to get the area \(92x-x^{2}\), and set it aside on the left. Lay out the area in mu and convert it into square bu. Cancel it against what was set aside on the left to get the expression whose root is to be extracted \(2{,}052+92x-x^{2}\) [this edition: the 2,052 needs the slash of a negative number: \(-2,052+92x-x^2\); see M.10]. Extract the root by the square method to get the breadth. Subtract it from the sum in bu to get the length. This agrees with the question. {\zhsmall Note: To work this out by the old method, multiply the sum in bu by itself to get 8,464. This is 4 times the area of the rectangle plus one square of the difference. Lay out the area and multiply it by 4 to get 8,208. Subtract this, leaving 256, the square of the difference, as the dividend. Use 1 as the edge and extract the square root to get a difference of 16 bu. Add it to the sum and take half to get the length. Subtract the difference from the length to get the breadth. Now work it out with the celestial element: it makes the source clear, makes the method flexible, and cuts the work severalfold. Set one rod provisionally below the Great Ultimate and use it to work out what you want. This gives the square, edge, corner, and appended pieces, positive and negative. Work out the notional area, letting the terms cancel or add to one another, to bring out the actual area. That is why I have supplied detailed workings for each problem, showing the rods upright and lying and making the positive and negative signs clear, so that it is all plain to see and easy for students to understand.}}
\Unit{qimeng-020.9}{20.9}{今有直田五畆八十八步，只云長平併之，得七十四步。問：較步幾何？\Gap 答曰：十八步。}{Suppose there is a rectangular field of 5 mu and 88 square bu. All you are told is that its length and breadth together are 74 bu. Question: What is their difference in bu? Answer: 18 bu.}
\UnitCont{術曰：立天元一爲較\Tian{0;1}，加入云數，爲二長\Tian{74;1}。又列云數，內減一較，餘爲二平式\Tian{74;-1}，二長、二平增乘起，爲四段積\Tian{5476;0;-1}，寄左。列畆通步，內子，四之，與寄左相消，得開方式\Tian{324;0;-1}，平方開之，得較。合問。}{Method: Set up one celestial element as the difference \(x\). Add it to the number you are told to get twice the length \(74+x\). Lay out the number you are told again and subtract one difference from it, leaving the expression for twice the breadth \(74-x\). Multiply out the product of twice the length and twice the breadth to get 4 times the area \(5{,}476-x^{2}\), and set it aside on the left. Convert the mu into square bu, add in the remaining square bu, and multiply by 4. Cancel this against what was set aside on the left to get the expression whose root is to be extracted \(324-x^{2}\). Extract the root by the square method to get the difference. This agrees with the question.}
\Unit{qimeng-020.10}{20.10}{今有直田四畆九分，只云長平差二十五步。問：長、平各幾何？\Gap 答曰：\Gap 平二十四步，\Gap 長四十九步。}{Suppose there is a rectangular field of 4 mu and 9 fen. All you are told is that the length and breadth differ by 25 bu. Question: What are the length and breadth? Answer: Breadth, 24 bu; length, 49 bu.}
\UnitCont{術曰：立天元一爲平\Tian{0;1}，加入云數爲長，以平乘起爲積\Tian{0;25;1}，寄左。列畆通步，與寄左相消，得開方式\Tian{1176;25;1}，平方開之，得平，加差，卽長。合問。}{Method: Set up one celestial element as the breadth \(x\). Add the number you are told to it to get the length, then multiply by the breadth to get the area \(25x+x^{2}\). Set it aside on the left. Convert the area in mu into square bu and cancel it against what was set aside on the left to get the expression whose root is to be extracted \(1{,}176+25x+x^{2}\) [this edition: the 1,176 needs the slash of a negative number: \(-1,176+25x+x^2\); see M.11]. Extract the root by the square method to get the breadth. Add the difference to get the length. This agrees with the question.}
\Unit{qimeng-020.11}{20.11}{今有直田六畆一十六步，只云長平較三十步。問：長平和幾何？\Gap 答曰：和八十二步。}{Suppose there is a rectangular field of 6 mu and 16 square bu. All you are told is that the length and breadth differ by 30 bu. Question: What is the sum of the length and breadth? Answer: The sum is 82 bu.}
\UnitCont{術曰：立天元一爲和\Tian{0;1}，加入云數，爲二長\Tian{30;1}。別列和，以減云數\Tian{-30;1}，餘爲二平，以二長、二平增乘起，爲四段積\Tian{-900;0;1}，寄左。列畆通步，內子，四之，與寄左相消，得開方式\Tian{-6724;0;1}，平方開之，得和。合問。}{Method: Set up one celestial element as the sum \(x\). Add the number you are told to it to get twice the length \(30+x\). Lay out the sum separately and subtract it from the number you are told [this edition: the other way round: the number from the sum; see M.12] \(-30+x\), leaving twice the breadth. Multiply out the product of twice the length and twice the breadth to get 4 times the area \(-900+x^{2}\), and set it aside on the left. Convert the mu into square bu, add in the remaining square bu, and multiply by 4. Cancel this against what was set aside on the left to get the expression whose root is to be extracted \(-6{,}724+x^{2}\). Extract the root by the square method to get the sum. This agrees with the question.}
\Unit{qimeng-020.12}{20.12}{今有方、圓田各一段，共地九畆四分五釐，只云方田面與圓田徑適等。問：方面、圓徑各幾何？\Gap 答曰：方面、圓徑各三十六步。}{Suppose there is one square field and one round field, with a combined area of 9 mu, 4 fen, and 5 li. All you are told is that the side of the square field is exactly equal to the diameter of the round field. Question: What are the side of the square and the diameter of the circle? Answer: The side of the square and the diameter of the circle are each 36 bu.}
\UnitCont{術曰：立天元一爲方面，亦爲圓徑\Tian{0;1}，自之，爲方積\Tian{0;0;1}，寄左。又列圓徑，自之，三因，四而一，爲圓積\Tian{0;0;075}，加入寄左，得式\Tian{0;0;175}，再寄。列畆通步，與再寄相消，得開方式\Tian{-2268;0;175}，平方開之，得方面、圓徑。合問。}{Method: Set up one celestial element as the side of the square and also the diameter of the circle \(x\). Multiply it by itself to get the area of the square \(x^{2}\), and set it aside on the left. Then lay out the diameter of the circle, square it, multiply by 3, and divide by 4 to get the area of the circle \(0.75x^{2}\). Add this to what was set aside on the left to get the expression \(1.75x^{2}\), and set it aside again. Convert the area in mu into square bu and cancel it against what was set aside again, giving the expression whose root is to be extracted \(-2{,}268+1.75x^{2}\). Extract the root by the square method to get the side of the square and the diameter of the circle. This agrees with the question.}
\Unit{qimeng-020.13}{20.13}{今有方、圓田各一段，共地七畆二十八步，只云方面不及圓徑一十三步。問：圓徑、方面各幾何？\Gap 答曰：\Gap 圓徑三十八步，\Gap 方面二十五步。}{Suppose there is one square field and one round field, covering 7 mu and 28 square bu in all. All you are told is that the side of the square is 13 bu shorter than the diameter of the circle. Question: What are the diameter of the circle and the side of the square? Answer: Diameter, 38 bu; side, 25 bu.}
\UnitCont{術曰：立天元一爲圓徑\Tian{0;1}，減不及，餘爲方面，自之\Tian{169;-26;1}，就分四之，爲四段方積\Tian{676;-104;4}，寄左。又列圓徑，自之，三因，亦爲四段圓積\Tian{0;0;3}，加入寄左，得\Tian{676;-104;7}，再寄。列畆通步，內子，四之，與再寄相消，得開方式\Tian{-6156;-104;7}，平方飜法開之，得圓徑，減不及，卽方面。合問。}{Method: Set up one celestial element as the diameter of the circle \(x\). Subtract the shortfall, leaving the side of the square. Square it \(169-26x+x^{2}\) and, to clear the fraction, multiply by 4 to get 4 times the area of the square \(676-104x+4x^{2}\). Set this aside on the left. Then lay out the diameter of the circle, square it, and multiply by 3 to get 4 times the area of the circle as well \(3x^{2}\). Add that to what was set aside on the left, giving \(676-104x+7x^{2}\), and set it aside again. Convert the mu into square bu, add in the remaining square bu, and multiply by 4. Cancel this against what was set aside again to get the expression whose root is to be extracted \(-6{,}156-104x+7x^{2}\). Extract the root by the reversal method for squares to get the diameter of the circle. Subtract the shortfall to get the side of the square. This agrees with the question.}
\Unit{qimeng-020.14}{20.14}{今有直田九畆八分，只云長取八分之五，平取三分之二，相併，得六十三步。問：長、平各幾何？\Gap 答曰：\Gap 平四十二步，\Gap 長五十六步。}{Suppose there is a rectangular field of 9 mu and 8 fen. All you are told is that \(\tfrac{5}{8}\) of the length and \(\tfrac{2}{3}\) of the breadth add up to 63 bu. Question: What are the length and breadth? Answer: Breadth, 42 bu; length, 56 bu.}
\UnitCont{術曰：依圖布筭，}{Method: Lay out the rods as in the diagram:}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{8}&&\kern4pt\BoardZh{長}&\RodInt{5}&&&8&&\kern4pt\BoardEn{length}&5&&\cr
\RodInt{3}&&\kern4pt\BoardZh{平}&\RodInt{2}&&&3&&\kern4pt\BoardEn{breadth}&2&&\cr
}{190pt}{}}%
}{}
\UnitCont{母互乘子，{\zhsmall 乃得長十五箇、平十六箇。}分母相乘，得二十四，以乘六十三，得一千五百一十二。{\zhsmall 卽是一十五長、一十六平數也。}立天元一爲平\Tian{0;1}，以十六乘之，減云數，餘爲一十五長\Tian{1512;-16}，用平乘之，爲一十五段積\Tian{0;1512;-16}，寄左。列畆通步，以一十五乘之，與寄左相消，得開方式\Tian{-35280;1512;-16}，平方開之，得平，以平除積，得長。合問。}{Cross-multiply the denominators and numerators. {\zhsmall This gives 15 lengths and 16 breadths.} Multiply the denominators together to get 24, and multiply 63 by that to get 1,512. {\zhsmall That is the total for 15 lengths and 16 breadths.} Set up one celestial element as the breadth \(x\). Multiply it by 16 and subtract the number you are told [this edition: the other way round: take the product from the number; see M.13], leaving 15 lengths \(1{,}512-16x\). Multiply by the breadth to get 15 times the area \(1{,}512x-16x^{2}\), and set it aside on the left. Convert the area in mu into square bu and multiply by 15. Cancel this against what was set aside on the left to get the expression whose root is to be extracted \(-35{,}280+1{,}512x-16x^{2}\). Extract the root by the square method to get the breadth, then divide the area by the breadth to get the length. This agrees with the question.}
\Unit{qimeng-020.15}{20.15}{今有直田一十一畆九分，只云長平和取十一分之二，長平較取十三分之七，較平差取八分之五，多於一平二步。問：長、平各幾何？\Gap 答曰：\Gap 平四十二步，\Gap 長六十八步。}{Suppose there is a rectangular field of 11 mu and 9 fen. All you are told is to take \(\tfrac{2}{11}\) of the sum of the length and breadth, \(\tfrac{7}{13}\) of their difference, and \(\tfrac{5}{8}\) of the difference between that difference and the breadth. Together these exceed one breadth by 2 bu. Question: What are the length and breadth? Answer: Breadth, 42 bu; length, 68 bu.}
\UnitCont{術曰：依圖布筭，}{Method: Lay out the rods as in the diagram:}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{11}&&\kern4pt\BoardZh{和}&\RodInt{2}&&&11&&\kern4pt\BoardEn{sum}&2&&\cr
\RodInt{13}&&\kern4pt\BoardZh{較}&\RodInt{7}&&&13&&\kern4pt\BoardEn{difference}&7&&\cr
\RodInt{8}&&\kern4pt\BoardZh{差}&\RodInt{5}&&&8&&\kern4pt\BoardEn{difference}&5&&\cr
}{190pt}{}}%
}{}
\UnitCont{母互乘子，{\zhsmall 乃得和二百八箇，較六百一十六箇，差七百一十五箇。}分母相乘，得一千一百四十四，以多於二步乘之，得二千二百八十八。{\zhsmall 別得一百九長內減一百二十二平餘數。}立天元一爲長\Tian{0;1}，一百九之，內減餘數式\Tian{-2288;109}，爲一百二十二段平，以長乘之，爲一百二十二段積\Tian{0;-2288;109}，寄左。列積，以一百二十二乘之，與寄左相消，得開方式\Tian{-348432;-2288;109}，飜法開之，得長，以長除積，得平。合問。}{Cross-multiply the denominators and numerators. {\zhsmall This gives 208 of the sum, 616 of the difference, and 715 of the difference between that difference and the breadth.} Multiply the denominators together to get 1,144, then multiply by the excess of 2 bu to get 2,288. {\zhsmall This also works out to what remains when 122 breadths are taken from 109 lengths.} Set up one celestial element as the length \(x\). Multiply it by 109 and take away the remainder just found, giving the expression \(-2{,}288+109x\) for 122 breadths. Multiply by the length to get 122 times the area \(-2{,}288x+109x^{2}\), and set it aside on the left. Lay out the area and multiply by 122. Cancel this against what was set aside on the left to get the expression whose root is to be extracted \(-348{,}432-2{,}288x+109x^{2}\). Extract the root by the reversal method to get the length, then divide the area by the length to get the breadth. This agrees with the question.}
\Unit{qimeng-020.16}{20.16}{今有直田一十九畆六分，只云長取强半，平取弱半，和取中半，較取太半，爲共，不及二長二步少半步。問：長、平各幾何？\Gap 答曰：\Gap 平五十六步，\Gap 長八十四步。}{Suppose there is a rectangular field of 19 mu and 6 fen. All you are told is that the strong half of the length, the weak half of the breadth, half their sum, and the greater half of their difference together fall short of twice the length by 2 bu and a lesser half of a bu. Question: What are the length and breadth? Answer: Breadth, 56 bu; length, 84 bu.}
\UnitCont{術曰：依圖布筭，}{Method: Lay out the rods as in the diagram:}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{4}&&\kern4pt\BoardZh{長}&\RodInt{3}&&&4&&\kern4pt\BoardEn{length}&3&&\cr
\RodInt{4}&&\kern4pt\BoardZh{平}&\RodInt{1}&&&4&&\kern4pt\BoardEn{breadth}&1&&\cr
\RodInt{2}&&\kern4pt\BoardZh{和}&\RodInt{1}&&&2&&\kern4pt\BoardEn{sum}&1&&\cr
\RodInt{3}&&\kern4pt\BoardZh{較}&\RodInt{2}&&&3&&\kern4pt\BoardEn{difference}&2&&\cr
}{190pt}{}}%
}{}
\UnitCont{母互乘子，{\zhsmall 得長七十二箇，平二十四箇，和四十八箇，較六十四箇。}分母相乘，得九十六，以乘不及，得二百二十四步。{\zhsmall 別得八長內減八平，餘八較，今從省，八約之，得二十八步，爲一較，卽一長內減一平。}立天元一爲平\Tian{0;1}，加入二十八步，爲長\Tian{28;1}，用平乘起爲積\Tian{0;28;1}，寄左。列畆，以二百四十乘之，與寄左數相消，得開方式\Tian{-4704;28;1}，平方開之，得平，以平除積，得長也。}{Cross-multiply the denominators and numerators. {\zhsmall This gives 72 lengths, 24 breadths, 48 sums, and 64 differences.} Multiply the denominators together to get 96, and multiply the shortfall by this to get 224 bu. {\zhsmall This also works out to 8 lengths less 8 breadths, leaving 8 differences. To save work, divide by 8 to get 28 bu for one difference, that is, one length less one breadth.} Set up one celestial element as the breadth \(x\). Add 28 bu to it to get the length \(28+x\), and multiply by the breadth to get the area \(28x+x^{2}\). Set it aside on the left. Lay out the area in mu, multiply by 240, and cancel against what was set aside on the left to get the expression whose root is to be extracted \(-4{,}704+28x+x^{2}\). Extract the root by the square method to get the breadth, then divide the area by the breadth to get the length.}
\Unit{qimeng-020.17}{20.17}{今有圓田一段，內有方池，容邊而占之，外餘地八畆六十五步七分半，只云四弧矢各濶一十三步。問：圓徑、池方各幾何？\Gap 答曰：\Gap 圓徑九十一步，\Gap 池方六十五步。}{Suppose there is a round field, part of it taken up by an inscribed square pond. There are 8 mu, 65 square bu, and \(7\tfrac{1}{2}\) fen of land left outside the pond. All you are told is that the arrow of each of the 4 arcs is 13 bu. Question: What are the diameter of the circle and the side of the pond? Answer: Diameter of the circle, 91 bu; side of the pond, 65 bu.}
\UnitCont{術曰：立天元一爲圓徑\Tian{0;1}，內減倍之云數\Tian{-26;1}，餘爲池方面，自之，就分四之，爲四段方積\Tian{2704;-208;4}，寄左。又列圓徑，自之，三因\Tian{0;0;3}，亦爲四段圓積，內減寄左\Tian{-2704;208;-1}，再寄。列畆通步，內子，四之，與再寄相消，得開方式\Tian{10647;-208;1}，平方開之，得圓徑，內減倍之云數，餘卽池方。合問。}{Method: Set up one celestial element as the diameter of the circle \(x\). Subtract twice the number you are told from it \(-26+x\), leaving the side of the square pond. Square it and, to clear the fraction, multiply by 4 to get 4 times the area of the square \(2{,}704-208x+4x^{2}\). Set it aside on the left. Then lay out the diameter of the circle, square it, and multiply by 3 \(3x^{2}\) to get 4 times the area of the circle as well. Subtract what was set aside on the left, giving \(-2{,}704+208x-x^{2}\), and set it aside again. Convert the mu into square bu, add in the remaining amount, and multiply by 4. Cancel this against what was set aside again to get the expression whose root is to be extracted \(10{,}647-208x+x^{2}\). Extract the root by the square method to get the diameter of the circle. Subtract twice the number you are told, leaving the side of the pond. This agrees with the question.}
\Unit{qimeng-020.18}{20.18}{今有方田，內有圓池占之，外餘地二畆六步，只云四角徑各長九步九分。問：池徑、田方各幾何？\Gap 答曰：\Gap 池徑一十八步，\Gap 田方二十七步。}{Suppose there is a square field with a round pond taking up part of it. There are 2 mu and 6 square bu of land left outside the pond. All you are told is that the distance from each of the 4 corners to the pond along the diagonal is 9 bu and 9 fen. Question: What are the diameter of the pond and the side of the field? Answer: Diameter of the pond, 18 bu; side of the field, 27 bu.}
\UnitCont{術曰：立天元一爲池徑\Tian{0;1}，加入倍之云數，爲方斜，就分五之，爲七段方田\Tian{99;5}，自之，爲四十九段方積\Tian{9801;990;25}，就分四之，爲一百九十六段方積也\Tian{39204;3960;100}，寄左。又列圓徑，自之，三因，爲四段圓積，就以四十九乘之\Tian{0;0;147}，亦爲一百九十六段圓積，以減寄左\Tian{39204;3960;-47}，再寄。列畆通步，內子，以一百九十六乘之，與再寄相消，得開方數式\Tian{-56052;3960;-47}，平方開之，得池徑，加入倍之角徑，五之，七而一，得田方。合問。}{Method: Set up one celestial element as the diameter of the pond \(x\). Add twice the number you are told to get the diagonal of the square. To clear the fraction, multiply by 5 to get 7 times the side of the square field \(99+5x\). Multiply this by itself to get 49 times the area of the square \(9{,}801+990x+25x^{2}\). To clear the fraction, multiply by 4 to get 196 times the area of the square \(39{,}204+3{,}960x+100x^{2}\), and set it aside on the left. Then lay out the diameter of the circle, square it, and multiply by 3 to get 4 times the area of the circle. Multiply this by 49 \(147x^{2}\) to get 196 times the area of the circle as well. Subtract it from what was set aside on the left, giving \(39{,}204+3{,}960x-47x^{2}\), and set it aside again. Convert the mu into square bu, add in the remaining square bu, and multiply by 196. Cancel this against what was set aside again to get the expression whose root is to be extracted \(-56{,}052+3{,}960x-47x^{2}\). Extract the root by the square method to get the diameter of the pond. Add twice the corner distance, multiply by 5, and divide by 7 to get the side of the field. This agrees with the question.}
\Unit{qimeng-020.19}{20.19}{今有直積一千二十四步，只云平除長、長除平，二數相併，得四步二分半。問：長、平各幾何？\Gap 答曰：\Gap 平一十六步，\Gap 長六十四步。}{Suppose there is a rectangle with an area of 1,024 square bu. All you are told is that if you divide the length by the breadth and the breadth by the length, the 2 results add up to 4 bu and \(2\tfrac{1}{2}\) fen. Question: What are the length and the breadth? Answer: The breadth is 16 bu and the length is 64 bu.}
\UnitCont{術曰：立天元一爲小平\Tian{0;1}，減云數，餘爲小長，以小平乘之，爲小積\Tian{0;425;-1}，與小積一筭相消，得開方式\Tian{1;-425;1}，平方開之，得小平二分五釐。再立天元一爲大長\Tian{0;1}，以乘小平，爲大平，以大長乘之，爲大積式\Tian{0;0;025}，與元積相消，得開方式\Tian{-1024;0;25}，平方開之，得大長，以小平乘之，卽大平。合問。}{Method: Set up one celestial element as the small breadth \(x\). Subtract it from the number you are told. What remains is the small length. Multiply this by the small breadth to get the small area \(4.25x-x^{2}\) [this edition: in the print the 1 of the last row stands under the 5 of 425; it belongs under the 4; see M.14]. Cancel it against the single rod for the small area to get the expression whose root is to be extracted \(1-4.25x+x^{2}\). Extract the root by the square method to get a small breadth of 2 fen and 5 li. Now set up one celestial element as the large length \(x\). Multiply the small breadth by it to get the large breadth. Multiply this by the large length to get the expression for the large area \(0.25x^{2}\). Cancel it against the original area to get the expression whose root is to be extracted \(-1{,}024+0.25x^{2}\). Extract the root by the square method to get the large length. Multiply it by the small breadth to get the large breadth. This agrees with the question.}
\Unit{qimeng-020.20}{20.20}{今有直積四千九十六步，只云長除平、平除長，二數相減，餘三步七分半。問：長、平各幾何？\Gap 答曰：\Gap 平三十二步，\Gap 長一百二十八步。}{Suppose there is a rectangle with an area of 4,096 square bu. All you are told is that if you divide the breadth by the length and the length by the breadth, the difference between the 2 results is 3 bu and \(7\tfrac{1}{2}\) fen. Question: What are the length and the breadth? Answer: The breadth is 32 bu and the length is 128 bu.}
\UnitCont{術曰：立天元一爲小長\Tian{0;1}，內減云數，餘爲小平，以小長乘之，爲小積\Tian{0;-375;1}，與小積一筭相消，得開方式\Tian{-1;375;1}，平方飜法開之，得小長四步，以除直積，得一千二十四步，爲大平羃，平方開之，得大平三十二步，以小長乘之，卽大長也。合問。}{Method: Set up one celestial element as the small length \(x\). Subtract the number you are told from it. What remains is the small breadth. Multiply this by the small length to get the small area \(-3.75x+x^{2}\). Cancel it against the single rod for the small area to get the expression whose root is to be extracted \(-1+3.75x+x^{2}\) [this edition: the 3.75 needs the slash of a negative number: \(-1-3.75x+x^2\); see M.15]. Extract the root by the reversal method for squares to get a small length of 4 bu. Divide the rectangle's area by this to get 1,024 square bu, the square of the large breadth. Take the square root to get a large breadth of 32 bu. Multiply it by the small length to get the large length. This agrees with the question.}
\Unit{qimeng-020.21}{20.21}{今有大、小方田二段，共積六千五百二十九步，只云小方面乘大方面，得三千一百二十步。問：二方面各幾何？\Gap 答曰：\Gap 大方面六十五步，\Gap 小方面四十八步。}{Suppose there is a pair of square fields, one large and one small, with a combined area of 6,529 square bu. All you are told is that the side of the small square times the side of the large square is 3,120 square bu. Question: How long is the side of each square? Answer: The side of the large square is 65 bu, and that of the small square is 48 bu.}
\UnitCont{術曰：別得今數爲弦羃，云數爲直積，倍之，減弦羃，餘有二百八十九步，平方開之，得較一十七步。立天元一爲大方面\Tian{0;1}，以減較步，餘爲小方面\Tian{-17;1}，以大方面乘之，爲直積\Tian{0;17;1}，與只云數相消，得開方式\Tian{-3120;-17;1}，平方飜法開之，得大方面，減較，卽小方面。合問。}{Method: Work this out separately: take the initial number as the square of the hypotenuse and the number you are told as the area of the rectangle. Double the area and subtract it from the square of the hypotenuse. The remainder is 289 square bu. Take the square root to get a difference of 17 bu. Set up one celestial element as the side of the large square \(x\). Subtract it from the difference [this edition: the other way round: the difference from it; see M.16], and what remains is the side of the small square \(-17+x\). Multiply this by the side of the large square to get the rectangle's area \(17x+x^{2}\) [this edition: the 17 needs the slash of a negative number: \(-17x+x^2\); see M.16]. Cancel it against the number you are told to get the expression whose root is to be extracted \(-3{,}120-17x+x^{2}\). Extract the root by the reversal method for squares to get the side of the large square. Subtract the difference to get the side of the small square. This agrees with the question.}
\Unit{qimeng-020.22}{20.22}{今有大、小方田二段，只云大方羃內減小方面，餘一千二百六十八步，又云小方羃內減大方面，餘七百四十八步。問：大、小方面各幾何？\Gap 答曰：\Gap 大方面三十六步，\Gap 小方面二十八步。}{Suppose there is a pair of square fields, one large and one small. All you are told is that subtracting the smaller side from the square of the larger side leaves 1,268 bu, and that subtracting the larger side from the square of the smaller side leaves 748 bu. Question: What are the sides of the large and small squares? Answer: The side of the large square is 36 bu, and that of the small square is 28 bu.}
\UnitCont{術曰：立天元一爲小方面\Tian{0;1}，自乘，內減又云數，爲大方面\Tian{-748;0;1}，自之，爲大方羃\Tian{559504;0;-1496;0;1}，寄左。又列小方面\Tian{0;1}，加入先云數\Tian{1268;1}，亦爲大方羃，與寄左相消，得開方式\Tian{558236;-1;-1496;0;1}，三乘方飜法開之，得小方面，加入先云數，共得一千二百九十六爲實，一爲廉，平方開之，得大方面。合問。}{Method: Set up one celestial element as the side of the small square \(x\). Square it and subtract the second number you are told to get the side of the large square \(-748+x^{2}\). Square this to get the square of the larger side \(559{,}504-1{,}496x^{2}+x^{4}\), and set it aside on the left. Now lay out the side of the small square \(x\) and add the first number you are told to get \(1{,}268+x\). This too is the square of the larger side. Cancel it against what was set aside on the left to get the expression whose root is to be extracted \(558{,}236-x-1{,}496x^{2}+x^{4}\). Extract the root by the reversal method for third multiplications to get the side of the small square. Add the first number you are told. Take the total, 1,296, as the dividend and 1 as the edge. Take the square root to get the side of the large square. This agrees with the question.}
\Unit{qimeng-020.23}{20.23}{今有直積二千六十五步，只云較乘和，得二千二百五十六步。問：長、平各幾何？\Gap 答曰：\Gap 平三十五步，\Gap 長五十九步。}{Suppose there is a rectangle with an area of 2,065 square bu. All you are told is that the difference of its sides times their sum is 2,256 square bu. Question: What are the length and the breadth? Answer: The breadth is 35 bu and the length is 59 bu.}
\UnitCont{術曰：立天元一爲平\Tian{0;1}，自之，爲平羃式\Tian{0;0;1}，加入云數，爲長羃，又以平羃乘之，爲積羃也\Tian{0;0;2256;0;1}，寄左。列積，自之，與寄左相消，得開方式\Tian{-4264225;0;2256;0;1}，三乘方開之，得平，以平除積，爲長也。}{Method: Set up one celestial element as the breadth \(x\). Square it to get the expression for the square of the breadth \(x^{2}\). Add the number you are told to get the square of the length. Multiply that by the square of the breadth to get the square of the area \(2{,}256x^{2}+x^{4}\), and set it aside on the left. Lay out the area and square it. Cancel this against what was set aside on the left to get the expression whose root is to be extracted \(-4{,}264{,}225+2{,}256x^{2}+x^{4}\). Extract the root by the third-multiplication method to get the breadth. Divide the area by the breadth to get the length.}
\Unit{qimeng-020.24}{20.24}{今有直田，長平相乘爲實，平方開之，得數加長平和，得一百二十九步，只云差三十九步。問：長、平各幾何？\Gap 答曰：\Gap 平二十五步，\Gap 長六十四步。}{Suppose there is a rectangular field. Multiply its length by its breadth and use the product as the dividend. Take the square root and add it to the sum of the length and breadth. You get 129 bu. All you are told is that the difference is 39 bu. Question: What are the length and the breadth? Answer: The breadth is 25 bu and the length is 64 bu.}
\UnitCont{術曰：立天元一爲和\Tian{0;1}，以減先云，餘爲開方數\Tian{129;-1}，自之，就分四之，爲四段直積\Tian{66564;-1032;4}，又加差羃，得式\Tian{68085;-1032;-4}，寄左。列和，自之，爲和羃\Tian{0;0;1}，與寄左相消，得開方數式\Tian{68085;-1032;3}，平方開之，得和八十九步，減差，半之，得平，加差，半之，卽長。合問。}{Method: Set up one celestial element as the sum \(x\). Subtract it from the first number you are told. What remains is the result of the root extraction \(129-x\). Square it and multiply it through by 4 to get 4 times the rectangle's area \(66{,}564-1{,}032x+4x^{2}\). Add the square of the difference to get this expression \(68{,}085-1{,}032x-4x^{2}\) [this edition: the 4 has a slash too many: \(68,085-1,032x+4x^2\); see M.17], and set it aside on the left. Lay out the sum and square it to get the square of the sum \(x^{2}\). Cancel it against what was set aside on the left to get the expression whose root is to be extracted \(68{,}085-1{,}032x+3x^{2}\). Extract the root by the square method to get a sum of 89 bu. Subtract the difference from the sum and halve the result to get the breadth. Add the difference to the sum and halve the result to get the length. This agrees with the question.}
\Unit{qimeng-020.25}{20.25}{今有大、中、小方田各一段，共積一萬四千三百八十四步，只云方方較等，其三方面相和，得二百四步。問：三方面各幾何？\Gap 答曰：\Gap 大方面八十四步，\Gap 中方面六十八步，\Gap 小方面五十二步。}{Suppose there is one square field of each size, large, middle, and small, with a combined area of 14,384 square bu. All you are told is that the sides differ by the same amount from one size to the next, and that the 3 sides add up to 204 bu. Question: What are the 3 side lengths? Answer: The side of the large square is 84 bu, the side of the middle square is 68 bu, and the side of the small square is 52 bu.}
\UnitCont{術曰：列云數，三約之。{\zhsmall 得中方面六十八步。}立天元一爲較\Tian{0;1}，加入中方面，爲大方面\Tian{68;1}，自之，爲大方積\Tian{4624;136;1}。又列較步，減中方面，餘爲小方面\Tian{68;-1}，自之，爲小方積\Tian{4624;-136;1}。又列中方面，自乘，爲中方積\Tian{4624}。三位併，得\Tian{13872;0;2}，寄左。列積，與寄左相消，得開方數式\Tian{-512;0;2}，平方開之，得較一十六步，加中方面，得大方面，中方面減較，卽小方面也。}{Method: Lay out the number you are told and divide it by 3. {\zhsmall This gives 68 bu for the side of the middle square.} Set up one celestial element as the difference \(x\). Add it to the side of the middle square to get the side of the large square \(68+x\). Square this to get the area of the large square \(4{,}624+136x+x^{2}\). Now lay out the difference in bu and subtract the side of the middle square [this edition: read 以 for \mbox{步:} lay out the difference and subtract it from the side of the middle square; see M.18]. What remains is the side of the small square \(68-x\). Square this to get the area of the small square \(4{,}624-136x+x^{2}\). Then lay out the side of the middle square and square it to get the area of the middle square \(4{,}624\). Add the 3 entries to get \(13{,}872+2x^{2}\), and set the result aside on the left. Lay out the total area and cancel it against what was set aside on the left to get the expression whose root is to be extracted \(-512+2x^{2}\). Extract the root by the square method to get a difference of 16 bu. Add it to the side of the middle square to get the side of the large square. Subtract the difference from the side of the middle square to get the side of the small square.}
\Unit{qimeng-020.26}{20.26}{今有古、徽、宻率圓田各一段，共積五千六百七十一步五十分步之十三，只云古徑不及宻徑七步，宻徑不及徽徑七步。問：三圓徑各幾何？\Gap 答曰：\Gap 古徑四十二步，\Gap 宻徑四十九步，\Gap 徽徑五十六步。}{Suppose there is one round field reckoned by the old method, one by Liu Hui's method, and one by the precise rate. Their combined area is \(5{,}671\tfrac{13}{50}\) square bu. All you are told is that the old-method diameter is 7 bu less than the close-rate diameter, and the close-rate diameter is 7 bu less than the diameter by Liu Hui's method. Question: What are the 3 diameters? Answer: The old-method diameter is 42 bu, the close-rate diameter is 49 bu, and the diameter by Liu Hui's method is 56 bu.}
\UnitCont{術曰：立天元一爲古徑\Tian{0;1}，自之，三因，爲四段古積，就以七百乘之，爲二千八百段古積\Tian{0;0;2100}。又列古徑，加七步，爲宻率徑\Tian{7;1}，自之，又二十二乘之，爲二十八段宻率\Tian{1078;308;22}，就以一百乘之，爲二千八百段宻積也\Tian{107800;30800;2200}。又列宻徑，加七步，爲徽徑\Tian{14;1}，自之，又以一百五十七乘之，爲二百段徽術\Tian{30772;4396;157}，就以十四乘之，亦爲二千八百段徽積也\Tian{430808;61544;2198}。三位併之\Tian{538608;92344;6498}，寄位。列積五千六百七十一步，通分內子，以五十六乘之，與寄位相消，得開方數式\Tian{-15340920;92344;6498}，平方開之，得古徑，加差七，得宻徑，又加七，得徽徑也。}{Method: Set up one celestial element as the old-method diameter \(x\). Square it and multiply by 3 to get 4 times the old-method area. Multiply this by 700 to get 2,800 times the old-method area \(2{,}100x^{2}\). Now lay out the old-method diameter and add 7 bu to get the close-rate diameter \(7+x\). Square it and multiply by 22 to get 28 times the close-rate area \(1{,}078+308x+22x^{2}\). Multiply this by 100 to get 2,800 times the close-rate area \(107{,}800+30{,}800x+2{,}200x^{2}\). Now lay out the close-rate diameter and add 7 bu to get the diameter by Liu Hui's method \(14+x\). Square it and multiply by 157 to get 200 times the area by Liu Hui's method \(30{,}772+4{,}396x+157x^{2}\). Multiply this by 14 to get 2,800 times the area by Liu Hui's method as well \(430{,}808+61{,}544x+2{,}198x^{2}\). Add the 3 entries to get \(538{,}608+92{,}344x+6{,}498x^{2}\), and leave the result in place. Lay out the area, 5,671 square bu. Convert it into parts, add in the numerator, and multiply by 56. Cancel this against what was left in place to get the expression whose root is to be extracted \(-15{,}340{,}920+92{,}344x+6{,}498x^{2}\). Extract the root by the square method to get the old-method diameter. Add the difference of 7 to get the close-rate diameter, then add another 7 to get the diameter by Liu Hui's method.}
\Unit{qimeng-020.27}{20.27}{今有圓田一段，周爲實，平方開之，得數加入圓積，共得一百一十四步。問：周、徑各幾何？\Gap 答曰：\Gap 周三十六步，\Gap 徑一十二步。}{Suppose there is a round field. Use its circumference as the dividend and take the square root. Add the result to the area of the circle for a total of 114 bu. Question: What are the circumference and the diameter? Answer: The circumference is 36 bu and the diameter is 12 bu.}
\UnitCont{術曰：立天元一爲圓徑\Tian{0;1}，自之，三因，爲四段圓積，以減四之共數，得\Tian{456;0;-3}，餘爲四箇外周開方數，自乘，爲十六箇外周也\Tian{207936;0;-2736;0;9}，寄左。列徑，三之，爲外周，以十六乘之，得\Tian{0;48}，與寄左相消，得開方數式\Tian{207936;-48;-2736;0;9}，三乘方翻法開之，得圓徑十二步，三之，卽周三十六步也。}{Method: Set up one celestial element as the diameter of the circle \(x\). Square it and multiply by 3 to get 4 times the area of the circle. Subtract this from 4 times the total to get \(456-3x^{2}\). This remainder is 4 times the square root of the outer circumference. Square it to get 16 times the outer circumference \(207{,}936-2{,}736x^{2}+9x^{4}\), and set it aside on the left. Lay out the diameter and multiply by 3 to get the outer circumference. Multiply this by 16 to get \(48x\). Cancel it against what was set aside on the left to get the expression whose root is to be extracted \(207{,}936-48x-2{,}736x^{2}+9x^{4}\). Extract the root by the reversal method for third multiplications to get a diameter of 12 bu. Multiply it by 3 to get the circumference, 36 bu.}
\Unit{qimeng-020.28}{20.28}{今有方臺一所，計積二百五十八尺，只云臺高不及下方二尺，却多如上方一尺。問：上、下方及高各幾何？\Gap 答曰：上方五尺，\Gap 下方八尺，\Gap 高六尺。}{Suppose there is a square terrace with a volume of 258 cubic chi. All you are told is that the height is 2 chi less than the side at the bottom but 1 chi more than the side at the top. Question: What are the top side, the bottom side, and the height? Answer: The top side is 5 chi, the bottom side is 8 chi, and the height is 6 chi.}
\UnitCont{術曰：立天元一爲上方\Tian{0;1}，加入一尺，爲臺高\Tian{1;1}，高却加二尺，爲下方\Tian{3;1}，自乘，得\Tian{9;6;1}，又上方自乘，得\Tian{0;0;1}，又上、下方相乘，得\Tian{0;3;1}，三位併之，又以高乘之，爲三段方臺積\Tian{9;18;12;3}，寄左。列積，三之，與寄左相消，得開方式\Tian{-765;18;12;3}，立方開之，得上方五尺，加一尺，得高六尺，就加二尺，得下方八尺。合問。}{Method: Set up one celestial element as the top side \(x\). Add 1 chi to get the height of the terrace \(1+x\). Add another 2 chi to the height to get the bottom side \(3+x\). Square it to get \(9+6x+x^{2}\). Square the top side as well to get \(x^{2}\), then multiply the top and bottom sides together to get \(3x+x^{2}\). Add the 3 entries and multiply by the height to get 3 times the volume of the square terrace \(9+18x+12x^{2}+3x^{3}\). Set it aside on the left. Lay out the volume, multiply it by 3, and cancel it against what was set aside on the left to get the expression whose root is to be extracted \(-765+18x+12x^{2}+3x^{3}\). Extract the root by the cube method to get a top side of 5 chi. Add 1 chi to get a height of 6 chi, then add 2 chi to get a bottom side of 8 chi. This agrees with the question.}
\Unit{qimeng-020.29}{20.29}{今有圓臺一所，計積五千四十尺，只云上、下周相和，得一百八尺，高不及上周一十六尺。問：上、下周及高幾何？\Gap 答曰：上周三十六尺，\Gap 下周七十二尺，\Gap 高二十尺。}{Suppose there is a round terrace with a volume of 5,040 cubic chi. All you are told is that the top and bottom circumferences add up to 108 chi and that the height falls short of the top circumference by 16 chi. Question: What are the top circumference, the bottom circumference, and the height? Answer: The top circumference is 36 chi, the bottom circumference is 72 chi, and the height is 20 chi.}
\UnitCont{術曰：立天元一爲臺高\Tian{0;1}，加一十六尺，爲上周\Tian{16;1}，以減於相和數，爲下周\Tian{92;-1}，自乘\Tian{8464;-184;1}，又上周自乘\Tian{256;32;1}，又上、下周相乘，得\Tian{1472;76;-1}，三位併之，又以高乘之，爲三十六段圓臺積\Tian{0;10192;-76;1}，寄左。列積，以三十六乘之，與寄左相消，得開方數式\Tian{-181440;10192;-76;1}，飜法開之，得臺高，加不及，卽上周，又上周減相和數，得下周也。}{Method: Set up one celestial element as the height of the terrace \(x\). Add 16 chi to get the top circumference \(16+x\). Subtract this from the sum to get the bottom circumference \(92-x\). Square it \(8{,}464-184x+x^{2}\). Square the top circumference too \(256+32x+x^{2}\), then multiply the top and bottom circumferences together to get \(1{,}472+76x-x^{2}\). Add the 3 entries and multiply by the height to get 36 times the volume of the round terrace \(10{,}192x-76x^{2}+x^{3}\). Set it aside on the left. Lay out the volume, multiply it by 36, and cancel it against what was set aside on the left to get the expression whose root is to be extracted \(-181{,}440+10{,}192x-76x^{2}+x^{3}\). Extract the root by the reversal method to get the height of the terrace. Add the shortfall to get the top circumference, then subtract the top circumference from the sum to get the bottom circumference.}
\Unit{qimeng-020.30}{20.30}{今有方錐，積九千四百八尺，只云高爲實，平方開之，得數少如下方二十二尺。問：下方及高各幾何？\Gap 答曰：下方二十八尺，\Gap 高三十六尺。}{Suppose there is a square pyramid with a volume of 9,408 cubic chi. All you are told is that if you use the height as the dividend and take the square root, the result is 22 chi less than the side of the base. Question: What are the side of the base and the height? Answer: The side of the base is 28 chi and the height is 36 chi.}
\UnitCont{術曰：立天元一爲開方數\Tian{0;1}，自乘，爲高也\Tian{0;0;1}。再列開方數，加少如，爲下方也\Tian{22;1}，自之，又高乘之，爲三段方錐積數也\Tian{0;0;484;44;1}，寄左。列積，三之，與寄左相消，得開方式\Tian{-28224;0;484;44;1}，三乘方開之，得六尺，爲開平方數，加少如，得下方二十八尺，又六尺自之，卽高。合問。}{Method: Set up one celestial element as the result of the root extraction \(x\). Square it to get the height \(x^{2}\). Lay out the root again and add the shortfall to get the side of the base \(22+x\). Square this and multiply by the height to get 3 times the volume of the square pyramid \(484x^{2}+44x^{3}+x^{4}\). Set it aside on the left. Lay out the volume, multiply it by 3, and cancel it against what was set aside on the left to get the expression whose root is to be extracted \(-28{,}224+484x^{2}+44x^{3}+x^{4}\). Extract the root by the third-multiplication method to get 6 chi, the result of the square-root extraction. Add the shortfall to get a base side of 28 chi. Square the 6 chi to get the height. This agrees with the question.}
\Unit{qimeng-020.31}{20.31}{今有圓錐，積三千七十二尺，只云高爲實，立方開之，得數不及下周六十一尺。問：下周及高各幾何？\Gap 答曰：下周六十四尺，\Gap 高二十七尺。}{Suppose there is a circular cone with a volume of 3,072 cubic chi. All you are told is that if you use the height as the dividend and take the cube root, the result falls short of the base circumference by 61 chi. Question: What are the base circumference and the height? Answer: The base circumference is 64 chi and the height is 27 chi.}
\UnitCont{術曰：立天元一爲開立方數\Tian{0;1}，再自乘，爲高也\Tian{0;0;0;1}。再列開立方數，加不及，爲下周也\Tian{61;1}，自之，又高乘之，爲三十六段積\Tian{0;0;0;3721;122;1}，寄左。列積，三十六乘之，與寄左相消，得開方式\Tian{-110592;0;0;3721;122;1}，四乘方開之，得三尺，爲開立方之數，加不及，得下周六十四尺，又列三尺，再自乘，得高二十七尺。合問。}{Method: Set up one celestial element as the result of the cube-root extraction \(x\). Cube it to get the height \(x^{3}\). Lay out the cube root again and add the shortfall to get the base circumference \(61+x\). Square this and multiply by the height to get 36 times the volume \(3{,}721x^{3}+122x^{4}+x^{5}\). Set it aside on the left. Lay out the volume, multiply it by 36, and cancel it against what was set aside on the left to get the expression whose root is to be extracted \(-110{,}592+3{,}721x^{3}+122x^{4}+x^{5}\). Extract the root by the fourth-multiplication method to get 3 chi, the result of the cube-root extraction. Add the shortfall to get a base circumference of 64 chi. Then lay out the 3 chi and cube it to get a height of 27 chi. This agrees with the question.}
\Unit{qimeng-020.32}{20.32}{今有立方、立圓、平方各一，共積一百二十七萬七千七百二十四尺，只云立圓徑不及立方面十四尺，却多平方面二十八尺。問：三事各幾何？\Gap 答曰：立方面九十八尺，\Gap 立圓徑八十四尺，\Gap 平方面五十六尺。}{Suppose there is a cube, a sphere, and a square, one of each, with a combined measure of 1,277,724 chi. All you are told is that the sphere's diameter is 14 chi less than the edge of the cube but 28 chi more than the side of the square. Question: What are the 3 dimensions? Answer: The cube's edge is 98 chi, the sphere's diameter is 84 chi, and the square's side is 56 chi.}
\UnitCont{術曰：立天元一爲立圓徑\Tian{0;1}，加十四尺，爲立方面\Tian{14;1}，再自乘，又以十六乘之，得\Tian{43904;9408;672;16}，爲十六段立方積，寄左。又列立圓徑，減二十八尺，爲平方面也\Tian{-28;1}，自之，又十六乘之，爲十六段平方積\Tian{12544;-896;16}，寄左。又列立圓徑，再自乘，九之，亦爲十六段立圓積\Tian{0;0;0;9}。三位併之，共爲十六段積\Tian{56448;8512;688;25}，再寄。列共積，十六乘之，與再寄相消，得開方式\Tian{-20387136;8512;688;25}，立方開之，得立圓徑，加不及，卽立方面，減多，卽平方面也。}{Method: Set up one celestial element as the sphere's diameter \(x\). Add 14 chi to get the edge of the cube \(14+x\). Cube it and multiply by 16 to get \(43{,}904+9{,}408x+672x^{2}+16x^{3}\), which is 16 times the cube's volume. Set it aside on the left. Now lay out the sphere's diameter and subtract 28 chi to get the side of the square \(-28+x\). Square it and multiply by 16 to get \(12{,}544-896x+16x^{2}\), which is 16 times the square's area. Set it aside on the left. Now lay out the sphere's diameter, cube it, and multiply by 9. This gives 16 times the sphere's volume as well \(9x^{3}\). Add the 3 entries to get 16 times the combined measure \(56{,}448+8{,}512x+688x^{2}+25x^{3}\), and set it aside again. Lay out the combined measure, multiply it by 16, and cancel it against what was set aside last to get the expression whose root is to be extracted \(-20{,}387{,}136+8{,}512x+688x^{2}+25x^{3}\). Extract the root by the cube method to get the sphere's diameter. Add the shortfall to get the cube's edge, and subtract the excess from the diameter to get the square's side.}
\Unit{qimeng-020.33}{20.33}{今有立圓、立方、平圓、平方各一，{\zhsmall 立圓從古法，平圓從宻率。}共積一萬八千五百八十六尺，只云立圓徑多於平圓徑二尺，却少於立方面八尺，立方面如平方面二分之一。問：四事各幾何？\Gap 答曰：立圓徑一十六尺，\Gap 立方面二十四尺，\Gap 平圓徑一十四尺，\Gap 平方面四十八尺。}{Suppose there is a sphere, a cube, a circle, and a square, one of each. {\zhsmall Use the old method for the sphere and the precise rate for the circle.} Their combined measure is 18,586 chi. All you are told is that the sphere's diameter is 2 chi more than the circle's diameter but 8 chi less than the cube's edge, and that the cube's edge is half the square's side. Question: What are the 4 dimensions? Answer: The sphere's diameter is 16 chi, the cube's edge is 24 chi, the circle's diameter is 14 chi, and the square's side is 48 chi.}
\UnitCont{術曰：立天元一爲立圓徑\Tian{0;1}，減二尺，餘爲平圓徑\Tian{-2;1}，自之，就以二十二乘之，爲二十八段積\Tian{88;-88;22}，就分四之，爲一百一十二段圓宻積\Tian{352;-352;88}。又列立圓徑，加八尺，爲立方面\Tian{8;1}，再自乘，又以一百一十二乘之，爲一百一十二段立方積也\Tian{57344;21504;2688;112}。又列立圓徑，再自乘，九因，爲十六段積\Tian{0;0;0;9}，又七之，爲一百一十二段立圓積\Tian{0;0;0;63}。又列立方面，二之，爲平方面\Tian{16;2}，自乘，又以一百一十二乘之，亦爲一百一十二段平方積也\Tian{28672;7168;448}。四位共併，爲一百一十二段積\Tian{86368;28320;3224;175}，寄左。列共積一萬八千五百八十六尺，以一百一十二乘之，得二百八萬一千六百三十二，與寄左相消，得開方式\Tian{1995264;28320;3224;175}，立方開之，得立圓徑一十六尺，加八尺，得立方面，減二尺，爲平圓徑，倍立方面，卽平方面。合問。}{Method: Set up one celestial element as the sphere's diameter \(x\). Subtract 2 chi to get the circle's diameter \(-2+x\). Square it and multiply by 22 to get 28 times the area \(88-88x+22x^{2}\). Multiply this through by 4 to get 112 times the precise-rate area of the circle \(352-352x+88x^{2}\). Now lay out the sphere's diameter and add 8 chi to get the cube's edge \(8+x\). Cube it and multiply by 112 to get 112 times the cube's volume \(57{,}344+21{,}504x+2{,}688x^{2}+112x^{3}\). Now lay out the sphere's diameter, cube it, and multiply by 9 to get 16 times the volume \(9x^{3}\). Multiply by 7 to get 112 times the sphere's volume \(63x^{3}\). Now lay out the cube's edge and double it to get the square's side \(16+2x\). Square this and multiply by 112 to get 112 times the square's area as well \(28{,}672+7{,}168x+448x^{2}\). Add all 4 entries to get 112 times the combined measure \(86{,}368+28{,}320x+3{,}224x^{2}+175x^{3}\), and set it aside on the left. Lay out the combined measure of 18,586 chi and multiply by 112 to get 2,081,632. Cancel this against what was set aside on the left to get the expression whose root is to be extracted \(1{,}995{,}264+28{,}320x+3{,}224x^{2}+175x^{3}\) [this edition: the 1,995,264 needs the slash of a negative number]. Extract the root by the cube method to get 16 chi for the sphere's diameter. Add 8 chi to the sphere's diameter to get the cube's edge, and subtract 2 chi from the sphere's diameter to get the circle's diameter. Double the cube's edge to get the square's side. This agrees with the question.}
\Unit{qimeng-020.34}{20.34}{今有立方、立圓、平方、古圓田、徽圓田各一，共積三萬三千六百二十二尺二百分尺之三十七，只云立方面不及立圓徑四尺，多如徽圓徑三尺，立圓徑如平方面三分之一，古圓周與立方面適等。問：五事各幾何？\Gap 答曰：立方面二十四尺，\Gap 立圓徑二十八尺，\Gap 平方面八十四尺，\Gap 古圓周二十四尺，\Gap 徽圓徑二十一尺。}{Suppose there is a cube, a sphere, a square, a round field reckoned by the old method, and a round field reckoned by Liu Hui's method, one of each, with a combined measure of \(33{,}622\tfrac{37}{200}\) chi. All you are told is that the cube's edge falls short of the sphere's diameter by 4 chi and exceeds the diameter of the circle by Liu Hui's method by 3 chi; that the sphere's diameter is \(\tfrac{1}{3}\) of the square's side; and that the old-method circumference is exactly equal to the cube's edge. Question: What are the 5 dimensions? Answer: The cube's edge is 24 chi, the sphere's diameter is 28 chi, the square's side is 84 chi, the old-method circumference is 24 chi, and the diameter by Liu Hui's method is 21 chi.}
\UnitCont{術曰：立天元一爲立方面，亦古圓周\Tian{0;1}，加不及四尺，爲立圓徑\Tian{4;1}，再自乘，九因，爲十六段積\Tian{576;432;108;9}，以二百二十五乘之，爲三千六百段立圓積\Tian{129600;97200;24300;2025}。又列立圓徑，三之，爲平方面\Tian{12;3}，自之，爲平方積，以三千六百乘之，爲三千六百段平方積也\Tian{518400;259200;32400}。又列立方面，減三尺，爲徽圓徑也\Tian{-3;1}，自之，又周一百五十七乘之，爲二百段積\Tian{1413;-942;157}，以十八乘之，爲三千六百段徽圓積\Tian{25434;-16956;2826}。又列古圓周，{\zhsmall 卽立方面。}自之，爲十二段積，以三百乘之，爲三千六百段古圓積\Tian{0;0;300}。又列立方面，再自乘，爲一段積，以三千六百乘之，爲三千六百段立方積\Tian{0;0;0;3600}。五位併之，得\Tian{673434;339444;59826;5625}，寄左。列積，通分內子，以十八乘之，與寄左相消，得開方式\Tian{-120366432;339444;59826;5625}，立方開之，得立方面、古圓周等數也，加四尺，得立圓徑，三之，爲平方面，又列立方面，減三尺，卽徽圓徑也。合問。}{Method: Set up one celestial element as the cube's edge, which is also the old-method circumference \(x\). Add the shortfall of 4 chi to get the sphere's diameter \(4+x\). Cube it and multiply by 9 to get 16 times the volume \(576+432x+108x^{2}+9x^{3}\). Multiply by 225 to get 3,600 times the sphere's volume \(129{,}600+97{,}200x+24{,}300x^{2}+2{,}025x^{3}\). Now lay out the sphere's diameter and triple it to get the square's side \(12+3x\). Square it to get the square's area, then multiply by 3,600 to get 3,600 times the square's area \(518{,}400+259{,}200x+32{,}400x^{2}\). Now lay out the cube's edge and subtract 3 chi to get the diameter by Liu Hui's method \(-3+x\). Square it and multiply by the circumference number, 157, to get 200 times the area \(1{,}413-942x+157x^{2}\). Multiply by 18 to get 3,600 times the area by Liu Hui's method \(25{,}434-16{,}956x+2{,}826x^{2}\). Now lay out the old-method circumference. {\zhsmall It is the cube's edge.} Square it to get 12 times the area. Multiply by 300 to get 3,600 times the old-method area \(300x^{2}\). Now lay out the cube's edge and cube it to get the volume of one cube. Multiply by 3,600 to get 3,600 times the cube's volume \(3{,}600x^{3}\). Add the 5 entries to get \(673{,}434+339{,}444x+59{,}826x^{2}+5{,}625x^{3}\), and set it aside on the left. Lay out the combined measure, convert it into parts, add in the numerator, and multiply by 18. Cancel this against what was set aside on the left to get the expression whose root is to be extracted \(-120{,}366{,}432+339{,}444x+59{,}826x^{2}+5{,}625x^{3}\). Extract the root by the cube method to get the value common to the cube's edge and the old-method circumference. Add 4 chi to get the sphere's diameter and triple that to get the square's side. Then lay out the cube's edge and subtract 3 chi to get the diameter by Liu Hui's method. This agrees with the question.}
\UnitEnd{qimeng-V.3}{V.3}{新編筭學啓蒙卷終}{End of this volume of the Newly Compiled Introduction to Mathematical Studies}
\VolumesDone
\Chapter{26}{望海島術{\zhsmall 出《楊輝筭法》。}}{Yang Hui's Two Problems on the Sea Island}{Yang Hui’s Two Problems on the Sea Island}{Yang Hui's Two Problems on the Sea Island}
\UnitMark{qimeng-Y.0}{Y.0}
\Unit{qimeng-Y.1}{Y.1}{今有望海島，立二表各五丈，{\zhsmall 丈當作步。}相去千步，前後參直。從前表却行一百二十三步，人目着地，取望島峰，與前表參齊；復從後表却行一百二十七步，人目著地，取望島峯，亦與後表參齊。問：島高及島距前表幾何？\Gap 答曰：島高四里五十五步，島距前表一百二里一百五十步。{\zhsmall 六尺爲一步，三百步爲一里。}}{Suppose there is a sea island you want to survey. Set up 2 sighting posts, each 5 zhang [this edition: zhang is right; the number should be 3, and 3 zhang are 5 bu; see L.11] high, {\zhsmall Zhang should be bu.} 1,000 bu apart, with the front and rear posts in line with the island. Walk back 123 bu from the front post. With your eye at ground level, sight the island's peak in line with the front post. Then walk back 127 bu from the rear post. With your eye at ground level, sight the island's peak in line with the rear post as well. Question: How high is the island, and how far is it from the front post? Answer: The island is 4 li 55 bu high, and it is 102 li 150 bu from the front post. {\zhsmall 6 chi make 1 bu, and 300 bu make 1 li.}}
\UnitCont{術曰：以表高乘表間，以相多爲法除之，得島高；以前表却行乘表間，以相多爲法除之，得島遠。按：表高者，五步也；表間者，千步也；前表却行者，一百二十三步也；相多者，前後表却行相減之餘四步也。每退千步，得贏四步，故贏滿表高，是得島高；每進千步，遆減四步，故減盡却行，是得島遠。然島高必須更加表高方准。}{Method: Multiply the post height by the distance between the posts. Use the excess as the divisor and divide to get the island's height. Multiply the distance walked back from the front post by the distance between the posts. Use the excess as the divisor and divide to get the distance to the island. Note: The post height is 5 bu; the distance between the posts is 1,000 bu; the distance walked back from the front post is 123 bu; and the excess is the 4 bu left when you subtract one walk back from the other. Every time you go back 1,000 bu, you gain 4 bu. When that gain reaches the height of the post, you have the island's height. Every time you go forward 1,000 bu, the distance you have to walk back decreases by another 4 bu. When it drops to nothing, you have the distance to the island. But for the island's height, you still have to add the post's height to get it right.}
\Unit{qimeng-Y.2}{Y.2}{今有竿，不知其高，從竿脚量距二十五尺，立十尺之表，表後五尺，立四尺窺穴，望見表端與竿參齊。問：竿高幾何？\Gap 答曰：四十尺。}{Suppose there is a pole and you do not know how high it is. Measure off 25 chi from the foot of the pole and set up a sighting post 10 chi high. At a point 5 chi behind the post, set up a sighting hole 4 chi high. Look through it and you see the tip of the post in line with the pole. Question: How high is the pole? Answer: 40 chi.}
\UnitCont{術曰：以窺穴減表高，得六尺，以乘量距爲實，以表後爲法除之，又加表高，得竿高。按：距遠五六，得高六六，更加窺下，是得竿高。}{Method: Subtract the height of the sighting hole from the post height, leaving 6 chi. Multiply this by the measured distance to get the dividend. Use the distance behind the post as the divisor and divide. Then add the post height to get the pole's height. Note: The distance is five sixes, so the rise is six sixes. Add the height below the sighting hole and you have the pole's height.}
\Chapter{27}{筭學啓蒙識誤}{Luo Shilin's Notes on Mistakes}{Luo Shilin’s Notes on Mistakes}{Luo Shilin's Notes on Mistakes}
\UnitMark{qimeng-M.0}{M.0}
\UnitHead{qimeng-M.1}{M.1}{金序}{Kim's Preface}
\UnitCont{守仝南道\Gap 仝州府尹\Gap 案：《明史·列傳二百八·朝鮮傳》：「王京爲朝鮮八道之中，東阻鳥嶺、忠州，西則南原、全州，道相通。」又嘉靖八年八月，陪臣柳溥上言：「國祖李旦，係本國全州人。」據此，則仝當是全字。}{``Governor of Dongnam Province''; ``Prefect of Dongju.'' Note: The Account of Joseon in Biographies 208 of the History of the Ming says: ``The royal capital stands at the center of the 8 provinces of Joseon. Joryeong Pass and Chungju block the way to the east; to the west lie Namwon and Jeonju, with roads linking them.'' Also, in the 8th month of the 8th year of the Jiajing reign, the vassal state's minister Yu Bo reported to the throne: ``Our founding sovereign Yi Dan was from Jeonju in our country.'' On this evidence, 仝 should be \mbox{全.}}
\UnitHead{qimeng-M.2}{M.2}{趙序}{Zhao's Preface}
\UnitCont{續撰重羌\Gap 案：羌當作差，重差見《九章》序。趙城亢鎮\Gap 案：亢當作元，《玉鑑》祖序：「趙元鎮已與之版而行矣，元鎮者，博雅之士也。」}{``Went on to write Double Qiang.'' Note: 羌 should be \mbox{差.} Double Differences is mentioned in the preface to the Nine Chapters. ``Zhao Cheng, styled Kangzhen.'' Note: 亢 should be \mbox{元.} Zu Yi's preface to the Jade Mirror says: ``Zhao Yuanzhen has already provided printing blocks for it and put it into circulation. Yuanzhen is a man of broad learning and cultivation.''}
\UnitHead{qimeng-M.3}{M.3}{九歸除法歌括}{The Nine Returns and Division: Mnemonic Verses}
\UnitCont{四一二十一\Gap 案：二十一，據數當爲二十二。}{``Four one, two, one below.'' Note: By the numbers, ``two, one below'' should be ``two, two below.''}
\UnitHead{qimeng-M.4}{M.4}{九歸除法弟二十七問}{The Nine Returns and Division, Problem 27}
\UnitCont{易䐉幾何\Gap 案：《集韻》：䐉，側吏、側持二切，訓肥貌，與問不協，據上文當作腦。}{``How much 䐉 do you get in exchange?'' Note: The Collected Rhymes gives 2 fanqie spellings for \mbox{䐉,} 側吏 and \mbox{側持,} and defines it as ``fat in appearance.'' This does not fit the question. From the text above, it should be \mbox{腦,} ``borneol.''}
\UnitHead{qimeng-M.5}{M.5}{折變互差弟十三問}{Conversion at Unlike Rates, Problem 13}
\UnitCont{小字雙行注石下倍之\Gap 案：上文「右上得二千」，此則石下當作右下。}{The note in two lines of small type says, ``Double what is below the stone.'' Note: The text above says, ``The upper right gives 2,000.'' So here ``below the stone'' should be ``at the lower right.''}
\UnitHead{qimeng-M.6}{M.6}{折變互差弟十五問}{Conversion at Unlike Rates, Problem 15}
\UnitCont{左上\Gap 倍左中\Gap 三因左下\Gap 案：三左字，據術皆當爲右字。}{``Upper left''; ``double the middle left''; ``multiply the lower left by 3.'' Note: According to the method, all 3 instances of ``left'' should be ``right.''}
\UnitHead{qimeng-M.7}{M.7}{田畮形段弟十四問}{Fields, Their Shapes and Pieces, Problem 14}
\UnitCont{梭田形圖\Gap 案：圖內中濶線，據形當爲從線，原圖誤作橫線。}{Diagram of the shuttle field. Note: Judging from the shape, the line inside the diagram marking the width at the middle should run vertically. It was mistakenly drawn horizontally in the original diagram.}
\UnitHead{qimeng-M.8}{M.8}{之分齊同弟一問}{Fractions, Brought into Step and Made the Same, Problem 1}
\UnitCont{小字雙行注乃開筭之戶𦟛也\Gap 案：𦟛譌，當从片作牖。}{The note in two lines of small type says, ``the doors and 𦟛 that let you into calculation.'' Note: 𦟛 is a misprint. It should be written with \mbox{片,} as \mbox{牖,} ``window.''}
\UnitHead{qimeng-M.9}{M.9}{之分齊同弟五問}{Fractions, Brought into Step and Made the Same, Problem 5}
\UnitCont{減多益小\Gap 案：前注云益少，據此，小當作少。}{``Take from the greater and add to the small.'' Note: The earlier note says ``add to the lesser.'' On that evidence, ``small'' should be ``lesser.''}
\UnitHead{qimeng-M.10}{M.10}{開方釋鎖弟八問}{Extracting Roots, Opening the Lock, Problem 8}
\UnitCont{開方式\Gap 案：上層實二千五十二當爲負，誤作正。}{Expression whose root is to be extracted. Note: The dividend of 2,052 in the upper row should be negative. It was printed as positive by mistake.}
\UnitHead{qimeng-M.11}{M.11}{開方釋鎖弟十問}{Extracting Roots, Opening the Lock, Problem 10}
\UnitCont{開方式\Gap 案：上層實一千一百七十六當爲負，誤作正。}{Expression whose root is to be extracted. Note: The dividend of 1,176 in the upper row should be negative. It was printed as positive by mistake.}
\UnitHead{qimeng-M.12}{M.12}{開方釋鎖弟十一問}{Extracting Roots, Opening the Lock, Problem 11}
\UnitCont{别列和，以減云數\Gap 案：云數非本數，據術，以減當作內減。}{``Lay out the sum separately and subtract it from the number you are told.'' Note: The number you are told is not the number you subtract from. As the method shows, ``subtract it from the number'' should be ``subtract the number from it.''}
\UnitHead{qimeng-M.13}{M.13}{開方釋鎖弟十四問}{Extracting Roots, Opening the Lock, Problem 14}
\UnitCont{以十六乘之，減云數\Gap 案：云數非減數，據術，以字錯簡，當在乘之之下，作「以減云數」。}{``Multiply it by 16 and subtract the number you are told.'' Note: The number you are told is not the number you subtract. As the method shows, the character 以 is in the wrong place. It should go after ``multiply it,'' giving ``subtract it from the number you are told.''}
\UnitHead{qimeng-M.14}{M.14}{開方釋鎖弟十九問}{Extracting Roots, Opening the Lock, Problem 19}
\UnitCont{小積式\Gap 案：下層天元羃一負當超二位，與中層四天元正上下相齊，原式誤未超位。}{Expression for the small area. Note: The negative 1 celestial-element square in the lower row should skip 2 places to line up directly under the positive 4 celestial elements in the middle row. The original expression mistakenly leaves it unshifted.}
\UnitHead{qimeng-M.15}{M.15}{開方釋鎖弟二十問}{Extracting Roots, Opening the Lock, Problem 20}
\UnitCont{開方式\Gap 案：中層方三步七分半當爲負，誤作正。}{Expression whose root is to be extracted. Note: The square in the middle row, 3 bu and \(7\tfrac{1}{2}\) fen, should be negative. It was printed as positive by mistake.}
\UnitHead{qimeng-M.16}{M.16}{開方釋鎖弟二十一問}{Extracting Roots, Opening the Lock, Problem 21}
\UnitCont{以減較步，餘爲小方面\Gap 案：較非本數，據術，{\zhsmall 以減當作內減。}直積式\Gap {\zhsmall 案：中層十七天元當爲負，誤作正。}}{``Subtract it from the difference, and what remains is the side of the small square.'' Note: The difference is not the number you subtract from. As the method shows, {\zhsmall ``subtract it from the difference'' should be ``subtract the difference from it.''} Expression for the rectangle's area. {\zhsmall Note: The 17 celestial elements in the middle row should be negative. They were printed as positive by mistake.}}
\UnitHead{qimeng-M.17}{M.17}{開方釋鎖弟二十四問}{Extracting Roots, Opening the Lock, Problem 24}
\UnitCont{又加差羃，得式\Gap {\zhsmall 案：下層天元羃四當爲正，誤作負。}}{``Add the square of the difference to get this expression.'' {\zhsmall Note: The 4 celestial-element squares in the lower row should be positive. They were printed as negative by mistake.}}
\UnitHead{qimeng-M.18}{M.18}{開方釋鎖弟二十五問}{Extracting Roots, Opening the Lock, Problem 25}
\UnitCont{又列較步，減中方面\Gap {\zhsmall 案：較爲天元，無步數也，又中方面非減數，據術，步當作以。}}{``Now lay out the difference in bu and subtract the side of the middle square.'' {\zhsmall Note: The difference is the celestial element, so you have no number of bu for it. Nor is the side of the middle square the number you subtract. As the method shows, \mbox{步,} ``bu,'' should be \mbox{以,} ``with it.''}}
\UnitHead{qimeng-M.19}{M.19}{求差分和弟四問}{Find the Difference, Divide the Sum, Problem 4}
\UnitCont{{\zhsmall 補}}{{\zhsmall Added}}
\UnitCont{交換一隻而秤之\Gap 案：交換應作各減。}{``Swap one bottle and weigh them.'' Note: ``Swap'' should be ``take from each.''}
\Chapter{28}{坿釋}{Luo Shilin's Added Explanations}{Luo Shilin’s Added Explanations}{Luo Shilin's Added Explanations}
\UnitMark{qimeng-X.0}{X.0}
\Unit{qimeng-X.00}{X.00}{{\zhsmall 凡魚豕之譌，已見《識誤》矣，其或術文不顯，苟非釋明，無以探源，故復坿釋于次。}}{{\zhsmall All the slips made by mistaking one character for another have already been pointed out in Notes on Mistakes. But where the wording of a method is not clear, there is no getting to the bottom of it unless it is explained. So I add these explanations below.}}
\UnitHead{qimeng-X.1}{X.1}{上卷}{Upper Volume}
\UnitCont{《庫務解稅》弟十一術：「以不稅者二十九、四十七相乘。」\Gap 案：先稅三十分取一，以子減母，餘不稅者二十九；次稅五十分取三，亦以子減母，餘不稅者四十七。}{Method 11 in Pawnshop and Tax Office: Pledges and Taxes: ``Multiply the untaxed parts, 29 and 47, together.'' Note: The first tax takes 1 part in 30. Subtract the numerator from the denominator, leaving 29 parts untaxed. The second tax takes 3 parts in 50. Again subtract the numerator from the denominator, leaving 47 parts untaxed.}
\Unit{qimeng-X.2}{X.2}{《折變互差》弟二術：「列欠錢數，五之爲實，以三十爲法。」\Gap 案：爲法之數，各以銀一兩、錢一貫爲適等之率，銀一兩折錢五貫，合錢一貫，共得六貫，因欠錢數五之，故亦五通六貫，得三十爲法。又術省椉，較捷。}{Method 2 in Conversion at Unlike Rates: ``Lay out the amount owed and multiply by 5 for the dividend. Take 30 as the divisor.'' Note: To get the divisor, take 1 liang of silver and 1 guan in cash as the rates for equal shares. Convert the 1 liang of silver to 5 guan in cash and add the 1 guan in cash, making 6 guan in all. Since the amount owed is multiplied by 5, multiply the 6 guan by 5 as well, giving 30 for the divisor. The other method saves a multiplication and is quicker.}
\Unit{qimeng-X.3}{X.3}{《折變互差》弟三術：「列欠錢數，五之爲實，以五十五爲法。」\Gap 案：此與弟二術同，唯弟二問銀錢適等，此則二分銀、一分錢，故以銀二兩折錢十貫，合錢一貫，共得一十一貫，亦五通，得五十五爲法。又術較捷。}{Method 3 in Conversion at Unlike Rates: ``Lay out the amount owed and multiply by 5 for the dividend. Take 55 as the divisor.'' Note: This is the same as in method 2, except that in problem 2 the silver and cash are in equal shares, whereas here there are 2 shares of silver to 1 of cash. So convert 2 liang of silver to 10 guan in cash and add the 1 guan in cash, making 11 guan in all. Again multiply by 5 to get 55 for the divisor. The other method is quicker.}
\Unit{qimeng-X.4}{X.4}{《折變互差》弟八術：「列共粟，以米六升椉之爲實，以二㪷三升五合爲法。」\Gap 案：共粟旣以米六升椉之，是六升爲分母矣，故以分母通粟一㪷，得粟六㪷，副置上、中、下三位，各以米六升、豆八升、粟一㪷除之，上得米一㪷，中得豆七升五合，下得粟六升，并之，得二㪷三升五合。}{Method 8 in Conversion at Unlike Rates: ``Lay out the total millet and multiply by 6 sheng of rice for the dividend. Take 2 dou 3 sheng 5 ge as the divisor.'' Note: Since the total millet is multiplied by 6 sheng of rice, 6 sheng is the denominator. So scale up 1 dou of millet by that denominator, giving 6 dou of millet. Set it out in 3 places, upper, middle, and lower, and divide them by 6 sheng of rice, 8 sheng of beans, and 1 dou of millet, respectively. This gives 1 dou of rice in the upper place, 7 sheng 5 ge of beans in the middle, and 6 sheng of millet in the lower place. Add them together to get 2 dou 3 sheng 5 ge.}
\Unit{qimeng-X.5}{X.5}{《折變互差》弟十二術：「列粟數，以五升一合二勺椉之爲實，以二㪷二升八合爲法。」\Gap 案：此與弟八術同，唯此則糙米二停，故以上文椉率五升一合二勺爲分母，通粟一㪷，得粟五㪷一升二合，副置上、下二位，上位倍之，爲糙米二停，各以糙米八升、細米五升一合二勺除之，上得糙米一㪷二升八合，下得細米一㪷，并之，得二㪷二升八合。}{Method 12 in Conversion at Unlike Rates: ``Lay out the millet and multiply by 5 sheng 1 ge 2 shao for the dividend. Take 2 dou 2 sheng 8 ge as the divisor.'' Note: This is the same as in method 8, except that here there are 2 shares of brown rice. So take the multiplier above, 5 sheng 1 ge 2 shao, as the denominator, and scale up 1 dou of millet by it, giving 5 dou 1 sheng 2 ge of millet. Set that out twice, in the upper and lower places. Double the upper number for the 2 shares of brown rice. Divide by 8 sheng of brown rice in the upper place and by 5 sheng 1 ge 2 shao of fine rice in the lower place. This gives 1 dou 2 sheng 8 ge of brown rice above and 1 dou of fine rice below. Add them together to get 2 dou 2 sheng 8 ge.}
\UnitHead{qimeng-X.6}{X.6}{中卷}{Middle Volume}
\UnitCont{《田畮形段》弟十五術：「副置濶二十八步，上位六之爲長，下位倍之爲廣，乃長廣相椉，得九千四百八步，{\zhsmall 乃是二箇四分半積。}以二箇四分半除之，爲田積步。」\Gap 案：濶卽斜也，此形田中心積爲一段斜自椉羃，并田四隅積，亦一段斜自椉羃，其田四邊積則爲四段斜椉方羃，合而計之，乃倍斜椉二方一斜之和羃，故倍下位爲廣，其長當爲二方一斜之和。然方五斜七云者，約率也，實則斜率七，其二方一斜之和爲一十七又七分之一，通分內子，得一百二十，爲七段二方一斜之和率，爲法之數，當以七段和率一百二十椉田濶，以七段斜率四十九除之，爲田長，各以二十約之，得和率六，斜率二箇四分半。解見《四元玉鑑·鎖套吞容》弟九問細艸下。}{Method 15 in Fields, Their Shapes and Pieces: ``Set out the width, 28 bu, twice. Multiply the upper entry by 6 for the length and double the lower entry for the breadth. Multiply the length by the breadth to get 9,408. {\zhsmall This is 2.45 times the area.} Divide by 2.45 to get the area.'' Note: The width is the slant. The area at the center of a field of this shape is the slant squared, and the areas of the 4 corners together make another slant squared. The pieces along the 4 sides have an area of 4 times the slant multiplied by the side. Put it all together and the area is twice the slant multiplied by the sum of 2 sides and 1 slant. That is why the number in the lower place is doubled for the breadth. The length should be the sum of 2 sides and 1 slant. Now ``side 5, slant 7'' is a rough rate. In fact, with 7 as the rate for the slant, the sum of 2 sides and 1 slant is \(17\tfrac{1}{7}\). Convert into sevenths and add in the numerator to get 120, the rate for 7 times the sum of 2 sides and 1 slant. To get the field's length, multiply its width by 120, the rate for 7 times the sum, and take 49, the rate for 7 times the slant, as the divisor. Divide both rates by 20 to get 6 for the sum and 2.45 for the slant. See the explanation under the detailed working for problem 9 of Interlocking and Enclosing Figures in the Jade Mirror of the Four Unknowns.}
\Unit{qimeng-X.7}{X.7}{《差分均配》弟四術：「列共分錢，內虛加一貫八百爲實，併各人分率，得一十一爲法。」\Gap 案：乙如甲五分之三，卻多如丙錢一貫八百，今旣虛加多丙錢一貫八百，則是丙與乙等，各爲三分，甲獨爲五分，故并甲、乙、丙三人分率，得一十一分。}{Method 4 in Sharing by Grades and Allotting in Proportion: ``Lay out the total to be shared. Add a notional 1 guan 800 wen for the dividend. Add the rates of the shares to get 11 as the divisor.'' Note: B gets \(\tfrac{3}{5}\) as much as A, but 1 guan 800 wen more than C. Once the 1 guan 800 wen that B gets over C is added as a notional sum, C and B are equal at 3 parts each, and A alone gets 5 parts. So the share rates for the 3 people, A, B, and C, add up to 11 parts.}
\UnitHead{qimeng-X.8}{X.8}{下卷}{Lower Volume}
\UnitCont{《開方釋鎖》弟十五術夾注：「別得一百九長內減一百二十二平餘數。」\Gap 案：此其率者，以上文夾注和二百八箇、{\zhsmall 卽二百八平、二百八長也。}較六百一十六箇、{\zhsmall 卽六百一十六長內減六百一十六平也。}差七百一十五箇{\zhsmall 卽一千四百三十平內減七百一十五長也。}三數相并，得一千二十二平、一百九長之共數于上位，乃以分母一千一百四十四通多于一平，得一千一百四十四平，以減上位，餘一百九長內減一百二十二平。}{Interlinear note to method 15 in Extracting Roots, Opening the Lock: ``This also works out to what remains when 122 breadths are taken from 109 lengths.'' Note: Here is where those rates come from. Take the terms in the interlinear note above: 208 times the sum, {\zhsmall that is, 208 breadths and 208 lengths,} 616 times the difference, {\zhsmall that is, 616 lengths minus 616 breadths,} and 715 times the other difference. {\zhsmall That is, 1,430 breadths minus 715 lengths.} Add the 3 numbers together, giving a total of 1,022 breadths and 109 lengths in the upper place. Then multiply the excess of 1 breadth by the denominator, 1,144, to get 1,144 breadths. Subtract this from the number in the upper place, leaving 109 lengths minus 122 breadths.}
\Unit{qimeng-X.9}{X.9}{《開方釋鎖》弟十六術夾注：「別得八長內減八平，餘八較。」\Gap 案：此與弟十五術同，以上文夾注長七十二箇、平二十四箇、和四十八箇、{\zhsmall 卽四十八平、四十八長也。}較六十四箇{\zhsmall 卽六十四長內減六十四平也。}四數相并，得八平、一百八十四長之共數于上位，乃以分母九十六通不及二長，得一百九十二長，以上位減之，餘八長內減八平，亦卽謂之八較。}{Interlinear note to method 16 in Extracting Roots, Opening the Lock: ``This also works out to 8 lengths less 8 breadths, leaving 8 differences.'' Note: This is the same as in method 15. From the interlinear note above, take 72 lengths, 24 breadths, 48 times the sum, {\zhsmall that is, 48 breadths and 48 lengths,} and 64 times the difference. {\zhsmall That is, 64 lengths minus 64 breadths.} Add the 4 numbers together to get a total of 8 breadths and 184 lengths in the upper place. Then multiply the shortfall of 2 lengths by the denominator, 96, to get 192 lengths. Subtract the number in the upper place from that, leaving 8 lengths less 8 breadths. That is also what is meant by 8 differences.}
\UnitEnd{qimeng-X.10}{X.10}{惟揚後學羅士琳茗香氏斠詮}{Collated and explained by Luo Shilin of Weiyang, styled Mingxiang, a student of a later generation.}
\Chapter{29}{羅士琳跋}{Luo Shilin's Afterword (1839)}{Luo Shilin’s Afterword (1839)}{Luo Shilin's Afterword (1839)}
\Unit{qimeng-L.1}{L.1}{是書與《四元玉鑑》同爲元大德時朱松庭先生所譔，二書久佚，《玉鑑》之名猶見於梅文穆公《赤水遺珍》中，是《玉鑑》尙有流傳之本，而是書竟絕無知者。向爲《玉鑑》補艸時，知是書與《玉鑑》相表裏，深以未見爲憾。近聞朝鮮以是書爲筭科試士，因郵凂都中士訪獲是書，爲朝鮮重刊本，卷首有朝鮮通政大夫、守全南道觀察使、兼兵馬水師節度使、巡察使、全州府尹金始振序，又元大德惟揚學筭趙城元鎮原序，各一首。}{This book, like the Jade Mirror of the Four Unknowns, was written by Master Zhu Songting during the Dade era of the Yuan. Both books were lost for a long time. The name of the Jade Mirror still appears in Mei Juecheng's Treasure Lost at the Red Waters, so a copy of the Jade Mirror must still have been in circulation. But no one at all knew of this book. When I was supplying the workings for the Jade Mirror, I knew that the two books went hand in hand, and I very much regretted not having seen this one. I recently heard that Joseon used it to examine candidates in mathematics. So I wrote to a scholar in the capital and asked him to look for it, and obtained a Joseon reprint. It opens with two prefaces: one by Kim Sijin of Joseon, Grand Master for Thorough Governance, serving as Governor of Jeonnam Province and concurrently as Commander of the Army and Navy, Circuit Inspector, and Prefect of Jeonju; and the original preface by Zhao Cheng, styled Yuanzhen, student of mathematics from Weiyang, in the Dade era of the Yuan.}
\Unit{qimeng-L.2}{L.2}{竊惟唐時選舉有明筭科，自《周髀》以迄王孝通之《緝古》，號爲十經，分限年歲，趙序「淳風之解十經」，卽此謂耳。厥後科目雖廢，去古未遠，文獻可徵，故言筭要當以宋元時秦、李、朱三家爲大備。秦氏箸《數學九章》，而古正負開方術顯；李氏箸《測圜海鏡》、《益古演段》二書，而古立天元一術傳；朱氏集秦、李之大成，而兼而有之，又推廣以至四元，于是實事求是，無隱不見，無微不彰矣。}{As I understand it, the Tang system for recruiting officials included an examination in mathematics. The books from the Zhou Gnomon through Wang Xiaotong's Continuation of Ancient Methods were known as the Ten Classics, with prescribed periods of study reckoned in years. This is just what Zhao's preface means by ``Li Chunfeng explained the Ten Classics.'' The examination was later abolished, but the old learning was not yet far removed, and there were still sources to turn to. So for the fullest account of mathematics, we should look to the three masters of the Song and Yuan: Qin Jiushao, Li Ye, and Zhu Shijie. Qin wrote Nine Sections, and the old method of extracting roots with positive and negative terms came to light. Li wrote the two books Sea Mirror of Circle Measurements and Old Mathematics in Expanded Sections, and the old method of setting up one celestial element was handed down. Zhu brought Qin's and Li's achievements together, mastered both, and extended their methods to four unknowns. From then on one could seek truth from facts: nothing hidden remained unseen, and no subtlety was left unexplained.}
\Unit{qimeng-L.3}{L.3}{案秦書自序淳祐七年，是歲丁未，爲元定宗二年。李氏二書，《海鏡》在《演段》之先，自序戊申，當爲元定宗三年。計秦、李兩家書先後厪差一年，秦、李同時，不待言矣。是書成于大德己亥，上距淳祐丁未五十三年，朱與秦之逮見不逮見未可知。攷硯堅序《演段》在至元壬午，先己亥才十七年，莫若序《玉鑑》謂朱氏「周游湖海二十餘年」，似朱與李猶得相及。}{Note: Qin's own preface is dated to the 7th year of Chunyou. That was the dingwei year, the 2nd year of Dingzong of the Yuan. Of Li's two books, the Sea Mirror came before Expanded Sections. His preface to it is dated wushen, which would be the 3rd year of Dingzong of the Yuan. Qin's and Li's books are barely a year apart, so it goes without saying that the men were contemporaries. This book was completed in the jihai year of Dade, 53 years counting from the dingwei year of Chunyou. Whether Zhu was in time to meet Qin we cannot know. But Yan Jian's preface to Expanded Sections is dated to the renwu year of Zhiyuan, only 17 years before jihai, and Mo Ruo says in his preface to the Jade Mirror that Zhu ``traveled far and wide among the lakes and seas for more than 20 years.'' It looks as though Zhu may still have been in time to meet Li.}
\Unit{qimeng-L.4}{L.4}{又案楊輝，字謙光，錢塘人，箸筭法六卷，阮相國文選樓亦有鈔本：一曰《田畮比類椉除捷法》上，二曰《田畮比類椉除捷法》下，三曰《筭法通變本末》，四曰《椉除通變筭寶》，五曰《法筭取用本末》，六曰《續古摘奇筭法》。其書淺陋不足觀，金序謂「舍易趨囏」，斯言韙矣。楊自序德祐乙亥，爲宋瀛國公元年，亦卽元至元十二年，在《海鏡》後、《演段》前，計先是書二十四年，楊與李當爲同時，朱與楊或亦可逮見。綜覈諸家，先後相距未踰六十年，以時攷之，彼時筭名最箸如李受益、郭邢臺諸公，亦適値其間，所以秝法大明。又如楊序所偁中山劉先生及史仲榮，《玉鑑》祖序所偁平陽蔣周等，雖其書不傳，其人莫攷，而其一時人才之盛，聰明精銳，已可槪見，宜乎筭之超越今古也。}{Another note: Yang Hui, styled Qianguang, was from Qiantang. He wrote six volumes on methods of calculation, of which there is also a manuscript copy in Grand Secretary Ruan's Wenxuan Library. Volume 1 is Quick Multiplication and Division for Fields by Type, Part one; volume 2 is Quick Multiplication and Division for Fields by Type, Part two; volume 3 is Methods of Calculation and Their Adaptations from Start to Finish; volume 4 is Treasury of Multiplication, Division, and Their Adaptations; volume 5 is Choosing and Applying Rules of Calculation from Start to Finish; and volume 6 is Continuing the Ancients: Selected Curiosities in Calculation. The book is shallow and crude and not worth reading. Kim's preface says that he ``passed over the easy way and went for the hard one,'' and that is right. Yang's own preface is dated to the yihai year of Deyou, the first year of the Song Duke of Ying and also the 12th year of the Yuan era of Zhiyuan. That puts it after the Sea Mirror and before Expanded Sections, 24 years before this book. Yang and Li must have been contemporaries, and Zhu may likewise have been in time to meet Yang. Set the dates of these masters side by side, and the span from first to last is no more than 60 years. Going by the dates, the men most renowned for mathematics then, such as Li Qian and Guo Shoujing, also happen to fall within that span. That is why calendrical calculation flourished. Take, too, Master Liu Yi of Zhongshan and Shi Zhongrong, whom Yang mentions in his preface, and Jiang Zhou of Pingyang and the others whom Zu Yi names in his preface to the Jade Mirror. Their books have not been handed down, and the men themselves cannot be traced. Even so, we can get a sense of how abundant the talent of that age was, and how keen and penetrating those minds were. No wonder its mathematics surpassed anything before or since.}
\Unit{qimeng-L.5}{L.5}{降及明季，以空談爲便，筭學寖失，書亦湮亡，致顧箬溪輩妄刪天元細艸，遂成絕學。今十經惟《綴術》失傳，餘與秦、李諸書次弟復出，皆收入《四庫全書》，而《玉鑑》亦經吾鄉阮相國續獲鈔錄，斯學因得復昌。是書在元時爲趙氏所刊，趙爲惟揚人，乃惟揚轉不可復得，不知何時流入彼中，足見遠人嚮學，知重是書，重爲刊梓。厯五百餘歲而得以復歸故土，豈非朱氏與吾鄉有緣，抑斯文未墜，冥冥中有嘿爲呵護者邪？}{By the late Ming, people found it easier to indulge in empty talk. The study of mathematics gradually fell away and its books disappeared too. It got to the point that Gu Yingxiang and men like him recklessly cut out the detailed workings with the celestial element, and the art died out. Today, of the Ten Classics only the Method of Interpolation is still missing. The others have resurfaced one by one along with the books of Qin and Li, and were all included in the Complete Library of the Four Treasuries. Our own Grand Secretary Ruan subsequently obtained the Jade Mirror as well and had it copied, so this learning has been able to flourish again. This book was printed by Zhao in the Yuan. Zhao was from Weiyang, yet eventually the book could no longer be found in Weiyang itself. We do not know when it made its way to Joseon, but it goes to show how people far away were drawn to learning, knew the worth of this book, and cut blocks to print it again. After more than 500 years it has been able to return home. Is it not that Zhu has a special tie to our part of the country? Or has this tradition been kept from falling away because someone, unseen, has been quietly watching over it?}
\Unit{qimeng-L.6}{L.6}{是書匪特與《玉鑑》堪爲表裏，且可與宋已前諸古筭書互相參覈，以斠今法之異同，似淺實深。昔梅徵君謂歸除歌括始于前明吳信民《九章比類》，是書九歸除法，惟「一歸如一進」、「五歸添一倍」、「九歸隨身下」三句與今文小異，餘悉相同。證以楊氏《椉除通變筭寶》卷中所載九歸新括，{\zhsmall 案楊書九歸新括下云：「以古句入注，兩存之。」其大字古句在上，云：「歸數求成十，歸餘自上加，半而爲五計，定位退無差。」其每句下小字雙行注云：「九歸見一下一，見四五作五，遇九成十。」其「八歸見一下二，見四作五，遇八成十」、其「七歸見一下三，見三五作五，遇七成十」諸語。}雖文句不同，而信非始于吳信民也可知。徵君又謂古算用籌，一至五皆從列，六至九皆橫一于上以當五。是書《明從橫訣》「一從十橫，百立千僵」凡十二句，與《孫子筭經》、《夏侯陽筭經》約略并同，證以《乾鑿度》「臥算爲年，立算爲日」，要皆詳明筭位，固不厪爲用籌言之也。}{Not only does this book go hand in hand with the Jade Mirror, but it can also be checked against the old mathematics books from the Song and earlier, to see where the methods we use now agree with the old ones and where they differ. It looks simple, but it goes deep. Mei Wending once held that the rhymes of the returns and division began with Wu Jing's Nine Chapters by Category in the former Ming. In this book's rules for the nine returns and division, only three lines differ slightly from the wording we use today: ``one returns as one, move up,'' ``five returns, add as much again,'' and ``nine returns, down beside the body.'' All the rest are the same. Compare the new rhymes for the nine returns in Yang's Treasury of Multiplication, Division, and Their Adaptations. {\zhsmall Note: Under New Rhymes for the Nine Returns, Yang's book says, ``Put the old lines into the notes so that both versions are kept.'' The old lines in large type above read, ``For the number you return by, aim to make ten; add the remainder of the return from above; reckon half as five; fix the place and move back without error.'' The notes in two lines of small print under each line have phrases like ``nine returns: see one, put one below; see four and a half, make five; meet nine, make ten,'' ``eight returns: see one, put two below; see four, make five; meet eight, make ten,'' and ``seven returns: see one, put three below; see three and a half, make five; meet seven, make ten.''} Though the wording is different, it is clear that the rhymes certainly did not begin with Wu Jing. Mei also says that ancient calculators used rods, with one to five all laid out upright, and with six to nine all having one rod laid crosswise on top to count as five. This book's Rhyme for Upright and Lying Rods says, ``Units stand upright, tens lie down; hundreds stand, thousands lie.'' Its 12 lines agree in outline with both Master Sun's Mathematical Classic and Xiahou Yang's Mathematical Classic. Compare Probing the Measures of Heaven: ``Lying numerals are for years, standing numerals for days.'' The main point in all of them is to make the places in a calculation clear. They are certainly not talking only about the use of rods.}
\Unit{qimeng-L.7}{L.7}{若夫古人行文有與今法不同者，如今之所謂弦和較，卽句較和，亦卽股較較，古則單言和較者，乃句股和較之省文，已詳釋于《玉鑑細艸》之校演後記矣。又如明程大位《筭法統宗·衰分章》載有四六差分、二八差分諸術，雖本楊書所引《指南筭法》，遞取幾分之幾爲率，固亦古法之遺。然是書《差分均配》弟七、弟八兩問亦有四六、二八諸差分，皆以下一字折差，與弟十問二八折、三七折同例，證以秦氏《數學九章》卷五《賦役》下弟二問均科緜稅，「下二等比中等六四折差，科率求之」，而用四折者亦合。又東原戴氏初從《永樂大典》中得劉徽所注之《九章》，因正負術有「正無人負之，負無人正之」，注謂「無人爲無對也」，句未分曉，誤以人字爲傳寫之譌，悉改作入字。是書《明正負術》下小字雙行案引《九章》注，謂「人作入非」，是妄改不始于戴氏，在元時已然。鄭注《周禮》有重差、夕桀，錢曉徵詹事疑夕桀爲互椉之譌，見《養新錄》，不知重差、夕桀二名已雜出秦書卷四《測望章》，此古名之厪見者。}{As for places where the old writers put things differently from the way we do now, take what we call the hypotenuse--sum difference. It is the same as the base--difference sum and the altitude--difference difference. But when the old writers said just ``sum and difference,'' that was short for ``sum and difference of the base and altitude.'' I have already explained this fully in the postscript on collating and working out the Detailed Workings of the Jade Mirror. Take another example: the methods for sharing by four and six and by two and eight in the Sharing by Grades chapter of the Ming writer Cheng Dawei's Comprehensive Methods of Calculation. They come from the Guide to Calculation quoted in Yang's book and take a certain fraction at each step as the rate. They too are certainly a survival of an old method. But problems 7 and 8 of Sharing by Grades and Allotting in Proportion in this book also have sharing by four and six and by two and eight. In each case they use the second digit to scale the shares, just like the scaling by two and eight and by three and seven in problem 10. Compare problem 2, on apportioning a silk-floss tax evenly, in the second part of Taxes and Labor Service in volume 5 of Qin's Nine Sections: ``Scale the lower two grades against the middle grade by six and four, and find the rates of assessment.'' There too the calculation agrees if you use \(\tfrac{4}{10}\). Again, when Dai Zhen first recovered the Nine Chapters with Liu Hui's commentary from the Yongle Encyclopedia, he came across these words in the method for positive and negative: ``When a positive has nobody across from it, make it negative; when a negative has nobody across from it, make it positive.'' The commentary says, ``Having nobody across from it means it has no counterpart.'' The wording was not clear to Dai, and he mistakenly took \mbox{人,} ``person,'' for a copyist's slip and changed it throughout to \mbox{入,} ``enter.'' The note in two lines of small print under The Rule for Positive and Negative Numbers in this book quotes the commentary on the Nine Chapters and says, ``Writing 入 for 人 is wrong.'' So the unwarranted change did not begin with Dai Zhen. It was already being made in the Yuan. Zheng's commentary on the Rites of Zhou has the terms double differences and xijie. Qian Daxin, Supervisor of the Heir Apparent's Household, suspected that xijie 夕桀 was a copyist's error for cross-multiplication \mbox{互椉,} as we see in his Notes on Cultivating the New. What he did not know was that double differences and xijie both already turn up in various places in the Surveying chapter in volume 4 of Qin's book. These are old names one rarely sees.}
\Unit{qimeng-L.8}{L.8}{是書求一、穿韜、雙據互換等名，洎貴賤反率、假令率，亦皆近今罕傳。案假令率本劉徽所注之《九章·盈不足章》，其貴賤反率，亦《九章·粟米章》謂爲其率、反其率是已。求一與秦書所載不同，楊輝《筭法通變》有求一代椉除，又有求一除等術是已。穿韜者，代椉代除也，楊書各設三百題，謂之穿除，證以《夏侯陽筭經》，亦有身外添幾減幾，并同此法，蓋今之飛歸，實穿韜之一種。互換之名，并見楊書《續古摘奇》及秦書卷六《錢穀章》，或名互換，或名互易，其中有所謂雁翅椉，與是書盈不足術維椉大略相似，維椉之名，《九章》、秦書互見。大氐諸率皆濫觴于宋元以前，然則古法之班班可攷，尙賴是書復顯而爲之佐證焉。}{The names used in this book, such as making it one, threading and sheathing, and exchange on two grounds, as well as dear and cheap, and the rate turned round, and trial rates, are all likewise rarely heard today. Note: Trial rates come from the chapter Too Much and Not Enough of the Nine Chapters with Liu Hui's commentary. Dear and cheap, and the rate turned round, is likewise what the Millet and Hulled Grain chapter of the Nine Chapters calls taking a rate as it stands and turning it round. Making it one differs from what is given in Qin's book. Yang Hui's Methods of Calculation and Their Adaptations has making it one in place of multiplication and division, and also division by making it one. Those are the methods meant here. Threading and sheathing means using substitutes for multiplication and for division. Yang's book gives 300 problems for each and calls it threading division. Compare Xiahou Yang's Mathematical Classic, which also has rules for adding or taking away so much outside the body. These are all the same method. What we now call flying returns is in fact a kind of threading and sheathing. The name mutual exchange occurs both in Yang's Continuing the Ancients: Selected Curiosities and in Cash and Grain in volume 6 of Qin's book. It is called sometimes mutual exchange and sometimes interchange. They have what is called goose-wing multiplication, which is broadly like the cross-multiplication in this book's method of excess and shortfall. The name cross-multiplication 維椉 occurs in both the Nine Chapters and Qin's book. Broadly speaking, all these rates have their source before the Song and Yuan. It is thanks to this book coming to light again to corroborate them that the old methods can still be checked point by point.}
\Unit{qimeng-L.9}{L.9}{特朝鮮依元大德時趙氏原槧本重雕，其《田畮形段》弟十四問梭田形圖騎版心，割去上方魚尾，與《玉鑑》首列四元自椉演段及五和五較三圖同病。蓋宋元時凡書之有圖者，多爲蝴蝶裝，如今之冊頁，作兩翼相合對形，故雖占中縫，于圖無礙，非若今時書線裝反折，致一圖而分陰陽面各半。然是書之所重不在圖，姑仍其舊。惟朝鮮本之版扇，視近刻《玉鑑細艸》本較廣，今但尠爲縮狹影刊，庶朱氏二書通爲一律。至款式，一依朝鮮原刻，其當時俗寫字，如那作𨙻、臺作䑓、假或作𪝒，又厘、畒之類，不可枚舉，亦不校改，俾存原本之眞，愼之至也。}{One thing about the Joseon edition, for which the blocks were cut anew from Zhao's original edition of the Dade era of the Yuan: the diagram of the shuttle field in problem 14 of Fields, Their Shapes and Pieces straddles the center strip of the block, and the upper fishtail has been cut away. The same fault affects the three diagrams at the start of the Jade Mirror, for the expansions of the four unknowns multiplied by themselves and for the five sums and five differences. In the Song and Yuan, most books with diagrams were butterfly-bound. As in an album today, the two wings faced each other and made a whole. A diagram could therefore cross the middle fold without being broken up. It was not like the thread-bound books of today, folded the other way, with half of a single diagram ending up on the front and half on the back of a leaf. But what matters in this book is not the diagrams, so for now I have left them as they were. The Joseon edition does have wider blocks than the recent printing of Detailed Workings of the Jade Mirror. I have made the facsimile just slightly narrower, in the hope of bringing Zhu's two books into the same format. As for the layout, I have followed the original Joseon blocks in every detail. There is no end to the common written forms of that time: 𨙻 for \mbox{那,} 䑓 for \mbox{臺,} sometimes 𪝒 for \mbox{假,} and forms such as 厘 and \mbox{畒.} I have left those unchanged too, taking the greatest care to preserve the original as it was.}
\Unit{qimeng-L.10}{L.10}{至于是書𬏉田之𬏉，并見《玉鑑》，或疑字書所無。案劉徽所注之《九章》本亦作𬏉，李籍《音義》謂：「當作宛，字之誤也。」蓋取《爾雅》「宛中，宛邱」注「中央隆高」之義。今刻從李所改，《楊輝筭法》作畹。攷《說文》畹下注「田三十畮也」，與中央隆高義迥別。《夏侯陽筭經》丸田注：「形如覆半彈丸。」術曰：「徑椉周，四而一。」與此合。丸、𬏉音近，畹、𬏉形近，似𬏉雖不見于字書，殆如明邢雲路《古今律秝攷》羃積之羃別作\Stacked{罒}{廾}，同爲筭書習用字。且《鶡冠子·天權篇》「躹蜚垂輙」之躹字、輙字，亦字書所無，無可疑義。又是書遆減、遆因之遆字凡數見，遆在《集韻》十二齊下，注「田黎切，姓也」，訓與術文不協，據術義當爲遞。《集韻》遞或作递，想因递、遆字形相似而譌，抑遞、遆亦筭書省筆假借字，無有确據，未敢以臆見率改，致後之學者滋惑。}{As for the character 𬏉 in this book's domed field, it also occurs in the Jade Mirror. Some have questioned it because the dictionaries do not have it. Note: The text of the Nine Chapters with Liu Hui's commentary also writes \mbox{𬏉.} In his Pronunciations and Meanings, Li Ji says, ``It should be written \mbox{宛.} The character is a mistake.'' He was presumably taking it in the sense of ``raised high in the center,'' the gloss in the Erya on ``wan in the middle, a wan hill.'' The current printing of the Nine Chapters follows Li's change, whereas Yang Hui's Methods of Calculation writes \mbox{畹.} Look up 畹 in the Shuowen and it says ``30 mu of land,'' which is quite different from being raised high in the center. The note on the ball field in Xiahou Yang's Mathematical Classic says, ``It is shaped like half a pellet laid flat side down.'' The method says, ``Multiply the diameter by the circumference and divide by four.'' That agrees with this book. 丸 and 𬏉 are close in sound, and 畹 and 𬏉 are close in shape. Though 𬏉 is not found in the dictionaries, it is probably like the character 羃 in the word for area, written ⿱罒廾 in the Ming scholar Xing Yunlu's Study of Pitch Standards and Calendars, Past and Present. Both are forms regularly used in books on mathematics. And the characters 躹 and 輙 in ``躹蜚垂輙'' in Heaven's Authority in Master Pheasant Cap are missing from the dictionaries too, without giving any cause for doubt. This book also has several instances of 遆 in subtracting in succession and multiplying by one digit in succession. The Jiyun has 遆 under rhyme 12, \mbox{齊,} with the gloss ``pronounced with the initial of 田 and the final and tone of \mbox{黎;} a surname.'' That meaning does not fit the wording of the methods. From what the methods do, it should be \mbox{遞.} The Jiyun gives 递 as a variant of \mbox{遞.} I suspect that 递 was mistaken for 遆 because they look so much alike. Or perhaps 遞 and 遆 are shorthand and borrowed forms used in mathematical books. Without firm evidence, I have not dared make a hasty change on my own say-so and leave later students all the more confused.}
\Unit{qimeng-L.11}{L.11}{金序謂「更以楊輝望海島一章添入卷尾」，案《楊輝筭法》卷末所載海島題解，蓋本諸劉徽《海島筭經》，彼中未見劉書，不知所本，遂以爲出自楊輝。其前題「今有望海島，立二表各五丈」下小字雙行注云「丈當作步」，此亦彼中所校。據楊書及劉徽本經，并云「高三丈」，蓋彼中鈔本誤三爲五，因不合數，轉疑不誤之丈字爲誤耳。又楊書及劉徽本經，并于術曰「爲法除之」下有「所得加表高」五字，今朝鮮重刊本無此句，而于案內云「必須更加表高方准」，此又彼中鈔本奪落之故。其後題則楊本《九章》以表望山術而變通諸數也。外此凡字誤、數誤，洎夫圖與式諸誤，悉各鑯出，別記于後。閒有術義隱晦，莫揭其恉，亦各𤕟詮，并坿後次。}{Kim says in his preface, ``I added Yang Hui's chapter Surveying a Sea Island by Sight at the end of the last volume.'' Note: The solution to the sea-island problem at the end of Yang Hui's Methods of Calculation was evidently based on Liu Hui's Sea Island. They had not seen Liu's book in Joseon and did not know what Yang had drawn on, so they took it to be his own. Under the words of the first problem, ``Suppose there is a sea island you want to survey. Set up 2 sighting posts, each 5 zhang high,'' a note in two lines of small print says, ``Zhang should be bu.'' This too is a correction made over there. But both Yang's book and Liu Hui's original classic say ``3 zhang high.'' The manuscript copy over there had apparently mistaken three for five, and when the numbers did not work out, they came to suspect that the character for zhang was wrong, when it was right all along. In both Yang's book and Liu Hui's original classic, the method also has the five characters that say ``add the height of the post to the result'' after ``use it as the divisor and divide.'' The Joseon reprint lacks that line, but its note says, ``you still have to add the post's height to get it right.'' Here again, something had dropped out of their manuscript copy. For the second problem Yang took the method of sighting a mountain with posts from the Nine Chapters and adapted the various numbers. Apart from these, I have singled out every error in the characters, the numbers, the diagrams, and the expressions, and recorded them separately at the back. Wherever a method is so obscure that its point does not come through, I have explained it as well and appended those explanations afterward.}
\Unit{qimeng-L.12}{L.12}{祖序《玉鑑》，謂朱氏「復游廣陵，踵門而學者雲集」。夫旣曰雲集，當不止一二人，曾幾何時，而學者姓氏莫知誰何，一無可攷。茲吾鄉從事朱氏學者又復雲集，愳後之無可攷亦如今，用是臚列：其究心游蓺，同治四元，則有江都沈與九{\zhsmall 齡}、田季華{\zhsmall 普實}，天長岑紹周{\zhsmall 建功}曁其從子秋舲{\zhsmall 淦}，全茮金禺谷{\zhsmall 望欣}。天長乃唐割江都、六合、高郵地所置，初爲千秋縣，尋改今名，本吾郡屬邑；全茮則在隋卽屬江都郡，當朱氏游廣陵，其時二邑尙同隸揚州路，故岑與金均得偁吾郡人。其督工校讐，則有儀徵陳樸生{\zhsmall 輅}、畢蘊齋{\zhsmall 光琦}，而此書之得以復歸吾郡者，爲甘泉汪孟慈{\zhsmall 喜孫}倡其始，皆有功于朱氏者焉。}{In his preface to the Jade Mirror, Zu Yi says of Zhu, ``He traveled to Guangling again, and students gathered like clouds at his door.'' If they gathered like clouds, there must have been more than one or two. Yet before long no one knew their names or who they were, and not a single one can be traced. Now the people of our region who study Zhu's work are once again gathering like clouds. I am afraid that they will be as impossible to trace in the future as the earlier students are now, so I set down their names here. Those who have devoted themselves to the practice of the art and studied the four unknowns together are Shen Yujiu {\zhsmall Ling} and Tian Jihua {\zhsmall Pushi} of Jiangdu, Cen Shaozhou {\zhsmall Jiangong} and his nephew Qiuling {\zhsmall Gan} of Tianchang, and Jin Yugu {\zhsmall Wangxin} of Quanjiao. Tianchang was established in the Tang from territory taken from Jiangdu, Luhe, and Gaoyou. It was first called Qianqiu County and soon took its present name. It was originally a county under our prefecture. Quanjiao already belonged to Jiangdu Commandery in the Sui. When Zhu traveled to Guangling, the two counties still both belonged to Yangzhou Circuit, so Cen and Jin can both be called men of our prefecture. Chen Pusheng {\zhsmall Lu} and Bi Yunzhai {\zhsmall Guangqi} of Yizheng supervised the workmen and collated the text. It was Wang Mengci {\zhsmall Xisun} of Ganquan who first took the initiative that brought this book back to our prefecture. All of them have done a service to Zhu.}
\Unit{qimeng-L.13}{L.13}{校斁，因書此于簡末，以見是書之可寶，兼知源流云。道光己亥七月旣朢，惟揚後學羅士琳茗香識。}{With the collation finished, I have written this at the end of the book to show why it is worth treasuring and to make known where it came from and how it was handed down. Written on the day after the full moon of the 7th month in the jihai year of Daoguang by Luo Shilin of Weiyang, styled Mingxiang, a student of a later generation.}

\clearpage\pagestyle{guide}
\clearpage\Drop{glossary}{0}{Chinese--English Glossary}
\Banner{EDITORIAL APPENDIX \quad / \quad 1}{Chinese--English Glossary}
\noindent The terms of the text with the English used for them here. The numbers on the right lead to passages where the term stands. The references name a published English work that explains it; where none is given, the explanation rests on the text itself.\par
\GlossHead{The book and its problems}
\TermRow{1}{門}{\Pinyin{FEFF006D00E9006E}{m{\'e}n}}{gate}{A class of problems. The book has twenty.}{\Go{u-qimeng-R.3}{R.3}, \Go{u-qimeng-R.6}{R.6}, \Go{u-qimeng-Z.2}{Z.2}, \Go{u-qimeng-C.1}{C.1} \dots}{Defined in \Go{u-qimeng-C.1}{C.1}}
\TermRow{2}{啓蒙}{\Pinyin{FEFF007101D0}{q{\v{\i}}} \Pinyin{FEFF006D00E9006E0067}{m{\'e}ng}}{introduction}{Literally taking off the covers from those who are still in the dark: teaching beginners.}{\Go{u-qimeng-Z.2}{Z.2}, \Go{u-qimeng-K.1}{K.1}, \Go{u-qimeng-C.5}{C.5}, \Go{u-qimeng-E.19}{E.19} \dots}{}
\TermRow{3}{總括}{\Pinyin{FEFF007A01D2006E0067}{z{\v o}ng} \Pinyin{FEFF006B007500F2}{ku{\`o}}}{the Essentials}{The tables and rules in front of the first gate.}{\Go{u-qimeng-E.19}{E.19}}{}
\TermRow{4}{今有\GlossSep 今欲\GlossSep 今要}{\Pinyin{FEFF006A012B006E}{j{\={\i}}n} \Pinyin{FEFF007901D20075}{y{\v o}u}, \Pinyin{FEFF006A012B006E}{j{\={\i}}n} \Pinyin{FEFF007900F9}{y{\`u}}, \Pinyin{FEFF006A012B006E}{j{\={\i}}n} \Pinyin{FEFF007900E0006F}{y{\`a}o}}{suppose there is; suppose you want to}{Opens a problem.}{\Go{u-qimeng-R.3}{R.3}, \Go{u-qimeng-011.6}{11.6}, \Go{u-qimeng-014.5}{14.5} \dots}{Cullen 44}
\TermRow{5}{只云}{\Pinyin{FEFF007A006801D0}{zh{\v{\i}}} \Pinyin{FEFF007900FA006E}{y{\'u}n}}{all you are told is}{Brings the conditions of a problem. \mbox{云數,} \mbox{只云數:} the number you are told.}{\Go{u-qimeng-004.4}{4.4}, \Go{u-qimeng-007.4}{7.4}, \Go{u-qimeng-007.5}{7.5}, \Go{u-qimeng-008.1}{8.1} \dots}{}
\TermRow{6}{答曰}{\Pinyin{FEFF006400E1}{d{\'a}} \Pinyin{FEFF007900750113}{yu{\=e}}}{answer}{}{\Go{u-qimeng-001.1}{1.1}, \Go{u-qimeng-001.2}{1.2}, \Go{u-qimeng-001.3}{1.3}, \Go{u-qimeng-001.4}{1.4} \dots}{Cullen 33}
\TermRow{7}{術曰\GlossSep 又術曰}{\Pinyin{FEFF0073006800F9}{sh{\`u}} \Pinyin{FEFF007900750113}{yu{\=e}}, \Pinyin{FEFF007900F20075}{y{\`o}u} \Pinyin{FEFF0073006800F9}{sh{\`u}} \Pinyin{FEFF007900750113}{yu{\=e}}}{method; another method}{The rule in words.}{\Go{u-qimeng-R.3}{R.3}, \Go{u-qimeng-001.8}{1.8}, \Go{u-qimeng-007.3}{7.3}, \Go{u-qimeng-008.2}{8.2} \dots}{Cullen 33}
\TermRow{8}{草曰}{\Pinyin{FEFF006301CE006F}{c{\v a}o} \Pinyin{FEFF007900750113}{yu{\=e}}}{working}{The calculation in full, in 13.10. 細草 are detailed workings.}{\Go{u-qimeng-013.10}{13.10}}{}
\TermRow{9}{合問\GlossSep 合前問}{\Pinyin{FEFF006800E9}{h{\'e}} \Pinyin{FEFF007700E8006E}{w{\`e}n}, \Pinyin{FEFF006800E9}{h{\'e}} \Pinyin{FEFF0071006900E1006E}{qi{\'a}n} \Pinyin{FEFF007700E8006E}{w{\`e}n}}{this agrees with the question; this agrees with the question above}{Closes a method.}{\Go{u-qimeng-001.8}{1.8}, \Go{u-qimeng-002.4}{2.4}, \Go{u-qimeng-002.11}{2.11}, \Go{u-qimeng-003.7}{3.7} \dots}{}
\TermRow{10}{依圖布筭}{\Pinyin{FEFF0079012B}{y{\={\i}}} \Pinyin{FEFF007400FA}{t{\'u}} \Pinyin{FEFF006200F9}{b{\`u}} \Pinyin{FEFF0073007500E0006E}{su{\`a}n}}{lay out the rods as in the diagram}{圖 is a counting board as well as a drawing.}{\Go{u-qimeng-012.8}{12.8}, \Go{u-qimeng-012.9}{12.9}, \Go{u-qimeng-016.2}{16.2}, \Go{u-qimeng-016.3}{16.3} \dots}{}
\GlossHead{Quick reckoning}
\TermRow{11}{因}{\Pinyin{FEFF0079012B006E}{y{\={\i}}n}}{multiply by one digit}{}{\Go{u-qimeng-R.2}{R.2}, \Go{u-qimeng-C.2}{C.2}, \Go{u-qimeng-001.0}{1.0}, \Go{u-qimeng-001.8}{1.8} \dots}{Defined in \Go{u-qimeng-001.0}{1.0}}
\TermRow{12}{乘}{\Pinyin{FEFF0063006800E9006E0067}{ch{\'e}ng}}{multiply}{By a number of several digits.}{\Go{u-qimeng-R.3}{R.3}, \Go{u-qimeng-C.2}{C.2}, \Go{u-qimeng-E.7}{E.7}, \Go{u-qimeng-E.17}{E.17} \dots}{Cullen 26}
\TermRow{13}{縱橫}{\Pinyin{FEFF007A00F2006E0067}{z{\`o}ng} \Pinyin{FEFF006800E9006E0067}{h{\'e}ng}}{upright and lying}{Units, hundreds and ten thousands are laid with upright rods, tens and thousands with lying ones.}{\Go{u-qimeng-C.2}{C.2}, \Go{u-qimeng-E.4}{E.4}, \Go{u-qimeng-001.0}{1.0}, \Go{u-qimeng-020.8}{20.8}}{Defined in \Go{u-qimeng-E.4}{E.4}; Mikami 27}
\TermRow{14}{釋九數}{\Pinyin{FEFF0073006800EC}{sh{\`{\i}}} \Pinyin{FEFF006A006901D4}{ji{\v u}} \Pinyin{FEFF0073006800F9}{sh{\`u}}}{the table of nines}{The multiplication table, up to nine times nine.}{\Go{u-qimeng-E.1}{E.1}, \Go{u-qimeng-005.0}{5.0}}{Defined in \Go{u-qimeng-E.1}{E.1}}
\TermRow{15}{呼如\GlossSep 言十}{\Pinyin{FEFF0068016B}{h{\=u}} \Pinyin{FEFF007200FA}{r{\'u}}, \Pinyin{FEFF007900E1006E}{y{\'a}n} \Pinyin{FEFF0073006800ED}{sh{\'{\i}}}}{when the rhyme says ``makes''; when it says ``ten''}{\mbox{一一如一:} one one makes one, a product of one digit. \mbox{二五一十:} two fives ten, a product of two.}{\Go{u-qimeng-E.4}{E.4}, \Go{u-qimeng-001.0}{1.0}, \Go{u-qimeng-002.0}{2.0}, \Go{u-qimeng-003.0}{3.0} \dots}{Defined in \Go{u-qimeng-001.0}{1.0}}
\TermRow{16}{身\GlossSep 本位}{\Pinyin{FEFF007300680113006E}{sh{\=e}n}, \Pinyin{FEFF0062011B006E}{b{\v e}n} \Pinyin{FEFF007700E80069}{w{\`e}i}}{the body; its own place}{The number that is being multiplied or divided, as it stands on the board.}{\Go{u-qimeng-C.2}{C.2}, \Go{u-qimeng-E.2}{E.2}, \Go{u-qimeng-001.0}{1.0}, \Go{u-qimeng-004.0}{4.0} \dots}{Defined in \Go{u-qimeng-001.0}{1.0}}
\TermRow{17}{身外加}{\Pinyin{FEFF007300680113006E}{sh{\=e}n} \Pinyin{FEFF007700E00069}{w{\`a}i} \Pinyin{FEFF006A00690101}{ji{\=a}}}{adding outside the body}{Multiplying by a number that begins with 1: the number stays, and what the other digits give is added behind it.}{\Go{u-qimeng-C.2}{C.2}, \Go{u-qimeng-E.7}{E.7}, \Go{u-qimeng-002.11}{2.11}, \Go{u-qimeng-003.4}{3.4} \dots}{Defined in \Go{u-qimeng-002.0}{2.0}}
\TermRow{18}{留頭乘}{\Pinyin{FEFF006C006900FA}{li{\'u}} \Pinyin{FEFF007400F30075}{t{\'o}u} \Pinyin{FEFF0063006800E9006E0067}{ch{\'e}ng}}{multiplying with the head held back}{The second digit of the multiplier comes first and the head, its first digit, last.}{\Go{u-qimeng-C.2}{C.2}, \Go{u-qimeng-003.0}{3.0}}{Defined in \Go{u-qimeng-003.0}{3.0}}
\TermRow{19}{隔位\GlossSep 破身}{\Pinyin{FEFF006700E9}{g{\'e}} \Pinyin{FEFF007700E80069}{w{\`e}i}, \Pinyin{FEFF007000F2}{p{\`o}} \Pinyin{FEFF007300680113006E}{sh{\=e}n}}{a place farther on; break up the body}{}{\Go{u-qimeng-003.0}{3.0}}{Defined in \Go{u-qimeng-003.0}{3.0}}
\TermRow{20}{身外減}{\Pinyin{FEFF007300680113006E}{sh{\=e}n} \Pinyin{FEFF007700E00069}{w{\`a}i} \Pinyin{FEFF006A006901CE006E}{ji{\v a}n}}{taking away outside the body}{Dividing by a number that begins with 1, the reverse of adding outside the body.}{\Go{u-qimeng-C.2}{C.2}, \Go{u-qimeng-E.7}{E.7}, \Go{u-qimeng-004.11}{4.11}, \Go{u-qimeng-008.3}{8.3}}{Defined in \Go{u-qimeng-004.0}{4.0}}
\TermRow{21}{求一}{\Pinyin{FEFF0071006900FA}{qi{\'u}} \Pinyin{FEFF0079012B}{y{\={\i}}}}{making it one}{An older way to divide: both numbers are doubled or halved until the divisor begins with 1.}{\Go{u-qimeng-004.0}{4.0}, \Go{u-qimeng-004.11}{4.11}, \Go{u-qimeng-005.0}{5.0}, \Go{u-qimeng-L.8}{L.8}}{Defined in \Go{u-qimeng-004.0}{4.0}, \Go{u-qimeng-004.11}{4.11}}
\TermRow{22}{九歸}{\Pinyin{FEFF006A006901D4}{ji{\v u}} \Pinyin{FEFF00670075012B}{gu{\={\i}}}}{the nine returns}{Dividing by a single digit with the division rhymes.}{\Go{u-qimeng-C.2}{C.2}, \Go{u-qimeng-E.2}{E.2}, \Go{u-qimeng-M.3}{M.3}, \Go{u-qimeng-M.4}{M.4} \dots}{Defined in \Go{u-qimeng-E.2}{E.2}; Mikami 89}
\TermRow{23}{歸除}{\Pinyin{FEFF00670075012B}{gu{\={\i}}} \Pinyin{FEFF0063006800FA}{ch{\'u}}}{return and take away}{Dividing by a number of several digits: the first digit by the rhymes, and what the others give is taken away.}{\Go{u-qimeng-C.2}{C.2}, \Go{u-qimeng-E.2}{E.2}, \Go{u-qimeng-M.3}{M.3}, \Go{u-qimeng-M.4}{M.4} \dots}{Defined in \Go{u-qimeng-005.0}{5.0}}
\TermRow{24}{逢\GlossSep 進}{\Pinyin{FEFF006600E9006E0067}{f{\'e}ng}, \Pinyin{FEFF006A00EC006E}{j{\`{\i}}n}}{meet; move up}{\mbox{逢三進成十:} when you meet three, move up and make ten.}{\Go{u-qimeng-R.3}{R.3}, \Go{u-qimeng-E.2}{E.2}, \Go{u-qimeng-005.0}{5.0}, \Go{u-qimeng-Y.1}{Y.1} \dots}{Defined in \Go{u-qimeng-E.2}{E.2}}
\TermRow{25}{添作\GlossSep 添一倍\GlossSep 下加\GlossSep 隨身下}{\Pinyin{FEFF007400690101006E}{ti{\=a}n} \Pinyin{FEFF007A007500F2}{zu{\`o}}, \Pinyin{FEFF007400690101006E}{ti{\=a}n} \Pinyin{FEFF007900ED}{y{\'{\i}}} \Pinyin{FEFF006200E80069}{b{\`e}i}, \Pinyin{FEFF0078006900E0}{xi{\`a}} \Pinyin{FEFF006A00690101}{ji{\=a}}, \Pinyin{FEFF0073007500ED}{su{\'{\i}}} \Pinyin{FEFF007300680113006E}{sh{\=e}n} \Pinyin{FEFF0078006900E0}{xi{\`a}}}{fill it up to; add as much again; add below; goes down beside the body}{What the rhymes tell to do on the board. \mbox{二一添作五:} 1 in the place of the tens, divided by 2, is filled up to 5.}{\Go{u-qimeng-E.2}{E.2}, \Go{u-qimeng-L.6}{L.6}}{Defined in \Go{u-qimeng-E.2}{E.2}}
\TermRow{26}{商除}{\Pinyin{FEFF007300680101006E0067}{sh{\=a}ng} \Pinyin{FEFF0063006800FA}{ch{\'u}}}{division by trial}{The old way: every digit of the quotient is estimated.}{\Go{u-qimeng-E.2}{E.2}, \Go{u-qimeng-020.1}{20.1}, \Go{u-qimeng-020.2}{20.2}}{Defined in \Go{u-qimeng-E.2}{E.2}}
\TermRow{27}{斤下留法\GlossSep 留數}{\Pinyin{FEFF006A012B006E}{j{\={\i}}n} \Pinyin{FEFF0078006900E0}{xi{\`a}} \Pinyin{FEFF006C006900FA}{li{\'u}} \Pinyin{FEFF006601CE}{f{\v a}}, \Pinyin{FEFF006C006900FA}{li{\'u}} \Pinyin{FEFF0073006800F9}{sh{\`u}}}{how to keep what is below the jin; the kept number}{The liang are kept as decimals of the jin of 16 liang: 12 liang are 0.75 jin.}{\Go{u-qimeng-E.3}{E.3}, \Go{u-qimeng-003.9}{3.9}, \Go{u-qimeng-003.10}{3.10} \dots}{Defined in \Go{u-qimeng-E.3}{E.3}}
\TermRow{28}{還源}{\Pinyin{FEFF0068007500E1006E}{hu{\'a}n} \Pinyin{FEFF0079007500E1006E}{yu{\'a}n}}{going back to the source}{Undoing a calculation. Gate 4 undoes gate 2, gate 5 undoes gates 1 and 3, and the second half of gate 17 the first.}{\Go{u-qimeng-R.3}{R.3}, \Go{u-qimeng-C.4}{C.4}, \Go{u-qimeng-003.20}{3.20}, \Go{u-qimeng-011.5}{11.5} \dots}{Defined in \Go{u-qimeng-011.5}{11.5}}
\GlossHead{Calculating with rods}
\TermRow{29}{筭}{\Pinyin{FEFF0073007500E0006E}{su{\`a}n}}{counting rod; calculation}{The book writes 筭 and, in its title, 算 in the same sense.}{\Go{u-qimeng-R.1}{R.1}, \Go{u-qimeng-R.3}{R.3}, \Go{u-qimeng-R.4}{R.4}, \Go{u-qimeng-R.5}{R.5} \dots}{Mikami 27}
\TermRow{30}{列\GlossSep 置}{\Pinyin{FEFF006C006900E8}{li{\`e}}, \Pinyin{FEFF007A006800EC}{zh{\`{\i}}}}{lay out; set out}{Put a number down in rods.}{\Go{u-qimeng-R.3}{R.3}, \Go{u-qimeng-R.4}{R.4}, \Go{u-qimeng-Z.2}{Z.2}, \Go{u-qimeng-E.18}{E.18} \dots}{Cullen 39}
\TermRow{31}{副置}{\Pinyin{FEFF006600F9}{f{\`u}} \Pinyin{FEFF007A006800EC}{zh{\`{\i}}}}{set out twice, side by side}{}{\Go{u-qimeng-008.5}{8.5}, \Go{u-qimeng-008.11}{8.11}, \Go{u-qimeng-009.15}{9.15}, \Go{u-qimeng-012.4}{12.4} \dots}{Cullen 50}
\TermRow{32}{副併}{\Pinyin{FEFF006600F9}{f{\`u}} \Pinyin{FEFF006200EC006E0067}{b{\`{\i}}ng}}{add up on the side}{\mbox{未併者:} those not yet added.}{\Go{u-qimeng-013.8}{13.8}, \Go{u-qimeng-016.1}{16.1}, \Go{u-qimeng-016.5}{16.5}}{Cullen 50}
\TermRow{33}{上位\GlossSep 下位}{\Pinyin{FEFF0073006800E0006E0067}{sh{\`a}ng} \Pinyin{FEFF007700E80069}{w{\`e}i}, \Pinyin{FEFF0078006900E0}{xi{\`a}} \Pinyin{FEFF007700E80069}{w{\`e}i}}{the upper place; the lower place}{}{\Go{u-qimeng-006.7}{6.7}, \Go{u-qimeng-006.8}{6.8}, \Go{u-qimeng-008.5}{8.5}, \Go{u-qimeng-009.15}{9.15} \dots}{}
\TermRow{34}{寄位}{\Pinyin{FEFF006A00EC}{j{\`{\i}}} \Pinyin{FEFF007700E80069}{w{\`e}i}}{leave it in its place}{A number that waits.}{\Go{u-qimeng-009.11}{9.11}, \Go{u-qimeng-009.12}{9.12}, \Go{u-qimeng-014.3}{14.3}, \Go{u-qimeng-014.5}{14.5} \dots}{}
\TermRow{35}{實}{\Pinyin{FEFF0073006800ED}{sh{\'{\i}}}}{dividend}{Literally what is full. In an equation the constant term.}{\Go{u-qimeng-R.3}{R.3}, \Go{u-qimeng-K.1}{K.1}, \Go{u-qimeng-E.18}{E.18}, \Go{u-qimeng-004.11}{4.11} \dots}{Cullen 27; Wylie 183; Mikami 74}
\TermRow{36}{法}{\Pinyin{FEFF006601CE}{f{\v a}}}{divisor; method, standard}{}{\Go{u-qimeng-R.4}{R.4}, \Go{u-qimeng-Z.1}{Z.1}, \Go{u-qimeng-Z.2}{Z.2}, \Go{u-qimeng-K.1}{K.1} \dots}{Cullen 27; Wylie 183}
\TermRow{37}{如法而一\GlossSep 實如法而一}{\Pinyin{FEFF007200FA}{r{\'u}} \Pinyin{FEFF006601CE}{f{\v a}} \Pinyin{FEFF00E90072}{{\'e}r} \Pinyin{FEFF0079012B}{y{\={\i}}}, \Pinyin{FEFF0073006800ED}{sh{\'{\i}}} \Pinyin{FEFF007200FA}{r{\'u}} \Pinyin{FEFF006601CE}{f{\v a}} \Pinyin{FEFF00E90072}{{\'e}r} \Pinyin{FEFF0079012B}{y{\={\i}}}}{divide by the divisor; divide the dividend by the divisor}{One for each time the dividend holds the divisor.}{\Go{u-qimeng-005.9}{5.9}, \Go{u-qimeng-005.11}{5.11}, \Go{u-qimeng-005.12}{5.12}, \Go{u-qimeng-005.13}{5.13} \dots}{Cullen 27}
\TermRow{38}{上法下實}{\Pinyin{FEFF0073006800E0006E0067}{sh{\`a}ng} \Pinyin{FEFF006601CE}{f{\v a}} \Pinyin{FEFF0078006900E0}{xi{\`a}} \Pinyin{FEFF0073006800ED}{sh{\'{\i}}}}{the upper number is the divisor, the lower the dividend}{}{\Go{u-qimeng-019.1}{19.1}, \Go{u-qimeng-019.2}{19.2}, \Go{u-qimeng-019.3}{19.3}, \Go{u-qimeng-019.4}{19.4} \dots}{}
\TermRow{39}{除}{\Pinyin{FEFF0063006800FA}{ch{\'u}}}{divide; take away}{}{\Go{u-qimeng-R.3}{R.3}, \Go{u-qimeng-C.2}{C.2}, \Go{u-qimeng-E.2}{E.2}, \Go{u-qimeng-E.7}{E.7} \dots}{Cullen 26}
\TermRow{40}{不滿法}{\Pinyin{FEFF006200F9}{b{\`u}} \Pinyin{FEFF006D01CE006E}{m{\v a}n} \Pinyin{FEFF006601CE}{f{\v a}}}{what does not fill the divisor}{The remainder of a division.}{\Go{u-qimeng-005.14}{5.14}, \Go{u-qimeng-005.19}{5.19}, \Go{u-qimeng-006.7}{6.7}, \Go{u-qimeng-007.11}{7.11} \dots}{}
\TermRow{41}{不盡}{\Pinyin{FEFF006200FA}{b{\'u}} \Pinyin{FEFF006A00EC006E}{j{\`{\i}}n}}{what is left over}{}{\Go{u-qimeng-015.2}{15.2}, \Go{u-qimeng-015.3}{15.3}, \Go{u-qimeng-015.4}{15.4}, \Go{u-qimeng-015.5}{15.5} \dots}{Cullen 27}
\TermRow{42}{命之\GlossSep 命分}{\Pinyin{FEFF006D00EC006E0067}{m{\`{\i}}ng} \Pinyin{FEFF007A0068012B}{zh{\={\i}}}, \Pinyin{FEFF006D00EC006E0067}{m{\`{\i}}ng} \Pinyin{FEFF00660113006E}{f{\=e}n}}{name it; name the parts}{Give a remainder as a fraction of the divisor.}{\Go{u-qimeng-005.14}{5.14}, \Go{u-qimeng-005.19}{5.19}, \Go{u-qimeng-007.11}{7.11}, \Go{u-qimeng-020.4}{20.4} \dots}{Cullen 27}
\TermRow{43}{併}{\Pinyin{FEFF006200EC006E0067}{b{\`{\i}}ng}}{add together}{}{\Go{u-qimeng-E.17}{E.17}, \Go{u-qimeng-005.19}{5.19}, \Go{u-qimeng-007.6}{7.6}, \Go{u-qimeng-008.4}{8.4} \dots}{Cullen 25}
\TermRow{44}{減\GlossSep 內減\GlossSep 反減}{\Pinyin{FEFF006A006901CE006E}{ji{\v a}n}, \Pinyin{FEFF006E00E80069}{n{\`e}i} \Pinyin{FEFF006A006901CE006E}{ji{\v a}n}, \Pinyin{FEFF006601CE006E}{f{\v a}n} \Pinyin{FEFF006A006901CE006E}{ji{\v a}n}}{subtract; take away from it; take it in turn from}{}{\Go{u-qimeng-C.2}{C.2}, \Go{u-qimeng-007.5}{7.5}, \Go{u-qimeng-008.9}{8.9} \dots}{Cullen 26}
\TermRow{45}{自乘\GlossSep 自之}{\Pinyin{FEFF007A00EC}{z{\`{\i}}} \Pinyin{FEFF0063006800E9006E0067}{ch{\'e}ng}, \Pinyin{FEFF007A00EC}{z{\`{\i}}} \Pinyin{FEFF007A0068012B}{zh{\={\i}}}}{multiply by itself}{\mbox{再自乘:} twice multiplied by itself, the cube.}{\Go{u-qimeng-009.1}{9.1}, \Go{u-qimeng-009.7}{9.7}, \Go{u-qimeng-017.14}{17.14}, \Go{u-qimeng-019.9}{19.9} \dots}{Cullen 26}
\TermRow{46}{身外加六\GlossSep 身外減六}{\Pinyin{FEFF007300680113006E}{sh{\=e}n} \Pinyin{FEFF007700E00069}{w{\`a}i} \Pinyin{FEFF006A00690101}{ji{\=a}} \Pinyin{FEFF006C006900F9}{li{\`u}}, \Pinyin{FEFF007300680113006E}{sh{\=e}n} \Pinyin{FEFF007700E00069}{w{\`a}i} \Pinyin{FEFF006A006901CE006E}{ji{\v a}n} \Pinyin{FEFF006C006900F9}{li{\`u}}}{add six outside the body; take away six outside the body}{Multiply by 16, divide by 16: from jin to liang and back.}{\Go{u-qimeng-E.7}{E.7}, \Go{u-qimeng-003.4}{3.4} \dots}{Defined in \Go{u-qimeng-E.7}{E.7}}
\GlossHead{Fractions}
\TermRow{47}{之分}{\Pinyin{FEFF007A0068012B}{zh{\={\i}}} \Pinyin{FEFF00660113006E}{f{\=e}n}}{fractions}{After the words of a fraction, \mbox{三分之二,} of three parts two.}{\Go{u-qimeng-C.4}{C.4}, \Go{u-qimeng-012.9}{12.9}, \Go{u-qimeng-016.1}{16.1}, \Go{u-qimeng-M.8}{M.8} \dots}{Defined in \Go{u-qimeng-016.1}{16.1}}
\TermRow{48}{分母\GlossSep 分子}{\Pinyin{FEFF00660113006E}{f{\=e}n} \Pinyin{FEFF006D01D4}{m{\v u}}, \Pinyin{FEFF00660113006E}{f{\=e}n} \Pinyin{FEFF007A01D0}{z{\v{\i}}}}{denominator; numerator}{Literally the mother and the child of the parts.}{\Go{u-qimeng-008.13}{8.13}, \Go{u-qimeng-008.14}{8.14}, \Go{u-qimeng-016.1}{16.1}, \Go{u-qimeng-016.7}{16.7} \dots}{Cullen 27, 28}
\TermRow{49}{齊同}{\Pinyin{FEFF007100ED}{q{\'{\i}}} \Pinyin{FEFF007400F3006E0067}{t{\'o}ng}}{bringing into step and making the same}{The denominators are made the same, and every numerator keeps in step with its own.}{\Go{u-qimeng-C.4}{C.4}, \Go{u-qimeng-M.8}{M.8}, \Go{u-qimeng-M.9}{M.9}}{Defined in \Go{u-qimeng-016.1}{16.1}; Chemla 27, 28}
\TermRow{50}{互乘}{\Pinyin{FEFF006800F9}{h{\`u}} \Pinyin{FEFF0063006800E9006E0067}{ch{\'e}ng}}{cross-multiply}{}{\Go{u-qimeng-008.13}{8.13}, \Go{u-qimeng-008.14}{8.14}, \Go{u-qimeng-008.15}{8.15}, \Go{u-qimeng-012.8}{12.8} \dots}{Cullen 83}
\TermRow{51}{通分內子}{\Pinyin{FEFF0074014D006E0067}{t{\=o}ng} \Pinyin{FEFF00660113006E}{f{\=e}n} \Pinyin{FEFF006E00E0}{n{\`a}} \Pinyin{FEFF007A01D0}{z{\v{\i}}}}{convert into parts and add in the numerator}{Also for units: \mbox{通兩內子,} convert into liang and add the liang.}{\Go{u-qimeng-008.15}{8.15}, \Go{u-qimeng-009.16}{9.16}, \Go{u-qimeng-011.6}{11.6}, \Go{u-qimeng-013.8}{13.8} \dots}{Chemla 35}
\TermRow{52}{等數\GlossSep 約法}{\Pinyin{FEFF0064011B006E0067}{d{\v e}ng} \Pinyin{FEFF0073006800F9}{sh{\`u}}, \Pinyin{FEFF007900750113}{yu{\=e}} \Pinyin{FEFF006601CE}{f{\v a}}}{common measure; the divisor that reduces}{}{\Go{u-qimeng-013.9}{13.9}, \Go{u-qimeng-016.1}{16.1}, \Go{u-qimeng-018.1}{18.1}, \Go{u-qimeng-018.2}{18.2} \dots}{Defined in \Go{u-qimeng-016.1}{16.1}; Cullen 39}
\TermRow{53}{課分\GlossSep 平分\GlossSep 經分\GlossSep 重有分\GlossSep 乘分\GlossSep 約分}{\Pinyin{FEFF006B00E8}{k{\`e}} \Pinyin{FEFF00660113006E}{f{\=e}n}, \Pinyin{FEFF007000ED006E0067}{p{\'{\i}}ng} \Pinyin{FEFF00660113006E}{f{\=e}n}, \Pinyin{FEFF006A012B006E0067}{j{\={\i}}ng} \Pinyin{FEFF00660113006E}{f{\=e}n}, \Pinyin{FEFF0063006800F3006E0067}{ch{\'o}ng} \Pinyin{FEFF007901D20075}{y{\v o}u} \Pinyin{FEFF00660113006E}{f{\=e}n}, \Pinyin{FEFF0063006800E9006E0067}{ch{\'e}ng} \Pinyin{FEFF00660113006E}{f{\=e}n}, \Pinyin{FEFF007900750113}{yu{\=e}} \Pinyin{FEFF00660113006E}{f{\=e}n}}{comparing, leveling, sharing, doubled, multiplying, reducing fractions}{The rules of the first chapter of the \emph{Nine Chapters}.}{\Go{u-qimeng-016.1}{16.1}, \Go{u-qimeng-L.2}{L.2}}{Defined in \Go{u-qimeng-016.1}{16.1}; Mikami 11}
\TermRow{54}{平實}{\Pinyin{FEFF007000ED006E0067}{p{\'{\i}}ng} \Pinyin{FEFF0073006800ED}{sh{\'{\i}}}}{leveling dividend}{}{\Go{u-qimeng-016.1}{16.1}, \Go{u-qimeng-016.5}{16.5}}{}
\TermRow{55}{中半\GlossSep 少半\GlossSep 太半\GlossSep 弱半\GlossSep 强半}{\Pinyin{FEFF007A0068014D006E0067}{zh{\=o}ng} \Pinyin{FEFF006200E0006E}{b{\`a}n}, \Pinyin{FEFF0073006801CE006F}{sh{\v a}o} \Pinyin{FEFF006200E0006E}{b{\`a}n}, \Pinyin{FEFF007400E00069}{t{\`a}i} \Pinyin{FEFF006200E0006E}{b{\`a}n}, \Pinyin{FEFF0072007500F2}{ru{\`o}} \Pinyin{FEFF006200E0006E}{b{\`a}n}, \Pinyin{FEFF0071006900E1006E0067}{qi{\'a}ng} \Pinyin{FEFF006200E0006E}{b{\`a}n}}{half; the lesser half, \(\frac{1}{3}\); the greater half, \(\frac{2}{3}\); the weak half, \(\frac{1}{4}\); the strong half, \(\frac{3}{4}\)}{In 19.3 多半 and 少半 mean more by half and less by half.}{\Go{u-qimeng-E.15}{E.15}, \Go{u-qimeng-008.15}{8.15}, \Go{u-qimeng-014.9}{14.9}, \Go{u-qimeng-019.5}{19.5}, \Go{u-qimeng-020.16}{20.16} \dots}{Defined in \Go{u-qimeng-E.15}{E.15}}
\GlossHead{Money, trade and taxes}
\TermRow{56}{貫\GlossSep 文}{\Pinyin{FEFF0067007500E0006E}{gu{\`a}n}, \Pinyin{FEFF007700E9006E}{w{\'e}n}}{guan; wen}{A string of 1,000 coins; one coin.}{\Go{u-qimeng-R.2}{R.2}, \Go{u-qimeng-R.3}{R.3}, \Go{u-qimeng-Z.2}{Z.2}, \Go{u-qimeng-001.2}{1.2} \dots}{}
\TermRow{57}{銀\GlossSep 錢}{\Pinyin{FEFF007900ED006E}{y{\'{\i}}n}, \Pinyin{FEFF0071006900E1006E}{qi{\'a}n}}{silver; qian}{Silver is weighed: 1 liang has 10 qian of 10 fen. After a number of liang 錢 is this weight; elsewhere it is money.}{\Go{u-qimeng-E.7}{E.7}, \Go{u-qimeng-001.1}{1.1}, \Go{u-qimeng-001.4}{1.4}, \Go{u-qimeng-003.6}{3.6} \dots}{}
\TermRow{58}{鋌\GlossSep 課銀}{\Pinyin{FEFF006400EC006E0067}{d{\`{\i}}ng}, \Pinyin{FEFF006B00E8}{k{\`e}} \Pinyin{FEFF007900ED006E}{y{\'{\i}}n}}{ingot; tax silver}{An ingot has 50 liang.}{\Go{u-qimeng-001.4}{1.4}, \Go{u-qimeng-005.4}{5.4} \dots}{Defined in \Go{u-qimeng-001.4}{1.4}, \Go{u-qimeng-005.4}{5.4}}
\TermRow{59}{直\GlossSep 價錢}{\Pinyin{FEFF007A006800ED}{zh{\'{\i}}}, \Pinyin{FEFF006A006900E0}{ji{\`a}} \Pinyin{FEFF0071006900E1006E}{qi{\'a}n}}{is worth; price}{}{\Go{u-qimeng-001.1}{1.1}, \Go{u-qimeng-001.2}{1.2}, \Go{u-qimeng-003.6}{3.6}, \Go{u-qimeng-003.16}{3.16} \dots}{}
\TermRow{60}{糴}{\Pinyin{FEFF006400ED}{d{\'{\i}}}}{buy grain}{}{\Go{u-qimeng-004.1}{4.1}, \Go{u-qimeng-005.1}{5.1}, \Go{u-qimeng-005.9}{5.9}, \Go{u-qimeng-005.25}{5.25} \dots}{}
\TermRow{61}{異乘同除}{\Pinyin{FEFF007900EC}{y{\`{\i}}} \Pinyin{FEFF0063006800E9006E0067}{ch{\'e}ng} \Pinyin{FEFF007400F3006E0067}{t{\'o}ng} \Pinyin{FEFF0063006800FA}{ch{\'u}}}{multiply by the unlike, divide by the like}{The rule of three. In 6.3 the silk that you have is multiplied by the silver, the other kind, and divided by the silk of the first sentence, its own kind.}{\Go{u-qimeng-C.2}{C.2}, \Go{u-qimeng-012.8}{12.8}}{Defined in \Go{u-qimeng-006.3}{6.3}}
\TermRow{62}{只有}{\Pinyin{FEFF007A006801D0}{zh{\v{\i}}} \Pinyin{FEFF007901D20075}{y{\v o}u}}{now you have only}{The number for which the answer is asked.}{\Go{u-qimeng-006.1}{6.1}, \Go{u-qimeng-006.2}{6.2}, \Go{u-qimeng-006.3}{6.3}, \Go{u-qimeng-006.4}{6.4} \dots}{}
\TermRow{63}{倒\GlossSep 換\GlossSep 易\GlossSep 博\GlossSep 對\GlossSep 準\GlossSep 折}{\Pinyin{FEFF006401CE006F}{d{\v a}o}, \Pinyin{FEFF0068007500E0006E}{hu{\`a}n}, \Pinyin{FEFF007900EC}{y{\`{\i}}}, \Pinyin{FEFF006200F3}{b{\'o}}, \Pinyin{FEFF0064007500EC}{du{\`{\i}}}, \Pinyin{FEFF007A006801D4006E}{zh{\v u}n}, \Pinyin{FEFF007A006800E9}{zh{\'e}}}{change for; exchange; barter; match; count as; convert into}{Ways of saying that one thing goes for another.}{\Go{u-qimeng-R.3}{R.3}, \Go{u-qimeng-R.6}{R.6}, \Go{u-qimeng-Z.1}{Z.1}, \Go{u-qimeng-Z.2}{Z.2}, \Go{u-qimeng-C.3}{C.3} \dots}{}
\TermRow{64}{庫務}{\Pinyin{FEFF006B00F9}{k{\`u}} \Pinyin{FEFF007700F9}{w{\`u}}}{pawnshop and tax office}{In the north a shop that lent money on pledges was called \mbox{解庫,} says Wu Zeng (12th century). 務 is the tax office of 7.7.}{\Go{u-qimeng-R.6}{R.6}, \Go{u-qimeng-C.2}{C.2}, \Go{u-qimeng-X.1}{X.1}}{}
\TermRow{65}{解稅}{\Pinyin{FEFF006A006900E8}{ji{\`e}} \Pinyin{FEFF00730068007500EC}{shu{\`{\i}}}}{pledges and taxes}{The heading joins the two: problems 7.1 to 7.5 are about loans, 7.6 to 7.11 about taxes.}{\Go{u-qimeng-R.6}{R.6}, \Go{u-qimeng-C.2}{C.2}, \Go{u-qimeng-X.1}{X.1}}{}
\TermRow{66}{典}{\Pinyin{FEFF0064006901CE006E}{di{\v a}n}}{raise on a pledge}{}{\Go{u-qimeng-007.1}{7.1}, \Go{u-qimeng-007.2}{7.2}, \Go{u-qimeng-L.7}{L.7}}{}
\TermRow{67}{本錢\GlossSep 元錢}{\Pinyin{FEFF0062011B006E}{b{\v e}n} \Pinyin{FEFF0071006900E1006E}{qi{\'a}n}, \Pinyin{FEFF0079007500E1006E}{yu{\'a}n} \Pinyin{FEFF0071006900E1006E}{qi{\'a}n}}{principal; the money put in}{}{\Go{u-qimeng-007.1}{7.1}, \Go{u-qimeng-007.2}{7.2}, \Go{u-qimeng-013.1}{13.1} \dots}{Cullen 58}
\TermRow{68}{利\GlossSep 月利\GlossSep 息錢}{\Pinyin{FEFF006C00EC}{l{\`{\i}}}, \Pinyin{FEFF0079007500E8}{yu{\`e}} \Pinyin{FEFF006C00EC}{l{\`{\i}}}, \Pinyin{FEFF0078012B}{x{\={\i}}} \Pinyin{FEFF0071006900E1006E}{qi{\'a}n}}{interest; monthly interest; profit}{}{\Go{u-qimeng-007.1}{7.1}, \Go{u-qimeng-007.2}{7.2}, \Go{u-qimeng-013.1}{13.1} \dots}{Cullen 58}
\TermRow{69}{稅務\GlossSep 稅}{\Pinyin{FEFF00730068007500EC}{shu{\`{\i}}} \Pinyin{FEFF007700F9}{w{\`u}}, \Pinyin{FEFF00730068007500EC}{shu{\`{\i}}}}{tax office; tax}{}{\Go{u-qimeng-R.6}{R.6}, \Go{u-qimeng-C.2}{C.2}, \Go{u-qimeng-007.7}{7.7} \dots}{Cullen 46}
\TermRow{70}{舶司}{\Pinyin{FEFF006200F3}{b{\'o}} \Pinyin{FEFF0073012B}{s{\={\i}}}}{the shipping office}{It took a share of the goods that came by sea, an eighth in 7.8 and 3 parts of 40 in 7.9. In full \mbox{市舶司.}}{\Go{u-qimeng-R.6}{R.6}, \Go{u-qimeng-007.8}{7.8}, \Go{u-qimeng-007.9}{7.9}, \Go{u-qimeng-007.10}{7.10}}{Defined in \Go{u-qimeng-007.8}{7.8}, \Go{u-qimeng-007.9}{7.9}, \Go{u-qimeng-007.10}{7.10}}
\TermRow{71}{客\GlossSep 貼與}{\Pinyin{FEFF006B00E8}{k{\`e}}, \Pinyin{FEFF007400690113}{ti{\=e}} \Pinyin{FEFF007901D4}{y{\v u}}}{merchant; pay back in addition}{The office keeps a round amount and gives money for what is too much.}{\Go{u-qimeng-007.7}{7.7}, \Go{u-qimeng-007.8}{7.8}, \Go{u-qimeng-007.9}{7.9} \dots}{Defined in \Go{u-qimeng-007.8}{7.8}}
\TermRow{72}{納\GlossSep 支}{\Pinyin{FEFF006E00E0}{n{\`a}}, \Pinyin{FEFF007A0068012B}{zh{\={\i}}}}{pay in; pay out}{}{\Go{u-qimeng-002.4}{2.4}, \Go{u-qimeng-002.8}{2.8}, \Go{u-qimeng-002.10}{2.10}, \Go{u-qimeng-004.4}{4.4} \dots}{}
\TermRow{73}{耗}{\Pinyin{FEFF006800E0006F}{h{\`a}o}}{allowance for loss}{Taken with the tax grain for what is spoiled in storage. \mbox{正粮:} the tax grain itself.}{\Go{u-qimeng-Z.1}{Z.1}, \Go{u-qimeng-007.6}{7.6}}{Defined in \Go{u-qimeng-007.6}{7.6}; Cullen 52}
\TermRow{74}{引}{\Pinyin{FEFF007901D0006E}{y{\v{\i}}n}}{yin}{A certificate for salt or tea and the load that it allows: 405 jin of salt in 5.19, 400 in 11.4.}{\Go{u-qimeng-R.3}{R.3}, \Go{u-qimeng-003.17}{3.17}, \Go{u-qimeng-003.20}{3.20}, \Go{u-qimeng-004.3}{4.3} \dots}{}
\TermRow{75}{鹽丁\GlossSep 夫匠\GlossSep 馬軍\GlossSep 步軍\GlossSep 水軍}{\Pinyin{FEFF007900E1006E}{y{\'a}n} \Pinyin{FEFF0064012B006E0067}{d{\={\i}}ng}, \Pinyin{FEFF0066016B}{f{\=u}} \Pinyin{FEFF006A006900E0006E0067}{ji{\`a}ng}, \Pinyin{FEFF006D01CE}{m{\v a}} \Pinyin{FEFF006A016B006E}{j{\=u}n}, \Pinyin{FEFF006200F9}{b{\`u}} \Pinyin{FEFF006A016B006E}{j{\=u}n}, \Pinyin{FEFF00730068007501D0}{shu{\v{\i}}} \Pinyin{FEFF006A016B006E}{j{\=u}n}}{salt worker; laborers and craftsmen; horsemen; foot soldiers; sailors}{}{\Go{u-qimeng-K.2}{K.2}, \Go{u-qimeng-002.10}{2.10}, \Go{u-qimeng-008.14}{8.14}, \Go{u-qimeng-008.15}{8.15}, \Go{u-qimeng-011.4}{11.4}}{}
\TermRow{76}{脚錢}{\Pinyin{FEFF006A006901CE006F}{ji{\v a}o} \Pinyin{FEFF0071006900E1006E}{qi{\'a}n}}{carriage}{Money for transport.}{\Go{u-qimeng-008.7}{8.7}, \Go{u-qimeng-011.5}{11.5}}{}
\TermRow{77}{折變}{\Pinyin{FEFF007A006800E9}{zh{\'e}} \Pinyin{FEFF0062006900E0006E}{bi{\`a}n}}{conversion}{Taking something else of the same worth in place of what is due: so the \emph{History of Song} explains the word.}{\Go{u-qimeng-R.6}{R.6}, \Go{u-qimeng-C.2}{C.2}, \Go{u-qimeng-M.5}{M.5}, \Go{u-qimeng-M.6}{M.6} \dots}{}
\TermRow{78}{互差}{\Pinyin{FEFF006800F9}{h{\`u}} \Pinyin{FEFF006300680101}{ch{\=a}}}{at unlike rates}{}{\Go{u-qimeng-R.6}{R.6}, \Go{u-qimeng-C.2}{C.2}, \Go{u-qimeng-M.5}{M.5}, \Go{u-qimeng-M.6}{M.6} \dots}{}
\TermRow{79}{足色金\GlossSep 八分金}{\Pinyin{FEFF007A00FA}{z{\'u}} \Pinyin{FEFF007300E8}{s{\`e}} \Pinyin{FEFF006A012B006E}{j{\={\i}}n}, \Pinyin{FEFF00620101}{b{\=a}} \Pinyin{FEFF00660113006E}{f{\=e}n} \Pinyin{FEFF006A012B006E}{j{\={\i}}n}}{gold of full color; gold of eight parts}{Color, \mbox{色,} is fineness: pure gold and gold with 8 parts in 10.}{\Go{u-qimeng-008.9}{8.9}, \Go{u-qimeng-008.10}{8.10}}{Defined in \Go{u-qimeng-008.9}{8.9}}
\TermRow{80}{雙據互換}{\Pinyin{FEFF0073006800750101006E0067}{shu{\=a}ng} \Pinyin{FEFF006A00F9}{j{\`u}} \Pinyin{FEFF006800F9}{h{\`u}} \Pinyin{FEFF0068007500E0006E}{hu{\`a}n}}{exchange on two grounds}{The rule of three with two conditions at once, workers and days.}{\Go{u-qimeng-C.3}{C.3}, \Go{u-qimeng-011.5}{11.5}, \Go{u-qimeng-L.8}{L.8}}{Defined in \Go{u-qimeng-011.5}{11.5}}
\TermRow{81}{貴賤反率}{\Pinyin{FEFF0067007500EC}{gu{\`{\i}}} \Pinyin{FEFF006A006900E0006E}{ji{\`a}n} \Pinyin{FEFF006601CE006E}{f{\v a}n} \Pinyin{FEFF006C01DC}{l{\leavevmode\rlap{\raise.62ex\hbox{\kern.04em\`{}}}\"u}}}{dear and cheap, and the rate turned round}{Two prices that differ by 1 and use up the money exactly. The rate is turned round when a coin buys several pieces.}{\Go{u-qimeng-C.3}{C.3}, \Go{u-qimeng-L.8}{L.8}}{Defined in \Go{u-qimeng-015.1}{15.1}}
\TermRow{82}{貴率\GlossSep 賤率}{\Pinyin{FEFF0067007500EC}{gu{\`{\i}}} \Pinyin{FEFF006C01DC}{l{\leavevmode\rlap{\raise.62ex\hbox{\kern.04em\`{}}}\"u}}, \Pinyin{FEFF006A006900E0006E}{ji{\`a}n} \Pinyin{FEFF006C01DC}{l{\leavevmode\rlap{\raise.62ex\hbox{\kern.04em\`{}}}\"u}}}{the dear rate; the cheap rate}{}{\Go{u-qimeng-015.1}{15.1}, \Go{u-qimeng-015.2}{15.2}}{Defined in \Go{u-qimeng-015.1}{15.1}}
\GlossHead{Sharing}
\TermRow{83}{甲\GlossSep 乙\GlossSep 丙\GlossSep 丁}{\Pinyin{FEFF006A006901CE}{ji{\v a}}, \Pinyin{FEFF007901D0}{y{\v{\i}}}, \Pinyin{FEFF006201D0006E0067}{b{\v{\i}}ng}, \Pinyin{FEFF0064012B006E0067}{d{\={\i}}ng}}{A, B, C, D}{The names of persons and things in the problems: the first of the ten stems. \mbox{戊,} \mbox{己,} \mbox{庚,} \mbox{辛,} and 壬 are E, F, G, H, and J.}{\Go{u-qimeng-K.1}{K.1}, \Go{u-qimeng-K.3}{K.3}, \Go{u-qimeng-013.1}{13.1}, \Go{u-qimeng-013.2}{13.2} \dots}{}
\TermRow{84}{差分}{\Pinyin{FEFF006300680101}{ch{\=a}} \Pinyin{FEFF00660113006E}{f{\=e}n}}{sharing by grades}{In the \emph{Nine Chapters} \mbox{衰分.}}{\Go{u-qimeng-C.3}{C.3}, \Go{u-qimeng-013.6}{13.6}, \Go{u-qimeng-013.7}{13.7}, \Go{u-qimeng-013.8}{13.8} \dots}{Cullen 45}
\TermRow{85}{求差分和}{\Pinyin{FEFF0071006900FA}{qi{\'u}} \Pinyin{FEFF006300680101}{ch{\=a}} \Pinyin{FEFF00660113006E}{f{\=e}n} \Pinyin{FEFF006800E9}{h{\'e}}}{find the difference, divide the sum}{What are the parts, when their sum and a difference are known?}{\Go{u-qimeng-C.3}{C.3}, \Go{u-qimeng-M.19}{M.19}}{Defined in \Go{u-qimeng-012.1}{12.1}}
\TermRow{86}{均配}{\Pinyin{FEFF006A016B006E}{j{\=u}n} \Pinyin{FEFF007000E80069}{p{\`e}i}}{allot in proportion}{}{\Go{u-qimeng-C.3}{C.3}, \Go{u-qimeng-X.7}{X.7}, \Go{u-qimeng-L.7}{L.7}}{}
\TermRow{87}{分率\GlossSep 分數}{\Pinyin{FEFF00660113006E}{f{\=e}n} \Pinyin{FEFF006C01DC}{l{\leavevmode\rlap{\raise.62ex\hbox{\kern.04em\`{}}}\"u}}, \Pinyin{FEFF00660113006E}{f{\=e}n} \Pinyin{FEFF0073006800F9}{sh{\`u}}}{the rates of the shares}{}{\Go{u-qimeng-008.10}{8.10}, \Go{u-qimeng-013.3}{13.3}, \Go{u-qimeng-013.4}{13.4}, \Go{u-qimeng-013.6}{13.6} \dots}{}
\TermRow{88}{折半差分\GlossSep 四六差分\GlossSep 二八差分}{\Pinyin{FEFF007A006800E9}{zh{\'e}} \Pinyin{FEFF006200E0006E}{b{\`a}n} \Pinyin{FEFF006300680101}{ch{\=a}} \Pinyin{FEFF00660113006E}{f{\=e}n}, \Pinyin{FEFF007300EC}{s{\`{\i}}} \Pinyin{FEFF006C006900F9}{li{\`u}} \Pinyin{FEFF006300680101}{ch{\=a}} \Pinyin{FEFF00660113006E}{f{\=e}n}, \Pinyin{FEFF00E80072}{{\`e}r} \Pinyin{FEFF00620101}{b{\=a}} \Pinyin{FEFF006300680101}{ch{\=a}} \Pinyin{FEFF00660113006E}{f{\=e}n}}{sharing by halves; by four and six; by two and eight}{Every share is a half, \(\frac{6}{10}\) or \(\frac{8}{10}\) of the one before. In 13.10 also \mbox{九一,} \(\frac{9}{10}\), and \mbox{三七,} \(\frac{7}{10}\).}{\Go{u-qimeng-013.6}{13.6}, \Go{u-qimeng-013.7}{13.7}, \Go{u-qimeng-013.8}{13.8} \dots}{Defined in \Go{u-qimeng-013.6}{13.6}, \Go{u-qimeng-013.7}{13.7}, \Go{u-qimeng-013.8}{13.8}}
\TermRow{89}{抛差}{\Pinyin{FEFF00700101006F}{p{\=a}o} \Pinyin{FEFF006300680101}{ch{\=a}}}{the differences thrown out}{13.9: they are taken off, and the rest is shared equally.}{\Go{u-qimeng-013.9}{13.9}}{Defined in \Go{u-qimeng-013.9}{13.9}}
\TermRow{90}{差實}{\Pinyin{FEFF006300680101}{ch{\=a}} \Pinyin{FEFF0073006800ED}{sh{\'{\i}}}}{the dividend of the difference}{}{\Go{u-qimeng-012.7}{12.7}, \Go{u-qimeng-012.9}{12.9}}{Defined in \Go{u-qimeng-012.9}{12.9}}
\TermRow{91}{衰相去}{\Pinyin{FEFF00630075012B}{cu{\={\i}}} \Pinyin{FEFF007800690101006E0067}{xi{\=a}ng} \Pinyin{FEFF007100F9}{q{\`u}}}{the step from grade to grade}{}{\Go{u-qimeng-012.9}{12.9}}{Defined in \Go{u-qimeng-012.9}{12.9}}
\GlossHead{Fields}
\TermRow{92}{形段}{\Pinyin{FEFF007800ED006E0067}{x{\'{\i}}ng} \Pinyin{FEFF0064007500E0006E}{du{\`a}n}}{shapes and pieces}{}{\Go{u-qimeng-R.3}{R.3}, \Go{u-qimeng-C.3}{C.3}, \Go{u-qimeng-M.7}{M.7}, \Go{u-qimeng-X.6}{X.6} \dots}{}
\TermRow{93}{畒法}{\Pinyin{FEFF006D01D4}{m{\v u}} \Pinyin{FEFF006601CE}{f{\v a}}}{mu divisor}{240 square bu make 1 mu.}{\Go{u-qimeng-E.11}{E.11}, \Go{u-qimeng-009.1}{9.1}, \Go{u-qimeng-009.2}{9.2}, \Go{u-qimeng-009.3}{9.3} \dots}{Defined in \Go{u-qimeng-E.11}{E.11}; Cullen 28}
\TermRow{94}{方田\GlossSep 直田}{\Pinyin{FEFF00660101006E0067}{f{\=a}ng} \Pinyin{FEFF0074006900E1006E}{ti{\'a}n}, \Pinyin{FEFF007A006800ED}{zh{\'{\i}}} \Pinyin{FEFF0074006900E1006E}{ti{\'a}n}}{square field; rectangular field}{}{\Go{u-qimeng-009.1}{9.1}, \Go{u-qimeng-009.2}{9.2}, \Go{u-qimeng-009.12}{9.12}, \Go{u-qimeng-019.8}{19.8} \dots}{Mikami 10}
\TermRow{95}{勾股田}{\Pinyin{FEFF0067014D0075}{g{\=o}u} \Pinyin{FEFF006701D4}{g{\v u}} \Pinyin{FEFF0074006900E1006E}{ti{\'a}n}}{base-and-altitude field}{A right triangle.}{\Go{u-qimeng-009.3}{9.3}}{Mikami 21}
\TermRow{96}{梯田\GlossSep 停闊\GlossSep 停濶}{\Pinyin{FEFF0074012B}{t{\={\i}}} \Pinyin{FEFF0074006900E1006E}{ti{\'a}n}, \Pinyin{FEFF007400ED006E0067}{t{\'{\i}}ng} \Pinyin{FEFF006B007500F2}{ku{\`o}}}{ladder field; the level width}{A trapezoid; the mean of its two widths.}{\Go{u-qimeng-009.4}{9.4}, \Go{u-qimeng-014.3}{14.3} \dots}{Defined in \Go{u-qimeng-009.4}{9.4}, \Go{u-qimeng-014.3}{14.3}}
\TermRow{97}{圭田}{\Pinyin{FEFF00670075012B}{gu{\={\i}}} \Pinyin{FEFF0074006900E1006E}{ti{\'a}n}}{jade-tablet field}{A triangle with two equal sides.}{\Go{u-qimeng-009.5}{9.5}}{Mikami 10}
\TermRow{98}{圓田}{\Pinyin{FEFF0079007500E1006E}{yu{\'a}n} \Pinyin{FEFF0074006900E1006E}{ti{\'a}n}}{round field}{}{\Go{u-qimeng-009.6}{9.6}, \Go{u-qimeng-009.7}{9.7}, \Go{u-qimeng-009.8}{9.8}, \Go{u-qimeng-009.9}{9.9} \dots}{Mikami 10}
\TermRow{99}{𬏉田\GlossSep 窊田}{\Pinyin{FEFF007701CE006E}{w{\v a}n} \Pinyin{FEFF0074006900E1006E}{ti{\'a}n}, \Pinyin{FEFF00770101}{w{\=a}} \Pinyin{FEFF0074006900E1006E}{ti{\'a}n}}{domed field; hollow field}{Both are reckoned like a round field. The \emph{Nine Chapters} write \mbox{宛田.} Luo Shilin discusses the character in his afterword.}{\Go{u-qimeng-R.3}{R.3}, \Go{u-qimeng-009.9}{9.9} \dots}{Defined in \Go{u-qimeng-009.9}{9.9}; Mikami 11}
\TermRow{100}{弧田\GlossSep 矢闊\GlossSep 弦長}{\Pinyin{FEFF006800FA}{h{\'u}} \Pinyin{FEFF0074006900E1006E}{ti{\'a}n}, \Pinyin{FEFF0073006801D0}{sh{\v{\i}}} \Pinyin{FEFF006B007500F2}{ku{\`o}}, \Pinyin{FEFF0078006900E1006E}{xi{\'a}n} \Pinyin{FEFF0063006800E1006E0067}{ch{\'a}ng}}{bow field; the arrow; the string}{A segment of a circle, its height, its chord.}{\Go{u-qimeng-009.10}{9.10}}{Mikami 11}
\TermRow{101}{錢田}{\Pinyin{FEFF0071006900E1006E}{qi{\'a}n} \Pinyin{FEFF0074006900E1006E}{ti{\'a}n}}{coin field}{A circle with a square hole.}{\Go{u-qimeng-009.11}{9.11}}{}
\TermRow{102}{三斜田\GlossSep 大斜\GlossSep 中斜\GlossSep 小斜\GlossSep 中股長}{\Pinyin{FEFF00730101006E}{s{\=a}n} \Pinyin{FEFF0078006900E9}{xi{\'e}} \Pinyin{FEFF0074006900E1006E}{ti{\'a}n}, \Pinyin{FEFF006400E0}{d{\`a}} \Pinyin{FEFF0078006900E9}{xi{\'e}}, \Pinyin{FEFF007A0068014D006E0067}{zh{\=o}ng} \Pinyin{FEFF0078006900E9}{xi{\'e}}, \Pinyin{FEFF0078006901CE006F}{xi{\v a}o} \Pinyin{FEFF0078006900E9}{xi{\'e}}, \Pinyin{FEFF007A0068014D006E0067}{zh{\=o}ng} \Pinyin{FEFF006701D4}{g{\v u}} \Pinyin{FEFF0063006800E1006E0067}{ch{\'a}ng}}{field with three slanting sides; the long, the middle, the short slant; the altitude inside}{A triangle.}{\Go{u-qimeng-009.13}{9.13}}{Mikami 70}
\TermRow{103}{梭田}{\Pinyin{FEFF00730075014D}{su{\=o}} \Pinyin{FEFF0074006900E1006E}{ti{\'a}n}}{shuttle field}{A rhombus, like a weaver's shuttle.}{\Go{u-qimeng-009.14}{9.14}, \Go{u-qimeng-M.7}{M.7}, \Go{u-qimeng-L.9}{L.9}}{}
\TermRow{104}{方五斜七}{\Pinyin{FEFF00660101006E0067}{f{\=a}ng} \Pinyin{FEFF007701D4}{w{\v u}} \Pinyin{FEFF0078006900E9}{xi{\'e}} \Pinyin{FEFF0071012B}{q{\={\i}}}}{side 5, slant 7}{The diagonal of a square of side 5 is nearly 7. In 9.15 the octagon is reckoned from it.}{\Go{u-qimeng-R.3}{R.3}, \Go{u-qimeng-009.15}{9.15}, \Go{u-qimeng-X.6}{X.6}}{Defined in \Go{u-qimeng-009.15}{9.15}}
\TermRow{105}{環田}{\Pinyin{FEFF0068007500E1006E}{hu{\'a}n} \Pinyin{FEFF0074006900E1006E}{ti{\'a}n}}{ring field}{}{\Go{u-qimeng-009.16}{9.16}}{Mikami 70}
\TermRow{106}{古法\GlossSep 徽術\GlossSep 宻率}{\Pinyin{FEFF006701D4}{g{\v u}} \Pinyin{FEFF006601CE}{f{\v a}}, \Pinyin{FEFF00680075012B}{hu{\={\i}}} \Pinyin{FEFF0073006800F9}{sh{\`u}}, \Pinyin{FEFF006D00EC}{m{\`{\i}}} \Pinyin{FEFF006C01DC}{l{\leavevmode\rlap{\raise.62ex\hbox{\kern.04em\`{}}}\"u}}}{the old method; Liu Hui's method; the precise rate}{The circumference for diameter 1: 3, \(\frac{157}{50}\) and \(\frac{22}{7}\).}{\Go{u-qimeng-E.2}{E.2}, \Go{u-qimeng-E.14}{E.14}, \Go{u-qimeng-009.16}{9.16} \dots}{Defined in \Go{u-qimeng-E.12}{E.12}, \Go{u-qimeng-E.13}{E.13}, \Go{u-qimeng-E.14}{E.14}; Mikami 70}
\GlossHead{Stores, earthworks, and buildings}
\TermRow{107}{倉\GlossSep 囤}{\Pinyin{FEFF00630101006E0067}{c{\=a}ng}, \Pinyin{FEFF006400F9006E}{d{\`u}n}}{granary; bin}{The granary has four straight walls, the bin is round.}{\Go{u-qimeng-C.3}{C.3}, \Go{u-qimeng-007.6}{7.6}, \Go{u-qimeng-010.6}{10.6}, \Go{u-qimeng-010.8}{10.8} \dots}{Defined in \Go{u-qimeng-010.1}{10.1}, \Go{u-qimeng-010.6}{10.6}}
\TermRow{108}{斛法}{\Pinyin{FEFF006800FA}{h{\'u}} \Pinyin{FEFF006601CE}{f{\v a}}}{hu divisor}{2.5 cubic chi make 1 hu.}{\Go{u-qimeng-010.1}{10.1}, \Go{u-qimeng-010.2}{10.2}, \Go{u-qimeng-010.3}{10.3}, \Go{u-qimeng-010.4}{10.4} \dots}{Defined in \Go{u-qimeng-010.1}{10.1}}
\TermRow{109}{平地聚粟\GlossSep 倚壁聚粟\GlossSep 內角聚粟}{\Pinyin{FEFF007000ED006E0067}{p{\'{\i}}ng} \Pinyin{FEFF006400EC}{d{\`{\i}}} \Pinyin{FEFF006A00F9}{j{\`u}} \Pinyin{FEFF007300F9}{s{\`u}}, \Pinyin{FEFF007901D0}{y{\v{\i}}} \Pinyin{FEFF006200EC}{b{\`{\i}}} \Pinyin{FEFF006A00F9}{j{\`u}} \Pinyin{FEFF007300F9}{s{\`u}}, \Pinyin{FEFF006E00E80069}{n{\`e}i} \Pinyin{FEFF006A006901CE006F}{ji{\v a}o} \Pinyin{FEFF006A00F9}{j{\`u}} \Pinyin{FEFF007300F9}{s{\`u}}}{millet heaped on level ground; against a wall; in an inner corner}{A cone, half a cone, a quarter of a cone.}{\Go{u-qimeng-010.2}{10.2}, \Go{u-qimeng-010.4}{10.4}, \Go{u-qimeng-010.5}{10.5}}{}
\TermRow{110}{商功}{\Pinyin{FEFF007300680101006E0067}{sh{\=a}ng} \Pinyin{FEFF0067014D006E0067}{g{\=o}ng}}{assessing labor}{The title of the fifth of the \emph{Nine Chapters}.}{\Go{u-qimeng-R.3}{R.3}, \Go{u-qimeng-C.3}{C.3}}{Wylie 171--173}
\TermRow{111}{穿地\GlossSep 堅\GlossSep 壤}{\Pinyin{FEFF0063006800750101006E}{chu{\=a}n} \Pinyin{FEFF006400EC}{d{\`{\i}}}, \Pinyin{FEFF006A00690101006E}{ji{\=a}n}, \Pinyin{FEFF007201CE006E0067}{r{\v a}ng}}{dug ground; packed earth; loose earth}{4 of ground give 3 packed and 5 loose.}{\Go{u-qimeng-E.5}{E.5}, \Go{u-qimeng-014.1}{14.1}, \Go{u-qimeng-L.3}{L.3}}{Defined in \Go{u-qimeng-014.1}{14.1}}
\TermRow{112}{袤}{\Pinyin{FEFF006D00E0006F}{m{\`a}o}}{length}{Of a wall or a canal.}{\Go{u-qimeng-014.2}{14.2}, \Go{u-qimeng-014.3}{14.3}, \Go{u-qimeng-014.4}{14.4}, \Go{u-qimeng-014.5}{14.5} \dots}{}
\TermRow{113}{程\GlossSep 人功\GlossSep 定功\GlossSep 徒}{\Pinyin{FEFF0063006800E9006E0067}{ch{\'e}ng}, \Pinyin{FEFF007200E9006E}{r{\'e}n} \Pinyin{FEFF0067014D006E0067}{g{\=o}ng}, \Pinyin{FEFF006400EC006E0067}{d{\`{\i}}ng} \Pinyin{FEFF0067014D006E0067}{g{\=o}ng}, \Pinyin{FEFF007400FA}{t{\'u}}}{norm; a man's labor; the labor that counts; laborers}{The norm depends on the season; a part is taken off for carrying away the earth.}{\Go{u-qimeng-R.3}{R.3}, \Go{u-qimeng-014.5}{14.5}, \Go{u-qimeng-014.6}{14.6} \dots}{Defined in \Go{u-qimeng-014.5}{14.5}; Cullen 61}
\TermRow{114}{方堡壔\GlossSep 圓堡壔}{\Pinyin{FEFF00660101006E0067}{f{\=a}ng} \Pinyin{FEFF006201CE006F}{b{\v a}o} \Pinyin{FEFF006401CE006F}{d{\v a}o}, \Pinyin{FEFF0079007500E1006E}{yu{\'a}n} \Pinyin{FEFF006201CE006F}{b{\v a}o} \Pinyin{FEFF006401CE006F}{d{\v a}o}}{square fort; round fort}{A square prism and a cylinder.}{\Go{u-qimeng-014.7}{14.7}, \Go{u-qimeng-014.8}{14.8}}{}
\TermRow{115}{方亭臺\GlossSep 圓亭臺\GlossSep 方臺\GlossSep 圓臺}{\Pinyin{FEFF00660101006E0067}{f{\=a}ng} \Pinyin{FEFF007400ED006E0067}{t{\'{\i}}ng} \Pinyin{FEFF007400E10069}{t{\'a}i}, \Pinyin{FEFF0079007500E1006E}{yu{\'a}n} \Pinyin{FEFF007400ED006E0067}{t{\'{\i}}ng} \Pinyin{FEFF007400E10069}{t{\'a}i}, \Pinyin{FEFF00660101006E0067}{f{\=a}ng} \Pinyin{FEFF007400E10069}{t{\'a}i}, \Pinyin{FEFF0079007500E1006E}{yu{\'a}n} \Pinyin{FEFF007400E10069}{t{\'a}i}}{square pavilion terrace; round pavilion terrace; square terrace; round terrace}{A truncated pyramid and a truncated cone.}{\Go{u-qimeng-014.9}{14.9}, \Go{u-qimeng-014.10}{14.10}, \Go{u-qimeng-020.28}{20.28}, \Go{u-qimeng-020.29}{20.29}}{Wagner 1979 3; Cullen 101}
\TermRow{116}{方錐\GlossSep 圓錐}{\Pinyin{FEFF00660101006E0067}{f{\=a}ng} \Pinyin{FEFF007A00680075012B}{zhu{\={\i}}}, \Pinyin{FEFF0079007500E1006E}{yu{\'a}n} \Pinyin{FEFF007A00680075012B}{zhu{\={\i}}}}{square pyramid; circular cone}{}{\Go{u-qimeng-014.11}{14.11}, \Go{u-qimeng-014.12}{14.12}, \Go{u-qimeng-020.30}{20.30}, \Go{u-qimeng-020.31}{20.31}}{Wagner 1979 3; Cullen 100}
\TermRow{117}{乳頭}{\Pinyin{FEFF007201D4}{r{\v u}} \Pinyin{FEFF007400F30075}{t{\'o}u}}{merlon}{One of the teeth of the battlements. By a report in the \emph{Yongle Encyclopedia} each took a little over 4.5 chi of the wall; here it is 14 chi for three.}{\Go{u-qimeng-014.13}{14.13}}{Defined in \Go{u-qimeng-014.13}{14.13}}
\TermRow{118}{水門\GlossSep 旱門}{\Pinyin{FEFF00730068007501D0}{shu{\v{\i}}} \Pinyin{FEFF006D00E9006E}{m{\'e}n}, \Pinyin{FEFF006800E0006E}{h{\`a}n} \Pinyin{FEFF006D00E9006E}{m{\'e}n}}{water gate; land gate}{}{\Go{u-qimeng-014.13}{14.13}}{}
\GlossHead{Heaps}
\TermRow{119}{堆積}{\Pinyin{FEFF00640075012B}{du{\={\i}}} \Pinyin{FEFF006A012B}{j{\={\i}}}}{heaps}{}{\Go{u-qimeng-R.3}{R.3}, \Go{u-qimeng-C.4}{C.4}}{}
\TermRow{120}{茭草}{\Pinyin{FEFF006A00690101006F}{ji{\=a}o} \Pinyin{FEFF006301CE006F}{c{\v a}o}}{hay}{Bundles of fodder stacked in rows, each with one bundle less.}{\Go{u-qimeng-017.1}{17.1}, \Go{u-qimeng-017.8}{17.8}}{}
\TermRow{121}{底子\GlossSep 每面}{\Pinyin{FEFF006401D0}{d{\v{\i}}} \Pinyin{FEFF007A01D0}{z{\v{\i}}}, \Pinyin{FEFF006D011B0069}{m{\v e}i} \Pinyin{FEFF006D006900E0006E}{mi{\`a}n}}{the bottom row; on each side}{}{\Go{u-qimeng-009.15}{9.15}, \Go{u-qimeng-017.1}{17.1}, \Go{u-qimeng-017.4}{17.4}, \Go{u-qimeng-017.5}{17.5} \dots}{}
\TermRow{122}{圓箭\GlossSep 方箭\GlossSep 心箭}{\Pinyin{FEFF0079007500E1006E}{yu{\'a}n} \Pinyin{FEFF006A006900E0006E}{ji{\`a}n}, \Pinyin{FEFF00660101006E0067}{f{\=a}ng} \Pinyin{FEFF006A006900E0006E}{ji{\`a}n}, \Pinyin{FEFF0078012B006E}{x{\={\i}}n} \Pinyin{FEFF006A006900E0006E}{ji{\`a}n}}{arrows in a round bundle; in a square bundle; the arrow in the middle}{Round about one arrow come 6, 12, 18; in the square bundle 4, 12, 20 or 1, 8, 16.}{\Go{u-qimeng-017.2}{17.2}, \Go{u-qimeng-017.3}{17.3} \dots}{Defined in \Go{u-qimeng-017.2}{17.2}, \Go{u-qimeng-017.3}{17.3}}
\TermRow{123}{三角垜\GlossSep 四角垜}{\Pinyin{FEFF00730101006E}{s{\=a}n} \Pinyin{FEFF006A006901CE006F}{ji{\v a}o} \Pinyin{FEFF0064007501D2}{du{\v o}}, \Pinyin{FEFF007300EC}{s{\`{\i}}} \Pinyin{FEFF006A006901CE006F}{ji{\v a}o} \Pinyin{FEFF0064007501D2}{du{\v o}}}{three-cornered pile; four-cornered pile}{Fruit in layers, triangles or squares.}{\Go{u-qimeng-017.4}{17.4}, \Go{u-qimeng-017.5}{17.5}, \Go{u-qimeng-017.11}{17.11}, \Go{u-qimeng-017.12}{17.12}}{Defined in \Go{u-qimeng-017.4}{17.4}, \Go{u-qimeng-017.5}{17.5}}
\TermRow{124}{立圓\GlossSep 圓毬}{\Pinyin{FEFF006C00EC}{l{\`{\i}}} \Pinyin{FEFF0079007500E1006E}{yu{\'a}n}, \Pinyin{FEFF0079007500E1006E}{yu{\'a}n} \Pinyin{FEFF0071006900FA}{qi{\'u}}}{sphere; ball}{The sphere is reckoned as \(\frac{9}{16}\) of the cube round it.}{\Go{u-qimeng-017.6}{17.6}, \Go{u-qimeng-017.13}{17.13}, \Go{u-qimeng-020.32}{20.32} \dots}{Defined in \Go{u-qimeng-017.6}{17.6}; Wagner 1978 6}
\TermRow{125}{虛積\GlossSep 虛實}{\Pinyin{FEFF0078016B}{x{\=u}} \Pinyin{FEFF006A012B}{j{\={\i}}}, \Pinyin{FEFF0078016B}{x{\=u}} \Pinyin{FEFF0073006800ED}{sh{\'{\i}}}}{the hollow volume; hollow and solid together}{}{\Go{u-qimeng-017.7}{17.7}, \Go{u-qimeng-020.8}{20.8}}{Defined in \Go{u-qimeng-017.7}{17.7}}
\GlossHead{Excess and shortfall; measures side by side}
\TermRow{126}{盈\GlossSep 剩\GlossSep 有餘}{\Pinyin{FEFF007900ED006E0067}{y{\'{\i}}ng}, \Pinyin{FEFF0073006800E8006E0067}{sh{\`e}ng}, \Pinyin{FEFF007901D20075}{y{\v o}u} \Pinyin{FEFF007900FA}{y{\'u}}}{excess; left over; too much}{}{\Go{u-qimeng-R.3}{R.3}, \Go{u-qimeng-018.1}{18.1}, \Go{u-qimeng-018.6}{18.6} \dots}{Cullen 81; Mikami 16}
\TermRow{127}{不足\GlossSep 少}{\Pinyin{FEFF006200F9}{b{\`u}} \Pinyin{FEFF007A00FA}{z{\'u}}, \Pinyin{FEFF0073006801CE006F}{sh{\v a}o}}{shortfall; short}{}{\Go{u-qimeng-R.3}{R.3}, \Go{u-qimeng-K.1}{K.1}, \Go{u-qimeng-C.4}{C.4}, \Go{u-qimeng-E.15}{E.15} \dots}{Cullen 81; Mikami 16}
\TermRow{128}{適足}{\Pinyin{FEFF0073006800EC}{sh{\`{\i}}} \Pinyin{FEFF007A00FA}{z{\'u}}}{exactly enough}{}{\Go{u-qimeng-018.3}{18.3}, \Go{u-qimeng-019.7}{19.7}}{Mikami 17}
\TermRow{129}{維乘}{\Pinyin{FEFF007700E90069}{w{\'e}i} \Pinyin{FEFF0063006800E9006E0067}{ch{\'e}ng}}{cross-multiply}{}{\Go{u-qimeng-018.1}{18.1}, \Go{u-qimeng-018.2}{18.2}, \Go{u-qimeng-018.4}{18.4}, \Go{u-qimeng-018.5}{18.5} \dots}{Cullen 83; Mikami 16}
\TermRow{130}{假令\GlossSep 令之}{\Pinyin{FEFF006A006901CE}{ji{\v a}} \Pinyin{FEFF006C00EC006E0067}{l{\`{\i}}ng}, \Pinyin{FEFF006C00EC006E0067}{l{\`{\i}}ng} \Pinyin{FEFF007A0068012B}{zh{\={\i}}}}{suppose; let it be}{The numbers that are tried.}{\Go{u-qimeng-018.6}{18.6}, \Go{u-qimeng-018.7}{18.7}, \Go{u-qimeng-018.8}{18.8} \dots}{}
\TermRow{131}{方程}{\Pinyin{FEFF00660101006E0067}{f{\=a}ng} \Pinyin{FEFF0063006800E9006E0067}{ch{\'e}ng}}{measures side by side}{Linear equations, set out in columns of rods.}{\Go{u-qimeng-R.3}{R.3}, \Go{u-qimeng-Z.2}{Z.2}, \Go{u-qimeng-C.4}{C.4}, \Go{u-qimeng-019.8}{19.8} \dots}{Cullen 7; Mikami 18}
\TermRow{132}{行}{\Pinyin{FEFF006800E1006E0067}{h{\'a}ng}}{column}{}{\Go{u-qimeng-R.2}{R.2}, \Go{u-qimeng-R.3}{R.3}, \Go{u-qimeng-R.5}{R.5}, \Go{u-qimeng-008.13}{8.13} \dots}{Mikami 18}
\TermRow{133}{正\GlossSep 負}{\Pinyin{FEFF007A006800E8006E0067}{zh{\`e}ng}, \Pinyin{FEFF006600F9}{f{\`u}}}{positive; negative}{Red and black rods; in the print a stroke goes through a negative number.}{\Go{u-qimeng-R.3}{R.3}, \Go{u-qimeng-R.5}{R.5}, \Go{u-qimeng-Z.2}{Z.2}, \Go{u-qimeng-C.4}{C.4} \dots}{Defined in \Go{u-qimeng-E.16}{E.16}; Mikami 89}
\TermRow{134}{同名\GlossSep 異名}{\Pinyin{FEFF007400F3006E0067}{t{\'o}ng} \Pinyin{FEFF006D00ED006E0067}{m{\'{\i}}ng}, \Pinyin{FEFF007900EC}{y{\`{\i}}} \Pinyin{FEFF006D00ED006E0067}{m{\'{\i}}ng}}{the same name; different names}{Of the same sign, of opposite signs.}{\Go{u-qimeng-E.15}{E.15}, \Go{u-qimeng-E.16}{E.16}, \Go{u-qimeng-E.17}{E.17}}{Defined in \Go{u-qimeng-E.16}{E.16}; Mikami 21}
\TermRow{135}{無人\GlossSep 毋人}{\Pinyin{FEFF007700FA}{w{\'u}} \Pinyin{FEFF007200E9006E}{r{\'e}n}, \Pinyin{FEFF007700FA}{w{\'u}} \Pinyin{FEFF007200E9006E}{r{\'e}n}}{no counterpart}{Literally nobody there: the place in the other column is empty. Zhu explains it as \mbox{無對,} having no counterpart, and says that \mbox{入,} enter, is a wrong reading. So Yang Hui had written in 1261, and Dai Zhen in his edition of the \emph{Nine Chapters}.}{\Go{u-qimeng-E.16}{E.16}, \Go{u-qimeng-019.3}{19.3}, \Go{u-qimeng-019.6}{19.6} \dots}{Defined in \Go{u-qimeng-E.16}{E.16}; Horng 2--7}
\TermRow{136}{同減異加\GlossSep 異減同加}{\Pinyin{FEFF007400F3006E0067}{t{\'o}ng} \Pinyin{FEFF006A006901CE006E}{ji{\v a}n} \Pinyin{FEFF007900EC}{y{\`{\i}}} \Pinyin{FEFF006A00690101}{ji{\=a}}, \Pinyin{FEFF007900EC}{y{\`{\i}}} \Pinyin{FEFF006A006901CE006E}{ji{\v a}n} \Pinyin{FEFF007400F3006E0067}{t{\'o}ng} \Pinyin{FEFF006A00690101}{ji{\=a}}}{subtract the same, add the different; subtract the different, add the same}{}{\Go{u-qimeng-019.1}{19.1}, \Go{u-qimeng-019.2}{19.2}, \Go{u-qimeng-019.3}{19.3}, \Go{u-qimeng-019.6}{19.6} \dots}{Defined in \Go{u-qimeng-E.16}{E.16}; Horng 7}
\TermRow{137}{遍乘\GlossSep 遍因}{\Pinyin{FEFF0062006900E0006E}{bi{\`a}n} \Pinyin{FEFF0063006800E9006E0067}{ch{\'e}ng}, \Pinyin{FEFF0062006900E0006E}{bi{\`a}n} \Pinyin{FEFF0079012B006E}{y{\={\i}}n}}{multiply all through}{Every number of the column.}{\Go{u-qimeng-019.1}{19.1}, \Go{u-qimeng-019.2}{19.2}, \Go{u-qimeng-019.5}{19.5}, \Go{u-qimeng-019.6}{19.6} \dots}{Mikami 18}
\TermRow{138}{直減}{\Pinyin{FEFF007A006800ED}{zh{\'{\i}}} \Pinyin{FEFF006A006901CE006E}{ji{\v a}n}}{subtract directly}{One column from the other, entry by entry.}{\Go{u-qimeng-019.1}{19.1}, \Go{u-qimeng-019.2}{19.2}, \Go{u-qimeng-019.3}{19.3}, \Go{u-qimeng-019.4}{19.4} \dots}{}
\TermRow{139}{空}{\Pinyin{FEFF006B014D006E0067}{k{\=o}ng}}{empty}{}{\Go{u-qimeng-E.6}{E.6}, \Go{u-qimeng-018.7}{18.7}, \Go{u-qimeng-019.1}{19.1}, \Go{u-qimeng-019.2}{19.2} \dots}{}
\GlossHead{Roots and the celestial element}
\TermRow{140}{開方釋鎖}{\Pinyin{FEFF006B01010069}{k{\=a}i} \Pinyin{FEFF00660101006E0067}{f{\=a}ng} \Pinyin{FEFF0073006800EC}{sh{\`{\i}}} \Pinyin{FEFF0073007501D2}{su{\v o}}}{extracting roots, opening the lock}{\mbox{釋鎖,} undoing a lock, is an old name for finding a root digit by digit.}{\Go{u-qimeng-C.4}{C.4}, \Go{u-qimeng-M.10}{M.10}, \Go{u-qimeng-M.11}{M.11}, \Go{u-qimeng-M.12}{M.12} \dots}{}
\TermRow{141}{羃}{\Pinyin{FEFF006D00EC}{m{\`{\i}}}}{square, power}{A number multiplied by itself; \mbox{立方羃,} a cube. In the \emph{Nine Chapters} the word means area.}{\Go{u-qimeng-R.3}{R.3}, \Go{u-qimeng-E.17}{E.17}, \Go{u-qimeng-019.8}{19.8}, \Go{u-qimeng-019.9}{19.9} \dots}{Defined in \Go{u-qimeng-E.17}{E.17}}
\TermRow{142}{方面}{\Pinyin{FEFF00660101006E0067}{f{\=a}ng} \Pinyin{FEFF006D006900E0006E}{mi{\`a}n}}{the side of the square}{}{\Go{u-qimeng-020.1}{20.1}, \Go{u-qimeng-020.2}{20.2}, \Go{u-qimeng-020.3}{20.3}, \Go{u-qimeng-020.4}{20.4} \dots}{}
\TermRow{143}{平方\GlossSep 立方\GlossSep 三乘方\GlossSep 四乘方}{\Pinyin{FEFF007000ED006E0067}{p{\'{\i}}ng} \Pinyin{FEFF00660101006E0067}{f{\=a}ng}, \Pinyin{FEFF006C00EC}{l{\`{\i}}} \Pinyin{FEFF00660101006E0067}{f{\=a}ng}, \Pinyin{FEFF00730101006E}{s{\=a}n} \Pinyin{FEFF0063006800E9006E0067}{ch{\'e}ng} \Pinyin{FEFF00660101006E0067}{f{\=a}ng}, \Pinyin{FEFF007300EC}{s{\`{\i}}} \Pinyin{FEFF0063006800E9006E0067}{ch{\'e}ng} \Pinyin{FEFF00660101006E0067}{f{\=a}ng}}{square; cube; third-multiplication power; fourth-multiplication power}{The last two are the fourth and the fifth power, called after the number of multiplications.}{\Go{u-qimeng-010.9}{10.9}, \Go{u-qimeng-017.11}{17.11}, \Go{u-qimeng-020.5}{20.5}, \Go{u-qimeng-020.31}{20.31} \dots}{Wylie 186; Mikami 72}
\TermRow{144}{借一筭}{\Pinyin{FEFF006A006900E8}{ji{\`e}} \Pinyin{FEFF0079012B}{y{\={\i}}} \Pinyin{FEFF0073007500E0006E}{su{\`a}n}}{borrow one rod}{It stands below the number and tells by its steps how many digits the root has.}{\Go{u-qimeng-020.1}{20.1}, \Go{u-qimeng-020.2}{20.2}}{Defined in \Go{u-qimeng-020.1}{20.1}; Mikami 13}
\TermRow{145}{超一位\GlossSep 超二位}{\Pinyin{FEFF006300680101006F}{ch{\=a}o} \Pinyin{FEFF0079012B}{y{\={\i}}} \Pinyin{FEFF007700E80069}{w{\`e}i}, \Pinyin{FEFF006300680101006F}{ch{\=a}o} \Pinyin{FEFF00E80072}{{\`e}r} \Pinyin{FEFF007700E80069}{w{\`e}i}}{skip one place; skip two places}{}{\Go{u-qimeng-020.1}{20.1}, \Go{u-qimeng-020.2}{20.2}, \Go{u-qimeng-M.14}{M.14}}{Defined in \Go{u-qimeng-020.1}{20.1}, \Go{u-qimeng-020.2}{20.2}; Mikami 75}
\TermRow{146}{上商}{\Pinyin{FEFF0073006800E0006E0067}{sh{\`a}ng} \Pinyin{FEFF007300680101006E0067}{sh{\=a}ng}}{set up the quotient}{A digit of the root, set above the number.}{\Go{u-qimeng-020.1}{20.1}, \Go{u-qimeng-020.2}{20.2}}{Defined in \Go{u-qimeng-020.1}{20.1}; Mikami 29}
\TermRow{147}{方法\GlossSep 廉法\GlossSep 隅法}{\Pinyin{FEFF00660101006E0067}{f{\=a}ng} \Pinyin{FEFF006601CE}{f{\v a}}, \Pinyin{FEFF006C006900E1006E}{li{\'a}n} \Pinyin{FEFF006601CE}{f{\v a}}, \Pinyin{FEFF007900FA}{y{\'u}} \Pinyin{FEFF006601CE}{f{\v a}}}{square divisor; edge divisor; corner divisor}{}{\Go{u-qimeng-E.18}{E.18}, \Go{u-qimeng-010.9}{10.9}, \Go{u-qimeng-017.11}{17.11} \dots}{Defined in \Go{u-qimeng-020.1}{20.1}, \Go{u-qimeng-020.2}{20.2}; Mikami 30, 31}
\TermRow{148}{退}{\Pinyin{FEFF0074007500EC}{tu{\`{\i}}}}{move back}{}{\Go{u-qimeng-E.3}{E.3}, \Go{u-qimeng-020.1}{20.1}, \Go{u-qimeng-020.2}{20.2}, \Go{u-qimeng-Y.1}{Y.1} \dots}{Mikami 75}
\TermRow{149}{從方\GlossSep 從廉}{\Pinyin{FEFF007A00F2006E0067}{z{\`o}ng} \Pinyin{FEFF00660101006E0067}{f{\=a}ng}, \Pinyin{FEFF007A00F2006E0067}{z{\`o}ng} \Pinyin{FEFF006C006900E1006E}{li{\'a}n}}{appended square; appended edge}{The coefficients of the first and of the second power, as in 17.11. The square and the edge are parts of the figure that is taken apart in the extraction of a root.}{\Go{u-qimeng-017.8}{17.8}, \Go{u-qimeng-017.9}{17.9}, \Go{u-qimeng-017.11}{17.11}, \Go{u-qimeng-017.12}{17.12} \dots}{Defined in \Go{u-qimeng-017.11}{17.11}; Wylie 183}
\TermRow{150}{天元}{\Pinyin{FEFF007400690101006E}{ti{\=a}n} \Pinyin{FEFF0079007500E1006E}{yu{\'a}n}}{celestial element}{The unknown. 立天元一爲…: set up one celestial element as … One rod is put below the place of the constant, which is the Great Ultimate.}{\Go{u-qimeng-R.3}{R.3}, \Go{u-qimeng-Z.2}{Z.2}, \Go{u-qimeng-019.9}{19.9}, \Go{u-qimeng-020.8}{20.8} \dots}{Defined in \Go{u-qimeng-020.8}{20.8}; Wylie 181; Mikami 81}
\TermRow{151}{太極}{\Pinyin{FEFF007400E00069}{t{\`a}i} \Pinyin{FEFF006A00ED}{j{\'{\i}}}}{the Great Ultimate}{The place of the constant term; Mikami calls it the great extreme. Below it follow the unknown, its square, and so on.}{\Go{u-qimeng-020.8}{20.8}}{Defined in \Go{u-qimeng-020.8}{20.8}; Mikami 91}
\TermRow{152}{段}{\Pinyin{FEFF0064007500E0006E}{du{\`a}n}}{piece}{\mbox{四段直積:} four pieces of the rectangle, four times its area.}{\Go{u-qimeng-R.3}{R.3}, \Go{u-qimeng-C.3}{C.3}, \Go{u-qimeng-E.17}{E.17}, \Go{u-qimeng-009.1}{9.1} \dots}{}
\TermRow{153}{寄左}{\Pinyin{FEFF006A00EC}{j{\`{\i}}} \Pinyin{FEFF007A007501D2}{zu{\v o}}}{set it aside on the left}{The first of two expressions for the same quantity.}{\Go{u-qimeng-019.6}{19.6}, \Go{u-qimeng-020.8}{20.8}, \Go{u-qimeng-020.9}{20.9}, \Go{u-qimeng-020.10}{20.10} \dots}{Wylie 183}
\TermRow{154}{再寄}{\Pinyin{FEFF007A00E00069}{z{\`a}i} \Pinyin{FEFF006A00EC}{j{\`{\i}}}}{set it aside again}{}{\Go{u-qimeng-020.12}{20.12}, \Go{u-qimeng-020.13}{20.13}, \Go{u-qimeng-020.17}{20.17}, \Go{u-qimeng-020.18}{20.18} \dots}{}
\TermRow{155}{相消}{\Pinyin{FEFF007800690101006E0067}{xi{\=a}ng} \Pinyin{FEFF007800690101006F}{xi{\=a}o}}{cancel against each other}{Take one expression from the other; what is left is the equation.}{\Go{u-qimeng-019.9}{19.9}, \Go{u-qimeng-020.8}{20.8}, \Go{u-qimeng-020.9}{20.9}, \Go{u-qimeng-020.10}{20.10} \dots}{Wylie 183}
\TermRow{156}{開方式\GlossSep 開方數式}{\Pinyin{FEFF006B01010069}{k{\=a}i} \Pinyin{FEFF00660101006E0067}{f{\=a}ng} \Pinyin{FEFF0073006800EC}{sh{\`{\i}}}, \Pinyin{FEFF006B01010069}{k{\=a}i} \Pinyin{FEFF00660101006E0067}{f{\=a}ng} \Pinyin{FEFF0073006800F9}{sh{\`u}} \Pinyin{FEFF0073006800EC}{sh{\`{\i}}}}{the expression whose root is to be extracted}{The equation, all on one side.}{\Go{u-qimeng-019.9}{19.9}, \Go{u-qimeng-020.8}{20.8}, \Go{u-qimeng-020.18}{20.18}, \Go{u-qimeng-020.24}{20.24} \dots}{}
\TermRow{157}{飜法\GlossSep 翻法}{\Pinyin{FEFF00660101006E}{f{\=a}n} \Pinyin{FEFF006601CE}{f{\v a}}}{reversal method}{While the root is found, the constant term changes its sign.}{\Go{u-qimeng-020.13}{20.13}, \Go{u-qimeng-020.15}{20.15}, \Go{u-qimeng-020.27}{20.27} \dots}{}
\TermRow{158}{長\GlossSep 平\GlossSep 闊}{\Pinyin{FEFF0063006800E1006E0067}{ch{\'a}ng}, \Pinyin{FEFF007000ED006E0067}{p{\'{\i}}ng}, \Pinyin{FEFF006B007500F2}{ku{\`o}}}{length; breadth; width}{長 and 平 are the two sides of a rectangle.}{\Go{u-qimeng-R.3}{R.3}, \Go{u-qimeng-E.11}{E.11}, \Go{u-qimeng-E.17}{E.17} \dots}{Defined in \Go{u-qimeng-E.17}{E.17}}
\TermRow{159}{和\GlossSep 較\GlossSep 差}{\Pinyin{FEFF006800E9}{h{\'e}}, \Pinyin{FEFF006A006900E0006F}{ji{\`a}o}, \Pinyin{FEFF006300680101}{ch{\=a}}}{sum; difference; difference}{}{\Go{u-qimeng-R.3}{R.3}, \Go{u-qimeng-R.6}{R.6}, \Go{u-qimeng-K.1}{K.1} \dots}{Defined in \Go{u-qimeng-E.17}{E.17}; Wylie 174}
\TermRow{160}{直積}{\Pinyin{FEFF007A006800ED}{zh{\'{\i}}} \Pinyin{FEFF006A012B}{j{\={\i}}}}{area of the rectangle}{}{\Go{u-qimeng-020.8}{20.8}, \Go{u-qimeng-020.19}{20.19}, \Go{u-qimeng-020.20}{20.20}, \Go{u-qimeng-020.21}{20.21} \dots}{}
\TermRow{161}{小長\GlossSep 小平\GlossSep 小積}{\Pinyin{FEFF0078006901CE006F}{xi{\v a}o} \Pinyin{FEFF0063006800E1006E0067}{ch{\'a}ng}, \Pinyin{FEFF0078006901CE006F}{xi{\v a}o} \Pinyin{FEFF007000ED006E0067}{p{\'{\i}}ng}, \Pinyin{FEFF0078006901CE006F}{xi{\v a}o} \Pinyin{FEFF006A012B}{j{\={\i}}}}{the small length; the small breadth; the small area}{Length divided by breadth, breadth divided by length, and their product, 1.}{\Go{u-qimeng-R.3}{R.3}, \Go{u-qimeng-E.17}{E.17}, \Go{u-qimeng-020.19}{20.19} \dots}{Defined in \Go{u-qimeng-E.17}{E.17}}
\TermRow{162}{股\GlossSep 弦}{\Pinyin{FEFF006701D4}{g{\v u}}, \Pinyin{FEFF0078006900E1006E}{xi{\'a}n}}{altitude; hypotenuse}{The longer leg and the long side of a right triangle. The shorter leg, 句 or \mbox{勾,} is the base.}{\Go{u-qimeng-009.3}{9.3}, \Go{u-qimeng-009.10}{9.10}, \Go{u-qimeng-009.13}{9.13}, \Go{u-qimeng-019.8}{19.8} \dots}{Mikami 21}
\TermRow{163}{弦和和}{\Pinyin{FEFF0078006900E1006E}{xi{\'a}n} \Pinyin{FEFF006800E9}{h{\'e}} \Pinyin{FEFF006800E9}{h{\'e}}}{the sum of hypotenuse and leg sum}{}{\Go{u-qimeng-019.8}{19.8}}{Defined in \Go{u-qimeng-019.8}{19.8}}
\GlossHead{Luo Shilin's words}
\TermRow{164}{識誤}{\Pinyin{FEFF007A006800EC}{zh{\`{\i}}} \Pinyin{FEFF007700F9}{w{\`u}}}{notes on mistakes}{In the text the places have a small triangle.}{\Go{u-qimeng-M.0}{M.0}}{}
\TermRow{165}{坿釋}{\Pinyin{FEFF006600F9}{f{\`u}} \Pinyin{FEFF0073006800EC}{sh{\`{\i}}}}{added explanations}{}{\Go{u-qimeng-X.0}{X.0}}{}
\TermRow{166}{案}{\Pinyin{FEFF00E0006E}{{\`a}n}}{note}{Opens a remark of his. The author's own remarks begin with \mbox{按.}}{\Go{u-qimeng-R.3}{R.3}, \Go{u-qimeng-M.1}{M.1}, \Go{u-qimeng-M.2}{M.2}, \Go{u-qimeng-M.3}{M.3} \dots}{}
\TermRow{167}{當作}{\Pinyin{FEFF00640101006E0067}{d{\=a}ng} \Pinyin{FEFF007A007500F2}{zu{\`o}}}{should be}{}{\Go{u-qimeng-001.0}{1.0}, \Go{u-qimeng-Y.1}{Y.1}, \Go{u-qimeng-M.2}{M.2}, \Go{u-qimeng-M.4}{M.4} \dots}{}
\TermRow{168}{上層\GlossSep 中層\GlossSep 下層}{\Pinyin{FEFF0073006800E0006E0067}{sh{\`a}ng} \Pinyin{FEFF006300E9006E0067}{c{\'e}ng}, \Pinyin{FEFF007A0068014D006E0067}{zh{\=o}ng} \Pinyin{FEFF006300E9006E0067}{c{\'e}ng}, \Pinyin{FEFF0078006900E0}{xi{\`a}} \Pinyin{FEFF006300E9006E0067}{c{\'e}ng}}{the upper, the middle, the lower row}{Of an expression in rods.}{\Go{u-qimeng-M.10}{M.10}, \Go{u-qimeng-M.14}{M.14}, \Go{u-qimeng-M.17}{M.17} \dots}{}
\GlossHead{Goods}
\TermRow{169}{羅\GlossSep 綾\GlossSep 錦}{\Pinyin{FEFF006C007500F3}{lu{\'o}}, \Pinyin{FEFF006C00ED006E0067}{l{\'{\i}}ng}, \Pinyin{FEFF006A01D0006E}{j{\v{\i}}n}}{gauze; twill; brocade}{Silks. \mbox{大羅:} wide gauze.}{\Go{u-qimeng-R.1}{R.1}, \Go{u-qimeng-004.2}{4.2}, \Go{u-qimeng-006.7}{6.7} \dots}{}
\TermRow{170}{絹\GlossSep 紬\GlossSep 苧絲}{\Pinyin{FEFF006A007500E0006E}{ju{\`a}n}, \Pinyin{FEFF0063006800F30075}{ch{\'o}u}, \Pinyin{FEFF007A006800F9}{zh{\`u}} \Pinyin{FEFF0073012B}{s{\={\i}}}}{plain silk; pongee; satin}{}{\Go{u-qimeng-001.5}{1.5}, \Go{u-qimeng-004.9}{4.9}, \Go{u-qimeng-005.21}{5.21} \dots}{}
\TermRow{171}{絲\GlossSep 綿子}{\Pinyin{FEFF0073012B}{s{\={\i}}}, \Pinyin{FEFF006D006900E1006E}{mi{\'a}n} \Pinyin{FEFF007A01D0}{z{\v{\i}}}}{silk thread; silk floss}{}{\Go{u-qimeng-E.6}{E.6}, \Go{u-qimeng-E.10}{E.10}, \Go{u-qimeng-003.4}{3.4} \dots}{}
\TermRow{172}{布\GlossSep 麻布\GlossSep 木綿}{\Pinyin{FEFF006200F9}{b{\`u}}, \Pinyin{FEFF006D00E1}{m{\'a}} \Pinyin{FEFF006200F9}{b{\`u}}, \Pinyin{FEFF006D00F9}{m{\`u}} \Pinyin{FEFF006D006900E1006E}{mi{\'a}n}}{cloth; hemp cloth; cotton cloth}{}{\Go{u-qimeng-R.1}{R.1}, \Go{u-qimeng-002.11}{2.11}, \Go{u-qimeng-004.10}{4.10} \dots}{}
\TermRow{173}{粟\GlossSep 黍\GlossSep 稻}{\Pinyin{FEFF007300F9}{s{\`u}}, \Pinyin{FEFF0073006801D4}{sh{\v u}}, \Pinyin{FEFF006400E0006F}{d{\`a}o}}{millet; broomcorn millet; rice in the husk}{}{\Go{u-qimeng-C.3}{C.3}, \Go{u-qimeng-E.9}{E.9}, \Go{u-qimeng-003.20}{3.20} \dots}{Cullen 30}
\TermRow{174}{米\GlossSep 粳米\GlossSep 糯米\GlossSep 細米\GlossSep 糙米\GlossSep 糲米\GlossSep 御米}{\Pinyin{FEFF006D01D0}{m{\v{\i}}}, \Pinyin{FEFF006A012B006E0067}{j{\={\i}}ng} \Pinyin{FEFF006D01D0}{m{\v{\i}}}, \Pinyin{FEFF006E007500F2}{nu{\`o}} \Pinyin{FEFF006D01D0}{m{\v{\i}}}, \Pinyin{FEFF007800EC}{x{\`{\i}}} \Pinyin{FEFF006D01D0}{m{\v{\i}}}, \Pinyin{FEFF00630101006F}{c{\=a}o} \Pinyin{FEFF006D01D0}{m{\v{\i}}}, \Pinyin{FEFF006C00EC}{l{\`{\i}}} \Pinyin{FEFF006D01D0}{m{\v{\i}}}, \Pinyin{FEFF007900F9}{y{\`u}} \Pinyin{FEFF006D01D0}{m{\v{\i}}}}{hulled grain, rice; ordinary rice; sticky rice; fine rice; brown rice; coarse hulled grain; imperial hulled grain}{}{\Go{u-qimeng-Z.1}{Z.1}, \Go{u-qimeng-003.8}{3.8}, \Go{u-qimeng-003.15}{3.15}, \Go{u-qimeng-005.16}{5.16}, \Go{u-qimeng-008.12}{8.12} \dots}{Cullen 30, 31}
\TermRow{175}{麥\GlossSep 麵\GlossSep 荳\GlossSep 粉}{\Pinyin{FEFF006D00E00069}{m{\`a}i}, \Pinyin{FEFF006D006900E0006E}{mi{\`a}n}, \Pinyin{FEFF006400F20075}{d{\`o}u}, \Pinyin{FEFF0066011B006E}{f{\v e}n}}{wheat; flour; beans; starch}{\mbox{菉荳:} mung beans.}{\Go{u-qimeng-003.10}{3.10}, \Go{u-qimeng-003.11}{3.11}, \Go{u-qimeng-005.18}{5.18}, \Go{u-qimeng-005.20}{5.20} \dots}{}
\TermRow{176}{香油\GlossSep 菜油\GlossSep 芝麻}{\Pinyin{FEFF007800690101006E0067}{xi{\=a}ng} \Pinyin{FEFF007900F30075}{y{\'o}u}, \Pinyin{FEFF006300E00069}{c{\`a}i} \Pinyin{FEFF007900F30075}{y{\'o}u}, \Pinyin{FEFF007A0068012B}{zh{\={\i}}} \Pinyin{FEFF006D00E1}{m{\'a}}}{sesame oil; rapeseed oil; sesame}{}{\Go{u-qimeng-003.9}{3.9}, \Go{u-qimeng-005.17}{5.17}, \Go{u-qimeng-008.1}{8.1} \dots}{}
\TermRow{177}{木香\GlossSep 沈香\GlossSep 降眞\GlossSep 白檀\GlossSep 檀香\GlossSep 乳香}{\Pinyin{FEFF006D00F9}{m{\`u}} \Pinyin{FEFF007800690101006E0067}{xi{\=a}ng}, \Pinyin{FEFF0063006800E9006E}{ch{\'e}n} \Pinyin{FEFF007800690101006E0067}{xi{\=a}ng}, \Pinyin{FEFF006A006900E0006E0067}{ji{\`a}ng} \Pinyin{FEFF007A00680113006E}{zh{\=e}n}, \Pinyin{FEFF006200E10069}{b{\'a}i} \Pinyin{FEFF007400E1006E}{t{\'a}n}, \Pinyin{FEFF007400E1006E}{t{\'a}n} \Pinyin{FEFF007800690101006E0067}{xi{\=a}ng}, \Pinyin{FEFF007201D4}{r{\v u}} \Pinyin{FEFF007800690101006E0067}{xi{\=a}ng}}{costus root; aloeswood; lakawood; white sandalwood; sandalwood; frankincense}{}{\Go{u-qimeng-002.5}{2.5}, \Go{u-qimeng-003.3}{3.3}, \Go{u-qimeng-003.13}{3.13}, \Go{u-qimeng-003.16}{3.16}, \Go{u-qimeng-015.1}{15.1} \dots}{}
\TermRow{178}{醮燈}{\Pinyin{FEFF006A006900E0006F}{ji{\`a}o} \Pinyin{FEFF00640113006E0067}{d{\=e}ng}}{lamps for a jiao offering}{A Daoist rite: by night, under the stars, with wine, food, and gifts, and a petition is read. So the \emph{History of the Sui} (juan 35) explains the word \mbox{醮.}}{\Go{u-qimeng-012.8}{12.8}}{Defined in \Go{u-qimeng-012.8}{12.8}}
\TermRow{179}{片腦}{\Pinyin{FEFF0070006900E0006E}{pi{\`a}n} \Pinyin{FEFF006E01CE006F}{n{\v a}o}}{borneol}{Flakes of a resin like camphor.}{\Go{u-qimeng-003.6}{3.6}, \Go{u-qimeng-005.14}{5.14}, \Go{u-qimeng-005.27}{5.27}}{}
\TermRow{180}{胡椒\GlossSep 丁香\GlossSep 茴香\GlossSep 官桂\GlossSep 桂花}{\Pinyin{FEFF006800FA}{h{\'u}} \Pinyin{FEFF006A00690101006F}{ji{\=a}o}, \Pinyin{FEFF0064012B006E0067}{d{\={\i}}ng} \Pinyin{FEFF007800690101006E0067}{xi{\=a}ng}, \Pinyin{FEFF0068007500ED}{hu{\'{\i}}} \Pinyin{FEFF007800690101006E0067}{xi{\=a}ng}, \Pinyin{FEFF006700750101006E}{gu{\=a}n} \Pinyin{FEFF0067007500EC}{gu{\`{\i}}}, \Pinyin{FEFF0067007500EC}{gu{\`{\i}}} \Pinyin{FEFF006800750101}{hu{\=a}}}{pepper; cloves; fennel; cassia bark; osmanthus flowers}{}{\Go{u-qimeng-003.2}{3.2}, \Go{u-qimeng-003.5}{3.5}, \Go{u-qimeng-003.7}{3.7}, \Go{u-qimeng-005.12}{5.12}, \Go{u-qimeng-015.6}{15.6} \dots}{}
\TermRow{181}{甘草\GlossSep 陳皮\GlossSep 人叄\GlossSep 梔子}{\Pinyin{FEFF00670101006E}{g{\=a}n} \Pinyin{FEFF006301CE006F}{c{\v a}o}, \Pinyin{FEFF0063006800E9006E}{ch{\'e}n} \Pinyin{FEFF007000ED}{p{\'{\i}}}, \Pinyin{FEFF007200E9006E}{r{\'e}n} \Pinyin{FEFF007300680113006E}{sh{\=e}n}, \Pinyin{FEFF007A0068012B}{zh{\={\i}}} \Pinyin{FEFF007A01D0}{z{\v{\i}}}}{licorice; dried tangerine peel; ginseng; gardenia fruit}{}{\Go{u-qimeng-003.12}{3.12}, \Go{u-qimeng-004.5}{4.5}, \Go{u-qimeng-005.13}{5.13}, \Go{u-qimeng-005.26}{5.26} \dots}{}
\TermRow{182}{銀朱\GlossSep 水銀\GlossSep 漆}{\Pinyin{FEFF007900ED006E}{y{\'{\i}}n} \Pinyin{FEFF007A0068016B}{zh{\=u}}, \Pinyin{FEFF00730068007501D0}{shu{\v{\i}}} \Pinyin{FEFF007900ED006E}{y{\'{\i}}n}, \Pinyin{FEFF0071012B}{q{\={\i}}}}{vermilion; mercury; lacquer}{}{\Go{u-qimeng-005.11}{5.11}, \Go{u-qimeng-005.15}{5.15}, \Go{u-qimeng-015.3}{15.3}}{}
\TermRow{183}{蜜\GlossSep 蠟}{\Pinyin{FEFF006D00EC}{m{\`{\i}}}, \Pinyin{FEFF006C00E0}{l{\`a}}}{honey; wax}{}{\Go{u-qimeng-002.6}{2.6}, \Go{u-qimeng-003.17}{3.17}, \Go{u-qimeng-005.10}{5.10}, \Go{u-qimeng-012.2}{12.2} \dots}{}
\TermRow{184}{裹\GlossSep 褁}{\Pinyin{FEFF0067007501D2}{gu{\v o}}}{parcel}{Of 2 jin 4 liang.}{\Go{u-qimeng-003.7}{3.7}, \Go{u-qimeng-005.15}{5.15}}{Defined in \Go{u-qimeng-003.7}{3.7}}
\TermRow{185}{腿裙\GlossSep 胖襖}{\Pinyin{FEFF0074007501D0}{tu{\v{\i}}} \Pinyin{FEFF007100FA006E}{q{\'u}n}, \Pinyin{FEFF007000E0006E0067}{p{\`a}ng} \Pinyin{FEFF01CE006F}{{\v a}o}}{leg skirts; padded jackets}{The leg skirts of a horseman's armor hang down over his thighs; the jackets are for foot soldiers.}{\Go{u-qimeng-008.14}{8.14}}{}
\Subhead{Works cited in the glossary}
\begingroup\small\raggedright
\noindent\hangindent=1.2em C.~Cullen, \emph{The \emph{\Pinyin{FEFF0053007500E0006E}{Su{\`a}n} \Pinyin{FEFF0073006800F9}{sh{\`u}} \Pinyin{FEFF00730068016B}{sh{\=u}}} `Writings on reckoning'}, Needham Research Institute Working Papers, 2004. \href{https://www.nri.cam.ac.uk/wp-content/uploads/2026/01/SuanshushuC.Cullen2004.pdf}{Free to read}; cited by page.\par\smallskip
\noindent\hangindent=1.2em Y.~Mikami, \emph{The Development of Mathematics in China and Japan}, Teubner, Leipzig, 1913; pages 89--91 are about Zhu Shijie and this work. Cited by page.\par\smallskip
\noindent\hangindent=1.2em A.~Wylie, Jottings on the science of the Chinese: arithmetic, \emph{North China Herald}, Shanghai, 1852; reprinted in his \emph{Chinese Researches}, Shanghai, 1897, 159--194. \href{https://archive.org/details/chineseresearche00wyliuoft}{Free to read}; cited by page of the reprint.\par\smallskip
\noindent\hangindent=1.2em K.~Chemla, Reading instructions of the past, classifying them, and reclassifying them, \emph{BJHS Themes} 5 (2020), 15--37. \href{https://doi.org/10.1017/bjt.2020.2}{Free to read}; cited by page.\par\smallskip
\noindent\hangindent=1.2em W.-S.~Horng, Zhengfu Shu and its transmission in Korea and Japan: Hwang Yun-sok vs.\ Takebe Katahiro (in Chinese), \emph{RIMS K\^oky\^uroku Bessatsu} B69 (2018), 1--15; cited by page.\par\smallskip
\noindent\hangindent=1.2em D.~B.~Wagner, An early Chinese derivation of the volume of a pyramid: Liu Hui, third century A.D., \emph{Historia Mathematica} 6 (1979), 164--188. \href{http://donwagner.dk/Pyramid/Pyramid.html}{Web edition}; cited by section.\par\smallskip
\noindent\hangindent=1.2em D.~B.~Wagner, Liu Hui and Zu Gengzhi on the volume of a sphere, \emph{Chinese Science} 3 (1978), 59--79. \href{http://donwagner.dk/SPHERE/SPHERE.html}{Web edition}; cited by section.\par\smallskip
\endgroup
\clearpage\Drop{measures}{0}{Measures, Rods, and Equations}
\Banner{EDITORIAL APPENDIX \quad / \quad 2}{Measures, Rods, and Equations}
\noindent The lists of the Essentials (\Go{u-qimeng-E.7}{E.7} to \Go{u-qimeng-E.15}{E.15}) and the rates that the problems use. The numbers lead to the passages.\par
\vskip 8pt
\noindent\begin{minipage}[t]{.48\linewidth}\small\raggedright
{\color{Ink}Length}\par\vskip 3pt\Rule\vskip 4pt
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.200\linewidth}@{\hskip .025\linewidth}>{\raggedright\arraybackslash}p{0.560\linewidth}@{\hskip .025\linewidth}>{\raggedright\arraybackslash}p{0.190\linewidth}@{}}
忽 \emph{hu}&the thread that a silkworm spins&\Go{u-qimeng-E.10}{E.10}\\
絲 \emph{si}&10 \emph{hu}&\\
毫 \emph{hao}&10 \emph{si}&\\
厘 \emph{li}&10 \emph{hao}&\\
分 \emph{fen}&10 \emph{li}&\\
寸 \emph{cun}&10 \emph{fen}&\\
尺 \emph{chi}&10 \emph{cun}&\\
丈 \emph{zhang}&10 \emph{chi}&\\
匹 \emph{pi}&a bolt of cloth, 32 or 24 \emph{chi}; also 26 and 38&\Go{u-qimeng-E.10}{E.10}, \Go{u-qimeng-006.5}{6.5}, \Go{u-qimeng-006.7}{6.7}, \Go{u-qimeng-013.2}{13.2}, \Go{u-qimeng-008.14}{8.14}\\
端 \emph{duan}&a length of cloth, 55 or 48 \emph{chi}&\Go{u-qimeng-E.10}{E.10}\\
步 \emph{bu}&5 \emph{chi}, or 6 where a \emph{li} has 300 \emph{bu}&\Go{u-qimeng-E.11}{E.11}, \Go{u-qimeng-014.2}{14.2}\\
里 \emph{li}&300 \emph{bu}&\Go{u-qimeng-E.11}{E.11}, \Go{u-qimeng-014.2}{14.2}\\
\end{tabular}\par\vskip 9pt
{\color{Ink}Fields}\par\vskip 3pt\Rule\vskip 4pt
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.200\linewidth}@{\hskip .025\linewidth}>{\raggedright\arraybackslash}p{0.560\linewidth}@{\hskip .025\linewidth}>{\raggedright\arraybackslash}p{0.190\linewidth}@{}}
步 \emph{bu}&the square of a \emph{bu}&\Go{u-qimeng-009.1}{9.1}\\
畒 \emph{mu}&240 square \emph{bu}&\Go{u-qimeng-009.1}{9.1}, \Go{u-qimeng-E.11}{E.11}\\
頃 \emph{qing}&100 \emph{mu}&\Go{u-qimeng-E.11}{E.11}\\
分 \emph{fen}, 厘 \emph{li}, 毫 \emph{hao}&a tenth, a hundredth, a thousandth of a \emph{mu}&\Go{u-qimeng-E.11}{E.11}\\
\end{tabular}\par\vskip 9pt
{\color{Ink}Parts of a whole}\par\vskip 3pt\Rule\vskip 4pt
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.200\linewidth}@{\hskip .025\linewidth}>{\raggedright\arraybackslash}p{0.560\linewidth}@{\hskip .025\linewidth}>{\raggedright\arraybackslash}p{0.190\linewidth}@{}}
中半&the middle half, \(\frac12\)&\Go{u-qimeng-E.15}{E.15}\\
少半&the lesser half, \(\frac13\)&\\
太半&the greater half, \(\frac23\)&\\
弱半&the weak half, \(\frac14\)&\\
强半&the strong half, \(\frac34\)&\\
\end{tabular}\par\vskip 9pt
\end{minipage}\hfill
\begin{minipage}[t]{.48\linewidth}\small\raggedright
{\color{Ink}Grain}\par\vskip 3pt\Rule\vskip 4pt
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.200\linewidth}@{\hskip .025\linewidth}>{\raggedright\arraybackslash}p{0.560\linewidth}@{\hskip .025\linewidth}>{\raggedright\arraybackslash}p{0.190\linewidth}@{}}
圭 \emph{gui}&6 grains of millet&\Go{u-qimeng-E.8}{E.8}\\
撮 \emph{cuo}&10 \emph{gui}&\\
抄 \emph{chao}&10 \emph{cuo}&\\
勺 \emph{shao}&10 \emph{chao}&\\
合 \emph{ge}&10 \emph{shao}&\\
升 \emph{sheng}&10 \emph{ge}&\\
㪷 \emph{dou}&10 \emph{sheng}&\\
斛 \emph{hu}, 碩 \emph{dan}&10 \emph{dou}; it fills 2.5 cubic \emph{chi}&\Go{u-qimeng-E.8}{E.8}, \Go{u-qimeng-010.1}{10.1}\\
\end{tabular}\par\vskip 9pt
{\color{Ink}Weight}\par\vskip 3pt\Rule\vskip 4pt
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.200\linewidth}@{\hskip .025\linewidth}>{\raggedright\arraybackslash}p{0.560\linewidth}@{\hskip .025\linewidth}>{\raggedright\arraybackslash}p{0.190\linewidth}@{}}
黍 \emph{shu}&a grain of broomcorn millet&\Go{u-qimeng-E.9}{E.9}\\
絫 \emph{lei}&10 \emph{shu}&\\
銖 \emph{zhu}&10 \emph{lei}&\\
分 \emph{fen}&6 \emph{zhu}&\\
兩 \emph{liang}&4 of these \emph{fen}, 24 \emph{zhu}; silver is counted in tenths, 錢 \emph{qian}, and hundredths, 分 \emph{fen}&\Go{u-qimeng-E.9}{E.9}, \Go{u-qimeng-003.6}{3.6}\\
斤 \emph{jin}&16 \emph{liang}&\\
秤 \emph{cheng}&15 \emph{jin}&\\
鈞 \emph{jun}&30 \emph{jin}&\\
碩 \emph{dan}&4 \emph{jun}, 120 \emph{jin}&\\
鋌 \emph{ding}&an ingot, 50 \emph{liang}&\Go{u-qimeng-001.4}{1.4}\\
引 \emph{yin}&a licensed load: of salt 405 \emph{jin}&\Go{u-qimeng-005.19}{5.19}\\
\end{tabular}\par\vskip 9pt
{\color{Ink}Money}\par\vskip 3pt\Rule\vskip 4pt
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.200\linewidth}@{\hskip .025\linewidth}>{\raggedright\arraybackslash}p{0.560\linewidth}@{\hskip .025\linewidth}>{\raggedright\arraybackslash}p{0.190\linewidth}@{}}
文 \emph{wen}&one copper coin, 錢&\Go{u-qimeng-001.1}{1.1}\\
貫 \emph{guan}&a string, 1,000 coins&\Go{u-qimeng-001.2}{1.2}\\
\end{tabular}\par\vskip 9pt
{\color{Ink}Circle and square}\par\vskip 3pt\Rule\vskip 4pt
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.200\linewidth}@{\hskip .025\linewidth}>{\raggedright\arraybackslash}p{0.560\linewidth}@{\hskip .025\linewidth}>{\raggedright\arraybackslash}p{0.190\linewidth}@{}}
古法&old method, circumference 3, diameter 1&\Go{u-qimeng-E.12}{E.12}\\
徽術&Liu Hui, 157 and 50&\Go{u-qimeng-E.13}{E.13}\\
宻率&Zu Chongzhi’s close rate, 22 and 7&\Go{u-qimeng-E.14}{E.14}\\
方五斜七&side 5, diagonal 7&\Go{u-qimeng-009.15}{9.15}\\
\end{tabular}\par\vskip 9pt
\end{minipage}\par

\GlossHead{Large and small numbers}
\noindent From \emph{yi} onward every name is \(10^{8}\) times the one before (\Go{u-qimeng-E.5}{E.5}); the last ones come from the Buddhist books. Of the small numbers (\Go{u-qimeng-E.6}{E.6}) the first eight are tenths of one another, and from Sand down each name is a hundred-millionth of the one before.\par
\vskip 6pt{\small\raggedright\noindent \mbox{億 \emph{yi} \(10^{8}\)} \quad \mbox{兆 \emph{zhao} \(10^{16}\)} \quad \mbox{京 \emph{jing} \(10^{24}\)} \quad \mbox{陔 \emph{gai} \(10^{32}\)} \quad \mbox{秭 \emph{zi} \(10^{40}\)} \quad \mbox{壤 \emph{rang} \(10^{48}\)} \quad \mbox{溝 \emph{gou} \(10^{56}\)} \quad \mbox{澗 \emph{jian} \(10^{64}\)} \quad \mbox{正 \emph{zheng} \(10^{72}\)} \quad \mbox{載 \emph{zai} \(10^{80}\)} \quad \mbox{極 \emph{ji} \(10^{88}\)} \quad \mbox{恒河沙 Ganges Sands \(10^{96}\)} \quad \mbox{阿僧祗 \emph{asamkhya} \(10^{104}\)} \quad \mbox{那由他 \emph{nayuta} \(10^{112}\)} \quad \mbox{不可思議 the Inconceivable \(10^{120}\)} \quad \mbox{無量數 Number Without Measure \(10^{128}\)}\par\vskip 7pt\noindent \mbox{分 \emph{fen} \(10^{-1}\)} \quad \mbox{厘 \emph{li} \(10^{-2}\)} \quad \mbox{毫 \emph{hao} \(10^{-3}\)} \quad \mbox{絲 \emph{si} \(10^{-4}\)} \quad \mbox{忽 \emph{hu} \(10^{-5}\)} \quad \mbox{微 \emph{wei} \(10^{-6}\)} \quad \mbox{纖 \emph{xian} \(10^{-7}\)} \quad \mbox{沙 Sand \(10^{-8}\)} \quad \mbox{塵 Dust \(10^{-16}\)} \quad \mbox{埃 Mote \(10^{-24}\)} \quad \mbox{渺 Faintness \(10^{-32}\)} \quad \mbox{漠 Dimness \(10^{-40}\)} \quad \mbox{糢糊 Blur \(10^{-48}\)} \quad \mbox{逡廵 Wavering \(10^{-56}\)} \quad \mbox{須臾 Moment \(10^{-64}\)} \quad \mbox{瞬息 Blink \(10^{-72}\)} \quad \mbox{彈指 Snap of the Fingers \(10^{-80}\)} \quad \mbox{刹那 Instant \(10^{-88}\)} \quad \mbox{六德 Six Virtues \(10^{-96}\)} \quad \mbox{虛 Emptiness \(10^{-104}\)} \quad \mbox{空 Void \(10^{-112}\)} \quad \mbox{淸 Clearness \(10^{-120}\)} \quad \mbox{淨 Purity \(10^{-128}\)}\par}

\GlossHead{Numbers and expressions in rods}
\noindent Units, hundreds and ten thousands stand upright, tens and thousands lie (\Go{u-qimeng-E.4}{E.4}). From six on, one rod across stands for five. A circle is an empty place.\par\smallskip
\noindent\hbox to\linewidth{\small\hbox to .1\linewidth{upright\hfil}\Tian{1}\,1\hfil\Tian{2}\,2\hfil\Tian{3}\,3\hfil\Tian{4}\,4\hfil\Tian{5}\,5\hfil\Tian{6}\,6\hfil\Tian{7}\,7\hfil\Tian{8}\,8\hfil\Tian{9}\,9}\par\smallskip
\noindent\hbox to\linewidth{\small\hbox to .1\linewidth{lying\hfil}\Tian{10}\,10\hfil\Tian{20}\,20\hfil\Tian{30}\,30\hfil\Tian{40}\,40\hfil\Tian{50}\,50\hfil\Tian{60}\,60\hfil\Tian{70}\,70\hfil\Tian{80}\,80\hfil\Tian{90}\,90}\par\medskip
\noindent From \Go{u-qimeng-019.9}{19.9} on, an expression in the unknown is written as a column: the constant on top, below it the coefficient of the unknown, then that of its square, and so on, the reverse of the order in the \emph{Sea Mirror} of Li Ye. No character stands beside the rows. A stroke through the last digit that is not zero makes a number negative. The place of the units is not marked either: 0.75 stands in the print as 075, and 4.25 as 425. The translation gives the true value; which one it is follows from the calculation.\par\medskip
\noindent\hbox to\linewidth{\small\hfil\Tian{0;1}\quad\(x\)\hfil\hfil\Tian{3136;-112;1}\quad\(3{,}136-112x+x^{2}\)\hfil\hfil\Tian{0;0;075}\quad\(0.75x^{2}\)\hfil}\par\medskip
\noindent In gates 16, 18 and 19 numbers are laid out side by side on the board. The boards are printed here as they stand in the book, from right to left, and beside them the same numbers in our digits.\par

\GlossHead{The equations with an unknown}
\noindent Zhu Shijie sets up an unknown for the first time in \Go{u-qimeng-019.9}{19.9}, and then in \Go{u-qimeng-020.8}{20.8} to \Go{u-qimeng-020.34}{20.34}. In the table \(x\) is his unknown, and the value is the one that he gives. He gives one value each time. Nine of the equations have a second positive one; it stands in the last column. In \Go{u-qimeng-020.8}{20.8} and \Go{u-qimeng-020.19}{20.19} it is the same field with length and breadth exchanged; in \Go{u-qimeng-020.14}{20.14} it belongs to another field, 52.5 by 44.8, whose ``length'' would be the shorter side. The others do not fit their problems.\par\vskip 6pt
\begingroup\small\EqLine{}{\itshape\(x\) is}{\itshape Equation}{\itshape Value}{\itshape Second value}\vskip1pt\Rule\vskip2pt
\EqLine{\Go{u-qimeng-019.9}{19.9}}{the hypotenuse}{\(7{,}105-238x+x^{2}=0\)}{35}{203}
\EqLine{\Go{u-qimeng-020.8}{20.8}}{the breadth}{\(-2{,}052+92x-x^{2}=0\)}{38}{54, the length}
\EqLine{\Go{u-qimeng-020.9}{20.9}}{the difference of the sides}{\(324-x^{2}=0\)}{18}{}
\EqLine{\Go{u-qimeng-020.10}{20.10}}{the breadth}{\(-1{,}176+25x+x^{2}=0\)}{24}{}
\EqLine{\Go{u-qimeng-020.11}{20.11}}{the sum of the sides}{\(-6{,}724+x^{2}=0\)}{82}{}
\EqLine{\Go{u-qimeng-020.12}{20.12}}{the side of the square and the diameter}{\(-2{,}268+1.75x^{2}=0\)}{36}{}
\EqLine{\Go{u-qimeng-020.13}{20.13}}{the diameter}{\(-6{,}156-104x+7x^{2}=0\)}{38}{}
\EqLine{\Go{u-qimeng-020.14}{20.14}}{the breadth}{\(-35{,}280+1{,}512x-16x^{2}=0\)}{42}{52.5}
\EqLine{\Go{u-qimeng-020.15}{20.15}}{the length}{\(-348{,}432-2{,}288x+109x^{2}=0\)}{68}{}
\EqLine{\Go{u-qimeng-020.16}{20.16}}{the breadth}{\(-4{,}704+28x+x^{2}=0\)}{56}{}
\EqLine{\Go{u-qimeng-020.17}{20.17}}{the diameter of the field}{\(10{,}647-208x+x^{2}=0\)}{91}{117}
\EqLine{\Go{u-qimeng-020.18}{20.18}}{the diameter of the pool}{\(-56{,}052+3{,}960x-47x^{2}=0\)}{18}{66.26}
\EqLine{\Go{u-qimeng-020.19}{20.19}}{breadth divided by length}{\(1-4.25x+x^{2}=0\)}{0.25}{4, length divided by breadth}
\EqLine{}{the length}{\(-1{,}024+0.25x^{2}=0\)}{64}{}
\EqLine{\Go{u-qimeng-020.20}{20.20}}{length divided by breadth}{\(-1-3.75x+x^{2}=0\)}{4}{}
\EqLine{\Go{u-qimeng-020.21}{20.21}}{the side of the large square}{\(-3{,}120-17x+x^{2}=0\)}{65}{}
\EqLine{\Go{u-qimeng-020.22}{20.22}}{the side of the small square}{\(558{,}236-x-1{,}496x^{2}+x^{4}=0\)}{28}{26.68}
\EqLine{\Go{u-qimeng-020.23}{20.23}}{the breadth}{\(-4{,}264{,}225+2{,}256x^{2}+x^{4}=0\)}{35}{}
\EqLine{\Go{u-qimeng-020.24}{20.24}}{the sum of the sides}{\(68{,}085-1{,}032x+3x^{2}=0\)}{89}{255}
\EqLine{\Go{u-qimeng-020.25}{20.25}}{the step from square to square}{\(-512+2x^{2}=0\)}{16}{}
\EqLine{\Go{u-qimeng-020.26}{20.26}}{the diameter by the old method}{\(-15{,}340{,}920+92{,}344x+6{,}498x^{2}=0\)}{42}{}
\EqLine{\Go{u-qimeng-020.27}{20.27}}{the diameter}{\(207{,}936-48x-2{,}736x^{2}+9x^{4}=0\)}{12}{12.66}
\EqLine{\Go{u-qimeng-020.28}{20.28}}{the upper side}{\(-765+18x+12x^{2}+3x^{3}=0\)}{5}{}
\EqLine{\Go{u-qimeng-020.29}{20.29}}{the height}{\(-181{,}440+10{,}192x-76x^{2}+x^{3}=0\)}{20}{}
\EqLine{\Go{u-qimeng-020.30}{20.30}}{the square root of the height}{\(-28{,}224+484x^{2}+44x^{3}+x^{4}=0\)}{6}{}
\EqLine{\Go{u-qimeng-020.31}{20.31}}{the cube root of the height}{\(-110{,}592+3{,}721x^{3}+122x^{4}+x^{5}=0\)}{3}{}
\EqLine{\Go{u-qimeng-020.32}{20.32}}{the diameter of the sphere}{\(-20{,}387{,}136+8{,}512x+688x^{2}+25x^{3}=0\)}{84}{}
\EqLine{\Go{u-qimeng-020.33}{20.33}}{the diameter of the sphere}{\(-1{,}995{,}264+28{,}320x+3{,}224x^{2}+175x^{3}=0\)}{16}{}
\EqLine{\Go{u-qimeng-020.34}{20.34}}{the side of the cube}{\(-120{,}366{,}432+339{,}444x+59{,}826x^{2}+5{,}625x^{3}=0\)}{24}{}
\endgroup

\clearpage\Drop{voice}{0}{How the English Was Made}
\Banner{EDITORIAL APPENDIX \quad / \quad 3}{How the English Was Made}
\noindent One English translation came before this one. The website Source Library, which has old books translated by AI, has had it since the spring of 2026: \emph{Sinp'y\u{o}n Sanhak kyemong}, after a Korean print of about 1660 in Harvard Library, with 154 of 155 pages in English (\href{https://sourcelibrary.org/book/sinp-yon-sanhak-kyemong-zhu}{sourcelibrary.org}). It goes page by page beside the pictures of that copy. Ours is made from Luo Shilin's print of 1839, with his notes on mistakes, his explanations, and his afterword. It stands passage by passage beside the Chinese, which was compared in two prints; the counting boards stand in it as boards, and its problems were calculated.\par\smallskip
\noindent Twenty-five pages of the other English can be read there without a key: Zhao Cheng's preface, the contents, the Essentials, and gates 1 to 4. They were read beside ours and beside the Chinese. Where the two say something different, the Chinese itself, an old commentary, or the calculation decided, twenty-four times for ours and twice for theirs, and there ours has followed. 密率 is the \emph{precise} rate (\Go{u-qimeng-E.14}{E.14}), and a number across from which there is nobody has \emph{no counterpart} (\Go{u-qimeng-E.16}{E.16}). The rest of it we have not seen. We know of no other English translation of the whole book (searched on 29 December 2026). Takebe Katahiro explained the whole of it in Japanese in 1690. Yoshio Mikami describes it on three pages of \emph{The Development of Mathematics in China and Japan} (Leipzig: Teubner, 1913, pp.~89--91), from which its English title is taken.\par
\Subhead{What the old books say about some of the words}
\noindent The writers of the prefaces speak in the words of the books that they had learned by heart, and Zhu Shijie in those of the shops and offices of his time. The translator had these sentences in Chinese beside the text. Here they are with our English.\par
\par\addvspace{6pt}\Needspace{4\baselineskip}\noindent{\color{Ink}一；數}\enspace \Go{u-qimeng-Z.1}{Z.1}\par\nobreak
{\small\hangindent=1.3em\hangafter=0\noindent 道生一，一生二，二生三，三生萬物。\ The way gives birth to one, one gives birth to two, two gives birth to three, and three gives birth to the ten thousand things. {\footnotesize(Laozi, 42)}\par}
\par\addvspace{6pt}\Needspace{4\baselineskip}\noindent{\color{Ink}成於九}\enspace \Go{u-qimeng-Z.1}{Z.1}\par\nobreak
{\small\hangindent=1.3em\hangafter=0\noindent 易變而為一，一變而為七，七變而為九。九變者，究也，乃復變而為一。\ The changing changes and becomes one, one changes and becomes seven, seven changes and becomes nine. With nine it has gone as far as it goes, and it changes back and becomes one. {\footnotesize(\emph{Liezi}, ``Heaven's Gifts'')}\par}
\par\addvspace{6pt}\Needspace{4\baselineskip}\noindent{\color{Ink}三數；十等}\enspace \Go{u-qimeng-Z.1}{Z.1}, \Go{u-qimeng-X.8}{X.8}\par\nobreak
{\small\hangindent=1.3em\hangafter=0\noindent 黃帝為法，數有十等，及其用也，乃有三焉。十等者，億、兆、京、垓、秭、壤、溝、澗、正、載；三等者，謂上、中、下也。\ The Yellow Emperor made the rule: numbers have ten grades, and they are used in three ways. The ten grades are \emph{yi}, \emph{zhao}, \emph{jing}, \emph{gai}, \emph{zi}, \emph{rang}, \emph{gou}, \emph{jian}, \emph{zheng}, \emph{zai}. The three ways are called the upper, the middle, and the lower. {\footnotesize(\emph{Notes on What Is Left of the Art of Numbers}, ascribed to Xu Yue (about 200))}\par}
\par\addvspace{6pt}\Needspace{4\baselineskip}\noindent{\color{Ink}九數之流九章是已}\enspace \Go{u-qimeng-Z.1}{Z.1}\par\nobreak
{\small\hangindent=1.3em\hangafter=0\noindent 周公制禮而有九數，九數之流，則《九章》是矣。\ The Duke of Zhou set down the rites, and so there were the nine reckonings. What has flowed down from the nine reckonings is the \emph{Nine Chapters}. {\footnotesize(Liu Hui, preface to the \emph{Nine Chapters} (263))}\par}
\par\addvspace{6pt}\Needspace{4\baselineskip}\noindent{\color{Ink}六藝}\enspace \Go{u-qimeng-Z.1}{Z.1}\par\nobreak
{\small\hangindent=1.3em\hangafter=0\noindent 三曰六藝：禮、樂、射、御、書、數。\ The third is the six arts: rites, music, archery, driving, writing, and numbers. {\footnotesize(\emph{Rites of Zhou}, the Minister of the Multitude)}\par}
\par\addvspace{6pt}\Needspace{4\baselineskip}\noindent{\color{Ink}敎國子；九數}\enspace \Go{u-qimeng-Z.1}{Z.1}, \Go{u-qimeng-E.1}{E.1}, \Go{u-qimeng-005.0}{5.0}\par\nobreak
{\small\hangindent=1.3em\hangafter=0\noindent 養國子以道，乃教之六藝：一曰五禮，二曰六樂，三曰五射，四曰五馭，五曰六書，六曰九數。\ He brings up the sons of the state in the way and teaches them the six arts: first the five rites, second the six kinds of music, third the five ways of shooting, fourth the five ways of driving, fifth the six kinds of writing, sixth the nine reckonings. {\footnotesize(\emph{Rites of Zhou}, the Protector)}\par}
\par\addvspace{6pt}\Needspace{4\baselineskip}\noindent{\color{Ink}賔賢能}\enspace \Go{u-qimeng-Z.1}{Z.1}\par\nobreak
{\small\hangindent=1.3em\hangafter=0\noindent 以鄉三物教萬民而賓興之\ By the three things of the districts he teaches the people, and those who do well he receives as guests and sends up. {\footnotesize(\emph{Rites of Zhou}, the Minister of the Multitude)}\par}
\par\addvspace{6pt}\Needspace{4\baselineskip}\noindent{\color{Ink}靡有孑遺}\enspace \Go{u-qimeng-Z.2}{Z.2}\par\nobreak
{\small\hangindent=1.3em\hangafter=0\noindent 周餘黎民、靡有孑遺。\ Of the people that were left to Zhou, not a single one remains. {\footnotesize(\emph{Songs}, ``The Milky Way'')}\par}
\par\addvspace{6pt}\Needspace{4\baselineskip}\noindent{\color{Ink}陰陽之消長}\enspace \Go{u-qimeng-Z.2}{Z.2}\par\nobreak
{\small\hangindent=1.3em\hangafter=0\noindent 日往則月來，月往則日來，日月相推而明生焉；寒往則暑來，暑往則寒來，寒暑相推而歲成焉。\ When the sun goes the moon comes, when the moon goes the sun comes; sun and moon push each other on, and so there is light. When the cold goes the heat comes, when the heat goes the cold comes; cold and heat push each other on, and so the year is made. {\footnotesize(The \emph{Changes}, ``Appended Statements'' II)}\par}
\par\addvspace{6pt}\Needspace{4\baselineskip}\noindent{\color{Ink}變通}\enspace \Go{u-qimeng-Z.2}{Z.2}, \Go{u-qimeng-L.11}{L.11}\par\nobreak
{\small\hangindent=1.3em\hangafter=0\noindent 變通者，趣時者也。\ To change and get through is to go with the times. {\footnotesize(The \emph{Changes}, ``Appended Statements'' II)}\par}
\par\addvspace{6pt}\Needspace{4\baselineskip}\noindent{\color{Ink}隱微}\enspace \Go{u-qimeng-Z.2}{Z.2}\par\nobreak
{\small\hangindent=1.3em\hangafter=0\noindent 探賾索隱，鉤深致遠\ To search what is tangled and look for what is hidden, to hook up what is deep and reach what is far. {\footnotesize(The \emph{Changes}, ``Appended Statements'' I)}\par}
\par\addvspace{6pt}\Needspace{4\baselineskip}\noindent{\color{Ink}拔茅連茹}\enspace \Go{u-qimeng-R.5}{R.5}, \Go{u-qimeng-Z.2}{Z.2}\par\nobreak
{\small\hangindent=1.3em\hangafter=0\noindent 拔茅茹，以其彙，征吉。\ Pull up the grass, and the roots come along, all of one kind. To set out is good. {\footnotesize(The \emph{Changes}, ``Getting Through'' (Tai), first line)}\par}
{\small\hangindent=1.3em\hangafter=0\noindent 茅之為物，拔其根而相牽引者也。茹，相牽引之貌也。\ Grass is a thing whose roots, when it is pulled up, draw one another along. \emph{Ru} is the look of drawing one another along. {\footnotesize(Wang Bi (226--249) on this line)}\par}
\par\addvspace{6pt}\Needspace{4\baselineskip}\noindent{\color{Ink}啓蒙}\enspace\emph{introduction}\par\nobreak
{\small\hangindent=1.3em\hangafter=0\noindent 匪我求童蒙，童蒙求我。\ It is not I who go looking for the young one in the dark. The young one in the dark comes looking for me. {\footnotesize(The \emph{Changes}, ``In the Dark'' (Meng))}\par}
\par\addvspace{6pt}\Needspace{4\baselineskip}\noindent{\color{Ink}豕亥；魚豕}\enspace \Go{u-qimeng-R.4}{R.4}, \Go{u-qimeng-K.1}{K.1}, \Go{u-qimeng-X.00}{X.00}\par\nobreak
{\small\hangindent=1.3em\hangafter=0\noindent 夫己與三相近，豕與亥相似。\ 己 is close to \mbox{三,} and 豕 looks like \mbox{亥.} {\footnotesize(\emph{Annals of Lü Buwei} (239 BC), ``On Looking into What Is Told'': a scribe had made ``three pigs'' of a date)}\par}
{\small\hangindent=1.3em\hangafter=0\noindent 書三寫，魚成魯\ Copy a book three times, and \mbox{魚,} fish, has become \mbox{魯,} Lu. {\footnotesize(Ge Hong, \emph{Baopuzi} (about 320), ``Far Reading'')}\par}
\par\addvspace{6pt}\Needspace{4\baselineskip}\noindent{\color{Ink}游藝；游秇；游蓺}\enspace \Go{u-qimeng-K.1}{K.1}, \Go{u-qimeng-L.12}{L.12}\par\nobreak
{\small\hangindent=1.3em\hangafter=0\noindent 依於仁，游於藝。\ Lean on what is humane, and roam in the arts. {\footnotesize(\emph{Analects} 7)}\par}
\par\addvspace{6pt}\Needspace{4\baselineskip}\noindent{\color{Ink}赤水遺珍}\enspace \Go{u-qimeng-L.1}{L.1}\par\nobreak
{\small\hangindent=1.3em\hangafter=0\noindent 黃帝遊乎赤水之北，登乎崐崘之丘，而南望，還歸，遺其玄珠。\ The Yellow Emperor was traveling north of the Red River. He climbed the heights of Kunlun and looked out to the south, and on the way home he lost his dark pearl. {\footnotesize(\emph{Zhuangzi}, ``Heaven and Earth'')}\par}
\par\addvspace{6pt}\Needspace{4\baselineskip}\noindent{\color{Ink}濫觴}\enspace \Go{u-qimeng-L.8}{L.8}\par\nobreak
{\small\hangindent=1.3em\hangafter=0\noindent 其源可以濫觴\ At its source it can just float a wine cup. {\footnotesize(\emph{Xunzi}, ``The Way of the Son'', about the Yangzi)}\par}
\par\addvspace{6pt}\Needspace{4\baselineskip}\noindent{\color{Ink}重句；測海}\enspace \Go{u-qimeng-Z.1}{Z.1}\par\nobreak
{\small\hangindent=1.3em\hangafter=0\noindent 度高者重表，測深者累矩，孤離者三望，離而又旁求者四望。\ To measure heights, use paired poles; to measure depths, use gnomons one above the other; for something isolated at a distance, take three sightings; for something at a distance that one must also locate to the side, take four sightings. {\footnotesize(Liu Hui, preface to the \emph{Nine Chapters} (263))}\par}
\par\addvspace{6pt}\Needspace{4\baselineskip}\noindent{\color{Ink}解；庫務}\enspace \Go{u-qimeng-007.1}{7.1}\enspace\emph{pawnshop}\par\nobreak
{\small\hangindent=1.3em\hangafter=0\noindent 江北人謂「以物質錢」爲「解庫」，江南人謂爲「質庫」。\ North of the river people say \emph{jieku} for ``lending money on things''; south of the river they say \emph{zhiku}. {\footnotesize(Wu Zeng, \emph{Notes from the Studio of Being Able to Change} (12th century), 2)}\par}
\par\addvspace{6pt}\Needspace{4\baselineskip}\noindent{\color{Ink}折變}\enspace \Go{u-qimeng-R.6}{R.6}, \Go{u-qimeng-C.2}{C.2}, \Go{u-qimeng-M.5}{M.5}, \Go{u-qimeng-M.6}{M.6}\enspace\emph{conversion}\par\nobreak
{\small\hangindent=1.3em\hangafter=0\noindent 其入有常物，而一時所輸則變而取之，使其直輕重相當，謂之「折變」。\ What is paid in are fixed things. When at some time something else is delivered, it is changed and taken in their place, and what it is worth is made to match. This is called \emph{zhebian}. {\footnotesize(\emph{History of Song}, treatise on food and money)}\par}
\par\addvspace{6pt}\Needspace{4\baselineskip}\noindent{\color{Ink}舶司；市舶司}\enspace \Go{u-qimeng-R.6}{R.6}, \Go{u-qimeng-007.8}{7.8}, \Go{u-qimeng-007.9}{7.9}, \Go{u-qimeng-007.10}{7.10}\enspace\emph{the shipping office}\par\nobreak
{\small\hangindent=1.3em\hangafter=0\noindent 提舉市舶司，掌蕃貨海舶征榷貿易之事，以來遠人，通遠物。\ The superintendent of the shipping office is in charge of foreign goods and seagoing ships, of duties and trade, so that people come from far away and things from far away get through. {\footnotesize(\emph{History of Song}, treatise on offices)}\par}
\par\addvspace{6pt}\Needspace{4\baselineskip}\noindent{\color{Ink}乳頭}\enspace \Go{u-qimeng-014.13}{14.13}\enspace\emph{merlon}\par\nobreak
{\small\hangindent=1.3em\hangafter=0\noindent 城上極是尖狹，有不及一尺濶者，其上不能容立一人，及無乳頭，㝷於城上裏邊用鍬钁直削向下三尺，以代乳頭。\ On top the wall was very sharp and narrow, at places not even one \emph{chi} wide, so that not one man could stand on it; and where there were no merlons (\emph{rutou}), they cut straight down three \emph{chi} with mattocks on the inner side of the top, in place of merlons. {\footnotesize(\emph{Record of the Defense of a City} (12th century), 3)}\par}
\par\addvspace{6pt}\Needspace{4\baselineskip}\noindent{\color{Ink}無人}\enspace \Go{u-qimeng-E.16}{E.16}, \Go{u-qimeng-019.3}{19.3}, \Go{u-qimeng-L.7}{L.7}\enspace\emph{no counterpart}\par\nobreak
{\small\hangindent=1.3em\hangafter=0\noindent 鄰位無算可入，故云：正無入者仍為正，負無入者仍為負。古本誤刻無人者，非。\ The neighboring place has no rods that could go in. So he says: a positive with nothing going in stays positive, a negative with nothing going in stays negative. The old copies wrongly print \mbox{無人,} and that is not right. {\footnotesize(Yang Hui, \emph{Nine Chapters Explained in Detail} (1261))}\par}
\Subhead{What the translator was asked}
\noindent The whole book was translated by an AI model, OpenAI's GPT-6.2 Sol, at its highest effort. It was given the Chinese in whole paragraphs, the quotations above, the glossary of this edition, and rules. It was first told this:\par
\smallskip\begingroup\small\setlength\parskip{2pt}
\noindent Translate these passages from an old Chinese book of mathematics into English. In every passage somebody is talking, to people who know what the talk is about. Read it until you see what is going on, and then say it in English in one go, the way they would say it today.\par
\noindent Be aware that a lot of translations of these old works have a strange history behind them. You are trying to get across to the modern reader, in modern terms, what the author actually meant to say, while honoring the symbolism, the terminology, the culture and everything else that was particular to the author and the life they had. None of that is erased. Choose words that mean to the modern reader, or at least clearly show the modern reader, what the author was actually saying, with the connotations the author intended, even where a traditional translation has it differently.\par
\endgroup\smallskip
\noindent And about exactness:\par
\smallskip\begingroup\small\setlength\parskip{2pt}
\noindent The readers rely on every sentence of yours as if it were the author's. Every sentence is translated in full: nothing left out, nothing shortened, nothing added, no explanation, no bracket of yours; what needs explaining goes into the notes. Quantifiers, conditions, negations and comparisons keep their exact force \mbox{(皆} all, 各 each, 凡 in every case, 莫不 none that does not, 不可 cannot, 不滿 less than). A mistake of the original is translated as it stands and entered in the notes as slip. Where he says nothing but a rule for calculating, it is a plain rule in English too: ``Method: ...'' with short imperatives.\par
\endgroup\smallskip
\noindent The whole instruction is in the \href{https://github.com/KokunoYumeto/chinese-mathematical-classics}{project's repository}.\par
\clearpage\Drop{edition}{0}{Text, Sources, and Credits}
\Banner{EDITORIAL APPENDIX \quad / \quad 4}{Text, Sources, and Credits}
\noindent This reader contains the whole of the \emph{Suanxue qimeng} (算學啓蒙) in Chinese and English: the three prefaces, the contents, the Essentials, the twenty gates with their 259 problems, two problems of Yang Hui that the Korean editor added, and the notes on mistakes, the explanations and the afterword of Luo Shilin. A problem with its answer and its method is one passage. Its number gives the gate and the problem, so that 7.11 is problem 11 of Gate 7.

\Subhead{The book and its prints}
Zhao Cheng had the book printed at Yangzhou in 1299, for Zhu Shijie, who came from the country around today's Beijing. In Korea it was one of the books on which the calculators of the state were examined. In Japan it was printed in 1658, in 1672 with notes, and in 1690 with the long commentary of Takebe Katahiro. In China it was lost. In the 1830s Luo Shilin got a copy from Beijing, of the Korean print that Kim Sijin had made in 1660. He had it cut again, page for page and somewhat smaller, and it came out in 1839 at Yangzhou, where the first print had been made. Where he held the print to be wrong he changed nothing. He put a small triangle beside the character and listed the places at the end.

\Subhead{The Chinese text}
The text is that of Luo Shilin's print of 1839, read from the copy of Peking University (\href{https://archive.org/details/02094060.cn}{volume 1} and \href{https://archive.org/details/02094061.cn}{volumes 2 and 3} at the Internet Archive). Twelve pages are missing in that scan: leaves 29 and 30 of volume~1 and leaves 25, 26, 33 and 34 of volume~3. They were read in a copy of the \href{https://rmda.kulib.kyoto-u.ac.jp/en/item/rb00028723}{Mathematics Library of Kyoto University}, a print of 1871 for which the Jiangnan Arsenal had that of 1839 traced and cut anew. The order of the parts is also that of the Kyoto copy. Every page was read twice, by two readers who did not see each other's work, and every place where they differ was looked up in both prints.\par
What is small in the print is small here. The punctuation is ours. A character that the print only writes in another way has its usual form here, except where the prefaces and notes speak about the character itself. A remark that runs over the end of a column stands in one piece. Luo's triangles are not repeated in the text; the table below names the places. The boards and expressions in counting rods and the nine drawings of fields were made anew after the print, the fields in their true proportions.

\Subhead{Places where the print itself does not fit}
Every problem was calculated from the numbers of its question, and so were the numbers in the methods and every expression in rods. In 33 passages a figure or a word is at odds with the calculation or the sense. The Chinese text keeps it, and a note in the translation beginning ``this edition'' says what is needed. The table lists these places. \textsf{L} marks those that Luo Shilin has in his \Go{u-qimeng-M.0}{notes on mistakes}. Each of the others was looked up in both prints.\par\smallskip
\begingroup\small\setlength{\parskip}{0pt}\noindent\SlipLine{\itshape Passage}{\itshape In the print}{\itshape Needed}{\itshape Why}\vskip1pt\Rule\vskip2pt
\SlipLine{\Go{u-qimeng-R.3}{R.3}}{柘}{䄷}{The character of the \emph{Shuowen} for the weight \emph{dan} is written with 禾, grain, and not with 木, wood.}
\SlipLine{\Go{u-qimeng-Z.1}{Z.1}}{重羌}{重差, double differences \textsf{L}}{The name of the method in the \emph{Nine Chapters}.}
\SlipLine{\Go{u-qimeng-Z.3}{Z.3}}{趙城亢鎮}{元鎮, Yuanzhen \textsf{L}}{Zhao Cheng's style; the preface to the \emph{Jade Mirror} has it so.}
\SlipLine{\Go{u-qimeng-K.2}{K.2}}{仝南道, 仝州}{全, twice \textsf{L}}{Jeonju in Jeolla.}
\SlipLine{\Go{u-qimeng-E.2}{E.2}}{四一二十一}{四一二十二 \textsf{L}}{10 by 4 is 2, with 2 left over.}
\SlipLine{\Go{u-qimeng-005.27}{5.27}}{䐉, fat}{腦, borneol \textsf{L}}{The question speaks of 片腦.}
\SlipLine{\Go{u-qimeng-006.4}{6.4}}{錢數, the coins}{銀數, the silver}{One has silver in this problem and coins in 6.2.}
\SlipLine{\Go{u-qimeng-007.2}{7.2}}{35}{25}{Method and answer are for 25.}
\SlipLine{\Go{u-qimeng-007.3}{7.3}}{幾何日, how many days}{月, months}{The interest and the answer go by the month.}
\SlipLine{\Go{u-qimeng-008.13}{8.13}}{石下, stone below}{右下, right below \textsf{L}}{The numbers stand in the right column.}
\SlipLine{\Go{u-qimeng-008.15}{8.15}}{左, left, three times}{右, right \textsf{L}}{The number of dou stand on the right.}
\SlipLine{\Go{u-qimeng-009.14}{9.14}}{the line in the drawing}{across the field \textsf{L}}{The width is meant; the line runs along the length.}
\SlipLine{\Go{u-qimeng-010.9}{10.9}}{列米, the hulled grain}{粟, the millet}{The question has millet.}
\SlipLine{\Go{u-qimeng-012.4}{12.4}}{交換, exchange}{各減, take away from each \textsf{L}}{Exchanging one would make the difference twice as large.}
\SlipLine{\Go{u-qimeng-013.2}{13.2}}{1,428 zhang}{1,428 chi}{$54\times26+24=1{,}428$}
\SlipLine{\Go{u-qimeng-015.5}{15.5}}{五億七千六百}{五億七千六百萬}{$100{,}000\times5{,}760=576{,}000{,}000$}
\SlipLine{\Go{u-qimeng-016.1}{16.1}}{𦟛}{牖, window \textsf{L}}{Doors and windows are meant.}
\SlipLine{\Go{u-qimeng-016.5}{16.5}}{小, small}{少, few \textsf{L}}{Take from the more and add to the fewer.}
\SlipLine{\Go{u-qimeng-016.7}{16.7}}{右行 beside both columns}{左行, left column}{The column with 13 and 18 is the left one.}
\SlipLine{\Go{u-qimeng-018.7}{18.7}}{2 dou 4 sheng}{3 dou 4 sheng}{He drinks 3 dou 4 sheng at every blossom: $60-34=26$.}
\SlipLine{\Go{u-qimeng-020.4}{20.4}}{全步, whole bu}{全尺, whole chi}{The question counts in chi.}
\SlipLine{\Go{u-qimeng-020.5}{20.5}}{全步, whole bu}{全尺, whole chi}{The same.}
\SlipLine{\Go{u-qimeng-020.8}{20.8}}{2,052}{$-2{,}052$ \textsf{L}}{$-2{,}052+92x-x^2=0$ for $x=38$}
\SlipLine{\Go{u-qimeng-020.10}{20.10}}{1,176}{$-1{,}176$ \textsf{L}}{$-1{,}176+25x+x^2=0$ for $x=24$}
\SlipLine{\Go{u-qimeng-020.11}{20.11}}{以減云數}{內減云數 \textsf{L}}{30 is taken from the sum, not the other way round.}
\SlipLine{\Go{u-qimeng-020.14}{20.14}}{以 before 十六}{以 before 減 \textsf{L}}{The product is taken from 1,512.}
\SlipLine{\Go{u-qimeng-020.19}{20.19}}{the $-1$ under the 5 of 425}{under the 4 \textsf{L}}{425 is 4.25, and the ones stand under the ones.}
\SlipLine{\Go{u-qimeng-020.20}{20.20}}{3.75}{$-3.75$ \textsf{L}}{$-1-3.75x+x^2=0$ for $x=4$}
\SlipLine{\Go{u-qimeng-020.21}{20.21}}{以減較步}{內減較步 \textsf{L}}{The difference is taken from the side.}
\SlipLine{}{17}{$-17$ \textsf{L}}{$x(x-17)=-17x+x^2$}
\SlipLine{\Go{u-qimeng-020.24}{20.24}}{$-4$}{4 \textsf{L}}{$4(129-x)^2=66{,}564-1{,}032x+4x^2$}
\SlipLine{\Go{u-qimeng-020.25}{20.25}}{步, bu}{以, with it \textsf{L}}{The difference is the unknown and has no number yet.}
\SlipLine{\Go{u-qimeng-020.33}{20.33}}{1,995,264}{$-1{,}995{,}264$}{$86{,}368-2{,}081{,}632=-1{,}995{,}264$}
\SlipLine{\Go{u-qimeng-Y.1}{Y.1}}{五丈, 5 zhang; 丈當作步}{三丈, 3 zhang \textsf{L}}{3 zhang are the 5 bu of the method; \emph{zhang} is right.}
\endgroup

\Subhead{The English text}
The English is an AI translation of every passage, made in December 2026. It says in the words of today what the Chinese says, and keeps its images. The \Go{voice}{pages on the translation} show what the translator was asked and what the old books say about some of the words. The measures keep their Chinese names; their sizes are in the \Go{measures}{table of measures}. Expressions in rods stand as formulas in the English, and boards stand beside the same numbers in our digits.

\Subhead{Books and papers on this work}
\begingroup\small\setlength\parskip{2pt}
\noindent Yoshio Mikami, \emph{The Development of Mathematics in China and Japan}, Leipzig 1913, pp.~89--91.\par
\noindent \emph{Sinp'y\u{o}n Sanhak kyemong}, by Zhu Shijie, on the website Source Library, 2026: an English translation, made by AI, of the pages of a Korean print of about 1660 in Harvard Library; 154 of 155 pages, \href{https://sourcelibrary.org/book/sinp-yon-sanhak-kyemong-zhu}{sourcelibrary.org/book/sinp-yon-sanhak-kyemong-zhu}.\par
\noindent Lam Lay-Yong, Chu Shih-chieh's \emph{Suan-hsüeh ch'i-meng}, \emph{Archive for History of Exact Sciences} 21 (1979), 1--31, \href{https://doi.org/10.1007/BF00327871}{doi:10.1007/BF00327871}.\par
\noindent Ho Peng-Yoke, Chu Shih-chieh, \emph{Dictionary of Scientific Biography}: his two books and their prints.\par
\noindent Morimoto Mitsuo, The \emph{Suanxue Qimeng} and Its Influence on Japanese Mathematics, in \emph{Seki, Founder of Modern Mathematics in Japan}, 2013, 119--132, \href{https://doi.org/10.1007/978-4-431-54273-5_9}{doi:10.1007/978-4-431-54273-5\_9}.\par
\noindent Hong Sung Sa, Hong Young Hee and Lee Seung On, two papers on the mathematics of the book, \emph{Journal for History of Mathematics} 26 (2013), 123--130 and 323--328, \href{https://doi.org/10.14477/jhm.2013.26.2_3.123}{doi:10.14477/jhm.2013.26.2\_3.123} and \href{https://doi.org/10.14477/jhm.2013.26.5_6.323}{doi:10.14477/jhm.2013.26.5\_6.323}.\par
\noindent Hong Sung Sa and Hong Young Hee, on a Korean book of notes to it, \emph{Journal for History of Mathematics} 22 (2009), no.~2, 1--12 (in Korean).\par
\noindent Wang Qingxiang, How the \emph{Suanxue qimeng} was received in Korea, \emph{S\={u}gakushi kenky\={u}} 151 (1996), 1--8 (in Japanese).\par
\noindent V. K. Zharov, On the ``Introduction'' to the \emph{Suanxue qimeng}, \emph{Istoriko-matematicheskie issledovaniya}, second series, 6 (41), 2001 (in Russian).\par
\noindent Gao Feng and others, an edition of the \emph{Suanxue qimeng} with corrections and notes, Zhongzhou guji chubanshe, 2020 (in Chinese).\par
\noindent Karine Chemla, \emph{Suanxue Qimeng}, in \emph{Encyclopaedia of the History of Science, Technology, and Medicine in Non-Western Cultures}, 2016, 4075--4076.\par
\noindent Wann-Sheng Horng, Zhengfu Shu and Its Transmission in Korea and Japan, \emph{RIMS Kôkyûroku Bessatsu} B69 (2018), 1--15 (in Chinese): the rule of signs in \Go{u-qimeng-E.16}{E.16}.\par\endgroup

\Subhead{Translation, Punctuation, and Editing}
\begingroup\small
\noindent Anthropic Claude Opus~5.6 (effort low) and Claude Sonnet~5.6 (effort low) read the pages of the print. Claude Opus~5.6 (effort max) settled the places where they differ, read the rods, calculated the problems, chose the technical words, wrote the glossary, drew the figures, and made this reader. Claude Opus~5.6 (effort medium) set the punctuation; a program found the characters the same before and after. OpenAI GPT-6.2 Sol (reasoning effort max) translated the whole from the Chinese. Claude Opus~5.6 (effort medium) then read the English beside the Chinese from beginning to end, and Claude Opus~5.6 (effort max) made the corrections. All of this was done in December 2026.\par\smallskip
\noindent The work, its prefaces, and its notes are in the public domain. The outlines of the Chinese characters come from the fonts Noto Serif CJK (SIL Open Font License 1.1) and Jigmo (CC0). The data files, the calculation, the instruction for the translation, and the records of the reading are in the \href{https://github.com/KokunoYumeto/chinese-mathematical-classics}{project's repository}. Corrections and better words are welcome there, as an issue.\par\endgroup

\end{document}